\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=26mm,right=26mm,top=26mm,bottom=26mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{microtype,graphicx,booktabs,longtable,array,tabularx}
\usepackage[dvipsnames]{xcolor}
\usepackage{enumitem,fancyhdr,titlesec}
\definecolor{InkBlue}{HTML}{173B54}
\definecolor{Accent}{HTML}{166562}
\definecolor{Muted}{HTML}{445460}
\definecolor{inklink}{HTML}{173B54}
\definecolor{ink}{HTML}{173B54}
\usepackage[unicode,colorlinks=true,linkcolor=InkBlue,citecolor=Accent,urlcolor=Accent,bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Local Projective Spaces and Borcherds Lie Algebras},pdfauthor={Zhijie Dong},pdfsubject={Local projective spaces, symplectic leaves, central fibres and the Gindikin-Karpelevich formula}}
\setlist{topsep=5pt,itemsep=3pt,parsep=1pt}
\renewcommand{\thesection}{\Roman{chapter}.\arabic{section}}
\newcounter{chapter}
\renewcommand{\thechapter}{\Roman{chapter}}
\newcommand{\partkey}{front}
\renewcommand{\theHsection}{\partkey.\arabic{section}}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\LocalAppendix}{%
  \setcounter{section}{0}%
  \renewcommand{\thesection}{\thechapter.\Alph{section}}%
  \renewcommand{\theHsection}{\partkey.app.\arabic{section}}}
\allowdisplaybreaks[2]
\newcommand{\runhead}{Introduction}
\titleformat{\section}{\large\bfseries\color{InkBlue}}{\thesection}{.7em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{.7em}{}
\titleformat{\subsubsection}{\normalsize\itshape}{\thesubsubsection}{.7em}{}
\titlespacing*{\section}{0pt}{16pt plus 3pt minus 2pt}{7pt}
\titlespacing*{\subsection}{0pt}{12pt plus 2pt minus 2pt}{5pt}
\titlespacing*{\subsubsection}{0pt}{9pt plus 1pt}{4pt}
\makeatletter
\def\toclevel@section{2}
\def\toclevel@subsection{3}
\def\toclevel@subsubsection{4}
\def\toclevel@paragraph{5}
\makeatother
\newcommand{\partband}{}
\newcommand{\paperpart}[2]{%
  \bookmark[level=0,dest=chapter.\arabic{chapter}]{Part #1. #2}%
  \noindent{\sffamily\bfseries\color{InkBlue}PART \MakeUppercase{#1}\enspace
     \textcolor{Muted}{\textbar}\enspace #2}\par
  \nobreak\vspace{9pt}}
\newcommand{\startchapter}[3]{%
  \clearpage\setcounter{section}{0}\setcounter{theorem}{0}\setcounter{equation}{0}%
  \renewcommand{\partkey}{#1}\refstepcounter{chapter}\label{ch:#1}%
  \partband
  \bookmark[level=1,dest=chapter.\arabic{chapter}]{\thechapter. #2}%
  \renewcommand{\runhead}{\thechapter.\enspace #3}%
  \thispagestyle{plain}%
  \noindent{\sffamily\small\bfseries\color{Accent}\MakeUppercase{Chapter \thechapter}}\par
  \nobreak\vspace{4pt}{\LARGE\color{InkBlue}\bfseries\raggedright\hyphenpenalty=10000\exhyphenpenalty=10000\noindent #2\par}%
  \nobreak\vspace{3pt}{\color{Accent}\hrule height .6pt}\nobreak\medskip}
\newcommand{\chapref}[1]{\hyperref[ch:#1]{Chapter~\ref*{ch:#1}}}
\newcommand{\chapline}[3]{%
  \noindent\hyperref[#1]{\makebox[3.2em][l]{#2}#3}\nobreak\hfill\pageref{#1}\par}
\newcommand{\tocline}[2]{%
  \noindent\hspace*{.9em}\hyperref[#1]{\makebox[4.45em][l]{\ref*{#1}}#2}\nobreak\hfill\pageref{#1}\par}
\newcommand{\tocgroup}[2]{\par\addvspace{7pt}\noindent{\bfseries\color{InkBlue}%
  \hyperref[ch:#1]{\makebox[3.8em][l]{\ref*{ch:#1}}#2}\hfill\pageref{ch:#1}}\par\nobreak}
\begin{document}
\thispagestyle{empty}
\pdfbookmark[0]{Local Projective Spaces and Borcherds Lie Algebras}{title}
\noindent{\small\color{Muted}\textsc{Preliminary manuscript}\hfill 18 December 2026}\par
\vspace{5pt}{\color{Accent}\hrule height .7pt}
\vspace{16pt}
\begin{center}
{\fontsize{24}{29}\selectfont\bfseries\color{InkBlue}
 Local Projective Spaces\\[3pt] and Borcherds Lie Algebras\par}
\vspace{10pt}
{\large Zhijie Dong\par}
\end{center}
\vspace{12pt}
\begingroup
\leftskip=1.2em \rightskip=1.2em
\noindent{\bfseries\color{Accent}Abstract.}
We study which features of Zastava spaces persist in the presence
of imaginary simple roots. Our starting point is Mirkovi\'c's local
projective space $\mathbb P_{\mathrm{loc}}(V^\alpha)$ over coloured
divisors on the affine line. For a symmetric quiver we classify the
symplectic leaves of its ordinary chart and determine their closure
order. Pulling back the local line gives each leaf an intrinsic
source. Even for a loopless quiver the sources can have imaginary
simple roots and unequal levels. For partitions of level one we
identify the opposite order on distinguished Higgs strata.
\par
For a symmetrizable Borcherds--Cartan matrix $C$ with even diagonal
we use the standard matching of levels. Interpolation and
factorization realize $U(\mathfrak n^+_{C^{\mathsf T}})$ as a Hopf
algebra on the top compactly supported cohomology of the positive
central fibres. For symmetric $C$, restriction to framed attractors
gives the irreducible highest-weight modules.
\par
The intersection cohomology trace on the ordinary central fibre
is a product over all positive roots. For the fibre
$\mathcal T_\alpha$ of the open symplectic leaf over $\alpha[0]$,
we prove the Borcherds Gindikin--Karpelevich formula
\[
 \sum_\alpha q^{-|\alpha|}\#\mathcal T_\alpha(\mathbb F_q)x^\alpha
 =\frac{1}{G_C(x,t)}
   \prod_{\rho\in\Phi^+_{\rm re}(C^{\mathsf T})}
        \frac{1-tx^\rho}{1-x^\rho},\qquad t=q^{-1}.
\]
The initial values determining $G_C$ distinguish isotropic simple
roots from those of negative square. We compute the open count by extension
by zero and, for symmetric $C$, also by summing intersection
cohomology traces over the leaves. In the symmetric Kac--Moody case
we identify the open leaf with a space of based maps, determine its
affinization and recover the known formula by both methods.
\par\endgroup
\vfill
\noindent{\sffamily\small\bfseries\color{Accent}CONTENTS}\hfill
{\small\hyperref[contents]{Detailed contents on p.~\pageref*{contents}}}\par
\vspace{4pt}{\color{Accent}\hrule height .45pt}\vspace{4pt}
\begingroup\small\setlength{\parskip}{.9pt}
\chapline{intro}{}{Introduction}
\par\addvspace{4pt}\noindent{\bfseries\color{InkBlue}\hyperref[ch:L]{Part One\enspace Collisions and symplectic leaves}}\par
\chapline{ch:L}{I}{Particles and symplectic leaves}
\chapline{ch:S}{II}{Intrinsic sources and the closure order}
\chapline{ch:F}{III}{Leaf closures and the Higgs branch}
\par\addvspace{4pt}\noindent{\bfseries\color{InkBlue}\hyperref[ch:A]{Part Two\enspace Central fibres and representations}}\par
\chapline{ch:A}{IV}{Based maps, affinization and exact defect}
\chapline{ch:B}{V}{Central fibres and the positive half of~a~Borcherds~Lie~algebra}
\chapline{ch:R}{VI}{Framed attractors and highest weights}
\par\addvspace{4pt}\noindent{\bfseries\color{InkBlue}\hyperref[ch:D]{Part Three\enspace The open leaf and the Gindikin--Karpelevich formula}}\par
\chapline{ch:D}{VII}{A Gindikin--Karpelevich formula for~Borcherds~Lie~algebras}
\chapline{ch:M}{VIII}{Marked covers and individual leaf counts}
\chapline{ch:C}{IX}{Intersection cohomology and phase monodromy}
\chapline{ch:E}{X}{The Borcherds correction factor by~summation~over~leaves}
\smallskip
\chapline{references}{}{References}
\endgroup
\clearpage
\phantomsection\label{intro}
\pdfbookmark[0]{Introduction}{introstart}
\noindent{\LARGE\bfseries\color{InkBlue}Introduction\par}
\vspace{4pt}
\phantomsection\label{intro:problem}
\pdfbookmark[1]{Zastava and imaginary simple roots}{introproblem}
\subsection*{Zastava and imaginary simple roots}
\noindent
Which features of Zastava spaces can one recover from a local
line bundle when the Lie algebra has imaginary simple roots?

For a simple simply connected group of simply laced finite type,
one can construct the compactified Zastava space from the Cartan
pairing on coloured divisors
\cite[Sections~2.4.2 and~2.4.6]{MYZ}. At distinct points of the
divisor the fibre is a product of projective lines. The pairing
specifies how to extend the family when the points come together.
Mirkovi\'c's construction of local projective spaces
\cite{Mir,MYZ} still makes sense if some diagonal entries of the
pairing are zero or negative. We study the resulting family
$\mathbb P_{\mathrm{loc}}(V^\alpha)$ and its two natural affine
charts.

\paragraph{A collision in a loopless quiver.}
Imaginary simple roots already occur in the geometry of these
charts for a Kac--Moody algebra. Consider the Kronecker
quiver with $m$ arrows. For $m=2,3$ the ordinary chart in degree
$\beta=(1,1)$ has a symplectic leaf on which the two colours
remain together under every Hamiltonian flow. They form a single
particle. Give this particle a colour of its own.
The order of interaction between two particles of the new colour is
\[
  \beta^{\mathsf T}
       \begin{pmatrix}2&-m\\-m&2\end{pmatrix}
  \beta=4-2m .
\]
Thus the new simple root is isotropic for two arrows and has
negative square for three. In both cases the positive Lie algebra
of the new one-colour system is one-dimensional.

The two geometries can nevertheless be distinguished by counting
points. Let $L_m$ be the leaf consisting of three particles of
degree $\beta$, and write $(L_m)_0$ for its fibre when all supports
are zero. At split good reduction we obtain
\[
 \#(L_2)_0(\mathbb F_q)=(q-1)^3+q(q-1),\qquad
 \#(L_3)_0(\mathbb F_q)=(q-1)^3 .
\]
These are lower leaves of the two original quivers. In each case
the leaf is the open leaf of its one-colour source.
Section~\ref{M:kronecker} derives the difference from the
Gindikin--Karpelevich formula for the two sources.

\paragraph{Three questions about a collision.}
\emph{Which groups of points move as one particle?}
In Part One we obtain a numerical criterion from the orders of
the local line along the diagonals. Applying it to each block
of a partition gives all the symplectic leaves of the ordinary
chart. Pulling back the same line along selections of blocks
gives the source of a leaf. Even when the original matrix is
symmetric the source can have unequal levels.

\emph{What algebra do the central fibres carry?}
In Part Two we separate supports to define a coproduct and use
interpolation on the projective family to define a product.
Together they realize the positive half of the enveloping algebra
of a Borcherds Lie algebra. Framing gives the irreducible
highest-weight modules.

\emph{How much of the intersection cohomology trace comes from
the open leaf?} In Part Three we compute the open count directly
by extension by zero. For a symmetric quiver we also recover it
from the total trace of Part Two by subtracting the contributions
of the smaller leaves. Each subtraction leads back to the
geometry of the sources in Part One.

\clearpage
\phantomsection\label{intro:geom}
\pdfbookmark[1]{The local line and the sources of leaves}{introgeom}
\section*{The local line and the sources of leaves}
\paragraph{The two charts.}
Let $I$ be a finite set of colours and let $C=(c_{ij})$ be a symmetric
Borcherds--Cartan matrix with $c_{ii}=2-2g_i$, $g_i\in\mathbb N$.
Equivalently, put $g_i$ loops at $i$ and $-c_{ij}$ edges between $i$
and $j$ for $i\ne j$. For a coloured degree $\alpha$ write
$N=|\alpha|=\sum_i\alpha_i$ and set
\[
 H_\alpha=\prod_{i\in I}\operatorname{Sym}^{\alpha_i}\mathbb A^1,
 \qquad
 \mathcal L_\kappa^\alpha=
 \mathcal O_{H_\alpha}\!\left(
    -\sum_i \tfrac{c_{ii}}{2}\Delta_{ii}
    -\sum_{i<j}c_{ij}\Delta_{ij}\right).
\]
Here $\Delta_{ii}$ is the reduced discriminant and $\Delta_{ij}$
is the divisor on which colours $i$ and $j$ meet. On the ordered
cover the former pulls back with multiplicity two. This accounts
for the factor $1/2$ in the formula. Over disjoint divisors the
local line of their sum is canonically the tensor product of their
lines.

For $D\in H_\alpha$ a selection is a coloured subdivisor $E\le D$.
Over distinct points, a selection amounts to deciding, independently
at each point $p$, whether to select $p$ or leave it empty. The two
states span a space $V_p$ of dimension two. Locality identifies
$V^\alpha_D$ with $\bigotimes_{p\in D}V_p$. Over collisions we use the
finite scheme of selections and the duality in
\eqref{L:loc:incidence-module}. With the convention of lines in
$V^\alpha$, the linear coordinates form $I^\alpha=(V^\alpha)^\vee$.
The Segre images
\[
  \prod_{p\in D}\mathbb P(V_p)\ \lhook\joinrel\longrightarrow\
       \mathbb P\!\left(\bigotimes_{p\in D}V_p\right)
       =\mathbb P(V_D^\alpha)
\]
descend from the ordered cover. Their scheme-theoretic closure
in $\mathbb P(V^\alpha)$ is
$Z_C^\alpha=\mathbb P_{\mathrm{loc}}(V^\alpha)$.
This is $X_\kappa^\alpha$ in \chapref{L}.

Write $s_\varnothing$ and $s_{\mathrm{full}}$ for the two extreme
coordinates. The positive and ordinary charts are
\[
 Z_\alpha^+=D_+(s_\varnothing),\qquad
 X_\alpha=Z_\alpha^+\cap D_+(s_{\mathrm{full}}),\qquad
 X_\alpha\ \subset\ Z_\alpha^+\ \subset\ Z_C^\alpha .
\]
At distinct supports their fibres are products of affine lines
and of punctured affine lines, respectively. Under the
identification of the local projective space with the compactified
Coulomb branch \cite[Theorem~3]{Dong}, $X_\alpha$ is the unframed
Coulomb branch of Braverman, Finkelberg and Nakajima
\cite{BFN2,BFNQ}, with the common scalar retained. This gives
coordinates for the Poisson bracket and its Hamiltonian flows. The projective family also contains the
opposite chart $D_+(s_{\mathrm{full}})$, which enters the
multiplication in Section~\ref{B:sec:dg}.

Let $O_\alpha$ be the open symplectic leaf of $X_\alpha$.
Over the divisor $\alpha[0]$ the inclusions above give
\[
 \mathcal T_\alpha=O_\alpha\cap F_\alpha
 \ \subset\ F_\alpha=(X_\alpha)_{\alpha[0]}
 \ \subset\ F_\alpha^+=(Z_\alpha^+)_{\alpha[0]}
 \ \subset\ \overline F_\alpha=(Z_C^\alpha)_{\alpha[0]} .
\]
The top compactly supported cohomology of $F_\alpha^+$ gives a graded piece of the
enveloping algebra. The trace of the intersection complex on
$F_\alpha$ involves all positive roots. The point count of
$\mathcal T_\alpha$ gives the Gindikin--Karpelevich formula.

\subsection*{Particles and the source of a leaf}
A degree $\beta$ moves as one particle if some symplectic leaf has
support entirely on the small diagonal of $H_\beta$.
For connected support $S$, Theorem~\ref{L:main:ambient}
gives the criterion
\[
 \left[-\eta^{\mathsf T} C(\beta-\eta)\geq 2
       \ \text{for all }0<\eta<\beta\right]
 \quad\text{or}\quad C_S\beta_S=0 .
\]
The interval is componentwise with its two endpoints removed.
The particle leaf is a cylinder. A partition $\mathfrak p$ of
$\alpha$ into such degrees determines a leaf $L_{\mathfrak p}$ of
dimension twice the number of occurrences. Every leaf arises once.
Passing to a leaf in its closure amounts to grouping occurrences and
summing their degrees. Only the resulting sums need satisfy the criterion.

To recover the leaf at collisions, regard its distinct particle
types $\beta_j$ as new colours. Write $\beta_j=r_j\lambda_j$
with $\lambda_j$ primitive for a null particle. For every other
particle take $r_j=1$ and $\lambda_j=\beta_j$. There are two maps
of divisors. The first records the support in the original colours,
and the second pulls back the local line on selections.
\[
 (D_j)_j\longmapsto\sum_j r_j\lambda_j D_j,\qquad
 (E_j)_j\longmapsto\sum_j\lambda_j E_j .
\]
Here $E_j$ is already the sum of the selections in $r_j$ copies
of $D_j$. The pairings of the pulled-back line are
$\lambda_j^{\mathsf T}C\lambda_k$. The new matrix is
\[
             (C_{\mathfrak p})_{jk}
                  =r_j\lambda_j^{\mathsf T}C\lambda_k .
\]
In the Kronecker example there is just one entry, $4-2m$.
For three arrows the pulled-back line on the symmetric power is
$\mathcal O(\Delta)$, with $\Delta$ the reduced discriminant.

\paragraph{How unequal levels arise.}
Attach a third vertex to the second vertex of the two-arrow
quiver by one edge. Put $\delta=(1,1,0)$ and
$\varepsilon=(0,0,1)$. Then $\delta$ is null on its support and
$\varepsilon^{\mathsf T}C\delta=-1$. In the order
$\varepsilon,\delta,2\delta$ the three levels are $1,1,2$ and
\[
  C_{\mathfrak p}=
   \begin{pmatrix}2&-1&-1\\-1&0&0\\-2&0&0\end{pmatrix}.
\]
The original quiver is loopless and its matrix symmetric. A single
leaf has led us to a nonsymmetric symmetrizable matrix with two
imaginary simple roots. We return to this example in
Section~\ref{L:ex:mixed_count}.

At a point of colour $j$ the selected multiplicity ranges from
zero to $r_j$. The corresponding projective coordinates are
$[X^{r_j}:X^{r_j-1}Y:\cdots:Y^{r_j}]$. For $r_j>1$ they trace
a Veronese curve in $\mathbb P^{r_j}$. In the levelled construction
$Z_C^\alpha$ of Definition~\ref{B:def:Z} we take the closure of
the Segre product of these curves. At level one this recovers
$\mathbb P_{\mathrm{loc}}(V^\alpha)$.

To compare the source with the leaf closure, we first match the
layers according to the symmetrizer, then compare with the model
in which every pair of layers of distinct colours interacts.
The two finite birational Poisson maps of \eqref{L:main:diagram}
relate their ordinary charts to the leaf closure.
If $S_{\mathfrak p}$ denotes the open leaf of the matching source,
Theorem~\ref{L:main:intrinsic} identifies
\[
             L_{\mathfrak p}\simeq S_{\mathfrak p}
                                 \setminus F_{\mathfrak p}.
\]
Here $F_{\mathfrak p}$ denotes a deletion locus. For example, for
$\{\delta,2\delta\}$ on a null cylinder the map is
$(P,Q)\mapsto[P]+2[Q]$. We remove $P=Q$. Equality of support
coordinates alone leaves two independent phases and does not force a
deletion. At zero support the resulting count is $(q-1)(q-2)$.

With more particles, two different groups may merge to the same
numerical degree. Keeping the groups marked distinguishes the
corresponding covers. Theorem~\ref{L:main:recursion} reduces the
deletion to new marked problems with strictly fewer particles.
The recursion depends only on the geometry of the marked covers.
Corollary~\ref{L:ex:leaf_arithmetic} evaluates it using the
open-leaf count proved in \chapref{D}.

\paragraph{The order on the Higgs side.}
There is another interpretation of the matrix $C_{\mathfrak p}$.
At level one the particle degrees are the dimensions of simple
preprojective modules. Grouping particles specializes a leaf of the ordinary
chart. On the Higgs branch a simple module can specialize to a
direct sum. Theorem~\ref{F:thm:main} identifies the two induced
orders in reverse for the distinguished strata of
Section~\ref{F:section:1}. Proposition~\ref{F:prop:ext} recovers the
source quiver from extensions. When a simple dimension occurs twice,
the point used to recover the quiver may differ from a general point
of the distinguished stratum. Section~\ref{F:section:5} illustrates
this distinction for two copies of a null root.

\clearpage
\phantomsection\label{intro:rep}
\pdfbookmark[1]{From based maps to highest weights}{introrep}
\section*{From based maps to highest weights}
We now let all the points of the divisor approach the origin.
To understand the top components of the resulting fibre, we first
describe the part accessible by simple root actions on based maps.
To multiply the classes dual to the components, we use the two
extreme charts of the projective family.

\subsection*{Based maps and the boundary}
This comparison uses a loopless quiver $Q$. Let $\mathcal B$ be the thick
full flag with base point $b$ and let $\gamma(\alpha)$ be the
sum of the simple coroots with multiplicities $\alpha_i$.
For symmetric $C$, with the conventions of Section~\ref{A:section:1},
Theorems~\ref{A:mt:main} and~\ref{A:af:main} give
\[
  \operatorname{Maps}_*^{\gamma(\alpha)}
       ((\mathbb P^1,\infty),(\mathcal B,b))\simeq O_\alpha,
  \qquad
  \operatorname{Aff}(O_\alpha)\simeq X_\alpha
\]
over the space of coloured divisors. To prove surjectivity onto $O_\alpha$,
one has to exclude a full-rank point trapped at a collision. A
degeneration produces a smaller block together with a defect. A
change of arc separates them while preserving the generic rank.
The extension to Pl\"ucker quasimaps in Theorem~\ref{A:af:qmain}
describes the reduced fibres over exact defects.

The distinction between an open immersion and an identification
of the whole open leaf is essential. For the matching levels
$(6,3,2)$ in Section~\ref{A:mt:example}, the ordinary chart in degree
$(1,1,1)$ is smooth symplectic but the maps omit a cylinder.
At zero support this changes the point count by $q-1$. Nevertheless the locus
of based maps meets every top-dimensional component of the ordinary
central fibre (Lemma~\ref{B:lem:dense}). This suffices for generation
of the algebra below. Identifying an open count with an orbit
intersection requires control of the entire open leaf. For
symmetrizable data the affinization of the space of based maps is
the normalization of the ordinary chart.

\subsection*{The positive half of the Borcherds Lie algebra}
For a loopless quiver, Finkelberg, Krylov and Mirkovi\'c
\cite[Section~5.4]{FKM} proposed to recover the positive half
of the enveloping algebra by interpolation and factorization.
Theorem~\ref{B:thm:hopf} gives the proposed isomorphism. The construction
uses both extreme charts of the local projective space and extends
to the levelled model with imaginary simple roots.

Let $C$ now be symmetrizable with even diagonal as in
\chapref{B}, and put $A=C^{\mathsf T}$. We use the Borcherds Lie
algebra $\mathfrak g(A)$ of \cite{Bor}, with one generator in the
positive half for each colour, including every imaginary colour.
The transposition comes from counting the layers at the opposite
end of an edge. For the chart of
Section~\ref{B:sec:model}, Theorem~\ref{B:thm:pbw} gives
\[
 \dim H_c^{2N}(F_\alpha^+,\mathrm{IC}_{Z_\alpha^+})
   =\#\operatorname{Irr}_N(F_\alpha)
   =\dim U(\mathfrak n_A^-)_{-\alpha}.
\]
The intersection complex here is normalized in degree zero on the
smooth locus and restricted from the ambient chart.

For the algebra structure we use constant coefficients.
Interpolation with the empty and full growth maps gives
multiplication, and separation of supports gives comultiplication.
Writing $u_i$ for the one-particle class of colour $i$, we obtain
the Hopf isomorphism of Theorem~\ref{B:thm:hopf}
\[
  U(\mathfrak n_A^+) \xrightarrow{\ \sim\ }
  \bigoplus_\alpha H_c^{2|\alpha|}(F_\alpha^+,\mathbb Q),
  \qquad e_i\longmapsto u_i .
\]
\paragraph{Generation.}
Once the relations are known, the dimension formula reduces the
proof to generation by the $u_i$. For loopless quivers we use the elementary
currents on based maps. For the purely imaginary case we compute the product
on the basis indexed by words modulo commutation of orthogonal
letters. 

For mixed data, fix a degree and replace each occurrence
of an imaginary colour by a distinct real vertex. The chart of this
loopless auxiliary quiver maps to the original chart by a finite quotient.
The product pulls back to the sum over labellings, so that averaging
the spanning words proves generation. The quotient must be taken
over the support base before setting the support equal to zero.

\paragraph{The framed quotient.}
For a symmetric quiver matrix $C$, let $I_{\rm re}$ and $I_{\rm im}$
index the vertices without and with loops, respectively.
Fix a dominant integral weight $\lambda$ and put
$w_i=\langle h_i,\lambda\rangle$.
For the framed attractor $A_v^w$, restriction along
$A_v^w\hookrightarrow F_v^+$ gives, after reversing words, a surjection
\[
 r_\lambda:U^-\longrightarrow
   \bigoplus_v H_c^{2|v|}(A_v^w,\mathbb Q),\qquad
 U^-=U(\mathfrak n^-).
\]
Theorem~\ref{R:th:main} identifies its kernel with
\[
  \sum_{i\in I_{\rm re}}U^-f_i^{w_i+1}
     +\sum_{\substack{j\in I_{\rm im}\\w_j=0}}U^-f_j .
\]
At a real vertex the pole order of a negative current detects
divisibility by a power of a simple generator. At an imaginary
vertex each label occurs once. A power relation on that label
can therefore contribute only when $w_j=0$. The finite quotient
in Section~\ref{R:section:7} carries this calculation to the
original attractor. We obtain the weight spaces
\[
   H_c^{2|v|}(A_v^w,\mathbb Q)
     \simeq V(\lambda)_{\lambda-\sum_i v_i\alpha_i}.
\]
For a loopless quiver this proves the weight-space statement of
\cite[Conjecture~3.25 and Remark~3.26(1)]{BFNQ}.

\phantomsection\label{intro:arith}
\pdfbookmark[1]{The total trace and the open count}{introarith}
\section*{The total trace and the open count}
On the ordinary central fibre the intersection complex gives a
weight to every point. On the open symplectic leaf this weight
is one. The sum of all weights and the number of points on the
open leaf give two series. Put $t=q^{-1}$ and
$u=1-t$. Write $m_\rho$ for the multiplicity of a positive root of
$\mathfrak g(A)$. With the degree-zero normalization of the intersection
complex, Theorem~\ref{B:thm:pbw} computes the alternating trace on the
whole ordinary fibre,
\[
  \sum_\alpha q^{-|\alpha|}
    \operatorname{Tr}\bigl(\mathrm{Fr}_q\mid
        R\Gamma_c(F_\alpha,\mathrm{IC}_{X_\alpha})\bigr)x^\alpha
   =\prod_{\rho>0}
       \left(\frac{1-tx^\rho}{1-x^\rho}\right)^{m_\rho}.
\]
This product runs over \emph{all} positive roots. For the open
symplectic leaf Theorem~\ref{D:th:top} gives
\begin{equation*}
 \boxed{\displaystyle
 I_C(x,t)=\sum_\alpha q^{-|\alpha|}\#\mathcal T_\alpha(\mathbb F_q)x^\alpha
   =\frac{P_A(x,t)}{G_C(x,t)},\qquad
 P_A(x,t)=\prod_{\rho\in\Phi^+_{\rm re}(A)}
       \frac{1-tx^\rho}{1-x^\rho}.}
\end{equation*}
Here and below the arithmetic identities are coefficientwise.
For any fixed finite range of degrees we work on a common split
model at places of good reduction and over every finite extension
of the residue field.

The second identity is our Gindikin--Karpelevich formula for
Borcherds Lie algebras. It makes sense without a flag variety.

\paragraph{The correction factor.}
The product $P_A$ runs over the positive \emph{real} roots.
The correction factor $G_C^{-1}$ is determined as follows.
The series $G_C$ has constant term one and is invariant under the
real simple reflections. It remains to specify the coefficients of
$J_C=P_A^{-1}G_C=I_C^{-1}$ on the fundamental cone
$\mathcal K=\{d\in\mathbb N^I:Ad\le0\}$. They multiply over connected
components of the support. For a component with an edge the coefficient
is $-ut^{|d|-1}$ if $d$ is squarefree on that component and its graph
is an admissible tree in the sense of Definition~\ref{D:def:tree},
and zero otherwise. In this rule $|d|$ is the sum of the entries on the component.
At a single imaginary vertex $i$ the initial series is
\[
  J_C(z)=
  \begin{cases}
    1-uz/(1-tz^2),&c_{ii}=0,\\
    1-uz,&c_{ii}<0 .
  \end{cases}
\]
These two one-vertex quivers have the same total trace series
$(1-tz)/(1-z)$, since in each case the positive Lie algebra has
one generator and dimension one. Inverting the two series gives the cubic
coefficients $u^3+ut$ and $u^3$. This accounts for the extra
$q(q-1)$ points in the two-arrow example. In particular, the root
multiplicities alone do not determine the open count.

For a family of Borcherds--Cartan matrices with one real simple root,
Kim and Lee \cite[Proposition~1.4 and Remark~1.5]{KL} obtained a
Gindikin--Karpelevich type identity expanding a product over a
distinguished subset of roots in a PBW basis. The geometric series
here counts points of $\mathcal T_\alpha$. Its initial values come
from Poisson rank at collisions.

\subsection*{First proof by extension by zero}
For any standard matching write $k_\alpha:O_\alpha\hookrightarrow
X_\alpha$ for the open immersion. Why are the coefficients of the
\emph{reciprocal} series simpler than the counts themselves?
Proposition~\ref{D:prop:inv} gives the identity
\[
 \left(\sum_\alpha
   [R\Gamma_c(\mathcal T_\alpha,\mathbb Q_\ell)]x^\alpha\right)
 \left(\sum_\alpha
   [R\Gamma(X_\alpha,k_{\alpha,!}\mathbb Q_\ell)]x^\alpha\right)=1
\]
in the Grothendieck ring of Galois representations with formal
variables $x_i$. Taking traces and replacing each $x_i$ by $q^{-1}x_i$
gives
\[
 [x^\alpha]J_C
   = q^{-|\alpha|}\operatorname{Tr}\!\left(
   \mathrm{Fr}_q\mid R\Gamma(X_\alpha,k_{\alpha,!}\mathbb Q_\ell)
   \right).
\]
Thus the reciprocal series involves ordinary cohomology on the
whole chart with the constant sheaf on the open leaf extended by zero.

On the fundamental cone contraction reduces the calculation to a
rank test. In squarefree degree on a connected support with edges,
each edge passing the test of Proposition~\ref{D:prop:sq}
contributes two to the Poisson rank, in addition to the two
directions common to the support. The integral lattice in
Definition~\ref{D:def:tree} decides which edges contribute.
This explains the dependence on the levels even when every
occupied colour occurs only once.

To go outside the cone, fix a real vertex $i$ and all
multiplicities except $n=\alpha_i$. Write $j_n$ for the
corresponding coefficient of $J_C$ and set
$b=\sum_{j\ne i}(-c_{ji})\alpha_j$. Two elementary shears give
\[
 D_n=j_n+u\sum_{a=0}^{n-1}j_a,\qquad
 D_n=D_{b-n}\quad(n\ge0),\qquad D_n=0\quad(n<0).
\]
If $2n>b$, only smaller heights occur on the right of the
reflection relation. This determines $j_n$ and hence $I_C$,
without classifying the lower leaves.

\clearpage
\phantomsection\label{intro:sum}
\pdfbookmark[1]{Summation over leaves and the Kac--Moody specialization}{introsum}
\subsection*{Second proof by summation over leaves}
For a symmetric quiver, with loops allowed, we can ask a finer
question. What does each leaf contribute to the total trace?
Let $a_\alpha$ be the coefficient of $x^\alpha$ in the product
over all positive roots, and let $w_\alpha(x)$ be the alternating
Frobenius trace on the stalk of $\mathrm{IC}_{X_\alpha}$ at $x$.
Write $\mathfrak p_{\rm op}$ for the partition into individual
vertex particles. The trace formula gives
\[
  \#\mathcal T_\alpha(\mathbb F_q)
   =q^{|\alpha|}a_\alpha
    -\sum_{\mathfrak p\ne\mathfrak p_{\rm op}}
       \ \sum_{x\in(L_{\mathfrak p}\cap F_\alpha)(\mathbb F_q)}
            w_\alpha(x).
\]
The source of each lower leaf has fewer particles. To evaluate the
inner sum we must both remove its deletion locus and retain the
action of permutations on the stalks at equal particles.
The marked covers of \chapref{M} distinguish the possible mergers.
Theorems~\ref{C:thm:primary} and~\ref{C:thm:arith} determine the
stalks and their phase invariants. Proposition~\ref{E:prop:leaf}
combines these data into a contribution for each partition.

On the root side, cutting the bridges of the occupied graph gives
a decomposition of the product with the same lower terms
(Theorem~\ref{E:thm:formal}). Matching these terms by induction
leaves the open count as the only unknown. This proves
Theorem~\ref{E:thm:count} without using any count from the first
proof. The induction includes the higher levels at isotropic vertices
that occur in the sources.

\paragraph{Monodromy along a leaf.}
Return to the three-arrow Kronecker quiver, now with only two
occurrences of each colour. The number of points of $\mathcal T_{(2,2)}$
over $\mathbb F_q$ at split good reduction is
\[
                  2(q-1)^2(3q^2-3q+1).
\]
One can compute this polynomial in coordinates using two elementary
currents. One can also start with the trace of Frobenius on the
whole ordinary fibre and remove the contributions of the three
smaller leaves. At a particle of degree $(2,2)$ the fourth
cohomology of the ordinary intersection complex has dimension two,
yet only one of the two lines contributes after integration over
the phase. The other line has sign monodromy. We work out these
calculations in Sections~\ref{L:ex:kronecker}, \ref{C:section:9}
and~\ref{E:section:9}--\ref{E:section:10}.

\subsection*{The Kac--Moody specialization}
Suppose the quiver is loopless and $C$ is symmetric. Every nontrivial tree with simple
edges has a leaf at which the squarefree degree gives the positive
row $2-1=1$. Thus all the nonconstant initial values of $J_C$ vanish.
The relative inverse of Muthiah, Pusk\'as and Whitehead \cite{MPW}
then gives $G_C^{-1}=\mathfrak m$. The identification of based
maps in Theorem~\ref{A:mt:main}, Proposition~\ref{A:a:pointmatch}
and Corollary~\ref{A:a:orbit} gives
\[
 \sum_\alpha q^{-|\alpha|}\#(T^{-\gamma(\alpha)}\cap S^0)x^\alpha
   = I_C(x,t)=\mathfrak m(x,t)P_A(x,t).
\]
This recovers the known Kac--Moody Gindikin--Karpelevich formula.

\noindent For split groups one obtains this formula by stabilization
\cite[Theorem~6.1]{Hebert} in the Macdonald formula
\cite[Theorem~7.3]{BPGR}. For the geometric proof in untwisted affine
type via Uhlenbeck spaces see \cite[Theorem~1.7]{BFK}.
Theorem~\ref{D:d:gk} and Corollary~\ref{E:cor:gk} give the two
geometric proofs. In both, the based-map comparison enters when
we pass from the open count to the orbit intersection. At unequal levels the precise obstruction
to $I_C=P_A\mathfrak m$ is given in Corollary~\ref{D:d:cmp}.

On the moving support base the summand of strict support on the
small diagonal gives the plethystic logarithm of the open series.
Corollary~\ref{E:e:weilm} expresses its alternating Weil class in
terms of $G_C$ and recovers the exponents of $\mathfrak m$ in
imaginary degrees in the loopless case. This class forgets the
individual cohomological degrees.

\clearpage
\phantomsection\label{intro:guide}
\pdfbookmark[1]{Guide to the proofs and notation}{introguide}
\section*{Guide to the proofs and notation}
\paragraph{Leaves and their closures.}
Theorems~\ref{L:main:ambient}--\ref{L:main:recursion} state the
geometric results together. \chapref{L} proves the particle
criterion and the classification. The two finite maps in
\chapref{S} determine which collisions change the leaf and
give the closure order. \chapref{F} interprets this order on the
Higgs branch. The proof of the marked recursion is in
Sections~\ref{L:cov:section} and~\ref{L:rec:section}.

\paragraph{Representations.}
The statements at the beginning of \chapref{B} separate the
character from the multiplication. Sections~\ref{B:section:1}--\ref{B:section:7}
give the character and the total trace.
Sections~\ref{B:section:8}--\ref{B:section:13} construct the Hopf
algebra and prove generation. For this step the results on based
maps in Sections~\ref{A:section:1}--\ref{A:section:7} also apply to
the auxiliary loopless quivers obtained by labelling imaginary
colours. The kernel computation in \chapref{R} then gives the
highest-weight quotient.

\paragraph{Two proofs of the open count.}
For the direct proof one can proceed from the standard matching
model of Section~\ref{B:sec:model} to \chapref{D}.
For the proof by summation, start with the total trace of
Theorem~\ref{B:thm:pbw}. Use the geometric recursion of
\chapref{M} and the stalks of \chapref{C} to evaluate the lower
terms in \chapref{E} by induction. The numerical evaluations in
Section~\ref{L:ex:section} use the direct formula and are independent
of this induction. Neither proof of the open count uses the
generation theorem.

\paragraph{Charts and normalizations.}
The full-rank criterion in Section~\ref{L:pi:setup} identifies
the open symplectic leaf in characteristic zero. In the point counts
we spread out this open subscheme. For unequal levels one must also
distinguish the ordinary chart used to calculate Poisson rank from
its normalization in the affinization theorem.
\par\smallskip
\begingroup\renewcommand{\arraystretch}{1.36}
\noindent\begin{tabularx}{\linewidth}{@{}p{.25\linewidth}X@{}}
\toprule
Object & Convention\\
\midrule
Projective family &
$Z_C^\alpha$ denotes the closure of the Segre product of the
one-particle curves. At level one it is
$X_\kappa^\alpha=\mathbb P_{\mathrm{loc}}(V^\alpha)$.\\
Ordinary chart &
$X_\alpha=Z_C^{\alpha,\circ}$, also written $Z^{\alpha,\circ}$
in the comparison of local lines.
The parentheses in $X(\alpha)$ denote the Higgs branch in
\chapref{F}.\\
Positive chart &
$Z_\alpha^+=Z_C^{\alpha,+}$, abbreviated to $Z_\alpha$ in
Chapters~\ref{ch:B}, \ref{ch:D} and~\ref{ch:C}.
The open condition $U_\alpha\ne0$ gives $X_\alpha$.\\
Central fibres &
$\overline F_\alpha$, $F_\alpha^+$ and $F_\alpha$ are the fibres
of the projective family, the positive chart and the ordinary chart,
respectively, over $\alpha[0]$. We write $\mathcal T_\alpha$ for
the part of $F_\alpha$ in the open leaf.\\
Degree &
$|\alpha|$ counts physical particles.
For a partition with data $(d_j,r_j,\lambda_j)$ the ambient
degree is $\sum_jd_jr_j\lambda_j$, and the dimension of the leaf
is $2\sum_jd_j$.\\
Intersection complex &
$\mathrm{IC}^0$ is constant in degree zero on the smooth locus.
On an equidimensional variety of dimension $d$ the perverse
normalization is $\mathrm{IC}^0[d]$.\\
Trace &
$t=q^{-1}$ and $u=1-t$ in the counting formulas.
The variable $v$ in the stalk polynomials records half the
cohomological degree.\\
Root datum &
$C$ gives the projective model. The positive roots in the
character and the real-root product belong to the transpose
$A=C^{\mathsf T}$.\\
\bottomrule
\end{tabularx}\par
\endgroup
\clearpage
\renewcommand{\runhead}{Contents}
\phantomsection\label{contents}
\pdfbookmark[0]{Contents}{toc}
\begingroup\small
\newcommand{\tocpart}[2]{%
 \noindent{\Large\bfseries\color{InkBlue}Contents\hfill
 \small\sffamily PART \MakeUppercase{#1}}\par
 \vspace{6pt}\noindent{\large\bfseries #2}\par}
\setlength{\parskip}{2.8pt}
\tocpart{One}{Collisions and symplectic leaves}
\par\medskip\noindent{\bfseries\hyperref[intro]{Introduction}\hfill\pageref{intro}}\par
\noindent\hspace*{.9em}\hyperref[intro:problem]{Zastava and imaginary simple roots}\hfill\pageref{intro:problem}\par
\noindent\hspace*{.9em}\hyperref[intro:geom]{The local line and the sources of leaves}\hfill\pageref{intro:geom}\par
\noindent\hspace*{.9em}\hyperref[intro:rep]{From based maps to highest weights}\hfill\pageref{intro:rep}\par
\noindent\hspace*{.9em}\hyperref[intro:arith]{The total trace and the open count}\hfill\pageref{intro:arith}\par
\noindent\hspace*{.9em}\hyperref[intro:sum]{Summation over leaves and the Kac--Moody specialization}\hfill\pageref{intro:sum}\par
\noindent\hspace*{.9em}\hyperref[intro:guide]{Guide to the proofs and notation}\hfill\pageref{intro:guide}\par
\tocgroup{L}{Particles and symplectic leaves}
\tocline{L:section:1}{Particles, intrinsic sources and the classification of leaves}
\tocline{L:section:2}{The local projective space and its torus action}
\tocline{L:section:3}{Punctual surfaces in the ordinary symmetric ambient space}
\tocline{L:section:4}{The numerical obstruction to a punctual leaf}
\tocline{L:section:5}{Construction and the reduced null fixed locus}
\tocline{L:section:6}{Support rank, direct uniqueness, and support fibres}
\tocline{L:section:7}{Block locality and the original ambient leaf closures}
\tocline{L:section:A}{The current identities and the degree-one obstruction}
\tocgroup{S}{Intrinsic sources and the closure order}
\tocline{L:section:8}{The local line and the standard intrinsic source}
\tocline{L:section:9}{The comparison with bounded Coulomb homology}
\tocline{L:section:10}{Two finite-dual maps to the leaf closure}
\tocline{L:section:11}{The ordinary comparison and the collision loci}
\tocline{L:section:12}{The order on leaf closures}
\tocgroup{F}{Leaf closures and the Higgs branch}
\tocline{F:section:1}{Particles and distinguished Higgs leaves}
\tocline{F:section:2}{Particle degrees and simple dimensions}
\tocline{F:section:3}{The closure of a Higgs leaf}
\tocline{F:section:4}{The quiver of the intrinsic source}
\tocline{F:section:5}{Two copies of the null root}
\clearpage
\setlength{\parskip}{1.5pt}
\tocpart{Two}{Central fibres and representations}
\tocgroup{A}{Based maps, affinization and exact defect}
\tocline{A:section:1}{Three comparisons}
\tocline{A:section:2}{Simple root actions and the open immersion}
\tocline{A:section:3}{The symmetric positive chart}
\tocline{A:section:4}{A reflection identity at coincident roots}
\tocline{A:section:5}{Producing a proper residual degree}
\tocline{A:section:6}{A Poisson change of arc}
\tocline{A:section:7}{Three unequal levels}
\tocline{A:section:8}{Degree one on a partial flag}
\tocline{A:section:9}{Full-flag charts at one collision}
\tocline{A:section:10}{Normalization and the global extension}
\tocline{A:section:11}{Extension of all Pl\"ucker coefficients}
\tocline{A:section:12}{Disjoint poles and the fibres}
\tocline{A:section:13}{What happens to a symplectic leaf}
\tocline{A:section:14}{The smallest affine contraction}
\tocline{A:section:A}{The Pl\"ucker bracket and the degree-one affine calculation}
\tocgroup{B}{Central fibres and the positive half of~a~Borcherds~Lie~algebra}
\noindent\hspace*{.9em}\hyperref[B:opening]{\hspace*{4.45em}The character and the multiplication}\hfill\pageref{B:opening}\par
\tocline{B:section:1}{The standard matching model}
\tocline{B:section:2}{Isotropy and collisions with a defect}
\tocline{B:section:3}{Concentration and the series of components}
\tocline{B:section:4}{The reciprocal series and the layer graph}
\tocline{B:section:5}{Vanishing on the fundamental cone}
\tocline{B:section:6}{Two shears and the transposed Cartan matrix}
\tocline{B:section:7}{The denominator and the arithmetic trace}
\tocline{B:section:8}{Two operations on the central fibres}
\tocline{B:section:9}{Right multiplication and generation}
\tocline{B:section:10}{The case of imaginary simple vertices}
\tocline{B:section:11}{Generation for mixed Borcherds data}
\tocline{B:section:12}{A finite quotient before specializing the support}
\tocline{B:section:13}{Descent of the multiplication}
\tocline{B:section:A}{The local projective space with loops}
\tocline{B:section:B}{The pushforward and the symmetric comparison}
\tocline{B:section:C}{Extension of the Coulomb comparison}
\tocgroup{R}{Framed attractors and highest weights}
\tocline{R:section:1}{The restriction map}
\tocline{R:section:2}{Two projections and the common scalar}
\tocline{R:section:3}{Purity on individual leaves}
\tocline{R:section:4}{When simple currents suffice}
\tocline{R:section:5}{The powers of a simple generator}
\tocline{R:section:6}{The quotient for a loopless quiver}
\tocline{R:section:7}{Descent at imaginary vertices}
\clearpage
\setlength{\parskip}{1.5pt}
\tocpart{Three}{The open leaf and the Gindikin--Karpelevich formula}
\tocgroup{D}{A Gindikin--Karpelevich formula for~Borcherds~Lie~algebras}
\tocline{D:section:1}{The normalized open-leaf series}
\tocline{D:section:2}{Geometry of the standard chart}
\tocline{D:section:3}{A reciprocal identity for the open leaf}
\tocline{D:section:4}{Contraction on the fundamental cone}
\tocline{D:section:5}{The squarefree calculation}
\tocline{D:section:6}{Reflection and reconstruction}
\tocline{D:section:7}{Comparison and examples}
\tocline{D:section:8}{The Macdonald identity and the correction factor}
\tocline{D:section:9}{The Kac--Moody orbit formula by extension by zero}
\tocgroup{M}{Marked covers and individual leaf counts}
\tocline{L:section:13}{Finite Poisson maps over algebraic symplectic leaves}
\tocline{L:section:14}{Marked recipes and the global deletion recursion}
\tocline{L:section:15}{Counting individual leaves}
\noindent\hspace*{5.35em}\hyperref[M:kronecker]{Three equal particles in a loopless quiver}\hfill\pageref{M:kronecker}\par
\tocline{L:section:B}{Local formal checks and reproducibility}
\tocgroup{C}{Intersection cohomology and phase monodromy}
\tocline{C:section:1}{The stalk formulas}
\tocline{C:section:2}{Geometric inputs and conventions}
\tocline{C:section:3}{Growth and a collision with twisted coefficients}
\tocline{C:section:4}{Twisted component counts and the ordinary fibre}
\tocline{C:section:5}{Reflections for the power condition}
\tocline{C:section:6}{Null geometry and the initial coefficients}
\tocline{C:section:7}{The null stalk from ordinary cohomology}
\tocline{C:section:8}{Arithmetic of the invariant stalks}
\tocline{C:section:9}{Three-arrow Kronecker examples}
\tocline{C:section:10}{A star with one central particle}
\tocline{C:section:11}{An independent phase argument at a vertex with loops}
\tocgroup{E}{The Borcherds correction factor by~summation~over~leaves}
\tocline{E:section:1}{The series and its initial conditions}
\tocline{E:section:2}{Leaf geometry and the three trace identities}
\tocline{E:section:3}{Marked deletions and the contribution of a leaf}
\tocline{E:section:4}{Reduction of the level data to a symmetric matrix}
\tocline{E:section:5}{Deleting marks in the inverse series}
\tocline{E:section:6}{The formal quotient and the conclusion of the induction}
\tocline{E:section:7}{The Kac--Moody orbit formula by summation over leaves}
\tocline{E:section:8}{The primitive summand on the small diagonal}
\tocline{E:section:9}{The three-arrow Kronecker quiver}
\tocline{E:section:10}{A coordinate count in degree \texorpdfstring{$(2,2)$}{(2,2)}}
\par\medskip\noindent{\bfseries\hyperref[references]{References}\hfill\pageref{references}}\par
\endgroup
\begingroup
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\A}{\mathbb A}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\cO}{\mathcal O}
\newcommand{\cR}{\mathcal R}
\newcommand{\cH}{\mathcal H}
\newcommand{\cI}{\mathcal I}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cL}{\mathcal L}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Proj}{\operatorname{Proj}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\sm}{\mathrm{sm}}
\newcommand{\topl}{\mathrm{top}}
\newcommand{\IC}{\operatorname{IC}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\pt}{\mathrm{pt}}
\newcommand{\etale}{\'{e}tale}
\newcommand{\der}{\operatorname{Der}}
\newcommand{\Fitt}{\operatorname{Fitt}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\mat}{\mathrm{mat}}
\newcommand{\allp}{\mathrm{all}}
\newcommand{\toprank}{\mathrm{top}}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cP}{\mathcal P}
\newcommand{\cS}{\mathcal S}
\newcommand{\cF}{\mathcal F}
\newcommand{\cV}{\mathcal V}
\newcommand{\cA}{\mathcal A}
\newcommand{\cK}{\mathcal K}
\newcommand{\cM}{\mathcal M}
\newcommand{\cT}{\mathcal T}
\renewcommand{\partband}{\paperpart{One}{Collisions and symplectic leaves}}
\startchapter{L}{Particles and symplectic leaves}{Particles and symplectic leaves}
\section{Particles, intrinsic sources and the classification of leaves}\label{L:section:1}
\label{L:main:introduction}

Over a divisor of distinct points the local projective space
$\mathbb P_{\mathrm{loc}}(V^\alpha)$ is a product of projective lines.
On its ordinary chart each point carries a nonzero phase. As the
points come together, which collisions persist under every
Hamiltonian flow?

For a single vertex with one loop, the ordinary chart in degree two
is~$\Sym^2(\A^1\times\Gm)$. The pair~$\{(x,u),(x,v)\}$ has a double support point for every choice of the phases~$u,v$. The symmetric Hamiltonian~$u+v$ moves the two positions at velocities~$u$ and~$v$ in the convention~$\dot f=\{f,u+v\}$. When~$u\ne v$, the positions separate and the pair belongs to the open leaf. When~$u=v$, the pair lies on a two-dimensional leaf along which the support moves as a double point.

For a finite unframed quiver with loops and multiple arrows, the
support is a coloured divisor on the affine line. Several colours
can move together as a single particle. Theorem~\ref{L:main:ambient}
characterizes the possible degrees of these particles and classifies
the symplectic leaves of the ordinary chart~$Z^{\alpha,\circ}$ by
partitions into such degrees. For a symmetric loopless quiver, Theorem~\ref{A:statement:1.1} identifies the open leaf with the space of based maps to the thick flag variety. The argument in Section~\ref{A:section:6} shows that every point of the open leaf comes from a map and gives the comparison on the zero fibre.

For particles at distinct positions, locality gives the leaf directly
from the partition. To treat collisions, we take the particle types
as new colours and pull back the original local line. Its pairings
and the multiplicities on null rays determine a levelled version of
the local projective space, whose ordinary chart is the
\emph{intrinsic source}.
Theorem~\ref{L:main:intrinsic} identifies the given leaf with the open
symplectic leaf of this source after removing certain collisions on
null cylinders. Theorem~\ref{L:main:recursion} decomposes the removed locus into marked covers of smaller leaves. Section~\ref{E:section:3} uses the resulting recursion to compute the contribution of a leaf to the trace of Frobenius.

\subsection{Particles and leaves}
Let~$I$ be the vertex set of the quiver~$Q$. Write~$g_i$ for the number of loops at~$i$ and~$m_{ij}$ for the total number of arrows in either direction between distinct vertices~$i,j$. The symmetric matrix
\begin{equation}\label{L:main:Cartan}
 C_{ii}=2-2g_i,\qquad C_{ij}=-m_{ij}\quad(i\ne j)
\end{equation}
will be restricted to the active support whenever a degree is fixed. For $\beta\in\N^I$ put
\[
 d_\beta(\eta)=-\eta^tC(\beta-\eta),
 \qquad 0\le\eta\le\beta.
\]
The notation~$0<\eta<\beta$ excludes only the endpoints~$0,\beta$ of this componentwise interval. We call such an~$\eta$ a \emph{proper cut} and~$d_\beta(\eta)$ its cut degree.

On $H_I^\alpha=\prod_{i\in I}\Sym^{\alpha_i}\A^1$ the matrix $C$
specifies a local line $\cL_\kappa$ by its orders along the
discriminant and resultant divisors, as in \eqref{L:loc:local-line}.
Selections of subdivisors give the linear coordinates
$I^\alpha=(V^\alpha)^\vee$ of \eqref{L:loc:incidence-module}.
On the locus of distinct points, locality gives the Segre embedding
of the product of projective lines. Its scheme-theoretic closure is
\[
 X_\kappa^\alpha=\mathbb P_{\mathrm{loc}}(V^\alpha)
        \ \subset\ \mathbb P(V^\alpha).
\]
Write $s_\varnothing,s_{\mathrm{full}}$ for the coordinates of the empty and full
selections. Inside $X_\kappa^\alpha$ the positive and ordinary charts are
\[
 Z^{\alpha,+}=D_+(s_\varnothing),\qquad
 X_\alpha=Z^{\alpha,\circ}=Z_\kappa^{\alpha,\circ}
        =Z^{\alpha,+}\cap D_+(s_{\mathrm{full}}).
\]
Restriction of the projection gives the support morphism
$\pi_\alpha:Z^{\alpha,\circ}\to H_I^\alpha$.
The comparison of~\cite{Dong} identifies this ordinary chart with
the unframed Coulomb branch of~\cite{BFN2}, retaining the common
scalar subgroup of $\prod_i\GL_{\alpha_i}$. We use this identification
to compute the Poisson bracket. Proposition~\ref{L:pi:positive-generation}
gives the generators of the positive chart in the BFN algebra.
On a completely separated ordered chart we use oriented torus
coordinates with $\{a_{i,r},\tau_{j,s}\}=\delta_{ij}\delta_{rs}\tau_{j,s}$.

\begin{definition}\label{L:statement:1.1}\label{L:main:bubble}
A nonzero degree $\beta$ with connected support $S$ is a \emph{bubble degree} if
\begin{equation}\label{L:main:bubble_criterion}
 \left[d_\beta(\eta)\ge2\text{ for every }0<\eta<\beta\right]
 \quad\text{or}\quad C_S\beta_S=0.
\end{equation}
If~$C_S\beta_S=0$, call~$\beta$ \emph{null} and write~$\beta=n\delta$ with~$\delta$ primitive. This convention includes degrees that satisfy both conditions. Call every other bubble degree \emph{strict}. A simple degree at a loopless vertex is strict since it has no proper cuts.
\end{definition}

A leaf is \emph{punctual} if its entire support image lies in the full coloured diagonal $\{(\beta_i[c])_i:c\in\A^1\}$. Its dimension is not part of this definition.

\begin{theorem}[Punctual particles and ordinary leaves]\label{L:statement:1.2}\label{L:main:ambient}
A nonzero degree~$\beta$ with connected support admits a punctual ambient symplectic leaf if and only if it is a bubble degree. This leaf is unique. It is the ordinary part~$S^{\beta,\circ}$ of the surface constructed in Section~\ref{L:pi:construction-section}, a cylinder~$\A^1\times\Gm$ with position~$c$ and phase~$u$. Write~$U$ for the full coordinate. For a null degree~$\beta=n\delta$ one has
\[
 U=u^n,\qquad\{c,u\}=u/n.
\]
For a strict bubble $U=u$ and $\{c,u\}=u$.

Let~$\mathfrak p$ be a partition of~$\alpha$ into bubble degrees, with~$m(\mathfrak p)$ parts counted with multiplicity. On the locus of pairwise distinct positions, the locality map of the original quiver sends the product of the corresponding cylinders, modulo permutations of equal types, into~$Z^{\alpha,\circ}$. The reduced closure of its image
\[
 Y_{\mathfrak p}:=Z_\kappa^\alpha(\mathfrak p)^\circ=Z_\kappa^{\alpha,\circ}(\mathfrak p)
\]
is integral and Poisson. Its smooth top-rank locus $L_{\mathfrak p}$ is one ambient leaf of dimension $2m(\mathfrak p)$, and
\begin{equation}\label{L:main:leaf_partition}
 Z^{\alpha,\circ}=\bigsqcup_{\mathfrak p}L_{\mathfrak p}.
\end{equation}
The indexing partition is unique. Moreover
$L_{\mathfrak q}\subseteq Y_{\mathfrak p}$ if and only if
$\mathfrak q$ is obtained by grouping occurrences of $\mathfrak p$
and taking their sums. Only the final sums have to be bubbles.
\end{theorem}

\subsection{The spaces that compare with a leaf}

To construct a source for~$L_{\mathfrak p}$, take one new colour for each distinct bubble degree in~$\mathfrak p=\{\beta_j^{d_j}:j\in J\}$. Write~$\mathbf d=(d_j)_j$. A particle of colour~$j$ has degree~$\beta_j=r_j\lambda_j$. For a strict particle put~$(\lambda_j,r_j)=(\beta_j,1)$. For a null particle of degree~$n\delta$ put~$(\lambda_j,r_j)=(\delta,n)$. We call~$r_j$ the \emph{level}.

The construction uses two maps on divisors. A tuple of particle supports~$(D_j)_j$ gives the original divisor~$\sum_j r_j\lambda_jD_j$. To pull back the local line bundle~$\cL_\kappa$ with its locality isomorphisms, we use the map on selected divisors~$F\mapsto\sum_j\lambda_jF_j$. For each colour~$j$, introduce~$r_j$ auxiliary vertices with the same full divisor~$D_j$. The divisor~$F_j$ is the sum of their selections. We take the scheme-theoretic image of this addition map. The pairwise orders of the pulled-back line are~$q_{jk}=\lambda_j^t C\lambda_k$, giving the symmetrizable matrix~$(C_{\mathfrak p})_{jk}=r_jq_{jk}$.

The local line supplies two choices of interaction between layers
of distinct colours. We can use all pairs of layers or match them
according to the symmetrizer, as in Definition~\ref{L:def:rules}.
For each choice we contract the entire selection ideal to the image
of addition and then take its finite dual. In the resulting coordinates,
a particle of colour $j$ traces a Veronese curve of degree $r_j$
in $\mathbb P^{r_j}$. For $r_j=1$ this is the entire projective
line, whereas for $r_j>1$ it is a proper subvariety of the
one-particle projective space. Taking the schematic closure of
the Segre product of these curves over distinct supports gives the
two levelled models~$Z_{\allp}$ and~$Z_{\mat}$, respectively. The ordinary chart of the matching
model is the standard intrinsic source~$\widetilde Z_{\mathfrak p}^\circ
=Z_{\mat}^\circ$. Dividing the levels on each connected component by their greatest common divisor gives the primitive presentation~$Z_{C_{\mathfrak p}}^{\mathbf d}$. Proposition~\ref{L:exp:veronese} compares the two projective coordinate rings.

Set
\begin{equation}\label{L:main:source_top}
 S_{\mathfrak p}=(\widetilde Z_{\mathfrak p}^\circ)^{\topl},
\end{equation}
the smooth locus where the global intrinsic Poisson bracket is nondegenerate. We also call this open leaf the \emph{top} of the source.

For each pair of distinct levels~$r,s$ on the same primitive null ray, consider the family in which a particle of degree~$r\delta$ and one of degree~$s\delta$ have the same cylinder point~$(c,u)$, with all remaining supports distinct and disjoint from~$c$. Let~$F=F_{\mathfrak p}$ be the union of the reduced closures of these families \emph{inside~$S_{\mathfrak p}$}. The equality concerns both the position and the physical phase on the cylinder. Equation~\eqref{L:src:deleted-phase-equation} expresses it in the raw finite-dual parameters.

\begin{theorem}[The ordinary intrinsic comparison]\label{L:statement:1.3}\label{L:main:intrinsic}
The comparison on ordinary charts factors as
\begin{equation}\label{L:main:diagram}
 Z_{C_{\mathfrak p}}^{\mathbf d,\circ}
 \xrightarrow[\sim]{\ \iota\ }
 Z_{\mat}^\circ \xrightarrow{\ f\ } Z_{\allp}^\circ
 \xrightarrow{\ e\ } Y_{\mathfrak p}.
\end{equation}
Here~$\iota$ is the componentwise Veronese identification with the bracket rescaled as in Proposition~\ref{L:exp:poisson-maps}.
The maps $f,e$ are finite birational Poisson surjections. Both
extend to finite morphisms of the projective models.
The restriction of $f$ identifies $S_{\mathfrak p}$ with the open
symplectic leaf of $Z_{\allp}^\circ$. Put $\sigma_{\mathfrak p}=e f$.
Then
\begin{equation}\label{L:main:leaf_comparison}
 \sigma_{\mathfrak p}^{-1}(L_{\mathfrak p})
 =S_{\mathfrak p}\setminus F
 \xrightarrow[\ \sigma_{\mathfrak p}\ ]{\ \sim\ }L_{\mathfrak p}.
\end{equation}
The source, its bracket and the deletion are defined on the standard ordinary coordinate algebra, without a normality assumption on that algebra.
\end{theorem}

\subsection{Marked covers}
A point of~$F$ can involve several simultaneous collisions. Over the separated part of a lower leaf, group the null particles meeting at a cylinder point into a \emph{packet} and mark it by the set of colours that met there. A \emph{recipe} records how often each packet occurs. For example, on one null ray a packet with levels~$1,2$ and a singleton of level~$3$ both have total level~$3$. They give distinct colours in the next source. Forgetting the marks can therefore produce a nontrivial cover, as in Section~\ref{L:ex:123}.

\begin{theorem}[Marked comparison and finite deletion recursion]\label{L:statement:1.4}\label{L:main:recursion}
For every admissible recipe~$\rho$ with coarse ambient leaf~$L_{\mathfrak q}$, the standard marked source~$\widetilde Z_\rho^\circ$ constructed independently in Section~\ref{L:rec:section} has a deletion locus~$F'_\rho$ in its open leaf such that
\begin{equation}\label{L:main:marked_comparison}
 E_\rho\cong(\widetilde Z_\rho^\circ)^{\topl}\setminus F'_\rho
\end{equation}
as finite \etale{} covers of $L_{\mathfrak q}$. Here $E_\rho$ is the corresponding locally closed piece of the original source top over that leaf. In the marked child, $F'_\rho$ uses pairs of distinct current null colours, including equal-level colours with different marks.

Every nontrivial step strictly lowers the number of particles. In each fixed total degree, over a common finite field of good characteristic for the comparisons, the point count of the deletion on the zero-support fibre thus reduces in finitely many steps to counts on the open leaves of standard marked sources.
\end{theorem}

\subsection{From particles to the closure order}
Theorem~\ref{L:main:ambient} has two parts. This chapter proves
the classification. The proof of the closure order in
\chapref{S} uses the intrinsic comparison of
Theorem~\ref{L:main:intrinsic}. The marked covers of
Theorem~\ref{L:main:recursion} enter the count in \chapref{M}.

First we classify the leaves in the original symmetric quiver. The grading of Section~\ref{L:loc:grading-section} comes from a torus action on the whole incidence module. Applied to the minuscule functions of Section~\ref{L:pi:setup}, it gives the cut obstruction in Section~\ref{L:pi:numerical}. For a cut of degree one the grading determines a bracket only up to a scalar. Appendix~\ref{L:pi:necessity-appendix} proves that this scalar is nonzero. Sections~\ref{L:pi:construction-section} and~\ref{L:pi:uniqueness-section} construct the punctual surfaces and prove uniqueness by specializing the symplectic form along an arc. This works even for a leaf lying entirely over the discriminant. Section~\ref{L:loc:locality-section} compares the local-line map with Poisson factorization through collisions within a block and constructs~$Y_{\mathfrak p}$ directly in the ambient space. Theorem~\ref{L:order:main} determines the closure order.

In \chapref{S} we compare~$Y_{\mathfrak p}$ with the intrinsic source. The induced matrix need only be symmetrizable. Only isotropic colours can have level greater than one. Sections~\ref{L:src:section} and~\ref{L:src:bounded-section} construct the source, compare its finite dual with bounded Coulomb homology and identify its bracket. In Section~\ref{L:exp:section} an inclusion of contracted ideals and a quadratic relation at torus fixed points enter the construction of the two finite projective maps. Section~\ref{L:src:collision-section} gives a second proof of finiteness on ordinary charts and computes the rank above a punctual block. The calculation determines the phase diagonals that define~$F_{\mathfrak p}$ and proves Theorems~\ref{L:src:top-comparison} and~\ref{L:exp:top}.

In \chapref{M} we determine the part of the source top above each lower leaf. Section~\ref{L:cov:section} proves that in characteristic zero the reduced inverse image of an algebraic symplectic leaf under a finite Poisson map is finite \etale{} over the leaf. The proof uses Hamiltonians pulled back from the target, since the reduced inverse image need not be a Poisson subscheme of the source. Section~\ref{L:rec:section} extends the comparison of marked covers from separated supports to the entire leaf. This proves the geometric recursion of Theorem~\ref{L:main:recursion} independently of any point count or stalk formula. In Section~\ref{L:ex:section}, Corollary~\ref{L:ex:leaf_arithmetic} evaluates the recursion using the open-leaf series of Theorem~\ref{D:statement:1.2}. The distinction between a particle and its multiplicity also enters the comparison with semisimple preprojective modules in Section~\ref{F:section:4}.

\subsection{Guide to the notation}
\label{L:main:notation}

\begingroup
\renewcommand{\arraystretch}{1.26}
\noindent\begin{tabularx}{\linewidth}{@{}p{.30\linewidth}X@{}}
\toprule
Symbol & Meaning in the comparison\\
\midrule
$C,\alpha,I$ & The original symmetric matrix, dimension vector and colour set.\\
$\mathfrak p,J,\mathbf d$ & A bubble partition, its distinct types and their multiplicities.\\
$\beta_j=r_j\lambda_j$ & The physical degree of one occurrence. Only a null degree is divided into primitive units.\\
$H,\ U\subset H$ & The support base for particles and its open locus of pairwise distinct positions. On a positive chart $U$ also denotes the full coordinate $s_{\mathrm{full}}/s_\varnothing$ when no base open is in use.\\
$\widetilde A,\ A,\ \rho,\ q$ & Layerwise selections, their scheme-theoretic addition image, addition, and projection to $H$.\\
$X_\kappa^\alpha(\mathfrak p)$ & The projective closure of the disjoint family in the original model.\\
$Z_\kappa^\alpha(\mathfrak p),\ Y_{\mathfrak p}$ & Its positive and ordinary charts.\\
$\Sigma_{\mathfrak p},\ L_{\mathfrak p}$ & The disjoint family and the entire ambient leaf that contains it.\\
$S^{\beta,\circ},\ S_{\mathfrak p}$ & One punctual cylinder and the open leaf of the matching source, respectively.\\
$F_{\mathfrak p},\ E_\rho$ & The subset removed inside $S_{\mathfrak p}$ and a piece distinguished by a packet recipe.\\
\bottomrule
\end{tabularx}\par
\endgroup

Three uses of multiplicity deserve emphasis. The total dimension
vector is $\alpha=\sum_jd_jr_j\lambda_j$, the number of moving
positions in the separated family is $\sum_j d_j$, and the number
of auxiliary vertices is $\sum_j r_j$. For example, for a single
null ray and $\mathfrak p=\{\delta,\delta,2\delta\}$ these data are
$4\delta$, three positions and three auxiliary vertices. The last
two numbers differ already for $\{\delta,3\delta\}$, which has
two positions and four auxiliary vertices. The difference matters
for the dimension of the leaf and for the degree of the projective
embedding.

\section{The local projective space and its torus action}\label{L:section:2}
\label{L:loc:grading-section}

This section fixes the action before choosing an affine chart. The character
lattice of the acting torus is $\Z\oplus\Z^S$. The first summand records
dilation of the support curve, and the second records selected coloured
degree. The degree used to form a projective spectrum is a separate degree.

\subsection{The line, the incidence correspondence, and the action}

Let $I$ be the original set of quiver vertices and, for the fixed full
degree $\alpha$, put $S=\supp(\alpha)\subset I$. We suppress inactive
colours. Let $C$ be the symmetric integral matrix restricted to $S$, and write
\[
 H^\gamma=\prod_{i\in S}\Sym^{\gamma_i}\A^1.
\]
Thus $C_{ii}=2-2g_i$, where $g_i$ is the number of loops, and $-C_{ij}$ is
the number of arrows joining different colours $i,j$. All arrow sums below
include multiplicity. Write $\Delta_{ii}$ for the reduced discriminant
divisor and $\Delta_{ij}$ for the resultant divisor, with an impossible
collision interpreted as the zero divisor. The local line is
\begin{equation}\label{L:loc:local-line}
 \cL^\gamma=
 \cO_{H^\gamma}\left(-\sum_i\frac{C_{ii}}2\Delta_{ii}
                         -\sum_{i<j}C_{ij}\Delta_{ij}\right).
\end{equation}
We use the fractional-ideal convention
$\cO(-k\,\operatorname{div}(p))=p^k\cO$. A generator of this line may
therefore be a rational function with a pole. On the cover with labelled
roots $a_{i,r}$ a convenient generator $u^\gamma$ has expression
\begin{equation}\label{L:loc:line-frame}
 l(\gamma)=
 \prod_i\prod_{r<s}(a_{i,r}-a_{i,s})^{C_{ii}}
 \prod_{i<j}\prod_{r,s}(a_{i,r}-a_{j,s})^{C_{ij}}.
\end{equation}
Its same-colour exponents are even, so it descends. Changing the signs of
resultant equations changes this generator by a nonzero constant only.
The generator is a nowhere-zero section of the specified line bundle,
including where its rational expression vanishes or has a pole.

For $0\leq\beta\leq\alpha$, use the incidence correspondence
\[
 H^\beta\xleftarrow{\ \mathrm{pr}_1\ }
 H^\beta\times H^{\alpha-\beta}
 \xrightarrow{\ \mathrm{pr}_2\ }H^\alpha,
 \qquad \mathrm{pr}_2(E,G)=E+G.
\]
Here $G$ is the complementary divisor. Let $D_i=E_iG_i$ be the monic polynomials on this correspondence,
where $\deg E_i=\beta_i$. We use the same finite-dual definition here
and for the levelled sources in Section~\ref{L:src:section}. Write
$\Disc(E)=\Res(E,E')$, with value $1$ for degrees zero and one.
Fix an ordering of the two arguments for each arrow. Put
\[
 \begin{array}{rlrl}
 \mathcal D(E)&=\Big(\prod_i\Disc(E_i)\Big),&
 H_\kappa(E)&=\prod_i\Disc(E_i)^{g_i}
              \prod_{i\to j,\,i\ne j}\Res(E_j,E_i),\\
 \multicolumn{4}{c}{\displaystyle
 \cJ_\kappa^{\alpha,\beta}=\mathcal D(E)
   \otimes(\mathrm{pr}_1^*\cL^\beta)^{-1}=(H_\kappa(E)).}
 \end{array}
\]
Changing this ordering only changes the sign of a generator. The one-layer addition image is the entire incidence
correspondence. Define
\begin{equation}\label{L:loc:incidence-module}
 \begin{split}
 I^{\alpha,\beta}
   &=\Big(\mathrm{pr}_{2*}\cJ_\kappa^{\alpha,\beta}\Big)^\vee
     =\mathrm{pr}_{2*}\mathcal Hom
      (\cJ_\kappa^{\alpha,\beta},\omega_{\mathrm{pr}_2}),\\
 I^\alpha&=\bigoplus_{0\leq\beta\leq\alpha}I^{\alpha,\beta},
 \qquad V^\alpha=(I^\alpha)^\vee .
 \end{split}
\end{equation}
Here and throughout, the dual of a module on a support base is
taken over that base. We also write $I_\kappa^\alpha=I^\alpha$.

\begin{lemma}[The residue frame]\label{L:statement:2.1}\label{L:fd:residue}
The functional
\[
 \tau_{\alpha,\beta}(P)
   =\Tr_{\mathrm{pr}_2}\left(
       \frac{P(E,G)}{\prod_i\Res(E_i,G_i)}\right)
\]
on the generic fibre extends over the base and generates the
relative dualizing module as a module on the incidence scheme.
Every section of $I^{\alpha,\beta}$ has a unique expression
\begin{equation}\label{L:fd:frame}
 \Phi_f\big(H_\kappa P\big)=\tau_{\alpha,\beta}(fP)
\end{equation}
for a regular function $f$ on that scheme, locally over the base.
\end{lemma}
\begin{proof}
For a single colour of degree $n$ and selected length $a$, the
addition map is induced by inclusion of the symmetric polynomials
in the polynomials symmetric separately in $a$ and $n-a$ roots.
It is finite free, for example by the Schur basis indexed by
partitions inside the $a$ by $n-a$ rectangle. Equivalently, take
invariants of the Young subgroup in the free module of polynomials
over the full symmetric ring. This is a graded projective module,
hence graded free by lifting a basis modulo the positive-degree ideal.
In monic coefficient coordinates the differential of multiplication
is $(\dot E,\dot G)\mapsto G\dot E+E\dot G$. Its determinant is
the signed Sylvester resultant. Both schemes are smooth, so the
relative canonical line, identified on the separable locus by trace,
is generated by the inverse Jacobian. Changing the constant sign
gives the stated generator. In particular the apparent denominator
in the trace introduces no pole. Tensor the single-colour perfect
pairings over the different colours. Multiplication by $H_\kappa$
identifies the incidence algebra with its principal ideal before
any base change. Dualizing gives \eqref{L:fd:frame}, including its
uniqueness.
\end{proof}

\paragraph{The coordinates used in the grading.}
We write $u^\beta f$ for the coefficient presentation of $\Phi_f$,
with the constant signs fixed by the chosen frame of
\eqref{L:loc:line-frame}. To see exactly what this means, let $u_a$
be the raw selected parameter of each labelled point of colour $i(a)$.
In the disjoint-support chart define
\begin{equation}\label{L:fd:change}
 s^{\{a\}}=\frac{u_a}{D'_{i(a)}(a_a)},\qquad
 \prod_{x\in E_i}D'_i(x)=\Disc(E_i)\Res(E_i,G_i).
\end{equation}
In the second equality $x$ runs over the labelled selected roots.
Thus the $E$ term in the value of $\Phi_f$ is
\[
 \frac{f(E,G)\prod_{a\in E}u_a}
      {H_\kappa(E)\prod_i\Res(E_i,G_i)}
 = f(E,G)\,\frac{\prod_i\Disc(E_i)}{H_\kappa(E)}
                    \prod_{a\in E}s^{\{a\}} .
\]
The quotient is the frame $l(E)$ up to the fixed scalar of its
multidegree. We absorb this scalar when writing $u^\beta f$.
This change of presentation identifies the local-line coordinates
with the finite dual on the entire support base by
Lemma~\ref{L:fd:residue}. The displayed division by $D'_i$ is only
used on the split open. A repeated root is treated by the functional
\eqref{L:fd:frame}, never by evaluating its separate fractions.
In particular there is only one ambient projective model.

Let $T=\Gm^{\mathrm{curve}}\times(\Gm)^S$. Dilation of $\A^1$ induces
actions on all the divisor spaces and on both maps in
\eqref{L:loc:incidence-module}. Each collision divisor is invariant. Pullback
of rational functions consequently gives a linearization of
\eqref{L:loc:local-line} by identifying the corresponding
fractional ideals under dilation. Put
\begin{equation}\label{L:loc:r-beta}
 \begin{split}
 r_\beta=\deg l(\beta)
   &=\sum_i C_{ii}\binom{\beta_i}{2}
       +\sum_{i<j}C_{ij}\beta_i\beta_j\\
   &=\frac{\beta^{\mathsf T}C\beta-\operatorname{diag}(C)\cdot\beta}{2}.
 \end{split}
\end{equation}
On the finite dual choose the lift in which the normalized
singleton parameters of \eqref{L:fd:change} have curve weight zero.
The raw singleton of colour $i$ then has weight $\alpha_i-1$, the
degree of $D'_i$ at that root. Equivalently one twists the natural
dual action on the $\beta$ summand by the curve character of
weight $\sum_i\beta_i(\alpha_i-1)$. Indeed the degree of the
residue denominator is $\sum_i\beta_i(\alpha_i-\beta_i)$, and
$\deg H_\kappa=\sum_i\beta_i(\beta_i-1)-r_\beta$.
In the coefficient frame the resulting coaction is
\begin{equation}\label{L:loc:global-coaction}
 u^\beta f(E,F)\longmapsto
 t^{r_\beta}b^\beta u^\beta f(tE,tF),
 \qquad b^\beta=\prod_i b_i^{\beta_i}.
\end{equation}
Here $f$ is an arbitrary regular function on the incidence space, not
necessarily homogeneous. Substitution twice multiplies the two curve
parameters and the two colour parameters. Thus this is a group coaction,
with identity at $(t,b)=(1,1)$, on the whole finite-pushforward module.
Its definition includes collisions.

The symmetric algebra $\Sym_{\cO_{H^\alpha}}I^\alpha$ inherits this
coaction, preserving symmetric degree. It therefore defines an algebraic
$T$-action on
\[
 \mathbb P(V^\alpha)=\Proj_{H^\alpha}\Sym I^\alpha.
\]
We use lines in $V^\alpha$, so elements of $I^\alpha$ are linear
coordinates. We record a character by the pullback formula
\[
 F((t,b)x)=t^r b^\kappa F(x).
\]
There is no change of sign in the degree of a linear coordinate when
passing from $I^\alpha$ to this projective bundle.

Over distinct support, the rational trivialization $1$ of the local
line and disjoint-union locality identify a fibre of $V^\alpha$ with a
tensor product of two-dimensional spaces, one for each point and its
empty or selected state. The local projective space
$X_\kappa^\alpha=\mathbb P_{\mathrm{loc}}(V^\alpha)$ is the
scheme-theoretic closure in $\mathbb P(V^\alpha)$ of the resulting
Segre family of products of projective lines \cite{Dong}. All weights
below refer to the specified divisor linearization
\eqref{L:loc:global-coaction}.

\begin{theorem}[Global action and affine weights]\label{L:statement:2.2}\label{L:loc:grading}
The action just constructed preserves the local projective space
$X_\kappa^\alpha=\mathbb P_{\mathrm{loc}}(V^\alpha)$, and preserves its
positive and ordinary charts. If $y_p^\beta$ is a homogeneous incidence
insertion of root degree $j$, the associated dehomogenized coordinate
satisfies
\begin{equation}\label{L:loc:coordinate-weight}
 \operatorname{wt}(z_p^\beta)=(r_\beta+j,\beta)
       \in\Z\oplus\Z^S.
\end{equation}
This is the character grading induced by the global $T$-action.
\end{theorem}
\begin{proof}
On the distinct-support open set the rational trivialization $1$ of each
local line gives the locality identifications. Dilation preserves this
trivialization, and colour weights add under a disjoint union of selected
divisors. Hence locality is equivariant and the Segre family is stable.

This also proves stability of its scheme-theoretic closure. For an
explicit algebraic check, let $R=\Sym I^\alpha$ over an affine base, and
invert a homogeneous discriminant $\Delta$ defining the distinct-support
open set. The Segre ideal $J_{\mathrm{disj}}\subset R[\Delta^{-1}]$ is
homogeneous for the torus characters. The closure ideal is
$J=J_{\mathrm{disj}}\cap R$. The character components of an element of
$J$ belong to $J_{\mathrm{disj}}$ and to $R$, hence to $J$. Thus $J$ is
homogeneous and the coaction descends to the closure. This is an action
on the closed scheme over $T$, not only a collection of automorphisms of
its complex points.

Let $s_\varnothing$ and $s_{\mathrm{full}}$ be the linear coordinates for the empty and full
selection. Their nonvanishing loci are stable because both are
semi-invariants, with $\operatorname{wt}(s_\varnothing)=(0,0)$. Define
\[
 Z^{\alpha,+}=X_\kappa^\alpha\cap\{s_\varnothing\ne0\},\qquad
 Z^{\alpha,\circ}=Z^{\alpha,+}\cap\{s_{\mathrm{full}}\ne0\}.
\]
The linear coordinate associated with $u^\beta y_p^\beta$ has weight
$(r_\beta+j,\beta)$ by \eqref{L:loc:global-coaction}. Dividing by $s_\varnothing$
leaves that character unchanged and gives \eqref{L:loc:coordinate-weight}.
\end{proof}

An arbitrary basis of an
incidence module need not be homogeneous. A nonhomogeneous insertion is
the sum of its homogeneous components and does not have one weight.
The linear coordinates all have symmetric, or Proj, degree one. Their
ratios by $s_\varnothing$ have Proj degree zero. These statements do not erase the
$\Z\oplus\Z^S$ character grading on the affine coordinate ring. The
torus acts on the projective space as well, but the grading used for
$\Proj$ is not the curve grading.

Only now, on the labelled distinct-support chart, write the singleton
coordinates as $s^{\{a\}}$. If $c(a)$ is their colour, the global action
has the local expression
\[
 a_a\longmapsto t a_a,\qquad
 s^{\{a\}}\longmapsto b_{c(a)}s^{\{a\}}.
\]
In particular pure curve scaling fixes $s^{\{a\}}$. With $l(E)$ given by
the chosen frame on a selected subset, evaluation of the incidence
section gives
\begin{equation}\label{L:loc:subset-evaluation}
 z_p^\beta=
 \sum_{\deg E=\beta}y_p^\beta(E,B-E)\,l(E)
                          \prod_{a\in E}s^{\{a\}}.
\end{equation}
The sum is the evaluation of a section of a finite pushforward, one
component for each selected subdivisor on this open set. Its extension
is the globally defined coordinate. Individual summands need not extend.

\begin{example}[One colour and a divisor of degree three]\label{L:statement:2.3}\label{L:loc:degree-three}
Take $C_{11}=-2$, full degree $\alpha=3$, and selected degree $\beta=2$.
Write the selected polynomial as $x^2-c_1x+c_2$ and the complementary
polynomial as $x-d$. If the full polynomial is
$x^3-e_1x^2+e_2x-e_3$, the incidence algebra is
\[
 \C[e_1,e_2,e_3,d]/(d^3-e_1d^2+e_2d-e_3),
\]
because $e_1=c_1+d$, $e_2=c_2+c_1d$, and $e_3=c_2d$.
It has the homogeneous basis $y_p^2=d^p$, $p=0,1,2$, over the support
ring. In this one-colour datum, $r_k=-k(k-1)$ for every selected degree $k$. Thus $r_2=-2$, and
\[
 \operatorname{wt}(z_p^2)=(p-2,2).
\]
With the frame $l(\{i,j\})=(a_i-a_j)^{-2}$, the first two coordinates
are exactly
\begin{align*}
 z_0^2&=\frac{s^{\{1\}}s^{\{2\}}}{(a_1-a_2)^2}
       +\frac{s^{\{1\}}s^{\{3\}}}{(a_1-a_3)^2}
       +\frac{s^{\{2\}}s^{\{3\}}}{(a_2-a_3)^2},\\
 z_1^2&=\frac{a_3s^{\{1\}}s^{\{2\}}}{(a_1-a_2)^2}
       +\frac{a_2s^{\{1\}}s^{\{3\}}}{(a_1-a_3)^2}
       +\frac{a_1s^{\{2\}}s^{\{3\}}}{(a_2-a_3)^2}.
\end{align*}
Thus the subscript records the chosen complementary-root insertion. It
does not define a new kind of coordinate. At $3[0]$ the incidence fibre
is $\C[d]/(d^3)$, not three reduced choices. The three sections
$u^2, u^2d,u^2d^2$ remain the linear coordinates supplied by the global
construction, although the displayed rational expressions cannot be
evaluated term by term at $a_1=a_2=a_3=0$.
\end{example}

\subsection{Comparison with the BFN degree}

Choose an orientation of the non-loop edges and put
\[
 G_\alpha=\prod_i\GL(V_i),\quad \dim V_i=\alpha_i,
 \qquad N_\alpha=\bigoplus_{i\to j}\Hom(V_i,V_j).
\]
The common scalar subgroup is retained. Let $\cR_\alpha$ be the BFN
space, formed using $\cO=\C[[z]]$ and $\C((z))$, and let
$\pi_{\Gr}:\cR_\alpha\to\Gr_{G_\alpha}$ be its projection. For
$0\leq\beta\leq\alpha$, the coweight
$\lambda_{\beta,i}=(1^{\beta_i},0^{\alpha_i-\beta_i})$ has closed orbit
\[
 \Gr_{G_\alpha}^{\lambda_\beta}
   =\prod_i\Gr(\alpha_i-\beta_i,V_i).
\]
Write $\mathcal K_i,\mathcal Q_i$ for its universal kernel and quotient,
of ranks $\alpha_i-\beta_i$ and $\beta_i$. Put $\cR^{\lambda_\beta}=\pi_{\Gr}^{-1}(\Gr_{G_\alpha}^{\lambda_\beta})$.
For a polynomial insertion $f$ in their Chern classes, the expression
\begin{equation}\label{L:loc:global-minuscule}
 M_\beta(f)=f\cap[\cR^{\lambda_\beta}]
\end{equation}
means pullback to $\cR^{\lambda_\beta}$, cap product, and pushforward
to $\cR_\alpha$. It is a global regular function. Dong's comparison
identifies its module of insertions with $I^{\alpha,\beta}$
\cite{Dong}. This fixes a constant normalization of the frame in each
selected degree. Relative to \eqref{L:loc:line-frame}, it may multiply all
coordinates of that degree by a fixed nonzero scalar. Neither weights
nor charts depend on these constants. In BFN formulas we always use
\eqref{L:loc:global-minuscule} with its fundamental-class normalization.

The positive algebra is generated by these minuscule functions and
support functions. The full class
\[
 U=[\cR^{\lambda_\alpha}]
\]
is a nonzero constant multiple of $s_{\mathrm{full}}/s_\varnothing$. Since the scalar
coweight acts trivially on $N_\alpha$, its opposite class gives the inverse
\[
 U^{-1}=[\cR^{-\lambda_\alpha}],\qquad
 \cO(Z^{\alpha,\circ})=\cO(Z^{\alpha,+})[U^{-1}].
\]

Let $h$ be minus one half the normalized BFN homological degree, so a
Chern root has $h$-degree one. Define the integer vectors
\begin{align}
 \mathbf a_{\alpha,i}
   &=(1-g_i)(1-\alpha_i)+\sum_{i\to j,\,j\ne i}\alpha_j,
       \label{L:loc:a-vector}\\
 \mathbf o_\alpha\cdot\kappa
   &=\sum_{i\to j}(\alpha_i\kappa_j-\alpha_j\kappa_i),
 \qquad \theta_\alpha=\operatorname{diag}(C)-C\alpha.
       \label{L:loc:theta-vector}
\end{align}

\begin{proposition}[Degree dictionary]\label{L:statement:2.4}\label{L:loc:degree-dictionary}
For a homogeneous function of character $(r,\kappa)$,
\begin{equation}\label{L:loc:degree-dictionary-formula}
 h=r+\mathbf a_\alpha\cdot\kappa,
 \qquad D=2h+\mathbf o_\alpha\cdot\kappa
         =2r+\theta_\alpha\cdot\kappa.
\end{equation}
If the insertion has polynomial degree $j$, then
\begin{equation}\label{L:loc:cut-degree}
 D(M_\beta(f))=d_\alpha(\beta)+2j,
 \qquad d_\alpha(\beta)=-\beta^{\mathsf T}C(\alpha-\beta).
\end{equation}
In particular support roots have $D$-degree two, $D(U)=0$, and
$h(M_\beta(1))+h(M_{\alpha-\beta}(1))=d_\alpha(\beta)$.
\end{proposition}
\begin{proof}
The minuscule orbit has dimension
$\sum_i\beta_i(\alpha_i-\beta_i)$. For an arrow $i\to j$, a selected
column and an omitted row make the matrix entry transform by $z^{-1}$.
Its constant coefficient must vanish. There are
$\beta_i(\alpha_j-\beta_j)$ such entries. The normalized BFN degree is
the matter codimension minus the orbit dimension, plus insertion degree
\cite[Section 2 and Section 3(v)]{BFN2}. Thus
\[
 h(M_\beta(f))=j+\sum_{i\to j'}\beta_i(\alpha_{j'}-\beta_{j'})
                    -\sum_i\beta_i(\alpha_i-\beta_i).
\]
Subtracting $r_\beta+j$ from \eqref{L:loc:r-beta} gives
$\mathbf a_\alpha\cdot\beta$. Support polynomials have equal $h$ and
$r$, and the generating family and $U^{-1}$ prove the first formula for
the whole algebra. Direct expansion gives
$2\mathbf a_\alpha+\mathbf o_\alpha=\theta_\alpha$, proving the second.
Finally substitute \eqref{L:loc:r-beta}. This gives
\eqref{L:loc:cut-degree}. Exchanging a selection and its complement in the
matter count counts both directions across every arrow and yields the
last assertion.
\end{proof}

The one-parameter subgroups are
\[
 \lambda_h(t)=(t,t^{\mathbf a_\alpha}),\qquad
 \lambda_D(t)=(t^2,t^{\theta_\alpha}).
\]
Thus $r$, $h$, and $D$ each come from a specified $\Gm$-action. None is
an informal degree assignment on an open chart. The pair $(h,\kappa)$
is an integral change of coordinates on the character lattice.
The pair $(D,\kappa)$ satisfies
$D\equiv\theta_\alpha\cdot\kappa\pmod2$ and corresponds to the
degree-two isogeny $(t,b)\mapsto(t^2,t^{\theta_\alpha}b)$.

Loop rotation of the formal parameter $z$ in the BFN construction
produces the quantization parameter $\hbar$, with $(h,\kappa)=(1,0)$.
Taking the commutator divided by $\hbar$ therefore gives
\begin{equation}\label{L:loc:bracket-degree}
 \deg_{(r,\kappa)}\{\ ,\ \}=(-1,0),
 \qquad \deg_D\{\ ,\ \}=-2.
\end{equation}
Curve dilation of the support coordinate $a$ and rotation of this formal
variable $z$ are different constructions. The degree dictionary relates
their consequences. For a cocharacter $(q,\nu)$ the pullback identity is
\[
 \{\lambda(t)^*F,\lambda(t)^*G\}
       =t^q\lambda(t)^*\{F,G\}.
\]
Colour actions are Poisson, whereas the $D$-action is conformally Poisson.

\begin{example}[Three arrows]\label{L:statement:2.5}\label{L:loc:three-arrows}
For three arrows $1\to2$ and $\alpha=(1,1)$, use the BFN-normalized full
class $U$ and singleton classes $x,y$. Then
$xy=(a_2-a_1)^3U$, and the weights are
\[
\begin{array}{c|c|c|c}
 & (r,\kappa_1,\kappa_2)&h&D\\ \hline
 a_1,a_2&(1,0,0)&1&2\\
 x&(0,1,0)&3&3\\
 y&(0,0,1)&0&3\\
 U&(-3,1,1)&0&0
\end{array}
\]
The $D$-fixed ordinary locus has $a_1=a_2=x=y=0$ and $U\ne0$.
For $h$, the coordinate $y$ is allowed to vary. Pure curve scaling has
no ordinary fixed point in this example, since $U$ is an invertible
function of nonzero curve weight.
\end{example}

\subsection{The fixed-locus statement used below}

For a torus action on $\Spec A$, its fixed scheme is
\begin{equation}\label{L:loc:fixed-ideal}
 (\Spec A)^T=\Spec(A/\langle A_\chi:\chi\ne0\rangle).
\end{equation}
It is generally not $\Spec A^T$. If a single integer grading is
nonnegative, the fixed quotient is $A_0$. In particular, if
$d_\alpha(\beta)>0$ for every proper selection, the generators above give
\begin{equation}\label{L:loc:positive-fixed-ring}
 A=\bigoplus_{D\geq0}A_D,qquad
 A_0=\C[U^{\pm1}],\qquad
 (Z^{\alpha,\circ})^{\lambda_D}=\Spec\C[U^{\pm1}].
\end{equation}
All support coordinates vanish on this centered fixed locus. This
calculation is used in the punctual uniqueness argument. The stronger
cut bound required for a Poisson surface is established in Theorem~\ref{L:pi:necessity}.
It does not identify an arbitrary non-null relative-colour fixed locus.

For later reference, if $\alpha=n\rho$ with $\rho$ primitive, the
relative-colour torus is
$H_\rho=(\ker((\Gm)^S\xrightarrow{\rho}\Gm))^\circ$.
A charge restricts trivially to $H_\rho$ precisely when it lies in
$\Z\rho$. This torus fixes supports, unlike $\lambda_D$.
Their fixed loci must therefore be distinguished, especially on a null
ray, where intermediate selections $k\rho$ can survive.

\section{Punctual surfaces in the ordinary symmetric ambient space}\label{L:section:3}
\label{L:pi:setup}

Let $Q$ be a finite unframed quiver, allowing loops and multiple arrows.
For a nonzero dimension vector $\beta$, put $S=\supp\beta$ and work with
the induced quiver on $S$. Write $g_i$ for the number of loops at $i$ and
$m_{ij}=m_{ji}$ for the number of arrows between distinct vertices. Thus
\begin{equation}\label{L:pi:matrix}
 C_{ii}=2-2g_i,\qquad C_{ij}=-m_{ij}\quad(i\ne j).
\end{equation}
In the punctual calculation we use $C_S$. In particular, a null
condition imposes no condition on rows outside $S$. Set
\[
 G=\prod_{i\in S}\GL_{\beta_i},\qquad
 N=\bigoplus_{h:i\to j}\Hom(\C^{\beta_i},\C^{\beta_j}).
\]
The common scalar subgroup of $G$ is retained. The ordinary ambient space
and its support morphism are
\begin{equation}\label{L:pi:ambient}
 X_\beta=Z^{\beta,\circ}=\mathcal M_C(G,N),\qquad
 \pi_\beta:X_\beta\longrightarrow\prod_{i\in S}\Sym^{\beta_i}\A^1.
\end{equation}
We use the positive algebra $A_\beta^+=\cO(Z^{\beta,+})$ and write
$A_\beta=\cO(X_\beta)$. The support roots on the ordered cover are denoted
$w_{i,a}$, $1\le a\le\beta_i$. These are the same support coordinates
written $a_{i,r}$ in the preceding grading discussion.

\phantomsection\label{ranktest}
\paragraph{The full-rank locus.}
We will use the following criterion on ordinary charts and on the sources of their leaves.
Let $X$ be an integral Poisson variety of dimension $2n$ over
$\mathbb C$ with a dense symplectic open subset. Then its locus
of Poisson rank $2n$ is the open symplectic leaf, even when
normality of $X$ is not known.

Indeed, let $x$ be a point at which $2n$ regular functions have an
invertible bracket matrix. The reduced singular locus is stable under
Hamiltonian derivations. To see this, apply a derivation over the
dual numbers to the Fitting ideal of the sheaf of differentials
defining the singular locus, and use stability of its radical in
characteristic zero, as in the proof of
Corollary~\ref{L:cov:top_components}. If $x$ were singular, the
restrictions of the functions to this Poisson subvariety would
still have invertible bracket matrix on a nonempty open subset.
At a smooth point of that subset the rank would exceed the
dimension. This proves smoothness at every point of full rank.
The nondegeneracy locus is open and irreducible, hence connected,
and its Hamiltonian directions span its tangent bundle. This
proves the criterion.

\begin{definition}\label{L:statement:3.1}\label{L:pi:punctual-def}
An ambient symplectic leaf is \emph{punctual} if its entire support image
lies in
\[
 \Delta_\beta=\{(\beta_i[c])_{i\in S}:c\in\A^1\}.
\]
No dimension assumption is included in this definition. For an integral
vector $0\le\eta\le\beta$, put
\begin{equation}\label{L:pi:cut}
 d_\beta(\eta)=-\eta^tC_S(\beta-\eta).
\end{equation}
The notation $0<\eta<\beta$ excludes only $\eta=0$ and $\eta=\beta$.
Individual components may be zero or full.
\end{definition}

\begin{theorem}[Punctual particle theorem]\label{L:statement:3.2}\label{L:pi:particle-theorem}
Suppose that $S$ is connected. A punctual ambient leaf exists precisely
when at least one of the following conditions holds.
\begin{align}
 &d_\beta(\eta)\ge2\quad\text{for every integral }0<\eta<\beta;
 \label{L:pi:strict-cut}\tag{B1}\\
 &C_S\beta=0.\label{L:pi:null-condition}\tag{B2}
\end{align}
When it exists, the leaf is unique. It is the ordinary part of a closed
Poisson surface
\[
 S^{\beta,+}\simeq\A^1_c\times\A^1_u\ \subset Z^{\beta,+},\qquad
 S^{\beta,\circ}\simeq\A^1_c\times(\Gm)_u.
\]
If $C_S\beta\ne0$, its bracket and full class are
$\{c,u\}=u$ and $U=u$. If $\beta=n\delta$ with $\delta$ primitive and
$C_S\delta=0$, they are
\begin{equation}\label{L:pi:null-scale}
 \{c,u\}=u/n,\qquad U=u^n.
\end{equation}
The loopless one-vertex degree $\beta=1$ is included in \eqref{L:pi:strict-cut}
vacuously. The two alternatives overlap exactly at primitive null degrees.
\end{theorem}

We first derive necessary conditions on~$\beta$ from the Poisson brackets of global functions. Section~\ref{L:pi:construction-section} constructs a cylinder for each degree that passes these tests. In Section~\ref{L:pi:uniqueness-section} the finiteness of the leaf decomposition and an estimate for the rank of the support map force every punctual leaf to be the constructed cylinder. This argument avoids identifying the whole fixed locus of the relative-colour torus in the non-null case.

\subsection{Global functions, component weights, and the symmetric grading}
\label{L:pi:global-data}

Put $\mathcal O=\C[[z]]$ and $\mathcal K=\C((z))$. The BFN space is
\[
 \cR=\{[g,s]\in G(\mathcal K)\times_{G(\mathcal O)}N(\mathcal O):
                         gs\in N(\mathcal O)\},
\]
with projection $\varpi:\cR\to\Gr_G$. We use normalized equivariant
Borel--Moore homology with its convolution product, writing
\[
 A_\beta=H_*^{G(\mathcal O)}(\cR),\qquad
 A_{\beta,\hbar}=H_*^{G(\mathcal O)\rtimes(\Gm)_{\rm rot}}(\cR).
\]
For lifts $\widehat f,\widehat g$ to the quantization, our sign convention is
\begin{equation}\label{L:pi:poisson-sign}
 \{f,g\}=\left.\frac{[\widehat g,\widehat f]}{\hbar}\right|_{\hbar=0}.
\end{equation}
In classical pure-torus coordinates this gives
\begin{equation}\label{L:pi:pure-torus}
 \{w_a,\tau_b\}=\delta_{ab}\tau_b,\qquad
 \{w_a,w_b\}=\{\tau_a,\tau_b\}=0.
\end{equation}
Here $a$ denotes a coloured root label. The $\tau_a$ are characters of the
dual gauge torus in the localization target. Their regularity is needed
only there. Classical BFN localization is an
injective Poisson homomorphism into $\C(w_a)[\tau_a^{\pm1}]$ after the
required root and matter-weight factors are inverted
\cite[Corollaries 5.21--5.22]{BFN2}.

The connected components of $\Gr_G$ are indexed by
$\pi_1(G)=\Z^S$. A gauge coweight $\lambda=(\lambda_{i,a})$ has component
index $\gamma_i=\sum_a\lambda_{i,a}$. This gives
\begin{equation}\label{L:pi:component-grading}
 A_\beta=\bigoplus_{\gamma\in\Z^S}(A_\beta)_\gamma,
 \qquad
 \{(A_\beta)_\gamma,(A_\beta)_{\gamma'}\}
       \subset(A_\beta)_{\gamma+\gamma'}.
\end{equation}
It defines the component-weight torus $T=(\Gm)^S$.

For $0\le\eta\le\beta$, let $\lambda_\eta$ have $\eta_i$ entries equal to
one and $\beta_i-\eta_i$ entries equal to zero at vertex $i$. Its
Grassmannian orbit is closed and minuscule. For an insertion
\begin{equation}\label{L:pi:insertion-ring}
 h\in\C[w_{i,a}]^{\prod_i(\mathfrak S_{\eta_i}\times
                                  \mathfrak S_{\beta_i-\eta_i})},
\end{equation}
define the global positive function
\begin{equation}\label{L:pi:global-M}
 M_\eta(h)=h\cap[\cR^{\lambda_\eta}],\qquad
 U=M_\beta(1).
\end{equation}
Pushforward to $\cR$ is understood. The insertion is symmetric separately
in selected and omitted roots. These are global homology classes before
localization, not individual rational summands of an abelianization formula.

\begin{proposition}[Positive generation]\label{L:statement:3.3}\label{L:pi:positive-generation}
The algebra $A_\beta^+$ is generated by support functions, the
$M_\eta(h)$ for $0<\eta<\beta$, and $U$. Moreover,
\begin{equation}\label{L:pi:ordinary-inversion}
 A_\beta=A_\beta^+[U^{-1}],\qquad
 Z^{\beta,\circ}=Z^{\beta,+}\cap\{U\ne0\}.
\end{equation}
\end{proposition}
\begin{proof}
The degree-one generation and minuscule decomposition of the positive
Rees algebra give these generators after its empty coordinate is set to
one \cite[Lemmas 6--7]{Dong}. The identification of its finite-dual
sections with the classes \eqref{L:pi:global-M} is the local-space/BFN
comparison of~\cite[Theorem~3 and Section~4, arXiv numbering]{Dong}. A general integral coweight becomes nonnegative after adding
a sufficiently large common scalar coweight. The latter class has no root
or matter Euler factor, so multiplication by a power of $U$ effects this
shift. This gives \eqref{L:pi:ordinary-inversion}.

We use the Poisson bracket on the positive chart throughout. To see
its compatibility with this localization, the positive part of the
rotation-equivariant convolution algebra is supported on lattices
contained in the standard lattice. In the convolution diagram the two
successive containments imply the total containment, so the positive
part is a subalgebra. On a finite coweight interval the orbit filtration
of its quotient in the full algebra has even, $\hbar$-torsion-free
subquotients, by the same equivariant orbit calculation as for
Lemma~\ref{L:pi:zero-degree}. Thus reduction modulo $\hbar$ injects the
positive part into the classical full algebra. Equivalently, a
commutator of positive lifts divisible by $\hbar$ in the full algebra
is divisible by $\hbar$ in the positive part. Each calculation takes
place in a sufficiently large finite interval. This proves the
Poisson assertion before $U$ is inverted.
\end{proof}

We distinguish the integer grading used below from the vector weight
$\gamma$. If a class of component weight $\gamma$ has normalized
homological degree $k$, define the \emph{symmetric BFN degree} by
\begin{equation}\label{L:pi:D-grading}
 \deg_D f=-k+\sum_{h:i\to j}(\beta_i\gamma_j-\beta_j\gamma_i).
\end{equation}
This is the componentwise shift of \cite[Remark 2.8(2)]{BFN2}. It is
defined on the global algebra, and its shift is additive in $\gamma$. In
particular, for an insertion of ordinary polynomial degree $r$,
\begin{equation}\label{L:pi:D-generators}
 \deg_D M_\eta(h)=d_\beta(\eta)+2r,\qquad
 \deg_D w=2,\qquad \deg_D U=0.
\end{equation}
Support coordinates in the middle formula mean symmetric support
polynomials of ordinary degree one. Since $\hbar$ has degree two and
component weight zero,
\begin{equation}\label{L:pi:D-bracket}
 \{(A_\beta)_d,(A_\beta)_e\}\subset(A_\beta)_{d+e-2}.
\end{equation}
This global grading defines a conformal Poisson action $D$ of $\Gm$.
The degree of the projective homogeneous coordinates is a separate grading.

\subsection{Translation and support Hamiltonians}

\begin{lemma}[Global common translation]\label{L:statement:3.4}\label{L:pi:translation}
There is an algebraic Poisson $\Ga$-action $\theta_t$ on $Z^{\beta,+}$
that translates every support root by $t$, fixes $U$, and preserves
component weights. For every $f\in A_\beta^+$,
\begin{equation}\label{L:pi:full-translation}
 \{f,U\}=U\left.\frac{d}{dt}\theta_t^*f\right|_{t=0}.
\end{equation}
\end{lemma}
\begin{proof}
For a support polynomial $P$, let $P_t(w)=P(w+t)$. Define $h_t$ in the
same way for a selected/omitted insertion. These substitutions preserve
all the symmetries in \eqref{L:pi:insertion-ring}. On the pure-torus
localization, $w_a\mapsto w_a+t$, $\tau_a\mapsto\tau_a$ is Poisson by
\eqref{L:pi:pure-torus}. Each summand in the minuscule localization formula
is an insertion times an Euler ratio times a torus monomial
\cite[Appendix A, Proposition A.2]{BFNQ}. Because the quiver is unframed,
all nonzero matter weights and gauge roots are differences of support
coordinates, also for loops. The Euler ratio is unchanged by translation.
Consequently this substitution sends $M_\eta(h)$ to $M_\eta(h_t)$.

The common scalar coweight $\lambda_\beta$ has a one-point orbit and pairs
to zero with all representation weights. Its localized class is
$U=\prod_a\tau_a$. Positive generation shows that the substitution
preserves the localized image of the entire algebra, with inverse $-t$.
Injectivity gives an automorphism of the actual global algebra and
preservation of its bracket. Its generator formulas are polynomial in
$t$, and substitution gives the action laws, proving algebraicity.
Finally, \eqref{L:pi:pure-torus} gives
\[
 \{f,\textstyle\prod_a\tau_a\}
       =(\prod_a\tau_a)\sum_a\partial_{w_a}f
\]
in the localization. Both sides of \eqref{L:pi:full-translation} are already
global functions, so injectivity proves that identity globally.
\end{proof}

Set $p_{i,r}=\sum_a w_{i,a}^r$. For an insertion in degree $\eta$, let
$p^{\rm sel}_{i,r}$ denote the corresponding selected power sum. In
particular $p^{\rm sel}_{i,0}=\eta_i$.

\begin{lemma}\label{L:statement:3.5}\label{L:pi:global-support-bracket}
For $r\ge0$ and every insertion $h$,
\begin{equation}\label{L:pi:support-insertion}
 \{p_{i,r+1},M_\eta(h)\}
       =(r+1)M_\eta(p^{\rm sel}_{i,r}h).
\end{equation}
For any $f\in(A_\beta)_\gamma$ one also has
\begin{equation}\label{L:pi:determinant}
 \{p_{i,1},f\}=\gamma_i f.
\end{equation}
\end{lemma}
\begin{proof}
In each localized minuscule summand the Euler ratio and insertion are
rational support functions. Their bracket with $p_{i,r+1}$ vanishes.
The torus monomial contributes $(r+1)$ times the selected $r$th power sum
by \eqref{L:pi:pure-torus}. Summing and using injectivity proves
\eqref{L:pi:support-insertion} as an identity of global classes.

For \eqref{L:pi:determinant} in arbitrary component weight, apply the BFN
character commutator to $\det_i$ \cite[Lemma 3.20]{BFN2}. On component
$\gamma$ the determinant map to $\Gr_{\Gm}$ has value $z^{\gamma_i}$.
Rotation changes it by $t^{\gamma_i}$. The comparison of left and right
convolution with $c_1(\det_i)=p_{i,1}$ therefore gives
$[\widehat f,p_{i,1}]=\hbar\gamma_i\widehat f$. Convention
\eqref{L:pi:poisson-sign} proves the assertion.
\end{proof}

\section{The numerical obstruction to a punctual leaf}\label{L:section:4}
\label{L:pi:numerical}

On a punctual leaf all first power sums are multiples of one position. Their linear relations force functions of most component weights to vanish on the leaf. We apply this observation first to opposite elementary currents to obtain inequalities on the rows of~$C_S$, and then to complementary selections to rule out a cut of degree one.

\begin{lemma}\label{L:statement:4.1}\label{L:pi:off-ray-vanishing}
If $L$ is punctual and $f\in(A_\beta)_\gamma$ with
$\gamma\notin\Q\beta$, then $f|_L=0$.
\end{lemma}
\begin{proof}
A global function vanishing identically on an ambient leaf has zero
bracket on that leaf with every global function, since the Poisson tensor
is tangent to the leaf. Choose $\nu\in\Q^S$ with
$\nu\cdot\beta=0$ and $\nu\cdot\gamma\ne0$. On $L$ one has
$p_{i,1}=\beta_i c$, so $\mu_\nu=\sum_i\nu_i p_{i,1}$ vanishes
identically. Equation \eqref{L:pi:determinant} gives
$0=\{\mu_\nu,f\}|_L=(\nu\cdot\gamma)f|_L$.
\end{proof}

Fix a loopless vertex $i$. The positive and negative elementary
minuscule coweights are $(1,0,\ldots,0)$ and $(0,\ldots,0,-1)$ at $i$,
zero elsewhere. Let $Q_i^{\rm taut}$ and $S_i^{\rm taut}$ be their
tautological quotient and subbundle lines, and define globally
\begin{equation}\label{L:pi:EF-def}
 E_{i,r}=c_1(Q_i^{\rm taut})^r\cap[\cR^{\varpi_{i,1}}],\qquad
 F_{i,s}=c_1(S_i^{\rm taut})^s\cap[\cR^{-w_0\varpi_{i,1}}].
\end{equation}
Their component weights are $e_i$ and $-e_i$. Define support polynomials
and a Laurent series at infinity by
\begin{equation}\label{L:pi:current-polynomials}
 Q_j(z)=\prod_a(z-w_{j,a}),\quad
 P_i(z)=\prod_{j\ne i}Q_j(z)^{m_{ij}},\quad
 H_i(z)=P_i(z)/Q_i(z)^2.
\end{equation}
The calculation in Proposition~\ref{L:pi:current} below proves the global
identity
\begin{equation}\label{L:pi:current-used}
 \{E_{i,r},F_{i,s}\}
       =-\varepsilon_i[z^{-r-s-1}]H_i(z),\qquad
 \varepsilon_i=(-1)^{\beta_i-1+\sum_{h:i\to j}\beta_j}.
\end{equation}
Its right side is a polynomial in the support coefficients. Neither the
definition of $F_{i,s}$ nor the use of this identity at collisions depends
on evaluating a rational localization summand there.

\begin{proposition}[Row inequalities]\label{L:statement:4.2}\label{L:pi:row-ineq}
If $|S|\ge2$ and a punctual leaf exists, then $C_S\beta\le0$.
For one active vertex of dimension $n$, the same inequality is automatic
when $g\ge1$. A loopless vertex has a punctual leaf only for $n=1$.
\end{proposition}
\begin{proof}
At a vertex with a loop,
$(C_S\beta)_i=(2-2g_i)\beta_i-\sum_{j\ne i}m_{ij}\beta_j\le0$.
At a loopless vertex suppose $b=(C_S\beta)_i>0$. Since $|S|\ge2$,
$e_i\notin\Q\beta$, so Lemma~\ref{L:pi:off-ray-vanishing} gives
$E_{i,b-1}|_L=0$ and hence $\{E_{i,b-1},F_{i,0}\}|_L=0$.
On the full diagonal, however,
$H_i(z)|_L=(z-c)^{-b}$, whose $z^{-b}$ coefficient is one.
Equation \eqref{L:pi:current-used} makes the bracket $-\varepsilon_i\ne0$,
a contradiction. The loopless one-vertex argument, including the
variable-centering correction, is proved in
Proposition~\ref{L:pi:single-loopless}.
\end{proof}

\subsection{Cuts and the degree-zero ring}

For $0\le\eta\le\beta$, direct expansion gives
\begin{equation}\label{L:pi:square-identity}
\begin{split}
 d_\beta(\eta)
 &=\sum_i-(C_S\beta)_i\frac{\eta_i(\beta_i-\eta_i)}{\beta_i}\\
 &\quad+\sum_{i<j}m_{ij}\beta_i\beta_j
                 \left(\frac{\eta_i}{\beta_i}-\frac{\eta_j}{\beta_j}\right)^2.
\end{split}
\end{equation}
If $C_S\beta\le0$ and is nonzero, all terms are nonnegative. Equality
for a proper cut would force $\eta=t\beta$ by connectedness, with
$0<t<1$. The first sum would then be
$t(1-t)\sum_i-(C_S\beta)_i\beta_i>0$. Thus all proper cuts are positive.

\begin{lemma}[Actual degree-zero algebra]\label{L:statement:4.3}\label{L:pi:zero-degree}
Suppose $d_\beta(\eta)>0$ for every proper nonzero integral cut.
Then $A_\beta$ has no negative $D$-degrees, and
\begin{equation}\label{L:pi:A0}
 (A_\beta)_0=\C[U,U^{-1}],\qquad
 ((A_\beta)_\gamma)_0=
 \begin{cases}\C U^r&\gamma=r\beta,\ r\in\Z,\\0&\text{otherwise}.
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
The orbit-filtration subquotient at a dominant gauge coweight $\lambda$
is $\C[\mathfrak t_G]^{W_\lambda}[\cR^\lambda]$
\cite[Lemma 2.6 and Proposition 6.1]{BFN2}. The generator in this
subquotient has degree
\begin{equation}\label{L:pi:degree-lambda}
 D(\lambda)=-\sum_i C_{ii}\sum_{a<b}|\lambda_{i,a}-\lambda_{i,b}|
             -\sum_{i<j}C_{ij}\sum_{a,b}|\lambda_{i,a}-\lambda_{j,b}|.
\end{equation}
We do not choose a global lift for a general nonminuscule generator.
Subtract the smallest entry of $\lambda$ from all entries, obtaining
$\lambda'\ge0$, and put
$\eta_i^{(k)}=\#\{a:\lambda'_{i,a}\ge k\}$. The identity
$|x-y|=\sum_{k\ge1}|\mathbf1_{x\ge k}-\mathbf1_{y\ge k}|$ gives
\begin{equation}\label{L:pi:threshold}
 D(\lambda)=\sum_{k\ge1}d_\beta(\eta^{(k)}).
\end{equation}
Every nonempty threshold is proper, because some entry of $\lambda'$ is
zero. Therefore $D(\lambda)>0$ unless all entries are one common integer
$r$. A polynomial insertion adds twice its ordinary degree.

For $\lambda=r\lambda_\beta$ the orbit is a point and the common scalar
acts trivially on $N$. Its global class localizes to
$\prod_a\tau_a^r$, without Euler factors. Injectivity gives
$[\cR^{r\lambda_\beta}]=U^r$ and $UU^{-1}=1$. Every class belongs to
a finite stage of the orbit filtration. The graded exact sequences of
that filtration transfer the preceding degree estimate to $A_\beta$, so
only the constant insertions on scalar strata can have degree zero.
Their component weights are the distinct vectors $r\beta$, proving
\eqref{L:pi:A0} without an infinite Hilbert-series argument.
\end{proof}

\begin{theorem}[Necessity]\label{L:statement:4.4}\label{L:pi:necessity}
A punctual ambient leaf in connected nonzero degree satisfies
\eqref{L:pi:strict-cut} or \eqref{L:pi:null-condition}.
\end{theorem}
\begin{proof}
The elementary loopless degree has no proper cuts, and other loopless
single-vertex degrees are excluded by Proposition~\ref{L:pi:single-loopless}.
In every remaining case Proposition~\ref{L:pi:row-ineq} gives
$C_S\beta\le0$. If it is zero, \eqref{L:pi:null-condition} holds.
Otherwise \eqref{L:pi:square-identity} gives positive integral proper cuts.
Suppose one has $d_\beta(\gamma)=1$. Proposition~\ref{L:pi:degree-one}
and Theorem~\ref{L:pi:coef-positive} prove the global identity
\[
 \{M_\gamma(1),M_{\beta-\gamma}(1)\}
        =a_{\beta,\gamma}U,\qquad a_{\beta,\gamma}\in\C^*.
\]
The nonzero coefficient is proved in Appendix~\ref{L:pi:necessity-appendix}, using the precise
bridge alternatives of Crawley--Boevey. Grading alone would only give
a scalar multiple of $U$, possibly zero.

One has $\gamma\notin\Q\beta$. Indeed, write $\beta=n\delta$ with
$\delta$ primitive. An integral vector on its rational ray is $k\delta$,
as follows from Bezout's identity for the entries of $\delta$. Its cut
degree is $-k(n-k)\delta^tC_S\delta$, an even integer since $C_S$ has
even diagonal. It cannot be one. Lemma~\ref{L:pi:off-ray-vanishing} now
forces $M_\gamma(1)|_L=0$, so the displayed bracket vanishes on $L$.
The right side is nowhere zero, a contradiction. All proper cuts are
therefore at least two.
\end{proof}

\section{Construction and the reduced null fixed locus}\label{L:section:5}
\label{L:pi:construction-section}

The cut criterion leads to two constructions. Under~\eqref{L:pi:strict-cut}, the grading leaves only the empty and full selections at the origin. For a null degree~$n\delta$, intermediate selections of degrees~$k\delta$ can survive as well. We identify the reduced fixed locus on the ordinary chart in that case and take the small diagonal of the resulting symmetric power.

\subsection{The empty/full surface}

Assume \eqref{L:pi:strict-cut}. On the positive chart the simultaneous
support diagonal with only the empty and full coordinates retained has
the restriction map
\begin{equation}\label{L:pi:strict-q}
 \begin{split}
 q:A_\beta^+&\longrightarrow\C[c,u],\\
 q(P)&=P(w_{i,a}=c),\qquad q(U)=u,\\
 q(M_\eta(h))&=0\qquad(0<\eta<\beta).
 \end{split}
\end{equation}
To construct the map on the actual ring, Proposition~\ref{L:pi:positive-generation}
and \eqref{L:pi:D-generators} give a nonnegative grading of $A_\beta^+$.
Its degree-zero subalgebra is $\C[U]$. Indeed, every nonconstant homogeneous
support insertion and every proper minuscule generator has positive
degree, and the powers of $U$ have distinct component weights.
Projection to degree zero is therefore an algebra map. Apply common
translation $\theta_t^*$ from Lemma~\ref{L:pi:translation} and project
its coefficients to degree zero. Relabel $t=c$ and $U=u$. The formula
$\theta_t^*M_\eta(h)=M_\eta(h_t)$ shows that every proper generator
is killed even after translation, while a support polynomial projects
to its value on the common diagonal. This gives \eqref{L:pi:strict-q}.
Since $U$ maps to $u$ and $p_{i,1}/\beta_i$ maps to $c$ for
$\beta_i>0$, the map is onto and its kernel defines the claimed closed
surface.

\begin{proposition}\label{L:statement:5.1}\label{L:pi:strict-construction}
The map \eqref{L:pi:strict-q} is Poisson for $\{c,u\}=u$.
Consequently it defines a closed Poisson surface $S^{\beta,+}$ whose
ordinary part $S^{\beta,\circ}$ is a punctual ambient leaf.
\end{proposition}
\begin{proof}
Give the target the grading $\deg c=2$, $\deg u=0$. The map $q$ is graded by
\eqref{L:pi:D-generators}. Translation preserves this surface and gives
\begin{equation}\label{L:pi:translation-restriction}
 q(\theta_t^*f)(c,u)=(qf)(c+t,u).
\end{equation}
Take two homogeneous nonconstant generators $f,g$, neither equal to $U$.
Support generators and proper minuscule generators have degrees at least
two, so their bracket has positive degree or is zero. Every target
monomial of positive degree is divisible by $c$, hence
$q\{f,g\}(0,u)=0$.

Apply the same argument to $\theta_t^*f,\theta_t^*g$. A translated proper
generator retains its proper index, so all its homogeneous components
still have degree at least two. A translated support generator may have
a constant term, which contributes no bracket. Lemma~\ref{L:pi:translation}
and \eqref{L:pi:translation-restriction} therefore give
\[
 0=q\{\theta_t^*f,\theta_t^*g\}(0,u)
   =q\{f,g\}(t,u)\qquad(t\in\C).
\]
Thus the restriction vanishes identically, as does $\{qf,qg\}$ since
both images lie in $\C[c]$. For a pair involving $U$,
\eqref{L:pi:full-translation} gives
$q\{f,U\}=u\partial_c(qf)=\{qf,u\}$. The Leibniz rule proves
Poisson compatibility on the whole algebra, and the kernel is a
Poisson ideal. On $u\ne0$ the induced tensor is nondegenerate. Ambient
Hamiltonians are tangent to the surface, and, since restriction is
surjective, span its tangent space. The connected cylinder is therefore
one ambient symplectic leaf.
\end{proof}

\subsection{Primitive null degrees and expansion}

Let $C_S\delta=0$, where $\delta$ is positive and primitive. Direct
expansion gives
\begin{equation}\label{L:pi:null-square}
 v^tC_Sv=\sum_{i<j}m_{ij}\delta_i\delta_j
                    \left(v_i/\delta_i-v_j/\delta_j\right)^2.
\end{equation}
Its kernel is $\Q\delta$ by connectedness. An integral vector on this
ray is an integral multiple of $\delta$. The form is even on integral
vectors. Hence $d_\delta(\eta)\ge2$ for every proper integral cut.
Proposition~\ref{L:pi:strict-construction} has already constructed
$S^{\delta,+}=\A^1_c\times\A^1_u$ with $\{c,u\}=u$, independently
of the comparison that follows. Conversely, for $n>1$ the proper cut
$\eta=\delta$ in $n\delta$ has $d_{n\delta}(\delta)=0$.
This proves the claimed overlap of \eqref{L:pi:strict-cut} and
\eqref{L:pi:null-condition}.

Fix $n\ge1$, put $\beta=n\delta$, and set
\[
 H=\ker\bigl(T\longrightarrow\Gm, (t_i)\longmapsto
                          \prod_i t_i^{\delta_i}\bigr).
\]
This torus is connected. A component weight is trivial on $H$ precisely
when it belongs to $\Z\delta$. We call its image in $\Z^S/\Z\delta$
the relative weight. Let $\mathfrak a\subset A_\beta$ be generated by
all nonzero relative-weight spaces and put
\[
 Y^\circ=(X_\beta^H)_{\red}=\Spec(A_\beta/\sqrt{\mathfrak a}),
 \qquad Y^+=\overline{Y^\circ}_{\red}\subset Z^{\beta,+}.
\]

\paragraph{Disjoint blocks before classifying leaves.}
We record the factorization in the pure-torus coordinates needed
here. Write $\beta=\beta^{(1)}+\cdots+\beta^{(l)}$ and let $D$ be the
open set of ordered block divisors with disjoint supports between
blocks. No condition is imposed on roots in the same block.
Denote the addition of the block divisors by $\mu$. This morphism
is \etale{} on $D$, since the polynomials being multiplied in each
colour are pairwise coprime. There is a Poisson isomorphism
\begin{equation}\label{L:pi:disjoint-comparison}
 j_D:\left(\prod_b Z^{\beta^{(b)},+}\right)_D
 \ \xrightarrow{\sim}\ Z^{\beta,+}\times_{\pi_\beta,\mu}D
\end{equation}
where on the right $\pi_\beta$ denotes the positive support map as
well. It takes the pure-torus coordinates on the fully separated
ordered chart to the identically labelled coordinates. In particular
$j_D^*U=\prod_b U_b$, so the isomorphism also restricts to ordinary
charts. We give a direct argument because it will be used for
points with repeated roots inside every block.

In an allocation $\sum_b\eta^{(b)}=\eta$, denote the selected and
omitted root multisets in block $b$ at colour $i$ by $E_{bi}$ and
$F_{bi}$. With the Euler convention of Appendix~\ref{L:pi:necessity-appendix}, set
\[
 R_{\boldsymbol\eta}=
 \prod_{a\ne b}
 \frac{\displaystyle\prod_{h:i\to j}
       \prod_{x\in E_{ai},\,y\in F_{bj}}(y-x)}
      {\displaystyle\prod_i
       \prod_{x\in E_{ai},\,y\in F_{bi}}(x-y)}.
\]
This expression and its inverse are regular insertions over $D$.
For example, a product of differences in the denominator is a
factor of the corresponding resultant of the \emph{total} polynomials
of the two blocks. The complementary factor is separately symmetric
in the selected and omitted roots. This reasoning takes place in
the incidence algebra and is valid over a nonreduced selection fibre.
The incidence algebra itself splits into the direct product over the
allocations, by coprimality across blocks. On each summand multiply
the restricted insertion $h_{\boldsymbol\eta}$ by
$R_{\boldsymbol\eta}$ and apply the tensor product of the block maps
$M_{\eta^{(b)}}$ to that insertion, extending by linearity over the
localized support ring. The sum of these elements defines $j_D^*$
on $M_\eta(h)$.

On the open set where even the internal roots are distinct, the
minuscule formula in the proof of Proposition~\ref{L:pi:degree-one}
gives exactly this rule. The factors within a block give its own
Euler ratio and the remaining factors give $R_{\boldsymbol\eta}$.
Thus the rule respects the relations and the Poisson bracket there
by \eqref{L:pi:pure-torus}. The block product over $D$ is an open
subset of a product of integral varieties. Its coordinate ring
therefore detects these identities on that dense open. For surjectivity
put an insertion on one allocation, multiplied by
$R_{\boldsymbol\eta}^{-1}$, and zero on the others. This recovers all
tensor products of block generators. For injectivity, base change by
$D$ is \etale{} over the total positive chart, so its source is reduced
and the inverse image of the dense separated open is dense, by
openness of \etale{} morphisms. On the fully ordered cover of this open, one recovers
each $\tau_a$ from the selection of the single label $a$ by dividing
by its invertible Euler ratio. Every other positive generator is a
polynomial in these characters by the minuscule formula. The two
algebras on the ordered cover are therefore identical polynomial
algebras over the support ring. This identification descends through
the finite \etale{} ordering cover. This proves \eqref{L:pi:disjoint-comparison}.
The same argument with ordered nested decompositions proves
associativity, since each pair crossing two blocks occurs exactly once.
Section~\ref{L:loc:locality-section} compares this Poisson isomorphism
with the locality of the original line. This proof is independent of the comparison of frames and of the
classification of leaves.

\begin{theorem}[Reduced null fixed comparison]\label{L:statement:5.2}\label{L:pi:null-fixed}
Expansion of the primitive null surface gives a closed Poisson immersion
\[
 j_n^+:\Sym^n(S^{\delta,+})\longrightarrow Z^{n\delta,+}
\]
with image $Y^+$. On ordinary loci it induces an isomorphism
\begin{equation}\label{L:pi:null-fixed-iso}
 j_n^\circ:\Sym^n(S^{\delta,\circ})\xrightarrow{\sim}Y^\circ.
\end{equation}
This theorem identifies the full reduced ordinary fixed locus, including
its collision locus. The positive assertion concerns the specified
closure $Y^+$. It makes no assertion about further components of the
positive fixed locus.
\end{theorem}

\begin{proof}
We give the construction, surjectivity, and collision exhaustion separately.
Write
\[
 B^+=\C[c_1,\ldots,c_n,u_1,\ldots,u_n]^{\mathfrak S_n},\quad
 B^\circ=B^+[(u_1\cdots u_n)^{-1}].
\]
For $J\subset\{1,\ldots,n\}$ put $D_J=\sum_{a\in J}[c_a]$.
On divisor correspondences expansion sends $D$ to $(\delta_iD)_i$
and $E\subset D$ to $\delta E\subset\delta D$. In monic-polynomial
coordinates it is the morphism $P\mapsto P^{\delta_i}$, separately on
the selected and omitted factors. Characteristic zero recovers the
coefficients of $P$ successively from those of any $P^{\delta_i}$.
The pulled-back local line has pairwise collision coefficient
\[
 2\sum_i(1-g_i)\delta_i^2-2\sum_{i<j}m_{ij}\delta_i\delta_j
       =\delta^tC_S\delta=0.
\]
We now construct the coordinate map directly, including its
normalization in the pure-torus frame. Put
\[
 a_\delta=\sum_{h:i\to j}\delta_i\delta_j,\qquad
 b_\delta=\sum_i\delta_i^2 .
\]
Here loops are counted in $a_\delta$. The equality
$\delta^tC_S\delta=0$ gives $a_\delta=b_\delta$. First take
$n$ primitive blocks at pairwise distinct positions $c_a$, with
ordinary phases $u_a$. Use \eqref{L:pi:disjoint-comparison} and restrict
each block to its closed primitive surface of
Proposition~\ref{L:pi:strict-construction}. Every allocation with a
proper nonempty selection in some block vanishes, even in the presence
of the cross insertions. Indeed these are sums of tensor insertions
after clearing invertible cross resultants, and the primitive surface
kills every insertion of that selected degree. Thus the surviving
allocations select entire blocks, indexed by a subset $J$. For
$a\in J$ and $b\notin J$ the cross ratio is
\[
 \frac{(c_b-c_a)^{a_\delta}}{(c_a-c_b)^{b_\delta}}
       =(-1)^{b_\delta}.
\]
In this normalization
$\epsilon_k=(-1)^{b_\delta k(n-k)}$ for $k=|J|$.
In particular $\epsilon_0=\epsilon_n=1$ and
$\epsilon_k=\epsilon_1^k$, since $k(k-1)$ is even. The sign can
equivalently be absorbed by multiplying all the primitive phases
by $\epsilon_1$. We retain it in the fundamental-class coordinates.

The resulting restriction formulas are
\begin{equation}\label{L:pi:null-expansion}
 q_n^+M_\eta(h)=
 \begin{cases}
 \displaystyle\epsilon_k\sum_{|J|=k}
 h\bigl((\delta_iD_J)_i,(\delta_iD_{J^c})_i\bigr)\prod_{a\in J}u_a,
                                  &\eta=k\delta,\\
 0,                                &\eta\notin\Z\delta.
 \end{cases}
\end{equation}
Selected roots in this formula are repeated $\delta_i$ times at colour
$i$, and omitted roots have the same multiplicities. In particular,
\begin{equation}\label{L:pi:null-basic-images}
 q_n^+(p_{i,r})=\delta_i\sum_a c_a^r,\quad
 q_n^+(M_{k\delta}(1))=\epsilon_ke_k(u),\quad
 q_n^+(U)=\prod_a u_a.
\end{equation}
The formulas are polynomials, even when the positions coincide or
some phases vanish. Define the map initially on the free algebra on
the positive generators. Every actual relation maps to a polynomial
vanishing on the dense open just used, so vanishes in the domain
$B^+$. This gives an algebra homomorphism $q_n^+$. Moreover, for
the product bracket $\{c_a,u_b\}=\delta_{ab}u_b$ with the remaining
coordinate brackets zero, the polynomial
\[
 q_n^+\{f,g\}-\{q_n^+f,q_n^+g\}
\]
vanishes on that same open for every pair of generators. This follows
from the Poisson property of \eqref{L:pi:disjoint-comparison} and of
the primitive surfaces. It therefore vanishes throughout $B^+$.
In particular, this also handles pairs of opposite nonzero relative
weights, whose bracket could have weight zero. Only this restriction
to the product of primitive surfaces is extended over collisions.
There is no use of a morphism from an unrestricted product of
ambient spaces at coincident support.

To prove surjectivity before any localization, the images already include
$e_k(u)$ and all $\sum_a c_a^r$. For the insertion
$p^{\rm sel}_{i,r}/\delta_i$ in degree $k\delta$, divide its image by
$\epsilon_k$ to obtain
$b_{r,k}=\sum_{|J|=k}(\sum_{a\in J}c_a^r)\prod_{a\in J}u_a$.
With $E(t)=\prod_a(1+u_at)$, one has
\begin{equation}\label{L:pi:mixed-power-sums}
 \frac{\sum_{k=1}^n b_{r,k}t^k}{E(t)}
 =\sum_a\frac{c_a^ru_at}{1+u_at}
 =\sum_{s\ge1}(-1)^{s-1}\left(\sum_a c_a^ru_a^s\right)t^s.
\end{equation}
Since $E(0)=1$, every coefficient on the left is a polynomial in the
known images. Hence all mixed power sums are in the image. They generate
$B^+$. Indeed, expand products of power sums and group their summands by
coincidences of indices. Induction on the number of distinct indices
expresses every distinct-index orbit sum in these products. Symmetric
monomial orbit sums are nonzero scalar multiples of such expressions.
We have obtained a closed immersion $j_n^+$. Localizing at $U$ gives
$j_n^\circ$, whose image is contained in $Y^\circ$ because all nonzero
relative weights vanish. More explicitly, decompose $n=\sum_b n_b$
and keep only the condition that different groups of $n_b$ particles
have disjoint supports. Combining $j_{n_b}^\circ$ by
\eqref{L:pi:disjoint-comparison} agrees with $j_n^\circ$ applied to the
sum of the cycles. Both maps are regular on this open subset of the
product of symmetric powers. They agree on its dense locus of
pairwise distinct primitive positions by associativity of the
allocation formula. The product is integral, so the identity persists
at coincidences within each group.

We next describe the derivations that will prove exhaustion. If $h$ is
$H$-invariant, its Hamiltonian preserves every relative-weight space,
hence $\mathfrak a$ and its radical. Consequently invariant functions
induce an intrinsic Poisson bracket on $A_\beta/\sqrt{\mathfrak a}$,
since every quotient function has an invariant lift. Each minimal prime of
this reduced algebra is preserved by these derivations. Indeed,
localization at a minimal prime is a field, the prime is the kernel of
the localization map, and a derivation extends to that localization.
This part of the exhaustion uses only the invariant Hamiltonians.

Let $W$ be an irreducible component of $Y^\circ$ whose support is
entirely on the full diagonal. Put $c=|\beta|^{-1}\sum_i p_{i,1}$.
Then $p_{i,r}|_W=n\delta_i c^r$. For a ray class with arbitrary insertion,
\eqref{L:pi:support-insertion} at $r=0$ gives
$\{c,M_{k\delta}(h)\}=(k/n)M_{k\delta}(h)$.
Its Hamiltonian preserves $W$, so taking its bracket with the identity
$p_{i,r+1}-n\delta_i c^{r+1}=0$ on $W$ yields
\begin{equation}\label{L:pi:all-insertions-step}
 M_{k\delta}(p^{\rm sel}_{i,r}h)|_W
       =k\delta_i c^r M_{k\delta}(h)|_W.
\end{equation}
This holds for every insertion $h$. Omitted power sums are total minus
selected power sums, and total support polynomials pass outside $M$.
Selected and omitted power sums generate the insertion ring in
characteristic zero. Applying \eqref{L:pi:all-insertions-step} repeatedly
therefore proves
\begin{equation}\label{L:pi:all-insertions}
 M_{k\delta}(h)|_W
 =h\bigl((k\delta_i[c])_i,((n-k)\delta_i[c])_i\bigr)
                    M_{k\delta}(1)|_W.
\end{equation}
This controls all insertion directions, including those arising from
nonreduced finite correspondences. It uses equations holding on an
entire component, not merely at a collision point.

For a closed point $x\in W$, set $c_0=c(x)$ and
$a_k=\epsilon_k^{-1}M_{k\delta}(1)(x)$. Since $a_n=U(x)\ne0$, the roots
$u_1,\ldots,u_n$ of
\[
 t^n-a_1t^{n-1}+a_2t^{n-2}-\cdots+(-1)^na_n
\]
are nonzero. At $y=\sum_a[(c_0,u_a)]$, formulas
\eqref{L:pi:null-expansion} and \eqref{L:pi:all-insertions} agree on every
ray generator. Non-ray generators vanish at both points. Support
functions and $U^{-1}$ agree as well. Positive generation gives
$x=j_n^\circ(y)$, so every such $W$ lies in the image.

For an arbitrary fixed ordinary point, decompose its support into
distinct positions. Choose an ordering of those positions. The torus
$H$ fixes each position, and the map \eqref{L:pi:disjoint-comparison}
is equivariant for the diagonal action on the corresponding product
by additivity of the component weights in each allocation. Its inverse
gives factors of degrees $\gamma^{(a)}$, each fixed by $H$.
The full coordinate of each factor is invertible and
has character $\gamma^{(a)}$, so $\gamma^{(a)}=n_a\delta$ with
$n_a\ge1$ and $\sum_a n_a=n$. We now induct on $n$. For $n=1$ there is
only one support position, covered by the preceding component argument.
For larger $n$, a component either has full-diagonal support or has a
dense open subset with at least two positions. In the latter case every
$n_a<n$, so induction and locality put that open subset in the image of
$j_n^\circ$. The image is closed, hence contains the whole component.
This proves exhaustion. Both sides are reduced, so equality of closed
points is equality of closed subschemes. Finally
$\Sym^n(S^{\delta,\circ})$ is dense in $\Sym^n(S^{\delta,+})$ and
$j_n^+$ is closed. Its image is exactly the prescribed positive closure.
\end{proof}

\subsection{The bracket on the null comparison and the ambient ideal}

\begin{lemma}\label{L:statement:5.3}\label{L:pi:null-degree}
In the null positive algebra there are no negative $D$-degrees. A
homogeneous function of nonzero relative weight has degree at least two.
\end{lemma}
\begin{proof}
Here $d_\beta(\eta)=\eta^tC_S\eta$. By \eqref{L:pi:null-square} this is
nonnegative, and it vanishes only on $\Q\delta$. Primitivity identifies
the integral points of that ray with $\Z\delta$, and evenness makes every
other value at least two. Formula \eqref{L:pi:D-generators} proves the
claim on generators. Each generator monomial has nonnegative degree.
If its relative weight is nonzero, at least one factor has nonzero
relative weight and thus degree at least two. The homogeneous generating
surjection proves the statement on the whole algebra.
\end{proof}

\begin{proposition}\label{L:statement:5.4}\label{L:pi:null-intrinsic}
Under Theorem~\ref{L:pi:null-fixed}, the intrinsic bracket induced by
invariant functions on $Y^+$ is the symmetric-product bracket for
\begin{equation}\label{L:pi:product-bracket}
 \{c_a,c_b\}=\{u_a,u_b\}=0,\qquad \{c_a,u_b\}=\delta_{ab}u_b.
\end{equation}
\end{proposition}
\begin{proof}
The Poisson restriction already computed implies this equality.
We also give an intrinsic check using only the ray classes, which
will determine the scale of the small diagonal in these coordinates.
An invariant Hamiltonian preserves $Y^\circ$. If a positive function
vanishes on $Y^+$, its bracket with that invariant function vanishes on
the dense ordinary part and hence on $Y^+$. Equivariance and the trivial
$H$-action on $B^+$ show that every function on $Y^+$ has an invariant
lift. These observations define its intrinsic bracket independently of
the lift.

The elementary symmetric functions $e_k(u)$ are scalar-normalized bare
ray classes of degree zero. Their pairwise brackets vanish because the
algebra has no negative degrees. Support functions commute. Applying
\eqref{L:pi:support-insertion} and the expansion formula gives
\begin{equation}\label{L:pi:null-mixed-bracket}
 \left\{\sum_a\frac{c_a^{r+1}}{r+1},e_k(u)\right\}
        =\sum_a c_a^r u_a\frac{\partial e_k}{\partial u_a}.
\end{equation}
The factor $\delta_i$ cancels after the $i$-coloured support sum and
selected insertion are divided by it. The scalar $\epsilon_k$ cancels
as well. On the ordered cover where the $c_a$ are distinct the bracket
lifts uniquely, since that cover is \'etale. The Vandermonde matrix for
$r=0,\ldots,n-1$ in \eqref{L:pi:null-mixed-bracket} gives
$\{c_a,e_k\}=u_a\partial e_k/\partial u_a$. On the further dense open
where the $u_a$ are distinct, the elementary-symmetric Jacobian is
invertible, giving \eqref{L:pi:product-bracket}. Both brackets are regular
on $B^+$ and agree densely, so they agree everywhere.
\end{proof}

Define $S^{\beta,+}$ as the image of
\[
 \A^1_c\times\A^1_u\longrightarrow\Sym^n(S^{\delta,+})
             \xrightarrow{j_n^+}Z^{\beta,+},\qquad
 (c,u)\longmapsto n[(c,u)].
\]
The first map is a closed immersion because the averages of the $c_a$ and of
the $u_a$ restrict to $c,u$. On it $e_k(u_1,\ldots,u_n)=\binom nk u^k$,
and $U=u^n$. The primitive coordinate $u$ is supplied by this morphism.
Its restriction is given by $M_\delta(1)/(n\epsilon_1)$, so no
choice of an $n$th root in the ambient ring is involved.

\begin{proposition}\label{L:statement:5.5}\label{L:pi:null-ambient}
The defining ideal of $S^{\beta,+}$ in the entire positive ambient
algebra is Poisson. Its bracket is $\{c,u\}=u/n$, and its ordinary part
is a punctual ambient leaf.
\end{proposition}
\begin{proof}
Let $q:A_\beta^+\to\C[c,u]$ be restriction and $J=\ker q$.
The map is equivariant for relative weights and graded for
$\deg c=2$, $\deg u=0$. Translation preserves this surface and satisfies
\eqref{L:pi:translation-restriction}. Take homogeneous $f\in J$ and $g$
of relative weights $\chi,\psi$.

If $\chi+\psi\ne0$, their bracket restricts to zero on the fixed
surface. If $\psi=-\chi\ne0$, Lemma~\ref{L:pi:null-degree} gives
$\deg f,\deg g\ge2$, so $q\{f,g\}$ has positive degree and vanishes
at $c=0$. Translation preserves their nonzero relative weights. All
homogeneous components of the translated inputs still have degree at
least two. The same translation argument as in
Proposition~\ref{L:pi:strict-construction} makes the restriction zero at
every $c$.

If $\chi=\psi=0$, restrict to $Y^+$ and use
Proposition~\ref{L:pi:null-intrinsic}. The small diagonal is a Poisson
subvariety of the symmetric product. To see this directly, at a diagonal
point the $n$ differential components of an invariant function are
equal. If its diagonal restriction is zero, their sum is zero, hence
each component is zero in characteristic zero. Its bracket with any
other invariant function therefore vanishes there. This proves the
Poisson-ideal assertion in the remaining case. The three cases imply
$\{J,A_\beta^+\}\subset J$.

The averages $n^{-1}\sum_a c_a$ and $n^{-1}\sum_a u_a$ have bracket
$n^{-2}\sum_a u_a$, restricting to $u/n$. By $U=u^n$, the ordinary
part is $u\ne0$. The induced bracket is nondegenerate there. The
Poisson-ideal assertion and surjectivity of restriction identify the
ambient Hamiltonian distribution with its tangent space. The connected
cylinder is one ambient leaf.
\end{proof}

\section{Support rank, direct uniqueness, and support fibres}\label{L:section:6}
\label{L:pi:uniqueness-section}

The generic symplectic form on~$X_\beta$ is a sum of terms, each involving the differential of a support coordinate. We specialize this expression to a leaf, even when every point of the leaf lies over the discriminant. It bounds the dimension of a punctual leaf and shows that the smooth part of each irreducible piece of a support fibre in the leaf is isotropic.

We use the symplectic singularity theorem and finiteness of the algebraic leaf decomposition for~$X_\beta$ from~\cite[Theorem~1.1 and Corollary~1.2]{Bellamy} and~\cite[Theorems~2.3 and~2.5]{Kaledin}. These results apply to the ordinary symmetric BFN space, including unframed representations with loops, independently of the classification in this chapter.

\subsection{A specialization lemma for the generic symplectic form}

\begin{lemma}\label{L:statement:6.1}\label{L:pi:specialization}
Let $L$ be an ambient leaf and $V$ a smooth locally closed analytic
subgerm of $L$ at $p$. Suppose the support polynomials on $V$ have the
form $\prod_{\nu=1}^s(z-c_\nu)^{\beta_i^{(\nu)}}$, with fixed coloured
multiplicities and holomorphic $c_\nu$. After a finite extension of the
meromorphic coefficient field of $V$, there are one-forms $\alpha_\nu$
such that
\begin{equation}\label{L:pi:specialization-form}
 \omega_L|_V=\sum_{\nu=1}^s dc_\nu\wedge\alpha_\nu.
\end{equation}
In particular the restricted form has rank at most $2s$, and is zero
when all $c_\nu$ are constant.
\end{lemma}
\begin{proof}
The analytic Darboux--Weinstein theorem for singular analytic Poisson
varieties \cite[Appendix A, Theorem A.1]{KaplanSchedler} gives an
isomorphism of Poisson germs
$(X_\beta,p)\simeq(L,p)\times(T,0)$ with transverse Poisson rank
zero at $0$. Choose Darboux coordinates $z$ on $L$
centered at $p$, so its symplectic form is constant. Choose a fixed
analytic arc $(a(t),b(t))$ through $(0,0)$ whose general point lies in
the separated chart of the ambient variety. Normality of the ordinary
BFN space gives an irreducible analytic germ meeting the dense open
chart. Cut the germ to a curve with a branch meeting that open and
normalize the branch. Shrink the chart if necessary so that all
characters $\tau_a$ and their inverses are regular on its ordering cover.
Set
\begin{equation}\label{L:pi:moving-family}
 \Phi(v,t)=(z(v)+a(t),b(t)).
\end{equation}
Take a principal open contained in the chosen chart which the arc
meets generically, and let $f$ be its defining function. In the
expansion of $\Phi^*f$ in $t$, some coefficient has nonzero value
at $v=p$. Hence $\Phi^*f$ is nonzero in $K((t))$ with
$K=\operatorname{Frac}\cO_{V,p}$. This simultaneous translation is
essential because the entire product $V\times T$ could lie in the
discriminant. Even the whole leaf $L$ may avoid the separated chart.
For generic $t$ the transverse
coordinate is constant in $v$ and Darboux translation preserves the
constant form. Consequently the generic form restricted to $V$-directions
pulls back to $\omega_L|_V$.

Pull back the finite ordering cover to $K((t))$ and choose a field
factor. In a common finite extension $F/K((t))$ its finitely many roots
and characters are defined. Here is the Puiseux step with the
coefficient extension included. If $k$ is the residue field of $F$,
then $k/K$ is finite separable. Hensel lifting a primitive element
gives a copy of $k$ in $F$ containing $K$. Completeness identifies
$F$ with $k((\varpi))$ for a uniformizer $\varpi$. Write
$t=\varpi^e b$ with $b$ a unit. Enlarge the coefficient field to
a finite $K'/k$ containing an $e$th root of the residue of $b$. A
second Hensel lift produces $b^{1/e}$, so $u=\varpi b^{1/e}$ is
a uniformizer with $u^e=t$ and $F\subset K'((u))$. Monicity of the
support equations makes the roots integral over $K[[t]]$, whence
\[
 w_a=c_{\nu(a)}+u h_a,\quad h_a\in K'[[u]],\qquad
 \tau_a=u^{n_a}v_a,\quad v_a\in K'[[u]]^*.
\]
The residue of each root is one of the specified $c_\nu$ because it is
a root of the specialized support polynomial.

Extend the coordinate derivations on $V$ uniquely from $K$ to $K'$ and
coefficientwise to $K'((u))$, fixing $u$. These are the correct lifts
through the finite cover because they agree on $K((t))$, and an extension of a
derivation to a separable algebraic field is unique. For every such derivation $D$ one has
$v_u(Dg)\geq v_u(g)$, with $v_u(0)=+\infty$, by the coefficientwise formula. Thus
\[
 d_Vw_a=dc_{\nu(a)}+O(u),\qquad
 d_V\log\tau_a=d_Vv_a/v_a,
 \quad \operatorname{CT}(d_V\log\tau_a)=d_V\log v_a(0).
\]
The last two expressions have no negative $u$-powers. Apply the generic
form $\omega=\sum_a dw_a\wedge d\log\tau_a$, up to its common sign,
to these directions and take the constant coefficient. The left side
is independent of $u$. No negative powers on the right can create
extra constant terms. This gives \eqref{L:pi:specialization-form}, with
$\alpha_\nu=\sum_{a:\nu(a)=\nu}d_V\log v_a(0)$.

All forms here are computed in the finite-dimensional analytic
cotangent frame of $V$, extended to $K'$. There is no need to identify the
entire algebraic module $\Omega_{K/\C}$ with that frame. The alternating
map in \eqref{L:pi:specialization-form} has image in the span of the $2s$
displayed covectors. Rank is preserved by field extension.
One can also average the coefficients of $\alpha_\nu$ by the
normalized trace $[K':K]^{-1}\Tr_{K'/K}$, since $dc_\nu$ and
the left side of \eqref{L:pi:specialization-form} are defined over $K$.
If all
$c_\nu$ are constant, the form vanishes generically and hence on the
smooth germ by holomorphicity.
\end{proof}

\begin{proposition}\label{L:statement:6.2}\label{L:pi:support-rank}
For a nonempty leaf $L$, let
$s(L)=\max_{x\in L}\#\supp\pi_\beta(x)$, counting distinct positions
without colours or multiplicities. Then $\dim L=2s(L)$. In particular,
every punctual leaf in nonzero degree is two-dimensional.
\end{proposition}
\begin{proof}
Choose $p$ attaining the maximum $s$ and disjoint small discs around its
support positions. On a small leaf germ the coloured multiplicities in
each disc are constant. No cluster can split, since the other discs
still each contain a position and splitting would exceed $s$. The
unique position $c_\nu$ in a disc is holomorphic, being the mean of the
roots of any active colour there. Lemma~\ref{L:pi:specialization} applied
to that entire leaf germ gives $\dim L\le2s$ by nondegeneracy.

Conversely, group all roots over each of these discs to obtain a
local analytic lift to the ordered block base $D$ of
\eqref{L:pi:disjoint-comparison}. The block polynomials depend
holomorphically on the original coefficients by coprimality between
different discs. The inverse Poisson isomorphism in
\eqref{L:pi:disjoint-comparison} supplies the block mean supports $c_\nu$ and invertible full
classes $U_\nu$, regular even with internal collisions. The full-class
and support identities give
\[
 \{c_\nu,U_\mu\}=\delta_{\nu\mu}U_\mu,\qquad
 \{c_\nu,c_\mu\}=\{U_\nu,U_\mu\}=0.
\]
The corresponding $2s$-dimensional pairing is nondegenerate at $p$,
since each $U_\nu(p)\ne0$. Thus the ambient Poisson rank is at least
$2s$, proving equality. For a punctual nonzero degree, $s=1$.
\end{proof}

\subsection{Uniqueness without a non-null fixed-ray isomorphism}

\begin{theorem}\label{L:statement:6.3}\label{L:pi:punctual-uniqueness}
Every punctual ambient leaf in connected degree is the surface
$S^{\beta,\circ}$ constructed above. In particular it is unique.
\end{theorem}
\begin{proof}
First suppose $C_S\beta\le0$ and is nonzero. The square identity and
Lemma~\ref{L:pi:zero-degree} give
\[
 A_{<0}=0,\qquad A_0=\C[U,U^{-1}],\qquad \deg_D c=2,\quad\deg_D U=0,
 \qquad c=|\beta|^{-1}\sum_i p_{i,1}.
\]
Let $L$ be any punctual leaf. Its dimension is two by
Proposition~\ref{L:pi:support-rank}, and $\{c,U\}=U$ everywhere.
With $H_f=\{f,-\}$, the infinitesimal common translation is
$-U^{-1}H_U$ by Lemma~\ref{L:pi:translation}, hence tangent to $L$.
The diagonal cocharacter of $T$ sends each localized $\tau_a$ to
$s\tau_a$. Its infinitesimal generator is $|\beta|H_c$. This is a
global algebraic $\Gm$-action, fixing $c$ and sending $U$ to
$s^{|\beta|}U$, also tangent to $L$. The two actions commute and their
directions on $(c,U)$ are $(1,0)$ and $(0,|\beta|U)$, independent
everywhere. Their complete $\Ga\times\Gm$-orbits stay in the leaf and
are open in it. Connectedness implies that $L$ is a single orbit.

It follows that $E_L=L\cap\{c=0,U=1\}$ is nonempty and finite. Indeed, from a
point with values $(c_0,U_0)$ the translation must be $-c_0$ and the
phase parameter solves $s^{|\beta|}U_0=1$. The conformal Poisson action
$D$ permutes the finite set of ambient leaves and therefore preserves
each one. Indeed, if $M$ is an exponent of the finite permutation
group, every element of $\C^*$ is an $M$th power, so its permutation
is trivial. As $D$ also preserves $c=0,U=1$, it fixes every point of
the finite set $E_L$.

In a nonnegatively graded affine algebra the fixed subscheme has ideal
generated by the positive-degree part and quotient $A_0$. Thus
$X_\beta^D=\Spec\C[U,U^{-1}]$, with precisely one fixed point having
$U=1$. Every punctual leaf passes through this point. Uniqueness of
the leaf through a point proves at most one, and the construction
supplies it in every degree permitted by necessity.

Now let $\beta=n\delta$ be null. We prove directly that $L$ lies
in the image of $j_n^\circ$, using only its explicit formula and
Poisson property. This avoids placing any prior restriction on
which component of the fixed locus can contain an ambient leaf.
By Lemma~\ref{L:pi:off-ray-vanishing} all non-ray weight functions
vanish on $L$. The identities $p_{i,r+1}=n\delta_i c^{r+1}$
hold \emph{along the entire leaf}. Their brackets on $L$ with
$M_{k\delta}(h)$ therefore agree. By
\eqref{L:pi:support-insertion} and \eqref{L:pi:determinant},
\[
 (r+1)M_{k\delta}(p^{\rm sel}_{i,r}h)|_L
  =(r+1)k\delta_i c^r M_{k\delta}(h)|_L .
\]
Repeating for arbitrary insertions gives the equality
\eqref{L:pi:all-insertions} with $W$ replaced by $L$. In particular,
for any $x\in L$ and $a_k=\epsilon_k^{-1}M_{k\delta}(1)(x)$, choose
the $n$ roots $u_a$ of the monic polynomial with elementary
coefficients $a_1,\ldots,a_n$. They are all nonzero since
$a_n=U(x)$. The point $j_n^\circ(\sum_a[(c(x),u_a)])$ agrees
with $x$ on support polynomials, all dressed selections and $U^{-1}$.
Thus $L$ lies in this closed Poisson image. Since restrictions of
ambient regular functions give the full coordinate algebra of the
image, their Hamiltonians induce the full Hamiltonian distribution
there. Conversely the ambient Hamiltonian flows preserve the closed
Poisson image. Hence $L$ corresponds to an entire leaf of
$\Sym^n(S^{\delta,\circ})$.

The leaves of this symmetric product with bracket
\eqref{L:pi:product-bracket} are the multiplicity strata. Locally at
a cycle, disjoint surface neighborhoods separate its distinct
points, and the stabilizer acts by permutations within their
equal-point groups. The invariant differentials in a group of size
$m$ are the diagonal covectors. They are realized by averages of
local coordinates and their pairing is the original nondegenerate
pairing divided by $m$. Invariant Hamiltonian flows preserve the
multiplicities, as can be seen by lifting them to the product.
The stratum of given multiplicities is connected since it is a
finite quotient of the ordered configuration space of distinct
surface points. Its whole tangent space is therefore generated by
these flows and it is a single leaf. If two distinct surface points
occur, their support coordinates can vary independently, even when
the two support values coincide at the given cycle. Only the stratum
$n[(c,u)]$ is punctual. This is $S^{\beta,\circ}$.

One vertex with one loop is included in this null argument. One
loopless vertex of rank one has $X_\beta=\A^1\times\Gm$ and is itself
one leaf. Rank at least two is excluded by
Proposition~\ref{L:pi:single-loopless}. Every other case falls under the
row inequalities, hence the two cases just proved. This completes
Theorem~\ref{L:pi:particle-theorem}. No assertion about the whole
non-null reduced fixed locus has entered the proof.
\end{proof}

\begin{remark}\label{L:statement:6.4}\label{L:pi:disconnected}
A punctual leaf cannot have disconnected active support. The BFN datum
then factors over the connected components, and their independent
common support translations move the common positions independently.
A nonempty leaf would therefore contain a point outside the full
diagonal. This explains the connectedness in the particle labels.
\end{remark}

\subsection{The support-fibre estimate before Hartogs}

\begin{proposition}\label{L:statement:6.5}\label{L:pi:fiber-isotropy}
If $L$ is an ambient leaf of dimension $2\ell$ and $V$ is an irreducible
locally closed subvariety of $L\cap\pi_\beta^{-1}(h)$, then
$\omega_L|_{V_{\sm}}=0$ and $\dim V\le\ell$.
\end{proposition}
\begin{proof}
At a general smooth point of $V$, all support residues in
Lemma~\ref{L:pi:specialization} are constants, so every $dc_\nu$ vanishes.
The restricted form therefore vanishes on a dense open subset,
and holomorphicity extends the vanishing to the smooth locus. Its tangent spaces are isotropic in the symplectic tangent
spaces of $L$, giving the dimension inequality. The moving family
\eqref{L:pi:moving-family} makes this argument valid for special support
fibres as well as general ones.
\end{proof}

\begin{corollary}[Independent ambient fibre bound]\label{L:statement:6.6}\label{L:pi:fiber-bound}
Let $Y\subset X_\beta$ be a reduced closed Poisson subvariety with
$\dim Y\le2m$. Then every support fibre satisfies $\dim Y_h\le m$.
\end{corollary}
\begin{proof}
A Poisson closed subvariety is preserved by ambient Hamiltonian flows,
so is a union of ambient leaves. There are finitely many such algebraic
leaves, independently by Bellamy's theorem, and those contained in $Y$
have dimension at most $2m$. Intersect the finite leaf stratification
with $Y_h$ and take irreducible locally closed pieces. Each has
dimension at most half that of its leaf by
Proposition~\ref{L:pi:fiber-isotropy}. Their finite union has dimension
at most $m$.
\end{proof}

Here is the dimension calculation used later. Suppose $Y$ is irreducible of dimension $2m$ and
adjoin $m$ ordered particle supports to $\cO(Y)$. This is finite because
the supports satisfy the ambient monic equations. Normalize in that
finite labelled function field, obtaining a finite $\widehat Y\to Y$
with a morphism to an $m$-dimensional ordered support base. Every fibre
still has dimension at most $m$. The part of that base outside the
separated-or-one-pair locus has dimension at most $m-2$, so its inverse
image has dimension at most $2m-2$. It therefore has codimension at
least two in the normal $2m$-dimensional $\widehat Y$, and only now may
Hartogs, or intersection of height-one localizations, be applied.

For the use of this estimate in the finite intrinsic-source comparison,
one needs only the following local observation.
For a separated product of already constructed punctual surfaces, its
reduced closure is Poisson and has dimension $2m$. By \eqref{L:pi:disjoint-comparison},
ambient Hamiltonians
are tangent to the product, hence preserve its vanishing ideal and its
closure. These facts do not require a finite map from an intrinsic
source, nor do they assert that such a source is normal or flat.

\section{Block locality and the original ambient leaf closures}\label{L:section:7}
\label{L:loc:locality-section}

A punctual particle can have repeated roots of a single colour. To combine several particles, we may invert resultants between different blocks, but every formula must remain regular when roots within a block coincide. We compare the factorization of the original local line with the Poisson block isomorphism on the global minuscule functions~\eqref{L:loc:global-minuscule}, using the finite dual of Section~\ref{L:loc:grading-section}. The resulting expressions have denominators only along cross-block collisions.

The local map~$j_{\mathfrak p}^{\mathrm{loc}}$ is defined on the product of punctual cylinders at distinct positions, with equal occurrences unordered. We take the schematic closure of its image in the original symmetric unframed model. This constructs the leaf closures and proves the classification before introducing the intrinsic sources.

\subsection{The two block maps}

Fix an ordered decomposition $\alpha=\beta_1+\cdots+\beta_m$ into
nonzero degrees. The
$\beta_a$ need not yet be bubble degrees. Choose
$V_i=\bigoplus_a V_i^{(a)}$, with $\dim V_i^{(a)}=\beta_{a,i}$, and put
\[
 G=\prod_i\GL(V_i),\qquad G_a=\prod_i\GL(V_i^{(a)}),\qquad
 L=\prod_aG_a.
\]
The matter representation restricted to $L$ decomposes as
\begin{align*}
 N&=\bigoplus_a N_a\oplus N_{\mathrm{cross}},\\
 N_a&=\bigoplus_{i\to j}\Hom(V_i^{(a)},V_j^{(a)}),\qquad
 N_{\mathrm{cross}}
   =\bigoplus_{i\to j}\bigoplus_{a\ne b}
                          \Hom(V_i^{(a)},V_j^{(b)}).
\end{align*}
Loops occur in both sums in the indicated way.

Let $D\subset\prod_aH^{\beta_a}$ be the open set on which the supports
of different blocks are disjoint, irrespective of colour. It is defined
by invertibility of
\begin{equation}\label{L:loc:cross-discriminant}
 \Delta_{\mathrm{cross}}
  =\prod_{a<b}\prod_{i,j}\prod_{r=1}^{\beta_{a,i}}
                      \prod_{s=1}^{\beta_{b,j}}
                   (a_{i,r}^{(a)}-a_{j,s}^{(b)}).
\end{equation}
This is symmetric within each block and colour. It contains no difference
between two roots of the same block. Write
\[
 R_a=\cO(H^{\beta_a}),\qquad
 A_a=\cO(Z^{\beta_a,\circ}),\qquad
 R=\left(\bigotimes_aR_a\right)[\Delta_{\mathrm{cross}}^{-1}],\qquad
 B=\left(\bigotimes_a A_a\right)\otimes_{\otimes_aR_a}R.
\]
Thus $\Spec B$ is the actual product of the smaller ordinary spaces over
$D$. The addition map $D\to H^\alpha$ is \etale{}. Indeed, in
one colour let $P=\prod_aP_a$ denote the product of the monic
polynomials of the blocks. Its differential is
$\sum_a\dot P_a\prod_{b\ne a}P_b$. Reduction modulo $P_a$ recovers
$\dot P_a$ since it has degree less than $\deg P_a$ and all the other
factors are units there. This gives the inverse differential in
families, including when $P_a$ has multiple roots. All maps below
retain the block labels until the explicit descent.

Original locality gives a scheme isomorphism
\begin{equation}\label{L:loc:original-map}
 i:\left(\prod_aZ^{\beta_a,\circ}\right)_D
            \xrightarrow{\sim}Z^{\alpha,\circ}\times_{H^\alpha}D.
\end{equation}
Here and below, original locality uses the coefficient presentation
$u^\eta h$ of the ambient finite-dual sections in
\eqref{L:fd:frame}--\eqref{L:fd:change}. In particular the coordinates
preserved on the ordered distinct-root chart by $i$ are the
$s^{\{p\}}$ of \eqref{L:fd:change}. If $p$ is a root in block $a$
of colour $i(p)$ and $D_i^{(b)}$ is the support polynomial of colour
$i$ in block $b$, the same prescription on raw parameters is
\begin{equation}\label{L:loc:raw-parameters}
 i^*u_p^{\mathrm{tot}}
     =u_p^{(a)}\prod_{b\ne a}D_{i(p)}^{(b)}(w_p).
\end{equation}
This follows by differentiating $D_i=\prod_b D_i^{(b)}$ at $w_p$.
The product over a selected divisor $E_i^{(a)}$ of the correction
from block $b$ is the unit $\Res(E_i^{(a)},D_i^{(b)})$ on the
correspondence over $D$. There is no separate evaluation of an
inverse derivative at a multiple root.

To verify \eqref{L:loc:original-map}, consider the finite scheme of
selected subdivisors over $D$. The idempotents of the disjoint union
of the support divisors split a selected divisor in every family.
Its lengths in the blocks are locally constant. For each allocation
of lengths the corresponding open and closed summand is the product
of the smaller selection schemes, with their full scheme structures.
Conversely the disjoint union of the smaller selections recovers
the given one. Locality of the line identifies the coefficient
modules on this summand, since precisely the factors between
selected divisors in different blocks are invertible. Taking the
finite pushforwards gives the tensor product of the smaller
coordinate modules.

Use the relative Segre embedding for this tensor product. Over the
ordered distinct-support open it carries the product of the local
projective spaces onto the defining Segre family for the total degree.
Both sides are schematic closures of that family. On the total side
the base change is flat. On the product side this follows from the
closed Segre embedding and schematic density of the product of the
defining opens, which can be checked by tensoring injections of
coordinate rings over $\C$ and then localizing on $D$.
The empty and full coordinates restrict to the products of the
corresponding coordinates up to support units. This proves the stated
ordinary isomorphism, using the local projective construction
\cite{Dong}. Its definition does not assert compatibility with the
product Poisson bracket.

For comparison, for any gauge datum $(H,M)$ write
\[
 \cR_{H,M}=
 \{[g,s]\in H(\C((z)))\times_{H(\C[[z]])}M[[z]]:
                                      gs\in M[[z]]\}.
\]
The three gauge data involved are $(G,N)$, $(L,N)$, and
$(L,\bigoplus_aN_a)$. The inclusion
\[
 k:\cR_{L,N}\longrightarrow\cR_{G,N},\qquad
 [g,s]_L\longmapsto[g,s]_G
\]
covers the direct-sum map of affine Grassmannians. The representation is
still $N$ on both sides. The inclusion of associated bundles
\[
 L(\C((z)))\times_{L(\C[[z]])}(\textstyle\bigoplus_aN_a)[[z]]
 \ \hookrightarrow\
 L(\C((z)))\times_{L(\C[[z]])}N[[z]]
\]
defines a supported pullback $r$ on normalized BFN homology. In a
finite-dimensional approximation one takes the Gysin map of the
zero section in the cross-block summand, with support in the extension
locus. Its inverse image is the extension locus for
$\bigoplus_a N_a$. The BFN homological normalization removes the
shift from these ambient vector spaces.

After the change of equivariance from $G$ to $L$, the Levi
localization formula followed by the supported pullback reads
\begin{equation}\label{L:loc:bfn-map}
 j^*=r\,k_*^{-1}\operatorname{res},\qquad
 j:\left(\prod_aZ^{\beta_a,\circ}\right)_D
             \xrightarrow{\sim}Z^{\alpha,\circ}\times_{H^\alpha}D.
\end{equation}
Here $\operatorname{res}$ includes extension of scalars from
$\cO(H^\alpha)$ to $R$. The projection from the target of $j$ to
$Z^{\alpha,\circ}$ is \etale{}, so the ambient Poisson tensor has a
unique lift to that target. We give a direct verification that $j$
is an isomorphism and Poisson for the product bracket on its source.
This also specifies the meaning of the localized formula when roots
inside a block coincide.

Choose a cocharacter acting by one scalar on each block, with the
scalars pairwise distinct. Its centralizer is $L$. At the level of
affine Grassmannians the fixed lattices split by blocks. The moving
roots of the gauge group are same-colour differences between blocks,
and the moving matter weights are differences across the blocks for
arrows of the quiver. All the corresponding difference products
are units over $D$. The inverse pushforward in \eqref{L:loc:bfn-map}
is the one for the Levi Grassmannian with the \emph{whole} representation
retained. The moving matter is removed only in the operation $r$.
These two operations are the subgroup and representation changes in
the localization calculation of \cite[Lemmas 5.10--5.13]{BFN2}.
For the geometric use of block localization see also \cite{Webster}.

One can start the calculation on the further open where every root
is distinct, using the torus localization of
\eqref{L:pi:pure-torus}. On its ordered cover $j$ identifies the
individual support and pure-torus coordinates on the two sides.
Indeed localization first into blocks and then into individual
summands gives precisely the same normal Euler denominators and
matter Euler numerators as localization in one step. We verify
this on the generators in \eqref{L:loc:full-allocation} below, then
show that the maps in both directions extend over $D$ itself.
In particular, the proof of the Poisson property over $D$ will use
the classical torus bracket and regularity, without localizing a
quantized algebra at classical support functions.

Write the change of coordinates, initially on the further separated
open, as
\begin{equation}\label{L:loc:T-definition}
 T=i^{-1}j,\qquad j=iT,\qquad T^*=j^*(i^*)^{-1}.
\end{equation}
We will prove preservation of the punctual surfaces directly. We do not
assume that $T$ is product-Poisson.

\subsection{Euler factors on the actual minuscule component}

Fix a block $a$ and $0\leq\eta\leq\beta_a$. The relevant smaller
minuscule orbit is
\[
 X_{a,\eta}=\prod_i\Gr(\beta_{a,i}-\eta_i,V_i^{(a)}),
 \qquad
 0\longrightarrow\mathcal K_i^{(a)}
  \longrightarrow V_i^{(a)}\otimes\cO
  \longrightarrow\mathcal Q_i^{(a)}\longrightarrow0.
\]
All bundles in the next formulas are on $X_{a,\eta}$. In particular
$V_i^{(b)}\otimes\cO$ is a constant equivariant bundle. Use the Euler
sign convention
\begin{equation}\label{L:loc:euler-sign}
 e(\Hom(V,W))=\prod_{v,w}(w-v).
\end{equation}
With this convention the positive class is the fundamental class
specified in \eqref{L:loc:global-minuscule}.

The component of the total minuscule orbit allocating all quotient
degree to block $a$ has inclusion
\[
 (K_i^{(a)})_i\longmapsto
       \left(K_i^{(a)}\oplus\bigoplus_{b\ne a}V_i^{(b)}\right)_i.
\]
Its normal bundle is
\begin{equation}\label{L:loc:normal-bundle}
 \bigoplus_{b\ne a}\bigoplus_i
              \Hom(V_i^{(b)}\otimes\cO,\mathcal Q_i^{(a)}).
\end{equation}
This follows by comparing $\Hom(K,Q)$ in the two Grassmannian tangent
spaces. In finite-dimensional approximations the BFN spaces over
these minuscule orbits are vector bundles. Since $k$ retains all of
$N$, the vector bundle upstairs restricts to the entire vector
bundle on this component. Thus the normal bundle in this step is
the pullback of \eqref{L:loc:normal-bundle}. Self-intersection divides
the restricted class by its Euler class in the inverse pushforward.
There is no matter factor in this step.

For an arrow $i\to j$, the positive modification multiplies the quotient
directions in block $a$ by $z$. A matrix from such a quotient direction
to block $b$ is consequently multiplied by $z^{-1}$. Requiring the
transformed section to be regular forces its constant coefficient to
vanish. The deleted constant coefficients form
\begin{equation}\label{L:loc:matter-bundle}
 \bigoplus_{b\ne a}\bigoplus_{i\to j}
              \Hom(\mathcal Q_i^{(a)},V_j^{(b)}\otimes\cO).
\end{equation}
For the operation $r$, the allowed cross-block sections form a
subbundle of the ambient cross-block sections, with quotient
\eqref{L:loc:matter-bundle}. Gysin pullback on the zero section
therefore contributes the Euler class of this quotient. The reverse matrix
direction is multiplied by $z$ and contributes no such condition.
A pointwise splitting of kernel and quotient explains this count.
The resulting Euler classes depend only on the universal subquotients
in \eqref{L:loc:normal-bundle} and \eqref{L:loc:matter-bundle}.
This recovers the two factors in the minuscule localization
calculation of \cite[Proposition A.2]{BFNQ}.

We can also check the normalization directly on the ordered
distinct-root chart. Write $P_i$ for the set of root labels of
colour $i$, $w_p$ for the corresponding support coordinate, and
$E_i\subseteq P_i$ for the selected labels. Put $E=\coprod_i E_i$.
The fixed-point term for this selection is
\begin{equation}\label{L:loc:torus-term}
 h(E,P\setminus E)
 \frac{\displaystyle\prod_{i\to j}
        \prod_{p\in E_i,\ q\in P_j\setminus E_j}(w_q-w_p)}
      {\displaystyle\prod_i
        \prod_{p\in E_i,\ q\in P_i\setminus E_i}(w_p-w_q)}
 \prod_{p\in E}\tau_p ,
 \qquad P=\coprod_i P_i.
\end{equation}
For an empty or a full selection all these ratios are one. If
$s_p$ denotes the singleton term with insertion one, divide
the factor after $h$ in \eqref{L:loc:torus-term} by
$\prod_{p\in E}s_p$. The result is
\[
 \frac{\displaystyle\prod_i\prod_{\substack{p,q\in E_i\\p\ne q}}
                          (w_p-w_q)}
      {\displaystyle\prod_{i\to j}
          \prod_{\substack{p\in E_i,\ q\in E_j\\p\ne q}}(w_q-w_p)}.
\]
It is the chosen generator of the selected line
\eqref{L:loc:line-frame} with a sign depending only on the selected
degree and the arrow convention. In particular changing the
number of omitted roots has no effect on this sign. In coefficient
coordinates the singleton is the one in
\eqref{L:loc:subset-evaluation}. In trace coordinates its value
already includes the inverse derivative of the full support
polynomial of its colour. The calculation explains why a singleton
in a smaller block and one in the total space must be compared in
the same coefficient convention.

There remains a necessary identification of the class being compared.
Let $f=h\cap[\cR^{\lambda_\eta}_{(a)}]$ be a global smaller class.
After base change to $D$, the total incidence correspondence is a
disjoint union of open-and-closed components indexed by allocations
$\eta_1+\cdots+\eta_m=\eta$. Put the insertion $h$ on the component
$(0,\ldots,\eta,\ldots,0)$ and zero on the others. The incidence--Chern
class identification gives an algebraic class $\widetilde h$ on this
base-changed total minuscule correspondence. In particular extension by
zero remains valid through internal collisions. Set
\[
 \widetilde f=\widetilde h\cap[\cR^{\lambda_\eta}_{\mathrm{tot}}].
\]
In original locality, all selected divisors outside block $a$ are
empty, so their local-line factors are the unit. The preceding
normalization check permits the same fundamental-class frame in both
degrees. Hence
\begin{equation}\label{L:loc:same-component-class}
 i^*\widetilde f=f\otimes1.
\end{equation}
This is an identity of sections on the open and closed summand of
the incidence scheme, with the trace-frame correction built into
both sides. Applying $j^*$ to this same class, the two Euler
calculations give
\begin{equation}\label{L:loc:comparison-formula}
 T^*\bigl(h\cap[\cR^{\lambda_\eta}_{(a)}]\bigr)
   =\left(h\,
       \frac{\displaystyle\prod_{b\ne a}\prod_{i\to j}
           e\bigl(\Hom(\mathcal Q_i^{(a)},V_j^{(b)}\otimes\cO)\bigr)}
            {\displaystyle\prod_{b\ne a}\prod_i
           e\bigl(\Hom(V_i^{(b)}\otimes\cO,\mathcal Q_i^{(a)})\bigr)}
     \right)\cap[\cR^{\lambda_\eta}_{(a)}].
\end{equation}
The result is an element of $B$, and need not belong to $A_a$ alone.
All support functions are fixed by $T$.

For clarity, the formula on a total class before selecting this component
is as follows. On $\prod_aX_{a,\eta_a}$ let $h_{\boldsymbol\eta}$ be
the restriction of the total insertion. Then
\begin{equation}\label{L:loc:full-allocation}
 \begin{split}
 j^*\bigl(h\cap[\cR^{\lambda_\eta}_{\mathrm{tot}}]\bigr)
   =\sum_{\substack{\sum_a\eta_a=\eta\\0\leq\eta_a\leq\beta_a}}
    \left(h_{\boldsymbol\eta}
      \frac{\displaystyle\prod_{i\to j}\prod_{a\ne b}
               e\bigl(\Hom(\mathcal Q_i^{(a)},\mathcal K_j^{(b)})\bigr)}
           {\displaystyle\prod_i\prod_{a\ne b}
               e\bigl(\Hom(\mathcal K_i^{(b)},\mathcal Q_i^{(a)})\bigr)}
    \right)
     \cap\mathop{\boxtimes}_a[\cR^{\lambda_{\eta_a}}_{(a)}].
 \end{split}
\end{equation}
Indeed the component normal bundle is the sum of the displayed
$\Hom(\mathcal K_i^{(b)},\mathcal Q_i^{(a)})$, and the deleted
constant coefficients are the displayed
$\Hom(\mathcal Q_i^{(a)},\mathcal K_j^{(b)})$.
Equivalently, partition each product in \eqref{L:loc:torus-term} into
pairs inside one block and pairs in two different blocks. The first
groups give the smaller minuscule classes. The others give precisely
the ratio in \eqref{L:loc:full-allocation}. The external cap product is
interpreted by expanding the cohomology coefficients, after clearing
denominators as below. In particular the total full class satisfies
$j^*U=\prod_aU_a$. This is different from the formula for $T^*U_a$.

\subsection{Regularity through internal collisions}

For $a\ne b$ put
\begin{equation}\label{L:loc:d-ab}
 d_{ab}=\prod_i e\bigl(\Hom(V_i^{(b)},V_i^{(a)})\bigr)
       =\prod_i\prod_{r,s}(a_{i,r}^{(a)}-a_{i,s}^{(b)}).
\end{equation}
It is a support function, invertible in $R$. The universal exact
sequence on $X_{a,\eta}$ gives
\[
 e\bigl(\Hom(V_i^{(b)}\otimes\cO,\mathcal K_i^{(a)})\bigr)
 e\bigl(\Hom(V_i^{(b)}\otimes\cO,\mathcal Q_i^{(a)})\bigr)
  =e\bigl(\Hom(V_i^{(b)},V_i^{(a)})\bigr).
\]
Define the polynomial cohomology class
\[
 \begin{split}
 P_{a,\eta}(h)
   &=h\prod_{b\ne a}\prod_{i\to j}
       e\bigl(\Hom(\mathcal Q_i^{(a)},V_j^{(b)}\otimes\cO)\bigr)\\
   &\qquad{}\cdot\prod_{b\ne a}\prod_i
       e\bigl(\Hom(V_i^{(b)}\otimes\cO,\mathcal K_i^{(a)})\bigr).
 \end{split}
\]
Consequently the right side of \eqref{L:loc:comparison-formula} is
\begin{equation}\label{L:loc:cleared-formula}
 T^*\bigl(h\cap[\cR^{\lambda_\eta}_{(a)}]\bigr)
   =\frac{P_{a,\eta}(h)\cap[\cR^{\lambda_\eta}_{(a)}]}
          {\prod_{b\ne a}d_{ab}}.
\end{equation}
There is no denominator inside this cap product. Its polynomial
coefficient is in
\[
 H^*_{G_a}(X_{a,\eta})\otimes\bigotimes_{b\ne a}R_b.
\]
Expand it as $\sum_\ell h_\ell\otimes b_\ell$. Its cap product means
the actual function
\[
 \sum_\ell\bigl(h_\ell\cap[\cR^{\lambda_\eta}_{(a)}]\bigr)b_\ell
                              \in\bigotimes_bA_b.
\]
Division by the displayed support units proves regularity everywhere
on $\Spec B$. Thus we have not evaluated rational individual-root
summands at an internal collision, or inferred extension merely from
an equality on a dense open set.

For \eqref{L:loc:full-allocation}, complete each denominator factor
$e(\Hom(\mathcal K_i^{(b)},\mathcal Q_i^{(a)}))$ to
$e(\Hom(V_i^{(b)},V_i^{(a)}))$ using both kernel--quotient sequences.
The three missing factors are polynomial Euler classes. This proves
the same regularity for the whole allocation formula.

At $\eta=\beta_a$ the Grassmannian is a point, with
$\mathcal Q_i^{(a)}=V_i^{(a)}$ and $\mathcal K_i^{(a)}=0$. In particular
\begin{equation}\label{L:loc:full-unit-formula}
 T^*U_a=A_a^{\mathrm{cross}}U_a,
 \qquad
 A_a^{\mathrm{cross}}=
 \frac{\displaystyle\prod_{b\ne a}\prod_{i\to j}
                       e\bigl(\Hom(V_i^{(a)},V_j^{(b)})\bigr)}
      {\displaystyle\prod_{b\ne a}d_{ab}}\in R^\times.
\end{equation}
Every numerator factor is also a cross-block difference. Thus
$T^*(U_a^{-1})=(A_a^{\mathrm{cross}})^{-1}U_a^{-1}$ is explicitly
regular on this same open set. This checks all inverse generators.

\begin{proposition}[Poisson block factorization]\label{L:statement:7.1}\label{L:loc:block-poisson}
For an arbitrary ordered decomposition into nonzero degrees,
\eqref{L:loc:bfn-map} is a Poisson isomorphism over $D$.
The comparison \eqref{L:loc:T-definition} defines a scheme
automorphism over $D$.
\end{proposition}
\begin{proof}
The two coordinate rings have no sections supported entirely over
an internal collision. Indeed the ordinary spaces are integral with
dense distinct-support open, and this remains true for their product
over $D$. For the total base change this follows also from
\eqref{L:loc:original-map}. By
Proposition~\ref{L:pi:positive-generation} and
\eqref{L:loc:full-allocation}, every generator of the total ring
has a regular pullback to $B$, including $U^{-1}$. Relations hold
on the ordered distinct-support chart, hence on the whole product.
This yields an injective algebra map over $R$.

To see surjectivity, take a class $M_\eta^{(a)}(h)$ on a single
factor. In the cohomology algebra on its allocation summand, denote
the Euler ratio of \eqref{L:loc:comparison-formula} by $E_{a,\eta}$.
It is a unit. We have already inverted its denominator. For the
numerator, the product of the factor
$e(\Hom(\mathcal Q_i^{(a)},V_j^{(b)}))$ and the corresponding
factor for $\mathcal K_i^{(a)}$ is
$e(\Hom(V_i^{(a)},V_j^{(b)}))$, a unit of $R$.
Extend $h E_{a,\eta}^{-1}$ by zero on the other allocations.
Formula \eqref{L:loc:full-allocation} sends the resulting total class
to $M_\eta^{(a)}(h)$, with unit insertions on the other blocks.
Thus the image contains every smaller positive generator, including
each $U_a$. It contains their individual inverses as well, since it
contains $(\prod_aU_a)^{-1}$. This proves surjectivity.

On the ordered distinct-support open the common pure phases and
support coordinates have bracket \eqref{L:pi:pure-torus} in both
descriptions. In particular brackets between distinct blocks in
these coordinates vanish. The difference of the two brackets on
regular functions is regular over $D$, so vanishes by density.
This proves the Poisson assertion on every internal collision.
The proof uses no punctual classification. In particular the
block calculation in Proposition~\ref{L:pi:support-rank} may be
applied independently of the leaf comparison below.
\end{proof}

For example, set
$\bar c_a=|\beta_a|^{-1}\sum_{i,r}a^{(a)}_{i,r}$.
After transport by $j$ the functions $\bar c_a,U_a$ on the
\etale{} chart satisfy
\[
 \{\bar c_a,U_b\}=\delta_{ab}U_b,\qquad
 \{\bar c_a,\bar c_b\}=\{U_a,U_b\}=0 .
\]
The corresponding skew matrix has rank $2m$ everywhere on the
ordinary chart. This gives a lower bound for the ambient rank even
where every block is internally punctual. We will get equality on
the specified product of surfaces from its Poisson ideal.

\subsection{Preservation of the punctual surfaces}

Assume now that all $\beta_a$ are bubble degrees. The punctual
classification in Theorem~\ref{L:pi:particle-theorem} supplies the
surfaces $S^{\beta_a,\circ}\cong\A^1_{c_a}\times{\Gm}_{u_a}$.
We recall their actual restriction homomorphisms, which are needed to
check preservation. Write
$q_\beta:\cO(Z^{\beta,\circ})\twoheadrightarrow\C[c,u^{\pm1}]$.
For a support polynomial it substitutes all roots by $c$. For an
insertion $h$, the notation $h(c)$ denotes the Chern-class substitution
\[
 c_r(\mathcal Q_i)\mapsto\binom{\eta_i}{r}c^r,
 \qquad
 c_r(\mathcal K_i)\mapsto\binom{\beta_i-\eta_i}{r}c^r.
\]
It is not evaluation at a point of a Grassmannian.

In the empty/full construction of Proposition~\ref{L:pi:strict-construction},
the restrictions are
\begin{equation}\label{L:loc:strict-restrictions}
 q_\beta(M_\eta(h))=0\quad(0<\eta<\beta),
 \qquad q_\beta(U)=u,\qquad \{c,u\}=u.
\end{equation}
In the null case, $\beta=n\delta$ with $\delta$ primitive, the
symmetric-product construction of Theorem~\ref{L:pi:null-fixed} gives
\begin{equation}\label{L:loc:null-restrictions}
 q_\beta(M_\eta(h))=
 \begin{cases}
  \epsilon_{\beta,k}\binom nk h(c)u^k,&\eta=k\delta,\quad0\leq k\leq n,\\
  0,&\eta\notin\Z\delta,
 \end{cases}
 \quad q_\beta(U)=u^n,\qquad\{c,u\}=u/n.
\end{equation}
The nonzero constants $\epsilon_{\beta,k}$ are those of the fixed
fundamental-class normalization, with
$\epsilon_{\beta,0}=\epsilon_{\beta,n}=1$. They are kept throughout
the comparison. The primitive-null overlap of the two descriptions is
counted once.

Taking their product over distinct $c_a$ gives a surjection
\begin{equation}\label{L:loc:surface-quotient}
 q:B\twoheadrightarrow
 C_{\mathrm{surf}}=
 \C[c_1,\ldots,c_m,u_1^{\pm1},\ldots,u_m^{\pm1},
                         (\prod_{a<b}(c_a-c_b))^{-1}].
\end{equation}
Its kernel is the defining ideal of the actual product of constructed
surfaces in the block product.

\begin{theorem}[Block comparison on the punctual product]\label{L:statement:7.2}\label{L:loc:locality}
The automorphism $T=i^{-1}j$ has the global formula
\eqref{L:loc:comparison-formula}, regular through all internal collisions.
It preserves $\ker q$. Consequently the images under original locality
$i$ and Poisson locality $j$ of the disjoint punctual product are equal,
scheme-theoretically. The equality is equivariant for permutations of
equal block types and descends to their unordered product.
\end{theorem}
\begin{proof}
The formula and regularity have been proved above. Apply $q$ to the
polynomial expression \eqref{L:loc:cleared-formula}. All roots in block
$a$ become $c_a$. For every generator $f=M_\eta^{(a)}(h)$ this gives
\begin{equation}\label{L:loc:restricted-factor}
 q(T^*f)=
 \left[\prod_{b\ne a}
   \frac{(c_b-c_a)^{\sum_{i\to j}\eta_i\beta_{b,j}}}
        {(c_a-c_b)^{\sum_i\eta_i\beta_{b,i}}}\right]q(f).
\end{equation}
If $q(f)=0$, this identity follows by applying its vanishing rule to
each polynomial insertion after clearing denominators. Thus it also
holds for classes not surviving on the surface.

Put $\gamma_a=\beta_a$ in the empty/full case and
$\gamma_a=\delta_a$ when $\beta_a=n_a\delta_a$ is null, and define the
support unit
\begin{equation}\label{L:loc:surface-factor}
 \psi_a(c)=\prod_{b\ne a}
  \frac{(c_b-c_a)^{\sum_{i\to j}\gamma_{a,i}\beta_{b,j}}}
       {(c_a-c_b)^{\sum_i\gamma_{a,i}\beta_{b,i}}}.
\end{equation}
In \eqref{L:loc:strict-restrictions}, all proper classes still vanish,
and the full class is transformed by $u_a\mapsto\psi_a u_a$.
In \eqref{L:loc:null-restrictions}, for $\eta=k\delta_a$ the factor
in \eqref{L:loc:restricted-factor} is exactly $\psi_a^k$. Hence every
intermediate Veronese coordinate, with every insertion, is transformed
by the same substitution $u_a\mapsto\psi_a u_a$. The constants
$\epsilon_{\beta_a,k}$ are unchanged.

These substitutions and $c_a\mapsto c_a$ define an automorphism
$\overline T^*$ of $C_{\mathrm{surf}}$. On all minuscule generators,
support functions and inverse full classes,
\[
 qT^*=\overline T^*q.
\]
They generate $B$, so the identity holds on the whole ring. Since both
automorphisms are invertible, $T^*(\ker q)=\ker q$. Finally $j=iT$
gives equality of the images. The formulas permute with equal block
types, proving the descent assertion.
\end{proof}

\begin{example}[One arrow, degree $(1,1)$]\label{L:statement:7.3}\label{L:loc:one-arrow}
Take one arrow $1\to2$, with blocks $(1,0)$ and $(0,1)$. Put
$\Delta=a_2-a_1$. The two block algebras are cylinders with full
classes $U_1,U_2$, and the product ring is
$\C[a_1,a_2,U_1^{\pm1},U_2^{\pm1},\Delta^{-1}]$.
For the total singleton classes $E_{1,0},E_{2,0}$ and full class $U$,
the comparison is
\[
\begin{array}{c|c|c}
 &i^*&j^*\\ \hline
 E_{1,0}&U_1&\Delta U_1\\
 E_{2,0}&U_2&U_2\\
 U&U_1U_2/\Delta&U_1U_2
\end{array}
\]
Indeed the modification $(z,1)$ forces the arrow's constant coefficient
to vanish, giving the Euler factor $a_2-a_1$, whereas $(1,z)$ does not.
The common scalar modification imposes no condition. Thus
$E_{1,0}E_{2,0}=\Delta U$ and
$T^*U_1=\Delta U_1$, $T^*U_2=U_2$.
For the product convention $\{a_i,U_i\}=U_i$,
\[
 \{\Delta U_1,U_2\}_{\mathrm{prod}}=U_1U_2\ne0.
\]
So $T$ is not product-Poisson. The two maps give the same surface
product image with different parametrizations. This distinction
persists in higher degree.
\end{example}

\subsection{The original closures and their top leaves}

Let $\mathfrak p=\{\beta^{d_\beta}\}$ be a bubble partition of
$\alpha$, and let $m=m(\mathfrak p)=\sum_\beta d_\beta$ be its number
of occurrences. Order them temporarily as $(\beta_1,\ldots,\beta_m)$,
and let $\Gamma_{\mathfrak p}=\prod_\beta\mathfrak S_{d_\beta}$.
For the empty partition use a point as both product and image. For
$m>0$ put
\[
 C_m=\{(c_1,\ldots,c_m)\in(\A^1)^m:c_a\ne c_b\text{ for }a\ne b\},
 \qquad
 \widehat{\mathcal P}_{\mathfrak p}
    =\left(\prod_a S^{\beta_a,\circ}\right)_{C_m}.
\]
The map $C_m\to D$ gives block $a$ the divisor
$(\beta_{a,i}[c_a])_i$. Define the ordered local map to be the
composite
\[
 \widehat{\mathcal P}_{\mathfrak p}
 \hookrightarrow
     \left(\prod_a Z^{\beta_a,\circ}\right)_D
 \xrightarrow[\sim]{i} Z^{\alpha,\circ}\times_{H^\alpha}D
 \xrightarrow{\ \mathrm{pr}_1\ } Z^{\alpha,\circ}.
\]
It is invariant under $\Gamma_{\mathfrak p}$, since the disjoint
selection decomposition respects relabelling. Write
\begin{equation}\label{L:loc:local-ordinary-map}
 \mathcal P_{\mathfrak p}
      =\widehat{\mathcal P}_{\mathfrak p}/\Gamma_{\mathfrak p},
 \qquad
 j_{\mathfrak p}^{\mathrm{loc}}:
      \mathcal P_{\mathfrak p}\longrightarrow Z^{\alpha,\circ},
 \qquad
 \Sigma_{\mathfrak p}
      =j_{\mathfrak p}^{\mathrm{loc}}(\mathcal P_{\mathfrak p})
\end{equation}
for the quotient, the descended morphism and its locally closed
image. The local map is defined using $i$. Using the Poisson block
map $j$ in the composite gives another parametrization of the same
image by Theorem~\ref{L:loc:locality}. In particular, the bracket on
the image will be calculated in the $j$-parametrization.

\begin{lemma}\label{L:statement:7.4}\label{L:loc:profiles}
The morphism $j_{\mathfrak p}^{\mathrm{loc}}$ is a locally closed
immersion. Its image is closed over the stratum of support divisors
with unordered multiplicity profiles $\mathfrak p$.
\end{lemma}
\begin{proof}
We first construct this support stratum with its reduced structure.
For a tuple of monic support polynomials $D_i$ put $P=\prod_iD_i$.
Having exactly $m$ distinct roots of $P$ is a locally closed
condition. Indeed the cokernel of multiplication by $P'$ modulo $P$
has dimension $\deg P-m$ there. On this reduced constant-rank locus
the cokernel is locally free. The monic polynomial $\gcd(P,P')$
varies regularly, by writing the relation for the first dependent
power of the variable in that quotient. Its degree is constant,
and the preceding powers give a basis on every fibre. If the quotient
is zero take the greatest common divisor to be one. Thus the monic
squarefree part $P/\gcd(P,P')$ is regular on this locus.

Ordering the roots of that squarefree polynomial gives a finite
\etale{} cover. On this cover the multiplicity of each colour at
each ordered root is locally constant. Indeed the finite locally
free algebra of the divisor $D_i$ splits by disjoint sections of
the reduced support, and the multiplicities are the ranks of these
summands. Equivalently one may apply the Chinese remainder theorem
to the pairwise coprime powers $(z-c_a)^{|\alpha|}$ and then
pass to the quotient by $D_i$. Accordingly the specified unordered
profile defines an open and closed part of the locus with $m$
positions. Denote this locally closed stratum of $H^\alpha$ by
$H_{\mathfrak p}$. The cover with profiles in the prescribed order
is $C_m\to H_{\mathfrak p}$, a $\Gamma_{\mathfrak p}$-torsor.
The inverse construction of the ordered tuple is
$D_i(z)=\prod_a(z-c_a)^{\beta_{a,i}}$.

Over $C_m$ pull back the block chart along $C_m\to D$.
The ordered product of ordinary surfaces is closed in this chart
by Theorem~\ref{L:pi:particle-theorem}. The base change of
$j_{\mathfrak p}^{\mathrm{loc}}$ along the torsor is exactly this
closed immersion, because an ordering of the profiles chooses one
lift of each unordered product point. More precisely the isomorphism
$\mathcal P_{\mathfrak p}\times_{H_{\mathfrak p}}C_m
 =\widehat{\mathcal P}_{\mathfrak p}$
is the standard descent isomorphism for a scheme equivariant
over a torsor. Closed immersions descend under this faithfully
flat cover. Composing with the locally closed support condition
proves the lemma.
\end{proof}

Now take schematic closure in the original spaces, starting only
from the separated ordinary locus \eqref{L:loc:local-ordinary-map}.
\begin{align}
 X_\kappa^\alpha(\mathfrak p)
   &=\overline{\Sigma_{\mathfrak p}}^{\,\mathrm{sch}}
                                    \subset X_\kappa^\alpha,
       \label{L:loc:projective-closure}\\
 Z_\kappa^\alpha(\mathfrak p)
   &=X_\kappa^\alpha(\mathfrak p)\cap Z^{\alpha,+},
 \qquad
 Y_{\mathfrak p}=Z_\kappa^\alpha(\mathfrak p)^\circ
   =X_\kappa^\alpha(\mathfrak p)\cap Z^{\alpha,\circ}.
       \label{L:loc:ordinary-closure}
\end{align}
Equivalently, for $\jmath:\Sigma_{\mathfrak p}\hookrightarrow
X_\kappa^\alpha$ the projective ideal is
$\ker(\cO_{X_\kappa^\alpha}\to\jmath_*\cO_{\Sigma_{\mathfrak p}})$.
Restriction to either ambient open commutes with this kernel.
Hence $Y_{\mathfrak p}$ is also the schematic closure in the ordinary
space, and $Z_\kappa^\alpha(\mathfrak p)$ is the schematic closure
in the positive space. No extension of
$j_{\mathfrak p}^{\mathrm{loc}}$ across a collision of the $c_a$
is assumed. These definitions precede the comparison with an
intrinsic source and any assertion about that source's normalization.

\begin{proposition}\label{L:statement:7.5}\label{L:loc:poisson-closure}
The locus $\Sigma_{\mathfrak p}$ is smooth, irreducible and locally
closed, is Poisson in $Z^{\alpha,\circ}$, and has a nondegenerate
induced bracket of dimension $2m$. Each closure in
\eqref{L:loc:projective-closure}--\eqref{L:loc:ordinary-closure} is integral
of dimension $2m$, with $\Sigma_{\mathfrak p}$ dense open. The positive
and ordinary closures are Poisson subvarieties.
\end{proposition}
\begin{proof}
The ideal of the product of the surfaces in $\Spec B$ is the
\emph{sum} of the extended surface ideals of Section~\ref{L:pi:construction-section}. Each extended
ideal is Poisson for the product bracket by the Leibniz rule, and
the same holds after restriction to $D$. The quotient has the
product of the nondegenerate surface brackets. Apply the Poisson
isomorphism $j$ of Proposition~\ref{L:loc:block-poisson} and use
Theorem~\ref{L:loc:locality} to identify the image with that under $i$.

For the ambient Poisson assertion it matters that this calculation
was made over the open $D$, before imposing the punctual support
conditions. The projection from the block chart to $Z^{\alpha,\circ}$
is \etale{} and Poisson. If an ambient function vanishes on
$\Sigma_{\mathfrak p}$, its pullback vanishes on the ordered
product, so its bracket with every ambient function vanishes there
as well. The covering is surjective over $\Sigma_{\mathfrak p}$,
so the asserted vanishing descends. This avoids putting a Poisson
structure on an arbitrary fibre over a support stratum.

The ordered product is smooth irreducible of dimension $2m$, and
the group $\Gamma_{\mathfrak p}$ acts freely. By the torsor
description and Lemma~\ref{L:loc:profiles}, its quotient
$\Sigma_{\mathfrak p}$ is smooth irreducible of that dimension.
In the $j$-parametrization its bracket is given by
\[
 \{c_a,u_b\}=\delta_{ab}u_b/n_b,\qquad
 \{c_a,c_b\}=\{u_a,u_b\}=0 ,
\]
where $n_b=1$ for a strict block and $n_b$ is the multiplicity of
the primitive null degree for a null block. This is nondegenerate.
At a point of a locally closed Poisson subvariety the map on
cotangent spaces from the ambient variety is surjective and the
ambient alternating form factors through this quotient. Its rank
therefore equals the rank on the subvariety, including at points
singular in the ambient space. This proves the rank assertion.

On any affine open meeting $\Sigma_{\mathfrak p}$, the ideal of
its schematic closure is the kernel of restriction to the domain
of regular functions on the nonempty open part of
$\Sigma_{\mathfrak p}$. It is prime. Local closedness makes the
original locus open in its closure. This proves integrality, density
and the dimension formula on all three ambient spaces.
If $F$ vanishes on the positive closure, then $\{F,G\}$ vanishes
on $\Sigma_{\mathfrak p}$ for every local ambient function $G$.
Regularity of the positive bracket and schematic density imply its
vanishing on the entire closure. Localization gives the ordinary
case.
\end{proof}

\begin{lemma}\label{L:statement:7.6}\label{L:loc:top-is-one-leaf}
Let $Y$ be a closed integral Poisson subvariety of a complex algebraic Poisson
variety, of dimension $2d$, with a nonempty smooth symplectic open
subset. Then
\[
 Y^{\topl}=\{y\in Y^{\sm}:\rk\pi_Y(y)=2d\}
\]
is one ambient symplectic leaf.
\end{lemma}
\begin{proof}
This is a nonempty Zariski open subset of $Y$, hence is irreducible and
analytically connected. Ambient Hamiltonians are tangent to $Y$.
More explicitly, for a local set of generators $f_1,\ldots,f_s$ of
its ideal, each Hamiltonian field $v$ satisfies
$v(f_i)=\sum_j b_{ij} f_j$. Along an integral curve the restrictions
of the $f_i$ solve a linear system. Uniqueness preserves their common
zero set, in both time directions.
Locally every function on $Y$ lifts to the ambient space, so on
$Y^{\topl}$ their vector fields span the full tangent space.
Hamiltonian flows preserve $Y$, its smooth locus and the rank of its
Poisson tensor. An ambient leaf through this locus therefore stays in
it, and each such leaf is open in it. Connectedness gives one leaf.
\end{proof}

\begin{theorem}[Ordinary ambient leaves]\label{L:statement:7.7}\label{L:loc:ambient-leaves}
For every bubble partition $\mathfrak p$, the locus
\[
 L_{\mathfrak p}=Y_{\mathfrak p}^{\topl}
\]
is one ambient symplectic leaf, of dimension $2m(\mathfrak p)$.
It contains $\Sigma_{\mathfrak p}$ as a dense open subset. These leaves
are pairwise distinct and give the decomposition
\begin{equation}\label{L:loc:leaf-partition}
 Z^{\alpha,\circ}=\coprod_{\mathfrak p}L_{\mathfrak p}.
\end{equation}
Moreover
$L_{\mathfrak p}=Z_\kappa^\alpha(\mathfrak p)^{\topl}$ and
$\overline{L_{\mathfrak p}}^{\,Z^{\alpha,+}}
       =Z_\kappa^\alpha(\mathfrak p)$.
\end{theorem}
\begin{proof}
Proposition~\ref{L:loc:poisson-closure} and
Lemma~\ref{L:loc:top-is-one-leaf} give the assertions for the top of each
ordinary closure. The positive top is likewise one leaf. By the full
class identity in Lemma~\ref{L:pi:translation},
\[
 \{F,U\}=U\,\partial_{\mathrm{tr}}F
                  \qquad(F\in\cO(Z^{\alpha,+})),
\]
the ideal $(U)$ is Poisson. The ordinary open is therefore saturated
by leaves. The positive top meets $\Sigma_{\mathfrak p}$, so it stays
in that ordinary open and equals $L_{\mathfrak p}$.

It remains to classify an arbitrary ordinary leaf $L$ in nonzero
degree. Ordinary BFN
Coulomb branches have symplectic singularities and finitely many
algebraic, locally closed leaves \cite{Bellamy,Kaledin}. Let $k$ be the
maximal number of distinct support positions attained on $L$. Pick
a point attaining this maximum. Temporarily order its positions
and write $\gamma_1,\ldots,\gamma_k$ for their nonzero coloured
profiles. Use the chart for this ordered decomposition, which is
available without any bubble condition by
Proposition~\ref{L:loc:block-poisson}. Near the chosen lift the
\etale{} projection is an analytic isomorphism of germs.
The product Poisson tensor has as its Hamiltonian distribution the
direct sum of the factor distributions. Indeed pullbacks of functions
from single factors already span that sum. Hence the chart $j$
identifies the leaf germ with a product of smaller leaf germs.
Let $L_a$ denote their connected factor leaves.

Each factor is punctual. Otherwise a nearby point in one factor would
split its support, while the other factors and their mutually
disjoint neighborhoods remain fixed. The resulting point would lie
on $L$ and have more than $k$ support positions. Thus a nonempty
analytic open subset of $L_a$ lies over its full diagonal. The
equations of this diagonal then vanish on the connected analytic
leaf $L_a$ by the identity theorem. This proves punctuality.
If the active graph were disconnected, its gauge group and
representation would split into independent components. By
\eqref{L:pi:ambient} the ordinary chart would then be the Poisson
product of the corresponding charts, even at coincident positions. By Lemma~\ref{L:pi:translation}
the Hamiltonian field of the full class of one component translates
its support with nonzero speed and fixes all other components.
This would split the support in the leaf germ. Thus each active
graph is connected.

The punctual theorem, Theorem~\ref{L:pi:particle-theorem}, now gives that
each $\gamma_a$ is a bubble degree and
$L_a=S^{\gamma_a,\circ}$. Let $\mathfrak p$ be their multiset.
The leaf $L$ meets the $j$-image of their disjoint product. By
Theorem~\ref{L:loc:locality}, this is $\Sigma_{\mathfrak p}$, which is
contained in $L_{\mathfrak p}$. Intersecting leaves agree, so
$L=L_{\mathfrak p}$. No dimension formula for arbitrary leaves has
been assumed in this exhaustion argument.

Finally, if $L_{\mathfrak p}=L_{\mathfrak q}$, their dense opens
$\Sigma_{\mathfrak p}$ and $\Sigma_{\mathfrak q}$ intersect in this
irreducible leaf. At an intersection point, the coloured multiplicity
vectors at its distinct support positions recover both multisets.
Thus $\mathfrak p=\mathfrak q$. For $\alpha=0$, the empty partition
gives the single point. Density proves the stated positive closure
identity.
\end{proof}

\begin{example}[Why the disjoint image is only an open part of the leaf]\label{L:statement:7.8}
For the one-loop quiver, the ordinary degree-$d$ space is
$\Sym^d(\A^1\times\Gm)$~\cite[Proposition~6.14]{BFN2}.
For $\mathfrak p=\{n,m\}$ the original disjoint image consists of
$n[P]+m[Q]$ with $c(P)\ne c(Q)$. Its leaf also contains points with
$c(P)=c(Q)$ and~$P\ne Q$, distinguished by their phases.
Thus the full leaf is the top of the original closure and strictly
contains the disjoint-support product.
\end{example}

\LocalAppendix

\section{The current identities and the degree-one obstruction}\label{L:section:A}
\label{L:pi:necessity-appendix}

This appendix supplies the computations used in
Theorem~\ref{L:pi:necessity}. All functions in a bracket are global BFN
classes before localization. Localization is used to verify identities
between such functions. In particular no summand with a root denominator
is evaluated on the full diagonal.

\subsection{Opposite elementary minuscule classes}

Fix a loopless vertex $i$, set $v=\beta_i$, and abbreviate
$w_k=w_{i,k}$, $\tau_k=\tau_{i,k}$, and $Q=Q_i$. Keep the indices on
the other support polynomials. In the classical pure-torus localization
put
\begin{align}
 a_k&=\frac{\displaystyle\prod_{h:i\to j}\prod_{b=1}^{\beta_j}
                              (w_{j,b}-w_k)}
                  {\displaystyle\prod_{l\ne k}(w_k-w_l)},
 \label{L:pi:current-a}\\
 b_k&=\frac{\displaystyle\prod_{h:j\to i}\prod_{b=1}^{\beta_j}
                              (w_k-w_{j,b})}
                  {\displaystyle\prod_{l\ne k}(w_l-w_k)}.
 \label{L:pi:current-b}
\end{align}
Each arrow is counted separately. The numerators are the matter Euler
factors for the positive and negative coweights, and the denominators
are the corresponding tangent Euler factors. The two minuscule formulas
of \cite[Appendix A, formulas (A.3), (A.5), and Proposition A.2]{BFNQ},
at $\hbar=0$ and zero framing, give
\begin{equation}\label{L:pi:current-localization}
 E_{i,r}=\sum_{k=1}^v w_k^ra_k\tau_k,
 \qquad F_{i,s}=\sum_{k=1}^v w_k^sb_k\tau_k^{-1}.
\end{equation}
These are images of the classes \eqref{L:pi:EF-def}. The insertion at a
fixed point is $w_k^r$ or $w_k^s$. The quantum negative insertion
$(w_k-\hbar)^s$ has the displayed classical limit. The classical
localization is injective independently of any quantum localization
that might invert $\hbar$.

Write $P=P_i=\prod_{j\ne i}Q_j^{m_{ij}}$. Then
\begin{equation}\label{L:pi:current-A}
 a_kb_k=\varepsilon_i A_k,\qquad
 A_k=\frac{P(w_k)}{Q'(w_k)^2},\qquad
 \varepsilon_i=(-1)^{v-1+\sum_{h:i\to j}\beta_j}.
\end{equation}

\begin{proposition}[Opposite-current coefficient identity]\label{L:statement:A.1}
\label{L:pi:current}
For a loopless vertex $i$ and $r,s\ge0$ there is a global identity
\begin{equation}\label{L:pi:current-final}
 \{E_{i,r},F_{i,s}\}
       =-\varepsilon_i\bigl[z^{-(r+s+1)}\bigr]\frac{P_i(z)}{Q_i(z)^2}.
\end{equation}
The coefficient on the right is a global polynomial support function.
\end{proposition}
\begin{proof}
Let $\partial_k=\partial/\partial w_k$, holding all other supports
fixed. The pure-torus brackets imply
$\{\tau_k,f\}=-(\partial_kf)\tau_k$ and
$\{f,\tau_l^{-1}\}=-(\partial_lf)\tau_l^{-1}$ for rational support
functions $f$. Thus the summand of the bracket with indices $(k,l)$ is
\begin{equation}\label{L:pi:current-summand}
 -\left(w_k^ra_k\partial_k(w_l^sb_l)
              +w_l^sb_l\partial_l(w_k^ra_k)\right)\tau_k\tau_l^{-1}.
\end{equation}
For $k\ne l$ the numerators of \eqref{L:pi:current-a}--\eqref{L:pi:current-b}
do not depend on the other same-colour variable, since $i$ has no loops.
Differentiation gives
\[
 \partial_k b_l=\frac{b_l}{w_l-w_k},\qquad
 \partial_l a_k=\frac{a_k}{w_k-w_l}.
\]
Every distinct-index term in \eqref{L:pi:current-summand} therefore
vanishes individually. The equal-index term is
$-\partial_k(w_k^{r+s}a_kb_k)$, so the localized bracket equals
\begin{equation}\label{L:pi:current-derivative}
 -\varepsilon_i\sum_k\partial_k(w_k^{r+s}A_k).
\end{equation}

At distinct roots the partial-fraction expansion is
\[
 \frac{P(z)}{Q(z)^2}=H_{\rm pol}(z)+
       \sum_k\left(\frac{A_k}{(z-w_k)^2}+\frac{B_k}{z-w_k}\right),
\]
where
\[
 B_k=\frac{P'(w_k)}{Q'(w_k)^2}
        -2\frac{P(w_k)}{Q'(w_k)^2}\sum_{l\ne k}\frac1{w_k-w_l}
     =\partial_k A_k.
\]
For the first equality, differentiate
$P(z)/\prod_{l\ne k}(z-w_l)^2$ at $z=w_k$. For the second, remember that
$Q$ varies with $w_k$ and use $Q'(w_k)=\prod_{l\ne k}(w_k-w_l)$.
$P$ is independent of the same-colour roots. For $d\ge0$, the negative
Laurent coefficient at infinity is consequently
\[
 [z^{-d-1}]\frac{P(z)}{Q(z)^2}
    =\sum_k\left(dw_k^{d-1}A_k+w_k^dB_k\right)
    =\sum_k\partial_k(w_k^dA_k),
\]
with the term involving $d$ omitted at $d=0$. Taking $d=r+s$ proves
\eqref{L:pi:current-final} in the localization.

Both sides are global. For the right side, write
$Q(z)=z^v(1+q_1z^{-1}+\cdots+q_vz^{-v})$. The inverse square of the
parenthesized series has polynomial coefficients in the $q_j$, since
its constant coefficient is one. Every fixed negative Laurent
coefficient of $P/Q^2$ is therefore polynomial in the coefficients of
$P,Q$. Classical injectivity proves the identity in $A_\beta$ itself,
including on every collision locus.
\end{proof}

Equivalently, if $E_i(z)=\sum_{r\ge0}E_{i,r}z^{-r-1}$ and
$F_i(w)=\sum_{s\ge0}F_{i,s}w^{-s-1}$, then
\[
 \{E_i(z),F_i(w)\}
  =\varepsilon_i\left[\frac{H_i(z)-H_i(w)}{z-w}\right]_{--},
\]
where the projection retains strictly negative powers of both variables.
The coefficient formulation avoids any ambiguity about polynomial parts.

\subsection{The loopless single-vertex case}

\begin{proposition}\label{L:statement:A.2}\label{L:pi:single-loopless}
For one loopless active vertex, a punctual ambient leaf exists only at
rank one. At rank one it is the entire cylinder $\A^1\times\Gm$.
\end{proposition}
\begin{proof}
For $G=\GL_1$, $N=0$, the pure-torus algebra is
$\C[w,\tau,\tau^{-1}]$, with $\{w,\tau\}=\tau$, proving the assertion.
Let $n\ge2$ and suppose a punctual leaf $L$ exists. Suppress the vertex
index on $E_r,F_s$ and set $c=n^{-1}\sum_k w_k$. Define global centered
functions by finite polynomial combinations
\begin{equation}\label{L:pi:centered-EF}
 \widetilde E_r=\sum_{a=0}^r\binom ra(-c)^{r-a}E_a,
 \qquad
 \widetilde F_s=\sum_{a=0}^s\binom sa(-c)^{s-a}F_a.
\end{equation}
Their localized insertions are $(w_k-c)^r$ and $(w_k-c)^s$. Write
\[
 Q_c(z)=\prod_k(z-(w_k-c))=z^n+q_1z^{n-1}+\cdots+q_n.
\]
The root equation, multiplied by the negative minuscule coefficient
and summed, gives for $m\ge n$
\begin{equation}\label{L:pi:centered-recurrence}
 \widetilde F_m=-\sum_{j=1}^n q_j\widetilde F_{m-j}.
\end{equation}
It is a global identity by injective localization. On $L$, $Q_c(z)=z^n$,
so $\widetilde F_m|_L=0$ for every $m\ge n$.

Fix $x\in L$ and put $c_0=c(x)$, a scalar. Let $E_r^{[c_0]}$ and
$F_s^{[c_0]}$ denote \eqref{L:pi:centered-EF} with $c$ replaced by this
constant. At $x$ their values agree with the centered functions.
Differentiating the powers of the variable shift in the binomial formula gives
\[
 (d\widetilde E_r)_x=(dE_r^{[c_0]})_x
                  -rE_{r-1}^{[c_0]}(x)(dc)_x,
\qquad
 (d\widetilde F_s)_x=(dF_s^{[c_0]})_x
                  -sF_{s-1}^{[c_0]}(x)(dc)_x.
\]
Terms of index $-1$ are omitted when the corresponding exponent
is zero. These equalities are in the cotangent space of the ambient
scheme at $x$ and can be paired with the Poisson bivector even at
a singular ambient point. The determinant identity
gives $\{c,E_r^{[c_0]}\}=E_r^{[c_0]}/n$ and
$\{c,F_s^{[c_0]}\}=-F_s^{[c_0]}/n$. Pairing the preceding differentials
therefore gives at $x$
\begin{equation}\label{L:pi:centered-correction}
 \{\widetilde E_r,\widetilde F_s\}
 =\{E_r^{[c_0]},F_s^{[c_0]}\}
  +\frac{s}{n}E_r^{[c_0]}F_{s-1}^{[c_0]}
  +\frac{r}{n}E_{r-1}^{[c_0]}F_s^{[c_0]}.
\end{equation}
For fixed $c_0$ the shifted formula in Proposition~\ref{L:pi:current}
uses $Q^{[c_0]}(z)=Q(z+c_0)$. This follows from the common
translation of Lemma~\ref{L:pi:translation}, since differences are
unchanged and the two insertions are shifted by the same constant.
Take $r=n-2$ and $s=n+1$. The two corrections involve, respectively,
$F_n^{[c_0]}(x)$ and $F_{n+1}^{[c_0]}(x)$, which vanish by
\eqref{L:pi:centered-recurrence} and equality of values. At $n=2$
the second correction is absent. The constant-centered current identity
has $P=1$ and $Q^{[c_0]}(z)=z^n$ at $x$, while $r+s+1=2n$. Hence
\[
 \{\widetilde E_{n-2},\widetilde F_{n+1}\}(x)
       =-(-1)^{n-1}[z^{-2n}]z^{-2n}=-(-1)^{n-1}\ne0.
\]
This contradicts the identical vanishing of $\widetilde F_{n+1}$ on
the ambient leaf. In particular, replacing variable centering by a
constant shift without \eqref{L:pi:centered-correction} would not justify
this proof.
\end{proof}

\subsection{The complementary coefficient and its constancy}

Let $R_i=\{(i,a):1\le a\le\beta_i\}$ and $R=\bigsqcup_iR_i$.
For a root label $a$ write $i(a)$ for its colour. For $J\subset R$ put
\begin{equation}\label{L:pi:Phi-F}
 \Phi_J=\prod_{\substack{a\in J\\b\in R\setminus J}}
                   (w_a-w_b)^{-C_{i(a),i(b)}},\qquad
 \partial_J=\sum_{a\in J}\frac{\partial}{\partial w_a},\qquad
 F_{C_S,\beta,\gamma}=\sum_{|J\cap R_i|=\gamma_i}\partial_J\Phi_J.
\end{equation}
These are initially rational expressions on distinct ordered supports.
Negative exponents, in particular those from loopless same-colour pairs,
are allowed.

\begin{proposition}\label{L:statement:A.3}\label{L:pi:degree-one}
Assume all proper integral cuts have positive degree and
$d_\beta(\gamma)=1$. Then $F_{C_S,\beta,\gamma}$ is a constant and
\begin{equation}\label{L:pi:complementary-bracket}
 \{M_\gamma(1),M_{\beta-\gamma}(1)\}
          =-\sigma_\gamma F_{C_S,\beta,\gamma}U,
\end{equation}
where
\begin{equation}\label{L:pi:complementary-sign}
 \sigma_\gamma=(-1)^{{\displaystyle
       \sum_i(g_i+1)\gamma_i(\beta_i-\gamma_i)
       +\sum_{\substack{h:i\to j\\i\ne j}}\gamma_i(\beta_j-\gamma_j)}}.
\end{equation}
\end{proposition}
\begin{proof}
Both minuscule classes have $D$-degree one. Their bracket has degree zero
and component weight $\beta$, so Lemma~\ref{L:pi:zero-degree} makes it
$cU$ for a scalar $c$. In particular this scalar is independent of
the supports before we write any rational formula. A homogeneous
rational function of degree zero can depend on ratios of differences,
so its degree by itself would be insufficient.

For a selected subset $J$ use the quotient convention for the
minuscule orbit. Its tangent space has summands from an omitted
line to a selected one of the same colour. A matter weight imposes
one equation on the constant term precisely for a map from a selected
source line to an omitted target line. Thus the minuscule Euler ratio is
\[
 \kappa_J=
 \frac{\displaystyle\prod_{h:i\to j}
       \prod_{a\in J\cap R_i}\prod_{b\in R_j\setminus J}(w_b-w_a)}
      {\displaystyle\prod_i
       \prod_{a\in J\cap R_i}\prod_{b\in R_i\setminus J}(w_a-w_b)}.
\]
The numerator includes loops and each arrow separately. In injective
localization \cite[Appendix A, Proposition A.2]{BFNQ},
\[
 M_\eta(1)=\sum_{|J\cap R_i|=\eta_i}\kappa_J\prod_{a\in J}\tau_a,
 \qquad U=\prod_{a\in R}\tau_a.
\]
Laurent monomials in the $\tau_a$ are independent over $\C(w_a)$.
The monomial of a pair $(J,K)$ in the bracket is the full monomial
exactly when $K=J^c$. Thus only complementary terms contribute to $c$.
This extraction is legitimate even though several noncomplementary
pairs can have the same Laurent monomial. Indeed the exponent vector
of $\tau$ is $\mathbf 1_J+\mathbf 1_K$, and the full monomial has
every entry one. Since every $\kappa_J$ depends on differences,
$\partial_R\kappa_J=0$, and \eqref{L:pi:pure-torus} gives
\[
 \left\{\kappa_J\prod_{a\in J}\tau_a,
              \kappa_{J^c}\prod_{b\in J^c}\tau_b\right\}
       =-\partial_J(\kappa_J\kappa_{J^c})\prod_{a\in R}\tau_a.
\]
In detail the coefficient before combining derivatives is
$\kappa_{J^c}\partial_{J^c}\kappa_J-
 \kappa_J\partial_J\kappa_{J^c}$.
Use $\partial_{J^c}\kappa_J=-\partial_J\kappa_J$ on the first
summand. For a selected and an omitted label of colour $i$, the combined factor
in $\kappa_J\kappa_{J^c}$ is
\[
 \frac{(w_b-w_a)^{g_i}(w_a-w_b)^{g_i}}
      {(w_a-w_b)(w_b-w_a)}
     =(-1)^{g_i+1}(w_a-w_b)^{2g_i-2}.
\]
For a nonloop arrow $i\to j$, comparison with $\Phi_J$ contributes a
minus sign precisely when its source label is selected and its target
label omitted. Counting these pairs proves
$\kappa_J\kappa_{J^c}=\sigma_\gamma\Phi_J$, with a sign depending only
on $\gamma$. Coefficient extraction gives
$c=-\sigma_\gamma\sum_J\partial_J\Phi_J$, proving both constancy and
the global identity. No collision evaluation is involved.
\end{proof}

\subsection{Nonvanishing of the degree-one coefficient}

\begin{theorem}\label{L:statement:A.4}\label{L:pi:coef-positive}
Suppose $S$ is connected, $C_S\beta\le0$ is nonzero, and a proper
integral cut $\gamma$ has degree one. Then
$F_{C_S,\beta,\gamma}$ is a positive integer.
\end{theorem}

We prove a slightly more general induction, needed because deleting a
subquiver can create a positive row at a dimension-one vertex. The
auxiliary condition is
\begin{equation}\label{L:pi:aux-row}
 (C_S\beta)_i\le0\quad\text{whenever }\beta_i>1.
\end{equation}
We always retain a connected graph with positive dimension vector and a specified proper degree-one cut.

\begin{lemma}\label{L:statement:A.5}\label{L:pi:aux-positive}
For a connected support satisfying \eqref{L:pi:aux-row} all integral cuts are nonnegative. If a
dimension-one vertex exists, all proper nonzero cuts are positive.
They are also positive if a degree-one cut exists and there is no
dimension-one vertex.
\end{lemma}
\begin{proof}
In \eqref{L:pi:square-identity}, a potentially negative first-sum term
can occur only at $\beta_i=1$, where its factor
$\eta_i(\beta_i-\eta_i)$ is zero. Thus all contributions are
nonnegative. Equality forces all ratios $\eta_i/\beta_i$ to be a
common $t$. A dimension-one vertex makes $t$ integral, so only the
empty and full cuts occur. Without such a vertex, the auxiliary
condition is $C_S\beta\le0$. It cannot be zero when a degree-one cut
exists, since then $d_\beta(\gamma)=\gamma^tC_S\gamma$ would be even.
A strictly negative row forces $t(1-t)=0$ in the square identity.
\end{proof}

Proposition~\ref{L:pi:degree-one} now proves constancy for every auxiliary
problem. Its proof requires neither a leaf nor the row-inequality
conclusion, so it may be applied afresh after each deletion.

\paragraph{Complementation and aligned deletion.}
For a degree-one cut,
\begin{equation}\label{L:pi:complement-symmetry}
 F_{C_S,\beta,\beta-\gamma}=F_{C_S,\beta,\gamma}.
\end{equation}
Indeed $\Phi_{J^c}=(-1)^{d_\beta(\gamma)}\Phi_J=-\Phi_J$, also for
negative integral exponents, and
$(\partial_J+\partial_{J^c})\Phi_J=0$.

Suppose $S=S_1\sqcup S_2$ has connected induced subgraphs, joined only
by a simple edge $j-k$, $j\in S_1$, $k\in S_2$, with $\beta_j=1$.
If the cut on $S_2$ is trivial and agrees with the choice at $j$, then
\begin{equation}\label{L:pi:aligned-deletion}
 F_{C_S,\beta,\gamma}
     =F_{C_{S_1},\beta_{S_1},\gamma_{S_1}}.
\end{equation}
For each choice on $S_1$ there is exactly one on $S_2$. No internal
factor of $S_2$ or bridge factor crosses the cut, so $\Phi_J$ is exactly
the product on $S_1$ and its derivatives in the other variables vanish.
The cut degree is unchanged. The only altered row on $S_1$ is at its
unrestricted dimension-one endpoint, so \eqref{L:pi:aux-row} survives.

These operations remove positive rows. If $|S|>1$ and
$(C_S\beta)_i>0$, then $\beta_i=1$ by \eqref{L:pi:aux-row}. It is a
loopless vertex and
$0<2-\sum_{j\ne i}m_{ij}\beta_j$. Connectedness makes the sum a
positive integer, hence one. Thus $i$ is a leaf joined by a simple
edge to a vertex $j$ of dimension one. If $\gamma_i=\gamma_j$,
aligned deletion removes $i$ and retains a proper degree-one cut. If
they differ, the bridge contributes one and the remaining cut has
degree zero. Lemma~\ref{L:pi:aux-positive} on the remaining graph, which
still contains the dimension-one vertex $j$, makes that cut trivial.
There is a single selected subset and its sole crossing factor is
$w_a-w_b$, with $a$ selected. Its selected derivative is one, so
\begin{equation}\label{L:pi:positive-row-terminal}
 F_{C_S,\beta,\gamma}=1.
\end{equation}

\begin{lemma}[The required Crawley--Boevey specialization]\label{L:statement:A.6}
\label{L:pi:cb-bridge}
Suppose $S$ is connected, $\beta_i>0$ on $S$, $C_S\beta\le0$ is
nonzero, and a proper cut has degree one. Then $S=S_1\sqcup S_2$ with
connected induced subgraphs joined by exactly one simple edge $j-k$,
and one of the following two conditions holds.
\begin{enumerate}
\item $j\in S_1$, $k\in S_2$, and $\beta_j=\beta_k=1$.
\item $j\in S_1$, $k\in S_2$, $\beta_j=1$, and
      $\beta_{S_2}=n\delta$ with $n\ge2$, $\delta$ positive primitive,
      $C_{S_2}\delta=0$, and $\delta_k=1$.
\end{enumerate}
\end{lemma}
\begin{proof}
By the definition in \cite[Section~7]{CBmoment},
connectedness and $C_S\beta\le0$ put $\beta$ in the fundamental
region $F_0$. The criterion in \cite[Corollary~5.7]{CBmoment} tests
membership in $\Sigma_0$, the dimension vectors of simple modules
over the undeformed preprojective algebra, by the inequalities
\[
 (\eta,\beta-\eta)\le -2\qquad(0<\eta<\beta),
 \qquad (v,w)=v^tC_Sw .
\]
All integral subdegrees are tested at parameter zero. In particular
we need no assertion that $\gamma$ or $\beta-\gamma$ is a root.
Our cut has $(\gamma,\beta-\gamma)=-1$, giving
$\beta\in F_0\setminus\Sigma_0$. Apply
\cite[Theorem~8.1]{CBmoment} at deformation parameter zero.
Admissible reflections require a nonzero parameter at the reflecting
vertex by \cite[Section~2]{CBmoment}, so none occur here and the present vector
and support are unchanged. The null alternative would force
$C_S\beta=0$, which is excluded. The two bridge alternatives are
cases (II) and (III) there. In either case, if either induced
subgraph were disconnected, a component missing the sole bridge
endpoint would be disconnected from the whole graph. Both induced
subgraphs are therefore connected. In case (III) the endpoint
on the extended Dynkin side is an extending vertex, giving
$\delta_k=1$. The cited theorem allows loops. It locates a bridge
in the underlying graph, and does not require the specified
$\gamma$ to select one side of that bridge. We analyze the given
cut at that bridge in the induction below.
\end{proof}

\paragraph{A terminal null block.}
Let $S_0$ be connected with $C_{S_0}\delta=0$ and $\delta_k=1$ at a
specified vertex. The null square identity \eqref{L:pi:null-square}
shows that its kernel is $\Q\delta$. For an integral
$0\le\alpha\le\delta$, membership in the kernel forces
$\alpha=t\delta$ with $t=\alpha_k\in\{0,1\}$. Since the form is
even integral,
\begin{equation}\label{L:pi:primitive-null-cut-bound}
 \alpha^tC_{S_0}\alpha\ge2
       \quad\text{if }0\le\alpha\le\delta,
                   \quad\alpha\notin\{0,\delta\}.
\end{equation}

\begin{lemma}\label{L:statement:A.7}\label{L:pi:null-terminal}
Attach a dimension-one external vertex to $k$ by a single simple edge.
Give $S_0$ dimension $n\delta$, select exactly $\delta$ there and
nothing at the external vertex. The sum $F$ for this cut is $n$ for
every $n\ge1$.
\end{lemma}
\begin{proof}
Let $z$ be the external variable. Its diagonal matrix entry does not
occur in a cut factor, so choose it to be two. The internal cut degree
is zero and the bridge contributes $\delta_k=1$. For $n=1$ the sole
crossing factor is the $k$-variable minus $z$, with derivative one.

For $n\ge2$, the negative of the full matrix times the full dimension
vector is one at $k$, zero at other vertices of $S_0$, and $n-2$ at
the external vertex. Lemma~\ref{L:pi:aux-positive} and
Proposition~\ref{L:pi:degree-one} prove that the rational sum is constant.
Separate the particles into $n$ blocks, each containing $\delta_i$
particles of colour $i$, and specialize
\begin{equation}\label{L:pi:null-terminal-limit}
 w_{i,a,l}=Tt_a+v_{i,a,l},\qquad
 1\le a\le n,\quad1\le l\le\delta_i,\qquad T\longrightarrow\infty.
\end{equation}
The $t_a$ are distinct and nonzero. The fixed offsets are generic so
that all within-block denominators are nonzero. Keep $z$ fixed.

For a selected subset $J$, let $\alpha^{(a)}$ be its coloured counts in
block $a$, so $\sum_a\alpha^{(a)}=\delta$. The total internal cut
degree on $S_0$ is zero. The within-block degree in block $a$ is
$\alpha^{(a)t}C_{S_0}\alpha^{(a)}$, so the exponent of $T$ in all
between-block factors is
$-\sum_a\alpha^{(a)t}C_{S_0}\alpha^{(a)}$. Unless $J$ is one complete
block, at least two nonzero $\alpha^{(a)}$ are proper, and
\eqref{L:pi:primitive-null-cut-bound} makes this exponent at most $-4$.
The unique bridge factor is of order $T$, hence $\Phi_J=O(T^{-3})$.
Take the derivative in the independent $w$ variables before
specializing \eqref{L:pi:null-terminal-limit}. Explicitly,
\[
 \frac{\partial_J\Phi_J}{\Phi_J}
   =\sum_{a\in J,\ b\in R\setminus J}
     \frac{-C_{i(a),i(b)}}{w_a-w_b},
\]
where the external label is included among the omitted ones. This
is a finite sum of fixed integer multiples of reciprocal differences. Within-block differences are
fixed nonzero numbers and all other relevant differences have order
$T$, so this logarithmic derivative is bounded. Consequently
$\partial_J\Phi_J\to0$.

If $J$ is complete block $a$, write
$\Phi_J=(w_{k,a,1}-z)H_J$. For every other block $b$, its internal
crossing differences have leading term $T(t_a-t_b)$ and total exponent
$-\delta^tC_{S_0}\delta=0$. Thus $H_J\to1$. For the derivative, the
leading reciprocal-difference coefficient cancels separately for
each $b$, since
$[T(t_a-t_b)+v_{i,a,l}-v_{j,b,l'}]^{-1}=
 [T(t_a-t_b)]^{-1}+O(T^{-2})$. Hence
\[
 \frac{\partial_JH_J}{H_J}
  =\sum_{b\ne a}\frac{-\delta^tC_{S_0}\delta}{T(t_a-t_b)}
                  +O(T^{-2})=O(T^{-2}).
\]
Since $\partial_J(w_{k,a,1}-z)=1$, it follows that
$\partial_J\Phi_J=H_J+(w_{k,a,1}-z)\partial_JH_J\to1$.
There are exactly $n$ complete blocks. Taking the finite sum and using
its constancy proves $F=n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{L:pi:coef-positive}]
We prove positivity under \eqref{L:pi:aux-row} by induction on $|S|$,
retaining the specified proper degree-one cut. For one vertex the cut
degree $-C_{ii}\gamma_i(\beta_i-\gamma_i)$ is even, so there is no
such case. A positive row either gives the terminal value one in
\eqref{L:pi:positive-row-terminal} or is removed by aligned deletion,
strictly reducing the number of vertices.

We may therefore assume $C_S\beta\le0$. It is nonzero because a null
vector would make every cut degree even. Apply
Lemma~\ref{L:pi:cb-bridge}. In its first case, let $d_1,d_2$ be the two
internal cut degrees. Each restricted vector satisfies
\eqref{L:pi:aux-row} because the only changed row is at a dimension-one bridge
endpoint. Lemma~\ref{L:pi:aux-positive} makes $d_1,d_2\ge0$, with
equality exactly for a trivial cut. The total degree is
\[
 1=d_1+d_2+\gamma_j(1-\gamma_k)+\gamma_k(1-\gamma_j).
\]
If the bridge contributes one, both sides are trivial and oppositely
chosen, and the sole crossing factor gives $F=1$. Otherwise one
internal degree is one and the other zero. The trivial side is aligned
and is removed by \eqref{L:pi:aligned-deletion}. Induction applies.

In the second structural case, write $s=\gamma_j\in\{0,1\}$ and let
$d_1$ be the internal degree on $S_1$. The null square identity on
$S_2$ gives
\begin{equation}\label{L:pi:second-bridge-degree}
 1=d_1+\gamma_{S_2}^tC_{S_2}\gamma_{S_2}
                 +s(n-\gamma_k)+(1-s)\gamma_k.
\end{equation}
The restriction to $S_1$ satisfies \eqref{L:pi:aux-row} because only
the row at $j$ has changed and $\beta_j=1$. Its internal degree is
nonnegative by Lemma~\ref{L:pi:aux-positive}, with equality precisely
for a trivial cut. The other terms are also nonnegative. The
quadratic term is even, so it is zero.
The kernel calculation gives $\gamma_{S_2}=r\delta$ with
$r=\gamma_k\in\{0,\ldots,n\}$. If $d_1=1$, the bridge contribution
is zero, forcing $r=0$ for $s=0$ and $r=n$ for $s=1$. The null side
is trivial and aligned, so delete it and use induction. If $d_1=0$,
the cut on $S_1$ is trivial and the bridge contribution is one. Either
$(s,r)=(0,1)$ or $(1,n-1)$. Complementation
\eqref{L:pi:complement-symmetry} reduces the latter to the former.
No particle on $S_1$ is then selected, and its only variable occurring
in a crossing factor is the variable at $j$. The sum is exactly that
of Lemma~\ref{L:pi:null-terminal}, hence equals $n>0$.

Every nonterminal operation reduces $|S|$, and every terminal value
is either one or a positive integer $n$. This proves the theorem and
the nonzero coefficient used in Theorem~\ref{L:pi:necessity}.
\end{proof}

\begin{example}[A sign check]\label{L:statement:A.8}\label{L:pi:current-sign-example}
For one arrow $1\to2$, no loops, and $\beta=(1,1)$, write
$a=w_{1,1}$ and $b=w_{2,1}$. At vertex one,
\[
 E_{1,0}=(b-a)\tau_{1,1},\quad F_{1,0}=\tau_{1,1}^{-1},\quad
 H_1(z)=\frac{z-b}{(z-a)^2},\quad\varepsilon_1=-1.
\]
Thus $\{E_{1,0},F_{1,0}\}=1$, agreeing with
\eqref{L:pi:current-final}. On a hypothetical punctual leaf $a-b=0$,
while $\{a-b,E_{1,0}\}=E_{1,0}$ forces $E_{1,0}$ to vanish there.
Its bracket with the global $F_{1,0}$ gives the contradiction. No
claim that $F_{1,0}$ vanishes on the leaf is needed.
\end{example}
\clearpage\endgroup
\begingroup
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\A}{\mathbb A}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\cO}{\mathcal O}
\newcommand{\cR}{\mathcal R}
\newcommand{\cH}{\mathcal H}
\newcommand{\cI}{\mathcal I}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cL}{\mathcal L}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Proj}{\operatorname{Proj}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\sm}{\mathrm{sm}}
\newcommand{\topl}{\mathrm{top}}
\newcommand{\IC}{\operatorname{IC}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\pt}{\mathrm{pt}}
\newcommand{\etale}{\'{e}tale}
\newcommand{\der}{\operatorname{Der}}
\newcommand{\Fitt}{\operatorname{Fitt}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\mat}{\mathrm{mat}}
\newcommand{\allp}{\mathrm{all}}
\newcommand{\toprank}{\mathrm{top}}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cP}{\mathcal P}
\newcommand{\cS}{\mathcal S}
\newcommand{\cF}{\mathcal F}
\newcommand{\cV}{\mathcal V}
\newcommand{\cA}{\mathcal A}
\newcommand{\cK}{\mathcal K}
\newcommand{\cM}{\mathcal M}
\newcommand{\cT}{\mathcal T}
\startchapter{S}{Intrinsic sources and the closure order}{Intrinsic sources and the closure order}
For two particles, knowing whether their positions agree need not
tell us whether their leaf has changed. In
Example~\ref{L:statement:7.8} the phases can still distinguish them.
To follow the phases through a collision, we give each particle type
its own colour and pull back the original local line. The resulting
space maps finitely to the leaf closure. We determine separately
which collisions lie over the given leaf and which produce smaller
leaves. This proves the comparison in \eqref{L:main:leaf_comparison}
and the closure criterion in Theorem~\ref{L:order:main}.

\section{The local line and the standard intrinsic source}\label{L:section:8}
\label{L:src:section}

Theorem~\ref{L:loc:ambient-leaves} constructs~$L_{\mathfrak p}$ in
the ordinary chart of~$\mathbb P_{\mathrm{loc}}(V^\alpha)$ over~$\C$.
We now use a levelled version of the local projective construction
with the particle types of~$\mathfrak p$ as colours. The original line, together with
its multiplication on disjoint divisors, determines their pairings.
For a particle of degree~$r\delta$ on a primitive null ray, we take
$r$ layers of selections over the same divisor. Thus one moving
position contributes a single Veronese curve of degree~$r$.

We keep the original symmetric matrix~$C$, writing~$\ell_i$ for the number of loops at an original vertex~$i$, so~$C_{ii}=2-2\ell_i$. The comparison will use Corollary~\ref{L:pi:fiber-bound} for the ambient closure and will impose no normality assumption on the source.

\subsection{The datum attached to an unmarked particle partition}\label{L:src:partsec}

Let $\mathfrak p$ be an unmarked partition of $\alpha$ into bubble degrees.
Index its distinct degrees by $j\in J$, and write
\begin{equation}
 \mathfrak p=\{\beta_j^{\,d_j}:j\in J\},\qquad
 \beta_j=r_j\lambda_j,\qquad m=\sum_{j\in J}d_j.
 \label{L:src:particle-data}
\end{equation}
The convention in this expression is important.  If $\beta_j$ lies on a
primitive null ray, $\lambda_j$ is the primitive null vector and $r_j$ is
its positive integral multiplicity.  In every other case $r_j=1$ and
$\lambda_j=\beta_j$.  Thus $\lambda_j$ is not asserted to be primitive
in the non-null case.  Set
\begin{equation}
 q_{jk}=\lambda_j^tC\lambda_k,\qquad
 \ell_j=1-\frac{q_{jj}}2,\qquad
 g_{jk}=-q_{jk}\quad(j\ne k).
 \label{L:src:pairing-data}
\end{equation}
These are integers, $\ell_j\geq0$, and $g_{jk}\geq0$.  Indeed, a
non-elementary non-null bubble has $C\lambda_j\leq0$ by the singleton
cuts in Theorem~\ref{L:pi:necessity}. The assertion for two different
elementary colours follows from the sign of the off-diagonal entries of
$C$.  We always have
\begin{equation}
 r_j>1\ \Longrightarrow\ q_{jj}=0\ \Longrightarrow\ \ell_j=1.
 \label{L:src:restricted-adjoints}
\end{equation}
Thus every colour of level greater than one carries exactly one adjoint. We use this restriction in the comparison with bounded Coulomb homology.

For an interacting pair $j,k$, put
\begin{equation}
 h_{jk}=\gcd(r_j,r_k),\qquad
 f_{jk}=\frac{r_j}{h_{jk}},\qquad
 f_{kj}=\frac{r_k}{h_{jk}},\qquad
 \nu_{jk}=h_{jk}g_{jk}.
 \label{L:src:valued-data}
\end{equation}
The loopless valued matrix has off-diagonal entries
$-r_jg_{jk}$ and $-r_kg_{jk}$ at this pair.  Its reduced edge integers
are $f_{jk},f_{kj}$ and its edge multiplicity is $\nu_{jk}$.
The $r_j$ levels over $j$ and the $r_k$ levels over $k$ are divided into
$h_{jk}$ consecutive matching blocks of sizes $f_{jk}$ and $f_{kj}$.
Each matching block is a complete bipartite graph with edge multiplicity
$\nu_{jk}$.  There are no matching edges between two levels of the same
current colour.  Each individual level over $j$ carries $\ell_j$ ordinary
self-discriminants.

\subsection{Pulling back the original local line}\label{L:exp:line}
Let $H_I$ denote the disjoint union of all the coloured divisor spaces.
Write $\Delta_{ii}$ for the reduced repeated-root divisor and
$\Delta_{ik}$ for the common-root divisor. The original datum is
\[
 \cL_\kappa=\cO\Big(-\sum_{i\le k}\kappa_{ik}\Delta_{ik}\Big),
 \qquad \kappa_{ii}=C_{ii}/2,\quad \kappa_{ik}=C_{ik}\ (i<k),
\]
together with its multiplication isomorphisms for disjoint divisors.
On $H_J$ pull back this entire datum along
\[
 \Exp(F)_i=\sum_j\lambda_{j,i} F_j,\qquad
 \cL_{\mathfrak p}=\Exp^*\cL_\kappa .
\]
For the full divisor $D\in H=H_J^{\mathbf d}=\prod_j\Sym^{d_j}\A^1$ put
$g(D)=\Exp((r_jD_j)_j)$. The two maps have different domains.
Write $\cL_j(E)=\cL_\kappa(\lambda_j E)$ and define
\[
 \cB_{jk}(E,F)=
 \cL_\kappa(\lambda_j E+\lambda_k F)
       \otimes\cL_j(E)^{-1}\otimes\cL_k(F)^{-1}.
\]
This quotient line has a specified trivialization wherever $E,F$
are disjoint. Its order in the divisor convention for $\cL_\kappa$
is computed by first cancelling all factors internal to one
of the two blocks. The same-colour discriminant has multiplicity
two on ordered roots, so the exponent for two moving points is
\[
 \sum_i C_{ii}\lambda_{j,i}\lambda_{k,i}
 +\sum_{i<i'}C_{ii'}
    (\lambda_{j,i}\lambda_{k,i'}+\lambda_{j,i'}\lambda_{k,i})
 =q_{jk}.
\]
For arbitrary $E,F$ this gives the frame $\Res(E,F)^{q_{jk}}$
up to a constant. In particular the quotient with its trivialization
is multiplicative in each variable. Direct substitution of repeated
roots into an equation for a discriminant may give the zero polynomial
although the pullback of the line is invertible. The induced matrix is
$(C_{\mathfrak p})_{jk}=r_jq_{jk}$, including the diagonal by
\eqref{L:src:restricted-adjoints}. The numbers $1/r_j$ symmetrize it.
Set $\mathbf d=(d_j)_j$. Write $U\subset H$ for the open set of pairwise distinct particle
supports. Even over $U$ the divisor $g(D)$ can have a multiple root at
every position. In the empty partition all the spaces are points
and the deletion is empty.

A layer means an auxiliary vertex $(j,l)$ with $1\le l\le r_j$.
Keep the full divisor $D_j$ common to these vertices. Form
\[
 \widetilde A=\{(D,(F_{j,l})):F_{j,l}\subseteq D_j\}
 \xrightarrow{\rho} A
 \xrightarrow{q} H,\qquad
 \rho(D,(F_{j,l}))=(D,F),\quad F_j=\sum_l F_{j,l}.
\]
Here $A$ is the \emph{scheme-theoretic image} and $q$ forgets $F$.
Write $p:A\to H_J$ for the selected divisor map, $\widetilde p$ for
the layered selection map, and $b$ for addition within each colour.
Thus $p\rho=b\widetilde p$.

\begin{definition}\label{L:statement:8.1}\label{L:def:rules}
The all-pairs prescription on auxiliary vertices is given by
\[
 \widetilde{\cL}_{\allp}=b^*\cL_{\mathfrak p}
 \simeq\bigotimes_{j,l}\cL_j(F_{j,l})
       \otimes\bigotimes_{j<k}\cB_{jk}(F_j,F_k).
\]
For the matching prescription retain the single-colour factors.
For each pair $j,k$ let $h=\gcd(r_j,r_k)$, divide the two ordered
layer sets into $h$ consecutive blocks of lengths $r_j/h,r_k/h$,
and let $E_b,G_b$ be the sums selected in block $b$ on the two sides.
Replace the factor $\cB_{jk}(F_j,F_k)$ by
\[
                 \bigotimes_{b=1}^{h}\cB_{jk}(E_b,G_b)^{\otimes h}.
\]
The resulting line is $\widetilde{\cL}_{\mat}$.
\end{definition}

In the auxiliary quiver every cross pair receives $g_{jk}$ edges in
the first rule. The second rule keeps the pairs with equal block
index and gives each $h g_{jk}$ edges. Different layers within a
single colour need no cross factor because their pairing is zero.
The original line supplies the factors in both rules. Matching is
the additional symmetrizer prescription.

\subsection{Addition, contraction, and finite duality}

In monic polynomial coordinates an ordinary selection is
$F_{j,l}G_{j,l}=D_j$. Take one copy per auxiliary vertex, using
the same monic $D_j$ on every layer of colour $j$. Thus the scheme
$\widetilde A$ above is their fibre product over $H$. Its map
$\rho$ is multiplication of all the $F_{j,l}$ at fixed $j$.
The coordinate ring of $A$ is the subalgebra generated over the
base by the coefficients of these products. This specific image
scheme is important at a multiple root. A choice of lifts is neither
an extra coordinate of $A$ nor a regular operation on $A$.

Throughout, the oriented self factor of a monic polynomial is
$\Disc(F)=\Res(F,F')=(-1)^{\deg F(\deg F-1)/2}\Disc_{\rm std}(F)$,
with empty products equal to one. An ideal is independent of this
constant sign. Its chosen frame in the residue calculation is sensitive to it.

\paragraph{The two contractions.}
Fix single-point frames, and use locality to view each line in its
rational product frame. For either choice put
\begin{align}
 \widetilde{\cJ}&=
   \Big(\prod_{j,l}(\Disc(F_{j,l}))\Big)
              \otimes(\widetilde p^*\widetilde{\cL})^{-1},
 &\cJ&=\{\xi\in\cO_A:\rho^*\xi\in\widetilde{\cJ}\},\label{L:eq:ideals}\\
 I&=(q_*\cJ)^\vee
   =q_*\mathcal Hom_A(\cJ,\omega_{A/H}),
 &\omega_{A/H}&\ \longleftrightarrow\
             \Hom_{\cO_H}(q_*\cO_A,\cO_H).\label{L:eq:dual}
\end{align}
Our discriminant is $\Res(F,F')$ in the directed frame. Thus the all-pairs
generator upstairs is
\[
 H_{\allp}=\prod_{j,l}\Disc(F_{j,l})^{\ell_j}
               \prod_{j<k}\Res(F_j,F_k)^{g_{jk}}.
\]
For matching the last product is changed according to
Definition \ref{L:def:rules}. Contraction is performed on the entire
ideal. This retains the original quiver in the finite correspondence.
The equality in \eqref{L:eq:dual} sends a functional $\varphi$ to
$\xi\mapsto [a\mapsto\varphi(a\xi)]$. Its inverse evaluates at $1$.

In $\operatorname{Proj}_H\Sym I$, take the schematic closure
of the separated Segre family whose one-particle factors have
coordinates $[1:u:\cdots:u^{r_j}]$ on the empty chart. Denote the
resulting levelled models by $Z_{\mat}$ and $Z_{\allp}$
for the matching and all-pairs prescriptions, respectively. The ordinary open in each inverts the
empty and full sections. For the ambient construction use the same
formulas with one layer per original colour and $\rho$ the identity on
the ordinary selection correspondence. This defines the three terms
of the section map
\begin{equation}\label{L:eq:sections}
                 g^*I_\kappa^\alpha
                 \xrightarrow{e^*} I_{\allp}
                 \xrightarrow{f^*} I_{\mat}.
\end{equation}

For the matching prescription write $I_{\mat}=\cI$ and
$Z_{\mat}^\circ=\widetilde Z_{\mathfrak p}^\circ$. We use
$X_\kappa^\alpha(\mathfrak p)$ for the projective closure
in \eqref{L:loc:projective-closure} and
$Z_\kappa^\alpha(\mathfrak p)$ for its positive chart.
The intermediate space $Z_{\allp}$ is defined entirely by the
pulled-back line and finite duality. Section~\ref{L:exp:section}
constructs the two arrows in \eqref{L:eq:sections}.

On the auxiliary selected-divisor space use the effective ideal of the
standard matching line.  Its pullback to $\widetilde A$ is generated, in
coherent signed resultant frames, by
\begin{equation}
 \prod_{j,l}\Disc(F_{j,l})^{\ell_j}
 \prod_{\{j,k\}}\prod_{b=0}^{h_{jk}-1}
 \prod_{\substack{l\in B_b^j\,;\ l'\in B_b^k}}
       \Res(F_{j,l},F_{k,l'})^{\nu_{jk}}.
 \label{L:src:auxiliary-ideal}
\end{equation}
Here $B_b^j,B_b^k$ are the matching blocks, and each unordered interacting
pair is written once with a fixed orientation for its resultant. For an
arrow $k\to j$ take the factor with head $j$ first, as in
\eqref{L:src:global-adjoint-resultant}. Reversing a factor changes a
generator by the constant sign prescribed by its two degrees.
Denote this ideal by $\widetilde{\cJ}$.  Define
\begin{equation}
 \cJ=\ker\bigl(\cO_A\longrightarrow
          \rho_*(\cO_{\widetilde A}/\widetilde{\cJ})\bigr),
 \qquad
 \cI=q_*\Hom_A(\cJ,\omega_{A/H}).
 \label{L:src:contraction-dual}
\end{equation}
The contraction is performed before taking the finite dual.  In particular,
\eqref{L:src:auxiliary-ideal} is not pulled back along a supposed map from
$A$ to the auxiliary selected-divisor space.

\begin{definition}[The actual standard source]\label{L:statement:8.2}
\label{L:src:construction}
Over the locus of distinct particle supports, take the Segre product of the
one-particle Veronese curves of degrees $r_j$.  Its scheme-theoretic closure
in $\mathbf P(\cI^\vee)$ is the standard projective source.  Write
$s_{\varnothing}$ and $s_{\mathrm{full}}$ for the empty and full homogeneous
sections.  The ordinary intrinsic source is the open subscheme
\begin{equation}
 \widetilde Z_{\mathfrak p}^{\circ}
   =D_+(s_{\varnothing})\cap D_+(s_{\mathrm{full}}).
 \label{L:src:ordinary-chart}
\end{equation}
The expression $\mathbf P(\cI^\vee)$ is meaningful for the coherent sheaf
in \eqref{L:src:contraction-dual}. Its local freeness is a conclusion of
Theorem~\ref{L:src:adjoint-comparison} below.
\end{definition}

On an affine chart $H=\Spec B$, $A=\Spec R$, finite duality means precisely
\begin{equation}
 \omega_{R/B}=\Hom_B(R,B),\qquad
 \Hom_R(J,\omega_{R/B})\simeq\Hom_B(J,B).
 \label{L:src:finite-dual-convention}
\end{equation}
The map sends $\Phi$ to $j\mapsto\Phi(j)(1)$ and its inverse sends $g$ to
$j\mapsto[r\mapsto g(rj)]$.  Thus neither invertibility of $J$ nor a
Gorenstein property of the addition image is being assumed.

We give the comparison on this datum directly. The corresponding
loopless construction is also described in \cite{Symm}. Fix a single
ordered colour, width $R$, and total selected length $s$. Put
\[
 X_{n,R,s}=\{L:z^R\C[[z]]^n\subset L\subset\C[[z]]^n,\
                       \dim(\C[[z]]^n/L)=s\}.
\]
This bounded locus is a finite closed union of Iwahori cells. Its
fixed points have charges $(a_i)$ with $0\leq a_i\leq R$ and $\sum a_i=s$.
The even cell filtration gives freeness over the ordered support ring
$B$ and surjectivity of cohomological restriction from the corresponding
affine Grassmannian component (use finite closed cell filtrations and
then their surjective inverse system). Anderson's tautological
generation theorem \cite{Anderson} therefore generates $H_T^*(X_{n,R,s})$
over $B$ by the Chern classes of the actual quotient $\C[[z]]^n/L$, since
the restricted virtual class is this quotient and its classes above
rank $s$ vanish. Under fixed-point restriction its characteristic
polynomial is $\prod_i(z-x_i)^{a_i}$. On the selection side, the
auxiliary factorization rings are finite free over $B$ (ordinary
single-level factorization is the Young-subgroup invariant extension,
followed by flat base change). Their tensor product embeds in its split
generic fibre. The ring of the scheme-theoretic addition image is the
subalgebra generated by the coefficients of the very same polynomials.
Thus both rings have the same embedded image on the labelled charges.
The proper equivariant Kronecker pairing on $X_{n,R,s}$ is perfect. To see this,
filter by the same even cells, pair the single-cell relative terms by
Thom, and dualize the resulting short exact sequences of free modules.
This identifies the finite dual with $H_*^T(X_{n,R,s})$, including its
fixed-point evaluations. Products treat several colours. Finite flatness
of $q$ descends along the finite faithfully flat ordering cover.

For later use, let $a,b$ be selected multiplicities at a pair of current
colours $j,k$.  On an ordered branch the contraction order is
\begin{equation}
 E_{jk}(a,b)=\nu_{jk}
   \max\left\{\sum_{v=1}^{h_{jk}}A_vB_v:
    \sum A_v=a,\ \sum B_v=b,\
    0\leq A_v\leq f_{jk},\ 0\leq B_v\leq f_{kj}\right\}.
 \label{L:src:matching-exponent}
\end{equation}
The maximum is attained by filling both profiles successively from the
first block.  To see this, order one profile decreasingly. Rearrangement
orders the other in the same way, and a linear functional with decreasing
coefficients is maximized by filling the earliest available blocks.
The same prefix choice works simultaneously at every edge incident to
a current colour.  At a same-colour pair, the self-discriminant order is
$2\ell_j\min(a,b)$.

\section{The comparison with bounded Coulomb homology}\label{L:section:9}\label{L:src:bounded-section}

The finite dual of Section~\ref{L:src:section} gives the linear coordinates of the projective source. To identify the entire ring with a Rees algebra, we first prove generation by bounded convolution classes. We then compare the two modules along each collision divisor. At a same-colour collision with one adjoint, the comparison uses the symmetric and antisymmetric lattices of Lemmas~\ref{L:src:null-dvr} and~\ref{L:src:bounded-adjoint}.

\subsection{Bounded homology and the restricted adjoint extension}

Fix an orientation of the valued graph.  For an arrow $k\to j$, use the
common disk with
\[
 z=z_j^{f_{jk}}=z_k^{f_{kj}},\qquad
 \Hom_{\C[[z]]}\bigl(\C[[z_k]]^{d_k},\C[[z_j]]^{d_j}\bigr)^{\oplus\nu_{jk}}.
\]
In addition, at $j$ take $\ell_j$ copies of
$\End_{\C[[z_j]]}(\C[[z_j]]^{d_j})$.  These define the extension conditions
in the original ramified variety of triples, denoted here by $\cR$.
The gauge group is $G=\prod_j\GL_{d_j}$.
For a positive dominant coweight $\mu$, write its components as
$\mu_{j,1}\geq\cdots\geq\mu_{j,d_j}\geq0$, and put
\begin{equation}
 \mathsf F_M=H_*^{G_{\cO}}
   \bigl(\cR^+_{\leq M\mathbf r}\bigr),\qquad
 \operatorname{Rees}(\mathsf F)
       =\bigoplus_{M\geq0}\mathsf F_M t^M.
 \label{L:src:bounded-rees}
\end{equation}
The subscript bounds every $\mu_{j,a}$ by $Mr_j$.

\begin{lemma}[Bounded projectivity and generation]\label{L:statement:9.1}
\label{L:src:bounded-generation}
Each $\mathsf F_M$ is finite projective over $H_G^*(\pt)=\cO(H)$, and
the multiplication map
\[
 \Sym^M_{\cO(H)}(\mathsf F_1)\longrightarrow\mathsf F_M
\]
is surjective.  These assertions hold before making any comparison with
the finite-dual source.
\end{lemma}

\begin{proof}
Choose a finite pole-order and congruence approximation containing the
finitely many coweight strata in a fixed box and the convolution
correspondences under consideration.  Over a $G_{\cO}$ orbit, the ramified
extension condition changes the ambient bundle by a finite-rank quotient.
An added adjoint is an ordinary endomorphism lattice on the corresponding
disk and has the same property.  The quotient is an associated vector
bundle for the stabilizer of the coweight.  The stratum homology is
therefore $B^{W_\mu}$, up to its even Thom shift, where
\[
 B=\C[x_{j,a}:j\in J,\ 1\leq a\leq d_j],\qquad
 W=\prod_j\mathfrak S_{d_j}.
\]
These coefficient modules are finite free over $B^W$.  A filtration by
closed unions of strata has even homology, so its long exact sequences
are short exact sequences.  Their projective quotients split as modules.
This proves finite projectivity of every bounded group.  The same
argument is compatible with enlarging the finite approximation.

For generation, decompose a coweight in the $M\mathbf r$ box into the
dominant clipped layers
\begin{equation}
 \mu^{(l)}_{j,a}
       =\min\{r_j,\max(0,\mu_{j,a}-lr_j)\},\qquad
 \mu=\sum_{l=0}^{M-1}\mu^{(l)}.
 \label{L:src:clipped-layers}
\end{equation}

We compute the dressed highest term on the open orbit of the
sum coweight. Write $Z$ for extension-condition pushforward followed
by inverse Thom in the ambient bundle. It preserves the dominance
filtration since it lies over the identity of the Grassmannian. The
zero-section module action of \cite[Section~2(iv)]{NW} and
\cite[Lemma~5.11]{BFN2} gives a classical algebra map to pure
Grassmannian convolution because acting on its unit gives $Z$, and
associativity identifies $Z(b_1*b_2)$ with $Z(b_1)*Z(b_2)$.
Adding the ordinary endomorphism spaces at each disk gives the same
module diagram. Their extension conditions are independent linear
summands. Indeed, on a finite approximation the ambient bundles, intersections
and excess bundles are direct sums in the matter variables. The zero
sections and Thom classes multiply, and the base convolution diagram
and its unit are unchanged.

On the orbit of $\lambda$, the induced map on the stratum module
multiplies a dressing by the Euler class $e_\lambda$ of the actual
loss quotient. This follows by inverse Thom for the inclusion of the
two orbit bundles. After restriction to the ordered torus, each
nontrivial loss contributes its root character with its given
multiplicity. On the weight-zero diagonal of an adjoint the loss is
zero. Thus $e_\lambda$ is nonzero. The map on this stratum is
injective, since its coefficient ring $B^{W_\lambda}$ is a domain.
By the classical case $N=0$ of
\cite[Proposition~6.2]{BFN2}, the coefficient of the
highest orbit for pure Grassmannian convolution of dominant classes
with dressings is their ordinary product. In particular the highest
coefficient $c$ of a product of our clipped layers with insertions
$b_l\in B^{W_{\mu^{(l)}}}$ satisfies, on the torus,
\[
      c\,e_\mu=\prod_l b_l\,e_{\mu^{(l)}} .
\]
Indeed $Z$ sends lower strata to lower strata, and
$W_\mu\subseteq W_{\mu^{(l)}}$. We use only the classical specialization. In the quantized formula the second dressing is shifted by~$\hbar\lambda$, as explained in~\cite[Erratum~(1) to Proposition~6.2, arXiv version]{BFN2}.

Here is the computation of these Euler classes without a restriction
on either ramification index. On an edge with $r_j=hf$, $r_k=hf'$,
the two elementary endpoint lattices have charges $a,b$. In residue
bases of the two common-disk modules the loss exponent is
\[
 p(a,b)=\sum_{u=0}^{f-1}\sum_{v=0}^{f'-1}
             \big(Q_{f',v}(b)-Q_{f,u}(a)\big)_+,\qquad
 Q_{f,u}(a)=\left\lfloor\frac{a+u}{f}\right\rfloor .
\]
Indeed, in a fixed residue $e$ the initial lattice starts at zero
and the final lattice starts at $\lceil(a-e)/f\rceil$. The substitution
$u=f-1-e$ gives the displayed expression. An entry of $\Hom(L_k,L_j)$
has that difference of valuations, and its negative Laurent modes
are exactly the losses for the extension condition. Denote a clip by
$C_{d,l}(a)=\min(d,(a-ld)_+)$. For $0\leq u<f$ one has
\[
        Q_{f,u}(C_{hf,l}(a))=C_{h,l}(Q_{f,u}(a)).
\]
This follows by splitting at $a=lhf$ and $a=(l+1)hf$ and translating
by the multiple $lhf$ in between. For each fixed pair $(u,v)$ the
two clipped integer heights are ordered in the same way in every
layer, because each clip is nondecreasing. Both endpoint heights
are at most $Mh$ and each is the sum of its $M$ clips. Hence the
sum of the layerwise positive differences is the positive difference
of the endpoint heights. Summing the residues and including all edge
multiplicities gives additivity of every edge loss. The same argument
with one residue gives the adjoint losses. Their actual Euler
characters, with the same orientations, therefore satisfy
$\prod_l e_{\mu^{(l)}}=e_\mu$. Cancelling $e_\mu$ proves
$c=\prod_l b_l$ in the stratum ring before localization.

There is also a geometric check on the multiplicity. Over a highest-orbit
endpoint $L_i\subset A_i=\C[[z_i]]^{d_i}$, after $l$ clipped layers
the intermediate lattice is necessarily
$L_i+z_i^{lr_i}A_i$. It contains this sum by positivity and the
layer bounds, and the colengths agree by the elementary divisors of
$L_i$. These sums form subbundles of constant rank over the open orbit,
so the intermediate chain varies regularly. Under the common-disk
identification $z_i^{lr_i}=z^{lh}$, a section preserving the two
end lattices preserves these intermediate lattices as well. To check the
intersection multiplicity, write $M_l$ for the common-disk Hom lattice of
the $l$th intermediate flag. Diagonalize the endpoint at each vertex.
For a fixed target/source line and residue pair, the exponent of $M_l$
in that matrix coordinate is
\[
 d_l=\min(A,lh)-\min(B,lh),\qquad
 A=\lceil(a-e)/f\rceil,\quad B=\lceil(b-e')/f'\rceil .
\]
The sequence is monotone in $l$ in either ordering of $A,B$. Thus in
each matrix coordinate, and hence on their direct sum, one has
\[
 \begin{aligned}
 (M_0\cap M_l)+(M_l\cap M_{l+1})&=M_l,\\
 (M_0\cap M_l)\cap(M_l\cap M_{l+1})&=M_0\cap M_{l+1}.
 \end{aligned}
\]
Both identities pass to the finite truncation by a common deep lattice.
The first makes the difference map onto the intermediate matter space
surjective, so the diagonal pullback in convolution is transverse. The
second identifies its pushforward with the full endpoint extension
lattice. Ordinary adjoints have the same calculation with $f=f'=1$
on the vertex disk. The flag on this orbit is unique with a regular
inverse as above, so iteration gives multiplicity one, with insertions
restricted to the same endpoint stabilizer.

One must also generate the full dressing ring $B^{W_\mu}$.  At a fixed
vertex the constant blocks of $\mu$ are consecutive.  Every boundary
between two such blocks is a strict descent of at least one clipped
layer.  The elementary symmetric functions of the corresponding prefix
are therefore invariant under that layer's stabilizer.  Dividing two
prefix generating polynomials, both with constant coefficient $1$,
expresses the elementary symmetric functions of each constant block in
the algebra generated by the layer invariant rings.  It follows that
\[
 B^{W_\mu}
   =\bigl\langle B^{W_{\mu^{(0)}}},\ldots,
                  B^{W_{\mu^{(M-1)}}}\bigr\rangle.
\]
Every dressed leading class is thus a sum of products of dressed
degree-one classes. Subtract a lift of this sum of products and proceed
down the finite dominance filtration. For $M=0$ the zero stratum gives
$\mathsf F_0=B^W$. This proves the stated surjectivity.
\end{proof}

We now give the same-colour calculation that is not part of the loopless
comparison.

\begin{lemma}[The null finite-dual lattice]\label{L:statement:9.2}
\label{L:src:null-dvr}
At a generic collision of two occurrences of one colour carrying one
adjoint, let $B_0$ be the ordered support DVR, with parameter $t=x_1-x_2$.
For any width $R\geq1$ and total selected multiplicity $s$, put
\[
 V_s=\operatorname{span}_{\C}
       \{v_1^av_2^{s-a}:0\leq a\leq R,\ 0\leq s-a\leq R\}.
\]
Let $V_s^+$ and $V_s^-$ be its symmetric and antisymmetric parts.
In the physical frame $u_1=tv_1$, $u_2=-tv_2$, the finite-dual lattice
of the actual contracted ideal is exactly
\begin{equation}
 B_0V_s^+\oplus tB_0V_s^-.
 \label{L:src:null-dvr-lattice}
\end{equation}
\end{lemma}

\begin{proof}
Translate $x_2$ to zero and put
$L_0=\max(0,s-R)$, $L_1=\lfloor s/2\rfloor$.
The combined selected polynomial on the branch $(a,s-a)$ is
$(z-t)^az^{s-a}$.  Its coefficients are polynomials in $e=at$ and $t$.
Conversely its first power sum is $e$.  Thus its finite addition algebra is
\begin{equation}
 R_s=B_0[e]\big/
        \prod_{a=\max(0,s-R)}^{\min(R,s)}(e-at).
 \label{L:src:null-selection-algebra}
\end{equation}
A lift with $L$ doubly selected levels has $K=s-2L$ singly selected
levels.  Its algebra is
\[
 B_0[e_1,\ldots,e_K]/(e_b(e_b-t):1\leq b\leq K),
 \qquad e=Lt+\sum_b e_b,
\]
and its self-discriminant ideal is $t^{2L}$.
If $\Delta_tF(e)=F(e+t)-F(e)$, then
\begin{equation}
 F\left(Lt+\sum_b e_b\right)
   =\sum_{A\subset\{1,\ldots,K\}}
      t^{-|A|}\Delta_t^{|A|}F(Lt)\prod_{b\in A}e_b.
 \label{L:src:finite-difference-expansion}
\end{equation}
This identity follows successively from $e_b^2=te_b$.
Consequently the contracted ideal is cut out by integrality under the
functionals
\begin{equation}
 \Lambda_{L,h}=t^{-2L-h}\Delta_t^h\operatorname{ev}_{Lt},
 \qquad L_0\leq L\leq L_1,\quad 0\leq h\leq s-2L.
 \label{L:src:difference-functionals}
\end{equation}

For $L=L_0$, the integer $K=s-2L_0$ is one less than the number of branches
in \eqref{L:src:null-selection-algebra}.  The functionals
$t^{-h}\Delta_t^h\operatorname{ev}_{L_0t}$ are the dual Newton basis of
$R_s$.  Hence the row $L=L_0$ in \eqref{L:src:difference-functionals}
already spans $t^{-2L_0}\Hom_{B_0}(R_s,B_0)$ and contains the original
dual lattice.  Dualizing the finite intersection of lattice conditions
over the DVR now says that $\Hom_{B_0}(J_s,B_0)$ is exactly the span of
\eqref{L:src:difference-functionals}. No additional dual summand is missing.

Under the indicated substitution, the value of $\Lambda_{L,h}$ is, up
to a nonzero sign,
\begin{equation}
 t^{K-h}(v_1v_2)^L v_2^{K-h}(v_1+v_2)^h.
 \label{L:src:difference-polynomial}
\end{equation}
The terms with $h=K$ form a triangular basis of $V_s^+$.
Those with $h=K-1$, after subtracting $t$ times symmetric terms, span
$tV_s^-$.  For every remaining term the phase polynomial lies in $V_s$.
If $K-h>0$, its antisymmetric part is multiplied by $t$.
This proves both inclusions in \eqref{L:src:null-dvr-lattice}.
\end{proof}

\begin{lemma}[Bounded adjoint comparison]\label{L:statement:9.3}
\label{L:src:bounded-adjoint}
For $(G,N)=(\GL_2,\End(\C^2))$, the actual positive bounded Coulomb
module of width $R$ and total charge $s$ identifies with
\begin{equation}
 \bigl(\C[x_1,x_2]\otimes V_s\bigr)^{\mathfrak S_2}
 \label{L:src:bounded-adjoint-invariants}
\end{equation}
under the canonical split identification.  In particular its ordered
pullback at $x_1=x_2$ is \eqref{L:src:null-dvr-lattice}.
\end{lemma}

\begin{proof}
By \cite[Proposition~6.14]{BFN2}, the ordinary Coulomb algebra for one
adjoint is
\[
 \C[x_1,x_2,v_1^{\pm1},v_2^{\pm1}]^{\mathfrak S_2},
\]
with the canonical identification on the split locus.  The bounded
homology injects into this full algebra by the even orbit filtration.
Its localization has only the charges $(a,s-a)$ with both entries in
$[0,R]$, since these are exactly the torus fixed points of its bounded
Grassmannian sector.  It therefore has a genuine inclusion into
\eqref{L:src:bounded-adjoint-invariants}.

Use the homological grading in which $x_i$ has degree $2$ and $v_i$ has
degree $0$.  The split identification is homogeneous because the one-adjoint
Euler factor cancels the Grassmannian root factor.  For a dominant
charge $(a,b)$ the adjoint loss and the orbit dimension are both $a-b$,
so the net shift in the orbit Poincare formula of
\cite[Section~2(iii)]{BFN2} is
\[
 2(a-b)-4\langle\rho,(a,b)\rangle=0.
\]
The dominance subquotients of the bounded module are consequently
$\C[x_1,x_2]^{W_{(a,b)}}$ with their usual polynomial gradings.
Decomposing \eqref{L:src:bounded-adjoint-invariants} by charge orbits gives
exactly the same coefficient modules and gradings.  Both sides have
finite-dimensional graded pieces since the number of charges is finite and
the support variables have positive degree.  The homogeneous inclusion
has equal Hilbert series, and hence is an equality.  This argument proves
preservation of the bounded module. It does not assume that property of
the ordinary-ring isomorphism.

Finally, write the ordered support algebra as its symmetric part plus
$(x_1-x_2)$ times its antisymmetric part.  Pulling its invariant tensor
module back to the ordered DVR gives $B_0V_s^+\oplus tB_0V_s^-$.
\end{proof}

\begin{theorem}[Restricted adjoint extension of the standard comparison]\label{L:statement:9.4}
\label{L:src:adjoint-comparison}
For the data \eqref{L:src:particle-data}--\eqref{L:src:restricted-adjoints},
the sheaf $\cI$ is locally free and the standard projective source is
canonically identified, in fixed resultant frames, with
$\Proj\operatorname{Rees}(\mathsf F)$.  Its empty chart is the positive
Coulomb chart. The coordinate ring of the ordinary open~\eqref{L:src:ordinary-chart} is the ordinary ramified Coulomb algebra with the indicated adjoint summands. This algebra carries a global regular Poisson bracket.
\end{theorem}

\begin{proof}
We first construct a global comparison before localizing.  On the addition
target define
\begin{equation}
 U_{\mathrm{cross}}
    =\prod_{k\to j}\Res(D_j,F_k)^{\nu_{jk}f_{jk}},\qquad
 U_{\mathrm{ad}}
    =U_{\mathrm{cross}}\prod_j\Res(F_j,D_j')^{\ell_j}.
 \label{L:src:global-adjoint-resultant}
\end{equation}

For an arrow $k\to j$, fix a layer $l'$ of $k$. For every matching
layer $l$ of $j$ use the polynomial identity
\[
 \Res(D_j,F_{k,l'})=
 \Res(F_{j,l},F_{k,l'})\Res(G_{j,l},F_{k,l'}).
\]
There are $f_{jk}$ such partners. Multiply over partners and over $l'$,
with edge multiplicity $\nu_{jk}$. The pullback of the corresponding
factor of $U_{\mathrm{cross}}$ is the entire matched edge generator
times a polynomial (up to the fixed orientation sign). This equality
holds in the auxiliary ring before any specialization.

For the self factors, $F_{j,l}G_{j,l}=D_j$ gives the polynomial identity
\begin{equation}
 \Res(F_{j,l},D_j')
    =\Res(F_{j,l},F_{j,l}')\Res(F_{j,l},G_{j,l}).
 \label{L:src:derivative-resultant}
\end{equation}
The first factor is the selected self-discriminant with its fixed sign.
Multiplicativity in $F_j=\prod_lF_{j,l}$ proves $U_{\mathrm{ad}}\in J$.
There is therefore a global injection
\begin{equation}
 m_{U_{\mathrm{ad}}}:\Hom_B(J,B)\longrightarrow\Hom_B(R,B),
 \qquad g\longmapsto[r\mapsto g(U_{\mathrm{ad}}r)].
 \label{L:src:global-dual-map}
\end{equation}
It is injective because it is injective on split branches and its domain
is torsion free over $B$.

The finite addition/cohomology identification and finite Kronecker duality
put the target of \eqref{L:src:global-dual-map} in the bounded affine
Grassmannian homology.  The ordinary adjoint summands also admit the
zero-section pullback with support.  Thus the construction of
\cite[Section~2(iv)]{NW}, with these additional summands, gives the
other global injection
\[
 z^*:\mathsf F_1\otimes_{B^W}B
           \longrightarrow\bigoplus_{\mathbf s}H_*^T(X_{\mathbf s})
           \simeq\Hom_B(R,B).
\]
Here $X_{\mathbf s}=\prod_jX_{d_j,r_j,s_j}$ is the product of the
bounded Grassmannian sectors defined above.
At a finite approximation this is the extension-condition pushforward
followed by the inverse Thom map.  Its generic Euler coefficients are
nonzero. Its injectivity also follows stratum by stratum.  An adjoint
weight zero contributes no loss quotient and introduces no vanishing
Euler factor.

Compare these two images at height one on the ordered support base.
At a cross-colour collision the addition algebra is split and the
calculation is the loopless one. Here the contraction order is
$E_{jk}(a,b)$, while the ramified loss satisfies
\begin{equation}
 \nu_{jk}p_{f_{jk},f_{kj}}(a,b)
       =\nu_{jk}f_{jk}b-E_{jk}(a,b),
 \quad
 p_{f,f'}(a,b)=\sum_{u=0}^{f-1}\sum_{v=0}^{f'-1}
       \left(\left\lfloor\frac{b+v}{f'}\right\rfloor
             -\left\lfloor\frac{a+u}{f}\right\rfloor\right)_+.
 \label{L:src:loss-contraction}
\end{equation}

To see the equality of exponents directly, put
$A_d=\min(f,(a-df)_+)$ and $B_d=\min(f',(b-df')_+)$ for $d\geq0$.
Exactly $A_d$ of the integers $Q_{f,u}(a)$ exceed $d$, and exactly
$B_d$ of the $Q_{f',v}(b)$ do. Therefore the sum of their pairwise
minima is $\sum_d A_dB_d$. Since $\sum_v Q_{f',v}(b)=b$, subtraction
gives $p(a,b)=fb-\sum_d A_dB_d$. The same sum is the maximum in
\eqref{L:src:matching-exponent}, attained by the prefix choices. At
this prime no roots of the same gauge colour coincide. Both the finite
selection ring and the fixed base contributions split by labelled
charges, and $z^*$ multiplies by the actual loss Euler class just
computed. Each side therefore gives the very same ideal times the
Kronecker representative of the charge. The self-resultants are units.

For clarity, we give the finite model for a same-colour collision with
spectators. This construction also applies to every width in the
cloning proposition below. Fix the box $M$ and total charges $s_i$.
For a single ramified arrow on its common disk $O=\C[[z]]$, write
$A_i=\C[[z_i]]^{d_i}$, $n_i=\operatorname{rank}_O A_i$,
$H_0=\Hom_O(A_k,A_j)$, and take $q\geq Mh_{jk}$. On the bounded
Grassmannian base $X$ the ambient bundle and constrained subspace
are represented by
\[
 E_q(L)=\Hom_O(L_k,L_j)/z^q H_0\subset z^{-q}H_0/z^qH_0,\qquad
 R_q(L)=E_q(L)\cap(H_0/z^qH_0).
\]
Indeed $z^qA_i\subseteq L_i\subseteq A_i$. The first condition is
linear on finite universal subquotients. Elementary divisors give its
constant dimension $qn_kn_j-n_k s_j+n_j s_k$, where
$s_i=\operatorname{length}_O(A_i/L_i)$. Hence on the reduced base
it is a vector bundle. Reduction suffices for Borel--Moore homology.
Use the same construction on each vertex disk for adjoints, then take
the direct sum. Increasing $q$ adds the same fixed deep quotient to
both models, compatibly with inverse Thom as in \cite[Section~2(ii)]{NW}.

Put $t=x_1-x_2$, $K=\ker(t)$ for the corresponding primitive torus
character, $F=X^K$, and $i:F\hookrightarrow X$. Write $R\subset E$
for the finite model, $R_0=R^K$, $j:R_0\hookrightarrow R$, and
$E|_F=E_0\oplus E_1$ for its fixed and moving parts. Let $Z_X,Z_F$
denote proper pushforward followed by inverse Thom in $E,E_0$.
Factor the inclusion $R_0\to E$ through $E_0$ and then $E|_F$.
The zero section of the moving summand and the projection formula give
\[
 Z_X j_*(c)= i_* Z_F\big(e_T(E_1)|_{R_0}\cap c\big).
\]
After localization at $(t)$, concentration makes $j_*$ an isomorphism.
The pullback of $E_1$ to $R_0$ has its zero section as its full
$K$-fixed space. Concentration for that bundle followed by inverse
Thom makes its Euler cap product invertible. Thus
$\im Z_X=i_*\im Z_F$ in the same localized homology module.
The $K$-fixed lattices split into the two-line factor and single
spectators. The fixed Hom conditions split along these weights.
On finite selections the restriction splits coprime support factors.
It is $i^*$ on tautological polynomials, so its transpose is precisely
$i_*$ by the proper Kronecker identity. Cross-block resultants are
units in the finite selection algebra itself. This proves the reduction
with spectators. For one adjoint, Lemmas~\ref{L:src:null-dvr}
and~\ref{L:src:bounded-adjoint} now identify the two local images.

For a level-one colour with arbitrary $\ell_j$, only the middle
minuscule sector remains to check.  Its selection algebra is
$B_0[e]/((e-x_1)(e-x_2))$ and its dual is the usual divided-difference
lattice.  Multiplication by
$\Res(F,D')^{\ell_j}$ multiplies its two branch evaluations by
$t^{\ell_j}$ and $(-t)^{\ell_j}$.  Localization of the $\mathbf P^1$
orbit divides the two adjoint Euler products by its tangent weights
$t$ and $-t$, giving the identical lattice.  The empty and full sectors
are central.  This includes $\ell_j=0$.  At every other height-one prime
all the relevant factors are units.

For completeness, $\Hom_B(J,B)$ is reflexive over the normal polynomial
ring $B$ since dualizing a finite presentation exhibits it as the kernel of
a map from a free module to a torsion-free module.  Its image under
\eqref{L:src:global-dual-map} is therefore reflexive.  The other image is
reflexive by Lemma~\ref{L:src:bounded-generation}.  Their height-one
localizations agree inside the same rational vector space, so the images
agree globally.  This gives
\begin{equation}
 \operatorname{rel}:\cI\xrightarrow{\sim}\mathsf F_1,
 \qquad z^*\operatorname{rel}=m_{U_{\mathrm{ad}}}.
 \label{L:src:degree-one-identification}
\end{equation}
The maps being compared were defined before ordering the roots.  Their
uniqueness in the common target gives the descent identity on the two
projections of the ordered support fibre product.  Finite faithfully flat
descent proves \eqref{L:src:degree-one-identification} over $H$.

We record how signs enter the projective comparison.  If on a split
branch $e_{\mathbf k}=h_{\mathbf k}^{-1}\epsilon_{\mathbf k}$ is the
actual finite-dual generator and
$z^*(r_{\mathbf k})=q_{\mathbf k}\xi_{\mathbf k}$, then
\begin{equation}
 \operatorname{rel}(e_{\mathbf k})
      =U_{\mathbf k}h_{\mathbf k}^{-1}q_{\mathbf k}^{-1}r_{\mathbf k}.
 \label{L:src:exact-generator-map}
\end{equation}

On the regular ordered chart the canonical untwisted selection coordinate
is $\epsilon_{\mathbf k}=h_{\mathbf k}e_{\mathbf k}$, using the
inclusion of the effective ideal in the structure sheaf. In the common
pure charge algebra the two descriptions send it to
$u^{\mathbf k}$ and $U_{\mathbf k}\tau^{\mathbf k}$, respectively.
The resultant gives $U_{\mathbf k}=\prod_a U_{\mathbf e_a}^{k_a}$ in
the fixed frames. The invertible diagonal change $u_a=U_{\mathbf e_a}\tau_a$
thus identifies the two homogeneous coordinate homomorphisms, including
their kernels in every degree. The full generator also agrees on the
base itself because the full selection sector is the base, and its auxiliary
generator equals $U_{\rm ad}$ there in the chosen frames, since
$F_{j,l}=D_j$. The full central shift has zero loss, while at the
empty selection the generators are units. Thus the comparison preserves
the specified ordinary charts.

The Rees algebra is generated in degree one and is flat over $H$ by
Lemma~\ref{L:src:bounded-generation}.  Its projective standard charts are
flat, since homogeneous localization is flat and its degree-zero part
is a direct summand.  A flat closed extension over an integral base
equals the schematic closure of its restriction to a dense open, since a
function vanishing on that restriction is base-torsion on the flat
extension and hence vanishes.  The two global projective schemes are
thus equal.

The empty section is the Rees parameter $t$.  The full coweight
$\eta_{j,a}=r_j$ is central at every gauge factor and has zero loss on
every edge and every adjoint.  Its class $y_\eta$ is an invertible shift
in the ordinary algebra.  Thus the empty chart is
$\Spec\bigcup_M\mathsf F_M$, and its intersection with the full chart
inverts $y_\eta$.  Every integral coweight becomes positive after adding
a sufficiently large multiple of $\eta$.  This identifies the ordinary
overlap with the full ordinary convolution algebra.

Finally choose integral loop-rotation weights $\mathsf d_j$ with
$r_j\mathsf d_j=D$ independent of $j$. One can take $D=\operatorname{lcm}_j r_j$.
Then $\mathsf d_jf_{jk}=\mathsf d_kf_{kj}$, so
$z_j\mapsto s^{\mathsf d_j}z_j$ preserves every common-disk equation,
as in \cite[Section~5(i)]{NW}, and also every ordinary adjoint condition.
The finite approximations and convolution correspondences are equivariant
for this rotation.  Their orbit filtrations have even equivariant
homology, with coefficient modules free over $\C[\hbar]$ after adjoining
rotation.  Specialization at $\hbar=0$ is therefore the actual classical
algebra and there is no $\hbar$-torsion.  Since classical convolution is
commutative, the expression
\begin{equation}
 \{a,b\}_{\mathrm{quant}}
      =\hbar^{-1}[\widetilde a,\widetilde b]\bmod\hbar
 \label{L:src:global-poisson}
\end{equation}
is a well-defined regular bracket in that algebra.  This proves closure
in the actual ring, without passing to its normalization.
In the sign convention where positive torus charge shifts support by
$+\mathsf d_j\hbar$, it satisfies
\[
 \{x_{j,a},\tau_{k,b}\}_{\mathrm{quant}}
     =\delta_{jk}\delta_{ab}\mathsf d_j\tau_{k,b}.
\]
We use $D^{-1}\{-,-\}_{\mathrm{quant}}$ throughout, obtaining
\begin{equation}
 \{x_{j,a},\tau_{k,b}\}
       =\delta_{jk}\delta_{ab}\frac{\tau_{k,b}}{r_j},\qquad
 \{x_{j,a},x_{k,b}\}=\{\tau_{j,a},\tau_{k,b}\}=0
 \label{L:src:torus-bracket}
\end{equation}
on the separated oriented torus chart.  An opposite convolution convention
reverses the overall bracket once. It does not change the scale separately
at different vertices.
\end{proof}

\subsection{Null cloning in every bounded degree}

\begin{proposition}[Actual null cloning]\label{L:statement:9.5}
\label{L:src:null-cloning}
Split a current null colour into individually labelled occurrences of the
same level, with identical external matching data and no mutual
interaction.  Let $W_0$ permute these clones.  If $\mathsf F'_M$ is the
bounded module of the cloned datum, then for every $M\geq0$
\begin{equation}
 \mathsf F_M=(\mathsf F'_M)^{W_0}.
 \label{L:src:all-bounded-cloning}
\end{equation}
The identifications respect multiplication. Consequently the original ordinary source is the finite permutation quotient of the ordinary source with labelled occurrences, before any normalization.
\end{proposition}

\begin{proof}

Both sides are projective over the original support base. The labelled
support algebra is finite free over its symmetric quotient. Averaging
makes the invariant module a direct summand in characteristic zero.
For each $M$ compare in the common rational space labelled by fully
split charges. On a generic same-null collision the fixed-lattice argument
in Theorem~\ref{L:src:adjoint-comparison} applies with width $Mr_j$.
On each side the inclusions of the fully split fixed points satisfy
$\ell=i\ell_F$. Hence $(\ell_*)^{-1}i_*=(\ell_{F*})^{-1}$ over the
fraction field, also when the two ambient bounded Grassmannians differ.
After strict henselization at the unordered generic collision one
separates the spectator labels. The only ramified stabilizer for the
pair is its transposition, acting on both roots and charges.
Lemma~\ref{L:src:bounded-adjoint} gives exactly the invariant clone lattice.
Taking invariants commutes with the flat base change by the Reynolds
projector. Faithful flatness descends the equality. At all other generic
collisions the fixed blocks and their matter data are identical on
the two sides, with unramified spectator permutations. Equality in
codimension one and reflexivity on the original support base give the
claimed identity of all bounded pieces.

The products are the same in the common split algebra, so these equalities
give an equality of graded Rees algebras.  Inverting the invariant full
section commutes with taking $W_0$-invariants and gives the asserted
ordinary ring equality.  This argument compares every $M$. It does not
infer reflexivity of the image of $\Sym^M\cI$ from the degree-one case.
\end{proof}

\begin{corollary}[One null colour]\label{L:statement:9.6}
\label{L:src:pure-null}
For a single null current colour of level $r$ and multiplicity $d$, the
actual ordinary source is
\begin{equation}
 \Sym^d(S_r),\qquad S_r=\A^1\times\Gm,
 \qquad \{c,v\}=v/r.
 \label{L:src:pure-null-source}
\end{equation}
On the split support locus its raw finite-dual parameter is
$u_a=D'(x_a)v_a$.
\end{corollary}

\begin{proof}
For a labelled singleton the adjoint is trivial, and the ordinary chart
is $\A^1\times\Gm$.  There are no interactions among the clones.
Proposition~\ref{L:src:null-cloning} gives their symmetric quotient, and
Lemma~\ref{L:src:null-dvr} fixes the indicated raw-to-physical frame.
\end{proof}

\begin{proposition}[Marked null colours and subgroup quotients]\label{L:statement:9.7}
\label{L:src:marked-quotient}
Suppose several current null colours have the same primitive degree,
the same level $R$, and identical data against every other current
colour.  Retain their distinct marks $T$, with multiplicities $d_T$.
After fully labelling these occurrences, let $\mathcal C$ be the common
actual standard ordinary algebra and put
\[
 W_\rho=\prod_T\mathfrak S_{d_T}
       \subset W_q=\mathfrak S_{\sum_Td_T}.
\]
Products of these groups may be taken independently at all coarse types.
The coordinate rings of the marked and merged sources are
\begin{equation}
 \cO(X_\rho)=\mathcal C^{W_\rho},\qquad
 \cO(X_q)=\mathcal C^{W_q}.
 \label{L:src:marked-invariant-rings}
\end{equation}
Their inclusion defines a finite surjective globally Poisson morphism
$X_\rho\to X_q$.
\end{proposition}

\begin{proof}
The fully cloned data agree because the levels and external interactions
agree, while the mutual null pairing is zero.  Apply
Proposition~\ref{L:src:null-cloning} to the two grouping operations, in
every bounded degree and then on the ordinary chart.  For an element
of $\mathcal C^{W_\rho}$ its $W_q$-orbit polynomial is monic with
coefficients in $\mathcal C^{W_q}$.  The invariant-ring inclusion is
therefore integral and finite. The induced map is surjective.  The
permutation action preserves \eqref{L:src:torus-bracket} and hence, by
density, the global bracket.  This proves the Poisson assertion.
No normality of $\mathcal C$ and no extension in a larger function
field are used.  Over a separated coarse configuration the fibre is
the coset set $W_\rho\backslash W_q$ after choosing one labelling.
\end{proof}

\begin{remark}\label{L:statement:9.8}
\label{L:src:marked-diagonals}
Distinct current marks remain distinct even when their numerical levels
coincide.  For example, $S_T\times S_{T'}\to\Sym^2S$ with equal levels
has its source top along the entire diagonal, whereas that diagonal maps
to a lower-rank locus of the target.  It must be removed when taking a
cover of the coarse top leaf.  The unequal-level formulation in
Theorem~\ref{L:src:top-comparison} below concerns the original unmarked
partition, with one current colour per distinct degree.  It is not the
deletion rule for a marked child.
\end{remark}

\section{Two finite-dual maps to the leaf closure}\label{L:section:10}\label{L:exp:section}
On disjoint particle supports the comparison with the original projective closure is given by~$j^{\rm loc}_{\mathfrak p}$. To extend it across collisions we construct the pullbacks of sections in~\eqref{L:eq:sections}. We begin with~$f^*$, which compares two ideals on the same selection scheme. We then construct~$e^*$ by expanding the current colours into the original ones. Once both linear systems are defined, we check that they have no base points and that the resulting projective maps are finite.

\subsection{Inclusion after contraction}
\begin{lemma}\label{L:statement:10.1}\label{L:exp:inclusionlemma}
After contraction $\cJ_{\mat}\subseteq\cJ_{\allp}$. In \eqref{L:eq:sections}
the map $f^*$ is restriction of functionals along this inclusion.
\end{lemma}
\begin{proof}
First separate roots within each colour. For an ordered pair of roots
of colours $j,k$ selected $u,v$ times let $A_b,B_b$ be their
occupancies in the two lists of blocks. A function pulled back from
$A$ takes the same value on all lifts of these merged choices.
Cyclically shifting the second list gives the lower bound
\begin{equation}\label{L:src:lower-exponent-bound}
 E_{jk}(u,v)\ \ge\ hg_{jk}\max_s\sum_b A_bB_{b+s}
 \ \ge\ g_{jk}\sum_s\sum_b A_bB_{b+s}=g_{jk}uv
\end{equation}
for its vanishing order. This is the requisite all-pairs order.
The cyclic shifts may change the selected lengths on individual
layers. All these lifts lie in $\widetilde A$, and a section
pulled back from $A$ agrees on all of them. The inclusion in the
lemma need not hold for the two auxiliary ideals.

To include simultaneous same-colour collisions let $S$ be the
coordinate ring of a fixed tuple of layer degrees, finite free
over $B_0=\cO(H)$ by tensoring the ordinary factorization rings.
For $\xi\in\cJ_{\mat}$ divide $\rho^*\xi$ by the common self factors
$\prod_{j,l}\Disc(F_{j,l})^{\ell_j}$ to obtain $a\in S$. Write
\[
 d=\prod_j\Disc(D_j),\qquad
 P=\prod_{j<k}\Res(F_j,F_k)^{g_{jk}},\qquad
 Q=\prod_{j<k}\Res(D_j,D_k)^{r_jr_kg_{jk}}.
\]
The ordered calculation and faithful flatness show $a\in PS[d^{-1}]$,
since distinct root pairs give nonassociate primes. Multiplicativity
of resultants and $F_j\mid D_j^{r_j}$ give $Q=PP'$ in $S$.
For some $N$ we have $d^Na\in PS$, hence $d^NP'a\in QS$.
The polynomials $d,Q$ have no common prime factor on the full support
base. Thus $d$ acts injectively on $B_0/(Q)$ and also on $S/QS$ by
freeness. It follows that $P'a\in QS$. As $Q$ is a nonzero divisor
in $S$, cancellation of $P'$ gives $a\in PS$. This proves the
assertion on every auxiliary component.
\end{proof}

In particular $f^*$ acts as the identity on occupancy coordinates
over $U$. It preserves both extreme frames up to constants. For
the full frame this follows from
$h_{jk} f_{jk} f_{kj}\,h_{jk}g_{jk}=r_jr_k g_{jk}$.

\subsection{A regular finite-dual expansion into the symmetric ambient}

Abbreviate
\begin{equation}
 X=\widetilde Z_{\mathfrak p}^{\circ},\qquad
 Y=Y_{\mathfrak p}:=Z_\kappa^\alpha(\mathfrak p)^\circ.
 \label{L:src:xy-abbreviation}
\end{equation}
By Theorem~\ref{L:loc:ambient-leaves}, $Y$ is the reduced closure of the
ambient leaf $L_{\mathfrak p}$.  We construct the map to this already
specified closed subspace. It is not used to define $Y$.
Label occurrences by $a$, put $j(a)\in J$, and use $x_a$ for support,
$u_a$ for the raw finite-dual parameter, and
\begin{equation}
 v_a=\frac{u_a}{D_{j(a)}'(x_a)}
 \label{L:src:physical-phase}
\end{equation}
on the locus where the points of each current colour are distinct.
The $v_a$ are the physical phases.  Formula
\eqref{L:src:physical-phase} is a split-chart formula. It is not a claim
that every individual $v_a$ is a global function on the unordered source.

\begin{proposition}[The two maps on the ordinary opens]\label{L:statement:10.2}
\label{L:src:regular-expansion}
The degree-one expansion $e^*$ in \eqref{L:eq:sections} gives a
regular map $e:Z_{\allp}^\circ\to Y$. Together with the restriction
of functionals it gives
\[
 X=Z_{\mat}^\circ\xrightarrow{\ f\ }Z_{\allp}^\circ
       \xrightarrow{\ e\ }Y,\qquad \sigma_{\mathfrak p}=e\circ f.
\]
On separated supports $f$ keeps the occupancies and $e$ has formula
\begin{equation}
 u_a^{\mathrm{amb}}
    =u_a\prod_{b\ne a}(x_a-x_b)^{
           r_b(\lambda_{j(a)}\cdot\lambda_{j(b)})
                     -\mathbf1_{j(a)=j(b)}}.
 \label{L:src:particle-expansion}
\end{equation}
The dot is the ordinary dot product of ambient dimension vectors.
In matching resultant frames the morphism sends the full section to the full section.
\end{proposition}

\begin{proof}
Fix an ambient selected degree $\eta$.  Its ordinary selection algebra
$A_\eta^{\mathrm{amb}}$ parametrizes $F_iG_i=D_i^{\mathrm{amb}}$.
It is a finite complete intersection over the ambient support base,
and the residue generator of its finite dual is
\begin{equation}
 \tau_{\mathrm{amb}}(P)
    =\Tr\left(\frac{P}{\prod_i\Res(F_i,G_i)}\right),
 \label{L:src:ambient-residue}
\end{equation}
interpreted by regular extension from distinct roots.  The Jacobian of
multiplication of the monic factors is the signed resultant.
Let $H_{\mathrm{amb}}$ generate the ambient effective matter ideal.
Write an ambient finite-dual functional uniquely as
\begin{equation}
 \phi(H_{\mathrm{amb}}P')=\tau_{\mathrm{amb}}(PP').
 \label{L:src:residue-first}
\end{equation}
The element $P$ in this equation is determined before changing the
support base. The polynomial $H_{\mathrm{amb}}$ can vanish identically after that change.

On the image of the addition map~$\rho$, expansion of a combined selection is
\[
 F_i^{\mathrm{amb}}=\prod_jF_j^{\lambda_{j,i}},\qquad
 D_i^{\mathrm{amb}}=\prod_jD_j^{r_j\lambda_{j,i}}.
\]
Denote the resulting map of selection schemes by $h$.  On the auxiliary
source set
\begin{equation}
 H_F=\prod_{j,l}\Disc(F_{j,l})^{\ell_j}
      \prod_{j\ne k}\prod_{l=1}^{r_j}\prod_{l'=1}^{r_k}
             \Res(F_{j,l},F_{k,l'})^{m'_{jk}}.
 \label{L:src:expansion-denominator}
\end{equation}
Here $m'_{jk}$ counts the copies of the cross resultant taken in the
indicated direction, so $m'_{jk}+m'_{kj}=g_{jk}$ for $j\ne k$.
These are resultant frames of the underlying effective ideal. Group
types with the same vector $\lambda$ consecutively, placing all groups
with $\lambda=e_i$ first. For these elementary vectors inherit the
ambient arrow directions. Use identical orientations from types with
the same $\lambda$ to each third group. Keep the chosen directions
fixed when ordering the factors. The result is a polynomial,
although its cross factors include all level pairs
rather than only the standard matching pairs.  To define $e^*$ take $\xi\in\cJ_{\allp}$.
For each fixed vector $\mathbf s$ of total selected lengths in
the current colours, first form
the unsigned functional
\begin{equation}
 \xi\longmapsto
   \sum_{\text{compatible auxiliary degrees}}
       \tau_{\widetilde A}
          \left((h\rho)^*P\,
                  \frac{\rho^*\xi}{H_F}\right).
 \label{L:src:finite-dual-expansion}
\end{equation}
Here $\tau_{\widetilde A}$ is the tensor product of the level
residue generators in Lemma~\ref{L:fd:residue}. The sum for $\mathbf s$
runs over the layer degrees with those totals. It can contribute
to the chosen original degree only if
$\eta=\sum_js_j\lambda_j$. Multiply this component by the constant
frame sign computed below before summing over $\mathbf s$.
The polynomial $H_F$ is the directed generator $H_{\allp}$.
Consequently $\rho^*\xi/H_F$ is regular by the defining contraction
for all pairs. Each summand is a finite-dual functional, including
on the closed locus where original roots coincide identically.
Restriction to $\cJ_{\mat}$ gives $f^*e^*$ by
Lemma~\ref{L:exp:inclusionlemma}. Explicitly the unsigned part factors
as pullback of $P$ under $h$, followed by the transpose of
$\xi\mapsto\rho^*\xi/H_F$ under the level residue pairing.
The construction is linear over the full support base. The perfect
pairing identifying $P$ is used before substituting $g(D)$.
It would not in general be possible to divide by the substituted
ambient matter polynomial.

There is a useful check on the choice of frame. For $D=FG$ one has
\[
 \Res(F,G)\Disc(F)^\ell=\Res(F,D')\Disc(F)^{\ell-1}
\]
on the split chart. When $r_j>1$ we have $\ell_j=1$. Multiplication
over its layers leaves exactly $\prod_aD'_j(x_a)^{k_a}$, cancelled by
the change $u_a=D'_j(x_a)v_a$. When $r_j=1$ there is only one lift.
Between different colours the resultant over all level pairs depends
only on the two total selected polynomials by multiplicativity.
Thus all auxiliary lifts of a specified occupancy have the same factor.

On split roots \eqref{L:src:finite-dual-expansion} is a sum of evaluations
of $P$.  A level-$r_a$ null packet selected $k$ times has coefficient
$\binom{r_a}{k}v_a^k$.  This is the coefficient of $(1+v_aT)^{r_a}$
in its primitive cycle description.  The internal Euler sign is canceled
by the primitive phase frame. Indeed, if
$L=\sum_i\delta_i^2=\sum_{i\to i'}\delta_i\delta_{i'}$, the two signs
have exponents $Lk(r_a-k)$ and $Lk(r_a-1)$, whose difference is even.
For a non-null packet $r_a=1$ and the coefficient is simply $v_a^k$.

We compute the remaining signs in the residue itself. Write $\chi_{jl}$
for the ambient oriented Euler form on $(\lambda_j,\lambda_l)$ and
$\chi'_{jl}$ for the current oriented Euler form in the resultant frames
just fixed. To compute each form, subtract the arrow count in the actual order of
the resultant from the corresponding dot product or Kronecker delta.
The matrix $D=\chi-\chi'$ is skew, by equality of the
symmetrizations. For occurrences $a,b$ of types $j,l$ set
$T=x_a-x_b$, $b_0=\lambda_j\cdot\lambda_l$ and $K=k_ak_b$.
The cross contribution to the ambient residue denominator is
\[
 T^{b_0k_a r_b-\chi_{jl}K}
 (-T)^{b_0k_b r_a-\chi_{lj}K}.
\]
Indeed the selected-to-omitted resultant gives exponents
$b_0k_a(r_b-k_b)$ and $b_0k_b(r_a-k_a)$, and the selected-to-selected
arrow factors add their respective oriented arrow counts times $K$.
For the source denominator the two exponents are
$\mathbf1_{j=l}k_a-\chi'_{jl}K$ and
$\mathbf1_{j=l}k_b-\chi'_{lj}K$. Across types this follows directly
from $H_F$. Within one type the extra exponent beyond $k_a$ or $k_b$
is $(\ell_j-1)$ times the number of levels selecting both roots. It
equals $-\chi'_{jj}K$ because $r_j=1$ or $\ell_j=1$.
On taking the ratio, the linear powers are exactly those in
\eqref{L:src:particle-expansion}. The remaining factor is
$T^{-D_{jl}K}(-T)^{D_{jl}K}=(-1)^{D_{jl}K}$.

Put $s_j=\sum_{a:j(a)=j}k_a$ and $n_j=r_jd_j$. The product of the
pair signs is $Q(\mathbf s)=(-1)^{\sum_{j<l}D_{jl}s_js_l}$.
Correct each output summand of degree $\mathbf s$ before summing
over summands with the same ambient degree. In frames preserving the
empty and full generators the correction is
\[
 C_{\mathbf n}(\mathbf s)=Q(\mathbf s)\prod_j a_j(\mathbf n)^{s_j},
 \qquad a_j(\mathbf n)=(-1)^{\sum_{l>j}D_{jl}n_l}.
\]
It equals $1$ at $\mathbf s=0,\mathbf n$. The additional character
changes the individual packet frames by $a_j(\mathbf n)$. Use these
same frames for $u_a$ and $v_a$ in \eqref{L:src:particle-expansion}.
Equivalently, keeping the individual frames fixed gives the correction
$Q$ alone and a full-section scalar $Q(\mathbf n)$.

Over the ordered open $U$ each lift of a prescribed occupancy
$k_a$ amounts to the choice of $k_a$ of the $r_a$ layers at each
point. The choices contribute equally, and hence the coefficient
of the corresponding term is $\prod_a\binom{r_a}{k_a}$. This is
the only summation of lifts in the two maps.
The separated image is the product of the constructed bubble
surfaces from Theorem~\ref{L:pi:particle-theorem}. On a null ray use
Theorem~\ref{L:pi:null-fixed}. Each change of phase in
\eqref{L:src:particle-expansion} is multiplication by a unit here.
Thus the image equals $\Sigma_{\mathfrak p}$, independently of
whether one uses original locality or the Poisson block map.
The full support of a separated point recovers its type at each
position. Each primitive phase is recovered from its cylinder
point, including on a null ray. These identifications descend
under permutations of equal types. Thus all ambient equations
vanish on the separated images.
They continue to vanish on the actual schematic source closure by
density.  The empty section maps to the empty section, so
\eqref{L:src:finite-dual-expansion} defines an affine morphism on that
chart. At full selection each matched or expanded copy between
types $j,l$ contributes $r_jr_l$ copies of the resultant of $D_j,D_l$,
with its chosen order. Indeed there are $h_{jl}f_{jl}f_{lj}$ matched
level pairs with multiplicity $h_{jl}$ per arrow copy. The self factors
agree as well. If $c_{jl}$ copies use the reverse of the order in
\eqref{L:src:global-adjoint-resultant}, the ratio of full generators,
computed on the dense split base, is the constant
\[
 \epsilon_{\rm full}
    =(-1)^{\sum_{j<l} c_{jl} r_j r_l d_j d_l},\qquad
 H_F|_{\rm full}=\epsilon_{\rm full}\,U_{\rm ad}|_{\rm full}.
\]
The equality holds on the whole base by the polynomial identity.
In the full-sector dual frame of $H_F$ the coefficient is $1$.
Transport to the dual frame of $U_{\rm ad}$ gives the explicit unit
$\epsilon_{\rm full}$. Thus full nonvanishing is preserved in either
description, and the map restricts to \eqref{L:src:ordinary-chart}.
The empty section permits dehomogenization on either source.
The full formula then restricts the two morphisms to ordinary
charts. On each affine chart the pullback of a local equation
of $Y$ vanishes on the schematically dense separated locus.
It vanishes on the whole source. This is the factorization through
the independently specified closure $Y$.
\end{proof}

\subsection{Coordinates on the projective closures}
\label{L:exp:projective}

The section maps
\[
     g^*I_\kappa^\alpha \xrightarrow{e^*}
     I_{\mathrm{all}} \xrightarrow{f^*} I_{\mathrm{mat}}
\]
give two linear systems. Their behavior on the common open of the
empty and full sections does not decide whether they have base points
on the projective boundary. We will determine the degree-one lattices,
compute the leading coefficients of products, and use the quadratic
relations to test both systems at torus fixed points.

Label the particles by $a$, ordered first by colour $j(a)$ and then
within each colour. Use the notation
\[
 B=\C[x_a],\qquad W=\prod_{j\in J}\mathfrak S_{d_j},\qquad
 B_0=B^W=\cO(H),\qquad t_{ab}=x_a-x_b,\qquad
 \Delta=\prod_{a<b}t_{ab}.
\]
Write $r_a=r_{j(a)}$, $\lambda_a=\lambda_{j(a)}$ and
$q_{ab}=q_{j(a)j(b)}$. For a width vector, its entry at a particle
will likewise mean its entry at that colour. Over the ordered cover
of $U$ use the physical parameters $v_a=u_a/D'_{j(a)}(x_a)$.
In particular the parameter in the raw one-particle Veronese curve
is $u_a$. Let $\star$ stand for $\mathrm{mat}$ or $\mathrm{all}$.
Evaluate a linear coordinate on the separated family in the frame
where the empty coordinate is $1$ and multiply by a degree-one variable
$T$. Write
\begin{equation}\label{L:exp:actual-ring}
 S_\star=\im\!\left(
    \Sym_{B_0} I_\star\longrightarrow
    B[\Delta^{-1}][v_a:a\ \text{a particle}][T]\right).
\end{equation}
Here and below we use the same notation for a module on the affine
base and its global sections. A homogeneous equation on this chart
vanishes on the whole separated projective family precisely when
its evaluation is zero, since the ordinary torus is schematically dense
in the product of projective lines. Taking the kernel of evaluation
therefore gives the equations of the schematic closure. In particular
$Z_\star=\Proj S_\star$ and $S_\star$ is a domain. We do not need
projective normality or the surjectivity of any restriction map from
global sections of a higher twist.

For an occupancy vector $\mathbf k=(k_a)$ with $0\le k_a\le r_a$ define
\begin{equation}\label{L:exp:pair-factors}
\begin{aligned}
 P_{\mathrm{all}}(\mathbf k)
    &=\prod_{a<b} t_{ab}^{q_{ab}k_a k_b},\\
 P_{\mathrm{mat}}(\mathbf k)
    &=\prod_{\substack{a<b\\j(a)=j(b)}}t_{ab}^{q_{ab}k_a k_b}
      \prod_{\substack{a<b\\j(a)\ne j(b)}}
         t_{ab}^{-E_{j(a)j(b)}(k_a,k_b)} .
\end{aligned}
\end{equation}
For distinct colours $j,k$ set $h=\gcd(r_j,r_k)$.
The exponent $E_{jk}(u,v)$ is $hg_{jk}$ times the maximum of
$\sum_{\nu=1}^{h}A_\nu B_\nu$ over integral profiles with totals
$u,v$ and bounds $0\le A_\nu\le r_j/h$, $0\le B_\nu\le r_k/h$.
In particular it vanishes if $g_{jk}=0$. We fix the order of the
cross differences in \eqref{L:exp:pair-factors}. Reversing a resultant
changes its frame by a sign. Within a colour the exponent is even, so
the displayed factors are equivariant for simultaneous permutations
of the labels and occupancies.

Write $W_{\mathbf k}$ for the stabilizer of $\mathbf k$ and
$v^{\mathbf k}=\prod_a v_a^{k_a}$. For $b\in B^{W_{\mathbf k}}$ put
\begin{equation}\label{L:exp:orbit}
 s_{\star,\mathbf k}(b)
    = T\sum_{\sigma\in W/W_{\mathbf k}}
           \sigma\!\left(b P_\star(\mathbf k)v^{\mathbf k}\right).
\end{equation}
The sum is over distinct occupancies, each taken once.

\begin{lemma}[The degree-one lattice]\label{L:statement:10.3}\label{L:exp:coefficients}
Evaluation identifies $I_\star$ with the direct sum of
$s_{\star,\mathbf k}(B^{W_{\mathbf k}})$ over the orbits of
$0\le\mathbf k\le\mathbf r$.
\end{lemma}

\begin{proof}
On the separated base, $A$ splits after ordering the roots. Its branches
correspond to merged occupancies. The contracted ideal is the unit ideal
there. Thus the linear coordinates have unique monomial expansions,
and the only question is which coefficients extend across collisions.
The ordering morphism is finite free. Its base change and localization
preserve the kernels defining $A$ and $\cJ_\star$, and also commute
with the dual of a finite module here by finite presentation and
flatness. We may consequently test the coefficients at the height-one
primes of $B$.

\paragraph{Different colours.}
At a generic diagonal between particles of distinct colours the roots
of each colour separately are still distinct. The selection schemes
split. At a fixed merged selection, a function belongs to the
contracted ideal if and only if its value belongs to the required ideal
on every lift. For all pairs the order at the colliding pair is
$g_{jk}uv$. For matching, the orders on the lifts are
$hg_{jk}\sum_\nu A_\nu B_\nu$. All profiles in the bounds above occur,
since each copy of a given root may be selected independently on each
layer. Intersection takes the maximum. Duality negates the resulting
order, and the derivatives in the change from $u_a$ to $v_a$ are units
at this prime.

\paragraph{One layer at a same-colour collision.}
Let $R$ be the local ring of the ordered base at this prime, with
uniformizer $t=x_1-x_2$ after renumbering the pair. Translate the two
roots to $t,0$. By coprimality, the choices on the other particles
split off. More explicitly, a divisor in the finite selection scheme
factors uniquely according to its coprime support factors, by the
Chinese remainder theorem. All factors joining the pair to other
particles are units. For one layer, the empty and full choices on this
pair give generators
\[
           1,\qquad t^{2-2\ell_j}v_1v_2
\]
up to units. Indeed the full discriminant contributes $t^{2\ell_j}$
in the ideal and the two derivatives contribute $-t^2$ in the numerator.
For a single selection the ring is $R[z]/(z(z-t))$. In the split
generic fibre the dual basis to $1,z$ has coordinates
$(0,1)$ and $(1/t,-1/t)$, with the branch $t$ first. Substituting
$u_1=tv_1$, $u_2=-tv_2$ gives the span of
\[
                   v_1+v_2,\qquad t(v_1-v_2).
\]
Thus the two coefficients must be congruent modulo $t$, and this
condition suffices. The spectator factors in the derivatives multiply
the two parameters by units congruent modulo $t$. Such a change
preserves exactly this span.

\paragraph{Several layers at a same-colour collision.}
Here $r=r_j>1$ implies $\ell_j=1$ and $q_{jj}=0$. We justify the
passage from the layered dual to the merged dual before computing the
coefficients. Fix the other occupancies and fix the total $s$ selected
on the pair. Let $R_s\subset S_s$ be the merged and layered selection
algebras over $R$ on this summand. Let $K$ be the fraction field of
$R$. We claim that inside $S_s\otimes_R K$ one has
\begin{equation}\label{L:exp:pair-saturation}
                 S_s\cap(R_s\otimes_R K)=R_s .
\end{equation}
Put $L=\max(0,s-r)$ and $n=s-2L$. Consider one component with $L$
layers selecting both roots, $n$ selecting one root, and the other
layers selecting neither. Choose any compatible lift of the spectator
occupancies. This component sees every possible occupancy of the first
root, from $L$ to $s-L$. Its ring is
\[
             R[z_1,\ldots,z_n]/(z_i^2-tz_i:1\le i\le n).
\]
The restriction of an element on the left of \eqref{L:exp:pair-saturation}
is symmetric in the $z_i$ on the generic fibre and hence over $R$ by
freeness. Square-free monomials form a basis. Their orbit sums are the
elementary symmetric functions, and for $Z=\sum_i z_i$ one has
\[
             a!\,e_a(z)=\prod_{b=0}^{a-1}(Z-bt).
\]
Indeed the equality holds at each generic choice $z_i\in\{0,t\}$
and the algebra is torsion free. It follows that the restriction is
a polynomial in $Z$. The first power sum of the merged divisor on
the translated pair is $Lt+Z$. Thus the restriction comes from an
element of $R_s$. That element agrees on all generic branches since
the chosen component sees all occupancies and both expressions depend
only on the merged choice. This proves \eqref{L:exp:pair-saturation},
including $n=0$.

Let $\widetilde J_s$ be the layered ideal in $S_s$. It is the unit
ideal over $K$. By \eqref{L:exp:pair-saturation} its contraction is
\[
 J_s=R_s\cap\widetilde J_s
     =(R_s\otimes_R K)\cap\widetilde J_s .
\]
Consequently $\widetilde J_s/J_s$ is torsion free over the discrete
valuation ring $R$, hence free. Restriction of duals is surjective.
On each layered component the pair ideal is the tensor product of the
one-layer ideals up to units. Restriction on generic evaluations adds
the occupancies. The merged linear coordinates are therefore spanned
over $R$ by the products of $r$ one-layer coordinates of total $s$.
Writing
\[
        A_0=v_1+v_2,\qquad B_1=t(v_1-v_2),\qquad C_0=v_1v_2 ,
\]
we obtain symmetric combinations from
$C_0^a A_0^{s-2a}$ for $L\le a\le\lfloor s/2\rfloor$, and $t$ times
antisymmetric combinations from $C_0^a B_1 A_0^{s-2a-1}$ for
$L\le a\le\lfloor(s-1)/2\rfloor$. Empty selections fill the remaining
layers. These two lists span the indicated modules by eliminating the
two extreme monomials $(s-a,a)$ and $(a,s-a)$ in succession, with a
single middle monomial if $2a=s$. Every product has congruent
coefficients at exchanged occupancies modulo $t$, since setting $t=0$
makes all four generators symmetric. Thus congruence is again the
entire condition.

\paragraph{Global coefficients.}
At a same-colour prime all factors in $P_\star$ other than the indicated
pair factor are units. At exchanged occupancies the corresponding units
are congruent modulo the difference, by equivariance. The computations
show that every actual coefficient after division by $P_\star$ is
regular at every height-one prime. Hence it belongs to $B$. Equivariance
then gives the form \eqref{L:exp:orbit}. Conversely, polynomial coefficients
with this equivariance satisfy every congruence just computed, since
exchanging two variables acts trivially modulo their difference.
Evaluating the resulting generic functional on any $\xi\in q_*\cJ_\star$
gives a rational function regular at every height-one prime of the
polynomial ring $B$. It belongs to $B^W=B_0$ by invariance. This is
precisely a functional in $I_\star$. Uniqueness follows from the
generic expansion, because $I_\star$ is torsion free over $B_0$.
\end{proof}

\subsection{Products of orbit sections}

Fix one of the two rules and abbreviate $S=S_\star$, $P=P_\star$ and
$s_{\mathbf k}=s_{\star,\mathbf k}$. We keep the totals
$\sum_{j(a)=j}\mu_a$ fixed for each colour when comparing occupancies.
These totals grade the algebra independently of the projective degree.
Sort each occupancy in nonincreasing order within each colour.
For sorted vectors write $\mu'\preceq\mu$ if every prefix sum within
each colour for $\mu'$ is bounded by the corresponding sum for $\mu$.
For a projective degree $m$ and $0\le\mu_a\le mr_a$ put
\begin{equation}\label{L:exp:segments}
 \mu_a^{(l)}=\min\{r_a,(\mu_a-lr_a)_+\},\qquad
 0\le l<m,\qquad P^{[m]}(\mu)=\prod_{l=0}^{m-1}P(\mu^{(l)}).
\end{equation}
Each segment is sorted and their sum is $\mu$.
In a fixed multidegree choose a linear extension of the finite dominance
order. Filter $S_m$ by allowing orbits up to a given position in
this list. We suppress $T^m$ when taking coefficients.

\begin{proposition}[Leading coefficients]\label{L:statement:10.4}\label{L:exp:leading}
In either actual coordinate algebra the coefficient of $v^\mu$
identifies the successive quotient at $\mu$ with
\begin{equation}\label{L:exp:graded-piece}
                    P^{[m]}(\mu)\, B^{W_\mu}.
\end{equation}
Each $S_m$ is a finite projective $B_0$-module. A section supported
on occupancies dominated by $\mu$ is a sum of products
$\prod_l s_{\nu^{(l)}}(b_l)$ with $\nu\preceq\mu$.
\end{proposition}

\begin{proof}
First we realize all coefficients in \eqref{L:exp:graded-piece}.
For $b_l\in B^{W_{\mu^{(l)}}}$ form the product of the $m$ orbit
sections at $\mu^{(l)}$ with these coefficients. For each colour, the
sum over any subset of $d$ positions in a term of the product is
at most the sum of the first $d$ entries of $\mu$. This follows by
using the same bound in each of the $m$ factors. Consequently every
sorted term is dominated by $\mu$. To obtain the particular monomial
$v^\mu$, each prefix must attain its bound separately in every
factor. This forces each occupancy to equal the indicated segment,
including when some entries coincide. The coefficient is exactly
\begin{equation}\label{L:exp:segment-product}
          P^{[m]}(\mu)\prod_{l=0}^{m-1}b_l .
\end{equation}
There is no stabilizer multiplicity in this formula.

The span of the products $\prod_l b_l$ equals $B^{W_\mu}$. Indeed,
it is the subalgebra generated by the segment invariant rings, all
of which lie in $B^{W_\mu}$. At a strict drop of $\mu$ within a colour,
some segment has a strict drop. Thus the elementary symmetric
polynomials of the prefix ending there lie in the corresponding
invariant ring. The full prefix of each colour is available as well.
For two successive such prefixes divide their generating polynomials
$\prod_a(1+x_a z)$ as formal power series, putting the larger prefix
in the numerator. Since the constant coefficient is $1$, comparison
of coefficients expresses the elementary symmetric polynomials of the
intervening constant block as polynomials in the prefix coefficients.
These block polynomials generate $B^{W_\mu}$.

For the reverse inclusion, take a section whose largest orbit is
$\mu$. It is a sum of products of linear coordinates by
\eqref{L:exp:actual-ring}. We bound the orders of its coefficient
at every difference $t_{ab}$.

For $q_{ab}\le0$ the relevant condition is an upper bound on pole
order. In the all-pairs case, consider two lists of $m$ entries with
respective totals $\mu_a,\mu_b$ and respective capacities $r_a,r_b$.
Their scalar product is maximal for the two lists given by
\eqref{L:exp:segments}. To see this, first put the entries of the two
lists in the same decreasing order, using pairwise interchanges.
With the second list fixed, moving mass in the first to the earliest
available positions cannot decrease the product. Then do the same
with the second list. The argument respects integral capacities.
In the matching case for distinct colours the same calculation uses
$mh$ positions, with capacities $r_a/h,r_b/h$, and multiplier
$hg_{j(a)j(b)}$. Grouping the filled positions in $m$ consecutive
groups of $h$ gives exactly the exponents in $P^{[m]}(\mu)$.
For the same colour with nonpositive pairing the first calculation
applies to both rules. This bounds the pole of each term before
summing.

The only positive pairing is $q_{aa'}=2$ for two particles of the
same colour with $r_a=r_{a'}=1$. Here the vanishing order must be
checked \emph{after} the coefficients of larger orbits have cancelled.
Relabel the pair as $1,2$, put $t=x_1-x_2$ and work over $B_{(t)}$.
Fix the exponents of all other particles as in $\mu$ and the pair
total $s=\mu_1+\mu_2$. By the one-layer calculation in
Lemma~\ref{L:exp:coefficients}, the coefficient polynomial in $v_1,v_2$
lies in the algebra generated over this local ring by
\[
         A_0=v_1+v_2,\quad B_1=t(v_1-v_2),\quad C_2=t^2v_1v_2 .
\]
Indeed one can first take each spectator monomial in each linear
factor, and all differences to spectators are units in this ring.
Using $B_1^2=t^2 A_0^2-4C_2$, write the pair polynomial as
\[
 \sum_{k=0}^{\lfloor s/2\rfloor}C_2^k
       \left(a_k A_0^{s-2k}+b_k B_1 A_0^{s-2k-1}\right),
\]
omitting the second term for $s=2k$. Put $u=\mu_1\ge v=\mu_2$.
If the least $k$ with a nonzero coefficient were smaller than $v$,
the two monomials of bidegrees $(s-k,k)$ and $(k,s-k)$ would have
coefficients $t^{2k}(a_k+t b_k)$ and $t^{2k}(a_k-t b_k)$.
Replacing $(u,v)$ by $(s-k,k)$ increases the larger entry and
decreases the smaller one by the same positive amount. Sorting with
the other entries of that colour therefore gives a strictly larger
dominance orbit. Both coefficients must vanish, a contradiction.
Hence the polynomial is divisible by $C_2^v$. This gives the required
order $2v$, since precisely $v$ segments of \eqref{L:exp:segments}
occupy both positions.

There are no denominators away from the differences. The coefficient
divided by $P^{[m]}(\mu)$ therefore belongs to $B$, and it is fixed
by $W_\mu$. The coefficient map has kernel the preceding step of
the filtration by equivariance. This proves \eqref{L:exp:graded-piece}.
Each $B^{W_\mu}$ is a direct summand of the finite free $B_0$-module
$B$ by averaging. The filtration consequently splits as a filtration
of $B_0$-modules. Finally \eqref{L:exp:segment-product} eliminates the
largest coefficient using products supported on its dominance lower
set. Continuing down the finite list proves the last assertion.
\end{proof}

\subsection{The primitive widths and the partition widths}

Work first on a connected component of the graph of nonzero
cross pairings. Put $c=\gcd_j r_j$, $w_j=r_j/c$ on this component.
The matrix $(C_{\mathfrak p})_{jk}=r_jq_{jk}$ has primitive left
symmetrizer $d'_j=\operatorname{lcm}_k(r_k)/r_j$.
Indeed the products $d'_jr_j$ are constant, and the greatest common
divisor of the $d'_j$ is one. It follows that
$\operatorname{lcm}_k(d'_k)/d'_j=w_j$. These are the primitive
widths of the standard matching construction of \cite{Symm} for
the off-diagonal data, with the given self factors retained.
Denote the matching coordinate algebra at width $w$ by $S_w$ and
that at width $r$ by $S_r$.

\begin{proposition}\label{L:statement:10.5}\label{L:exp:veronese}
Keeping $C_{\mathfrak p}$ fixed gives an isomorphism of graded
algebras over the support base
\[
                  S_r\simeq S_w^{(c)}
                    =\bigoplus_{m\ge0}(S_w)_{cm}.
\]
The empty and full coordinates on the left are identified with the
respective $c$-th powers on the right in compatible frames.
On all components together the induced isomorphism
$\iota$ from the primitive presentation to $Z_{\mathrm{mat}}$
is the product of these Veronese identifications, followed by the
Segre presentation. It identifies the ordinary opens.
\end{proposition}

\begin{proof}
Assume $c>1$, as the assertion for $c=1$ is immediate.
All colours on this component then have zero self-pairing.
For an interacting pair $j,k$ the matching multiplicity is
$\gcd(|(C_{\mathfrak p})_{jk}|,|(C_{\mathfrak p})_{kj}|)=hg_{jk}$.
It is unchanged when the number of blocks is reduced from $h$ to
$h/c$. The block capacities are unchanged as well. Equivalently the
pairing used with widths $w$ is $cq_{jk}$, since the matrix is held
fixed. Thus a list of $h$ blocks at width $r$ consists of $c$ lists
of $h/c$ blocks at width $w$.

For $0\le\mu_a\le r_a$, write
$\mu_a^{(l)}=\min\{w_a,(\mu_a-lw_a)_+\}$ for $0\le l<c$.
The simultaneous filling calculation in Proposition~\ref{L:exp:leading}
gives
\[
       \prod_{l=0}^{c-1}P_{\mathrm{mat},w}(\mu^{(l)})
                        =P_{\mathrm{mat},r}(\mu).
\]
For any other splitting the pole order at each pair is at most this
large. Thus by Lemma~\ref{L:exp:coefficients} a product of $c$ linear
coordinates at width $w$ lies in the width-$r$ degree-one lattice,
identifying $T_r$ with $T_w^c$. Conversely \eqref{L:exp:segment-product}
with $m=c$ and capacities $w$ realizes any prescribed leading
coefficient of the width-$r$ lattice. Subtract and proceed down the
dominance order. This proves equality in the first regraded degree.
The two rings are generated by that degree, since any product of $cm$
linear factors at width $w$ can be grouped into $m$ products of
length $c$. The empty and full occupancies each have just one
splitting, which proves the assertion about these sections.

For different connected components all cross factors are units equal
to one in the chosen frames. The separated evaluations in disjoint
sets of variables identify the total degree-$m$ piece with the
external tensor product of the corresponding degree-$m$ pieces.
This is the Segre product of graded algebras over the component
bases. The isomorphism of projective schemes follows componentwise
from invariance of $\Proj$ under Veronese. No identification of the
two finite selection schemes is required.
\end{proof}

\subsection{The base locus and finiteness of the two maps}

Return to the partition widths $r$. The original colour torus has
weight $\lambda_a$ on $v_a$ in the section convention, so that
the weight of \eqref{L:exp:orbit} is
\[
                    \eta(\mathbf k)=\sum_a k_a\lambda_a .
\]
We use only the differences of projective weights. The two systems
of linear coordinates are stable under this torus because restriction
preserves the merged selection and expansion sends it to the ambient
selection of degree $\eta(\mathbf k)$.

\begin{lemma}[Coordinates at a fixed point]\label{L:statement:10.6}\label{L:exp:fixed-orbit}
At a torus fixed point $p$ of a geometric support fibre of either
$Z_{\mathrm{mat}}$ or $Z_{\mathrm{all}}$, exactly one sorted
occupancy $\mathbf k$ has some $s_{\star,\mathbf k}(b)(p)\ne0$.
Every $k_a$ in it is either $0$ or $r_a$, and
$s_{\star,\mathbf k}(1)(p)\ne0$.
\end{lemma}

\begin{proof}
The degree-one coordinates generate the hyperplane bundle, so some
coordinate is nonzero. All weight coordinates nonzero at a fixed
point have the same weight, say $\eta$. Suppress $\star$ and take two
such coordinates $s_{\mathbf k}(b)$ and $s_{\mathbf l}(d)$ with
sorted occupancies. Their product has no terms outside the dominance
lower set of $\mathbf k+\mathbf l$, by the prefix bounds. By
Proposition~\ref{L:exp:leading} in degree two, at least one product
nonzero at $p$ has occupancies
\[
    \mu^{(0)}=\min(\mu,\mathbf r),\qquad
    \mu^{(1)}=(\mu-\mathbf r)_+,\qquad
    \mu\preceq\mathbf k+\mathbf l .
\]
Comparisons and minima in the first two expressions are entrywise.
Each of the two weights equals $\eta$ and
$\mu^{(0)}\ge\mu^{(1)}$. Hence
$\sum_a(\mu_a^{(0)}-\mu_a^{(1)})\lambda_a=0$.
Every $\lambda_a$ is effective and nonzero, so
$\mu^{(0)}=\mu^{(1)}$. It follows that $\mu_a$ is either $0$ or
$2r_a$. For its per-colour totals such a sorted vector is the unique
maximum for dominance among vectors bounded by $2\mathbf r$.
The reduction has kept all these totals, so $\mu=\mathbf k+\mathbf l$.
Consequently $\mathbf k=\mathbf l$ and their entries are endpoints.
This argument also applies to the square of a single coordinate.

For this $\mathbf k$ the expression
\[
             s_{\mathbf k}(b)^2-s_{\mathbf k}(1)s_{\mathbf k}(b^2)
\]
has zero coefficient at $2\mathbf k$ because only two identical
occupancies can sum to that vector. Its other orbits have strictly
smaller dominance and the same per-colour totals. If the expression
were nonzero at $p$, the preceding degree-two reduction would give
an endpoint maximum strictly below $2\mathbf k$ with those totals.
This is impossible. The expression thus vanishes at $p$, which proves
the assertion about $s_{\mathbf k}(1)$.
\end{proof}

\begin{theorem}[Finite projective comparisons]\label{L:statement:10.7}\label{L:exp:finiteness}
The linear systems induced by $f^*$ and $e^*$ are base-point-free on
their respective projective sources. They give finite birational
surjections
\[
 Z_{\mathrm{mat}}\xrightarrow{\ f\ } Z_{\mathrm{all}}
       \xrightarrow{\ e\ } X_\kappa^\alpha(\mathfrak p).
\]
Each arrow pulls back the target hyperplane bundle to the source
hyperplane bundle in the partition-width presentation. The inverse
image of the ordinary open at each step is exactly the ordinary
open of the source. Both restrictions are finite birational
surjections as well.
\end{theorem}

\begin{proof}
If the base locus meets a geometric support fibre, its intersection
with that fibre is closed, invariant and projective. It contains a
fixed point. Indeed choose a cocharacter separating the finitely many
distinct weights on the projective coordinates. Its limit at zero
lands in a single weight space and is therefore fixed by the whole
torus. We test the two systems at these points.

For $f$ let $\mathbf k$ be the unique orbit of
Lemma~\ref{L:exp:fixed-orbit} on $Z_{\mathrm{mat}}$. At an endpoint
selection the matching and all-pairs exponents agree. If both
particles are full, the exponent of the ideal is
$hg_{jk}h(r_j/h)(r_k/h)=g_{jk}r_jr_k$ and if either is empty it
is zero. Since $f^*$ is the identity on split selections, it takes
$s_{\mathrm{all},\mathbf k}(1)$ to
$s_{\mathrm{mat},\mathbf k}(1)$. These are equalities of sections
by the evaluation description \eqref{L:exp:actual-ring}. The latter
section is nonzero at the point.

For $e$ apply the same lemma to $Z_{\mathrm{all}}$ and take the
ambient section of selected degree $\eta(\mathbf k)$ given by the
constant polynomial $1$ in the line frame of the residue pairing.
At the endpoint occupancy the lift to the layers is unique. For each
colour $j$ every layer selects the same divisor consisting of the
particles with $k_a=r_a$. For a layer selection $F_{j,l}$ use
\[
   \Res(F_{j,l},D'_j)
      =\Disc(F_{j,l})\Res(F_{j,l},D_j/F_{j,l}).
\]
After replacing the $u_a$ by $D'_{j(a)}(x_a)v_a$, the factors from
the derivative cancel the denominators of the residue functionals.
The coefficient of $v^{\mathbf k}$ in the pullback is consequently
\[
    \prod_{j,l}\Disc(F_{j,l})^{1-\ell_j}
       \prod_{j<k}\Res(F_j,F_k)^{-g_{jk}}
        =\epsilon_{\mathbf k}P_{\mathrm{all}}(\mathbf k),
           \qquad \epsilon_{\mathbf k}\in\C^\times ,
\]
where $F_j=\prod_l F_{j,l}$ in polynomial notation. In the self
factor we used that $r_j>1$ forces $\ell_j=1$. The sign coming from
an oriented frame is constant on this orbit, since the layer degrees
are fixed and the formula is equivariant under permutations of
particles of the same colour. The equality determines the orbit
component of the global section by Lemma~\ref{L:exp:coefficients}.
All other orbits vanish at the fixed point. Hence the value is a
nonzero constant times $s_{\mathrm{all},\mathbf k}(1)(p)$.

The absence of base points gives morphisms to the target projective
spaces. On the separated ordinary family they are the indicated
selection and expansion maps. Pullbacks of equations of the actual
target closures vanish there and hence vanish identically by schematic
density. This proves the asserted factorizations. The tautological
quotients defining the two morphisms give the hyperplane bundle
identifications.

The first arrow is over $H$ and the second covers the finite map
$g:H\to H_I^\alpha$. Indeed, for each labelled position $x_a$ choose
$i$ with $\lambda_{a,i}>0$. Then $x_a$ is a root of the monic
polynomial $g(D)_i$. The finitely many generators of $B$ are integral
over the ambient support ring, and $B_0\subset B$ is finite over that
Noetherian ring as well. Both arrows are proper since the sources are
projective over their support bases and the targets are separated
over the respective bases of the morphisms. Each irreducible component
of a geometric fibre lies over a single support point by finiteness
on the bases. Its source hyperplane bundle is ample and also trivial,
being pulled back from a point. Such a projective component has
dimension zero. Thus both maps are quasi-finite and proper, hence
finite.

Their images are closed and contain the dense families defining the
targets, which proves surjectivity. On the separated ordinary family
$f$ preserves every coordinate. For $e$, the coloured multiplicity
of $g(D)$ at an individual support point recovers the type
$\beta_j=r_j\lambda_j$, because the particle types are distinct.
After separating the points by locality, the first nonempty
one-particle coefficient recovers the phase in the empty frame
by division by $\binom{r_j}{1}=r_j$ and the invertible frame factor.
This inverse on the labelled locus commutes with the permutations
within each colour. It gives a rational inverse downstairs. The
closures are integral, so the maps are birational. Finally each
section map preserves the empty and full sections up to units.
The ordinary assertions follow by restricting to their simultaneous
nonvanishing loci.
\end{proof}

\begin{example}[A collision where the first arrow identifies two points]\label{L:statement:10.8}
\label{L:exp:two-loops}
Take two vertices with one loop each, joined by one edge, and
$\mathfrak p=\{2e_1,2e_2\}$. Put $t=x-y$. Then $w=(1,1)$ and
$r=(2,2)$. In the primitive presentation the coordinates satisfy
$z_{10}z_{01}=t^2z_{00}z_{11}$. The image in the all-pairs
presentation has coordinates, indexed by the two selected
multiplicities from zero to two,
\[
 \begin{pmatrix}
 z_{00}^2 & z_{00}z_{01} & z_{01}^2\\
 z_{00}z_{10} & t z_{00}z_{11} & z_{01}z_{11}\\
 z_{10}^2 & z_{10}z_{11} & z_{11}^2
 \end{pmatrix}.
\]
Indeed the order at $(1,1)$ is two in the matching ideal and one
in the all-pairs ideal. The factor $t$ comes from $f^*$, while the
binomial multiplicity $\binom21^2$ occurs only in $e^*$. At
$t=z_{10}=z_{01}=0$, $z_{00}=1$ and $z_{11}\ne0$, the two signs
of $z_{11}$ give the same image under $f\iota$. Both points lie
in the ordinary open.
\end{example}

\subsection{The Poisson structure on the intermediate space}
\label{L:exp:poisson}

The bracket on the matching space has already been obtained by
quantization in Theorem~\ref{L:src:adjoint-comparison}. To put a bracket
on the all-pairs space we work on its own coordinate algebra. In the
common rational function field set
\begin{equation}\label{L:exp:pair-bracket}
 \{x_a,x_b\}=0,\qquad
 \{x_a,v_b\}=\delta_{ab}\frac{v_b}{r_a},\qquad
 \{v_a,v_b\}=\frac{q_{ab}v_av_b}{x_a-x_b}\quad(a\ne b).
\end{equation}
For three different indices the coefficient $(x_a-x_b)^{-1}$
commutes with the third phase and the remaining terms in Jacobi
cancel in pairs. Jacobi with a support coordinate follows from
the diagonal action of that coordinate on monomials. The formulas
are invariant under permutations of like colours.

\begin{proposition}\label{L:statement:10.9}\label{L:exp:poisson-maps}
With $T$ central, \eqref{L:exp:pair-bracket} preserves both homogeneous
rings \eqref{L:exp:actual-ring}. It induces Poisson brackets on the
positive and ordinary charts. In the normalization of
\eqref{L:exp:pair-bracket} both ordinary comparison maps are Poisson.
\end{proposition}

\begin{proof}
Both algebras are generated in degree one over $B_0$. The pieces of
degrees one and two are finite projective by
Proposition~\ref{L:exp:leading}. To check their membership it suffices
to test all height-one primes on the smooth support base. Off the
diagonals the assertion follows from \eqref{L:exp:pair-bracket}. At
the generic point of a diagonal we may split off the spectator roots
by an \'etale extension. Factors involving only distinct supports are
units. We suppress the common powers of $T$.

\paragraph{Two different colours.}
Let $r,s$ be the levels, $t=x_1-x_2$ and $g=-q_{12}$. Put $h=1$
for the all-pairs rule and $h=\gcd(r,s)$ for matching. Given
occupancies $a,b$, fill the two lists of $h$ blocks from the same
end. Write $x_i,y_i$ for the numbers in each block divided by the
respective capacities $r/h,s/h$. Here $x_i,y_i$ are fractions
used only in this calculation. With a bar denoting an average over
the list, the allowed factor is
\[
 \bar x=a/r,\quad \bar y=b/s,\quad
 E(a,b)=grs\,\overline{xy},\qquad
 F_{ab}=t^{-E(a,b)}v_1^a v_2^b .
\]
For a second pair $c,d$ write $z_j,w_j$ for its two lists.
Differentiating gives
\[
 \{F_{ab},F_{cd}\}=\frac{F_{ab}F_{cd}}{t}
 \left[g(bc-ad)+E(c,d)(a/r-b/s)-E(a,b)(c/r-d/s)\right].
\]
The bracketed scalar equals $grs$ times the average over $i,j$ of
\begin{equation}\label{L:exp:excess}
 yz(1-x)(1-w)-xw(1-y)(1-z),
 \qquad (x,y,z,w)=(x_i,y_i,z_j,w_j).
\end{equation}
If $g=0$ there is nothing to check. Otherwise fill the combined
$2h$ blocks for $(a+c,b+d)$ from the same end. The maximum
allowable pole order in degree two is at least $E(a,b)+E(c,d)$.
If it is greater, integrality gives room for the extra simple pole.
If it is equal then rearranging any two blocks, one from each
list, cannot improve the scalar product. Redistribute their
totals $x+z,y+w$ by filling the first block as far as possible
on both sides. The increase in scalar product is
\[
 \begin{array}{c|cc}
  &y+w\le1& y+w\ge1\\ \hline
 x+z\le1& xw+yz &(1-y)x+(1-w)z\\
 x+z\ge1& (1-x)y+(1-z)w &(1-x)(1-w)+(1-y)(1-z).
 \end{array}
\]
In each case the two nonnegative summands vanish separately.
Both monomials of \eqref{L:exp:excess} are then zero. Thus no
extra pole occurs. Brackets with regular coefficients and spectator
terms give only products times regular functions in these local
coordinates.

\paragraph{Two roots of the same colour.}
If $q_{jj}=0$, the local lattice is given by simultaneous permutation
of the two roots and phases, with the separate occupancy bounds.
There is no pole from this pair. The bracket preserves invariance and
adds the bounds. Lemma~\ref{L:exp:coefficients} and
Proposition~\ref{L:exp:leading} give the required membership.
Otherwise $r_j=1$. Set $q=q_{jj}$ and
\[
 A=v_1+v_2,\quad B_1=t(v_1-v_2),\quad C_0=t^q v_1v_2,\qquad
 m=(x_1+x_2)/2,\quad z=t^2 .
\]
These three sections and the empty one generate the degree-one
lattice over the symmetric local base. Direct calculation gives
\begin{align*}
 \{A,B_1\}&=-A^2+(4-2q)t^{-q} C_0,
 &\{A,C_0\}&=\{B_1,C_0\}=0,\\
 \{m,(A,B_1,C_0)\}&=(A/2,B_1/2,C_0),
 &\{z,(A,B_1,C_0)\}&=(2B_1,2zA,0).
\end{align*}
For $q=2$ the potentially singular term vanishes. For $q<0$ its
coefficient is regular in $z$. The term $C_0$ in a quadratic
expression is multiplied by the empty section. For a spectator
$b$ put $h_i=(x_i-x_b)^{-1}$,
$\gamma=(h_1+h_2)/2$ and $\epsilon=(h_1-h_2)/(2t)$.
Both coefficients are symmetric and regular. One obtains
\[
 \{(A,B_1,C_0),v_b\}
 = q_{j,j(b)}v_b(\gamma A+\epsilon B_1,\,
                 z\epsilon A+\gamma B_1,\,2\gamma C_0).
\]
In particular only spectators have been labelled when differentiating
coefficients at the ramification divisor. This completes the
height-one calculation on the actual rings. Localizing at the empty
section and then at the full section gives the assertion for the
charts.

\paragraph{Identification of the maps.}
On the matching chart \eqref{L:src:torus-bracket} gives
\eqref{L:exp:pair-bracket} after the derivative correction
\eqref{L:src:physical-phase}, as computed in
\eqref{L:src:physical-bracket} below. If $w_j=r_j/c$ on a component,
the bracket with coefficient $1/w_j$ is multiplied by $1/c$.
The cross pairing changes by the same factor, since the matrix stays
fixed. This convention makes $\iota$ Poisson. The map $f$ preserves
the phases and is Poisson on the separated open, hence everywhere.
In the row of the ambient comparison for particle $a$ the raw
parameter is, up to the fixed frame sign,
\[
 u_a^{\mathrm{amb}}=v_a
        \prod_{b\ne a}(x_a-x_b)^{r_b\lambda_a\cdot\lambda_b}.
\]
The two derivatives of these products contribute
$-\lambda_a\cdot\lambda_b$ apiece to the mixed bracket coefficient.
The result is $q_{ab}-2\lambda_a\cdot\lambda_b$. We check this
coefficient independently in the ambient chart. Set
$M_{ab}=\sum_{i\to j}\lambda_{a,i}\lambda_{b,j}$, with loops
included. If $p_a$ is the phase in the Poisson product of the
punctual surfaces, the original locality phase is
$\psi_a p_a$ by \eqref{L:loc:surface-factor}. To obtain the raw
ambient phase one multiplies by the cross-block derivative factor
$\prod_{b\ne a}(x_a-x_b)^{r_b\lambda_a\cdot\lambda_b}$
from \eqref{L:fd:change}. The denominator of $\psi_a$ cancels it,
so the raw ambient phase in the Poisson product is
\[
 p_a\prod_{b\ne a}(x_b-x_a)^{r_b M_{ab}}
\]
up to a constant. Since $\{x_a,p_a\}=p_a/r_a$ and different
blocks commute, its mixed coefficient is
$-M_{ab}-M_{ba}=q_{ab}-2\lambda_a\cdot\lambda_b$.
This proves the identity on the separated surface product,
including when a block itself has coincident original roots.
Density gives the identity of regular brackets on the entire
intermediate ordinary chart.
\end{proof}

\section{The ordinary comparison and the collision loci}\label{L:section:11}\label{L:src:collision-section}
Theorem~\ref{L:exp:finiteness} proves finiteness on the projective models. On the ordinary charts we give a second proof to determine the integral extension at a collision. The two-particle calculation isolates the units contributed by particles away from the collision. These units also enter the rank calculation and the phase equation defining the deletion. To pass from one pair to arbitrary collisions, we use the support-fibre bound and the normalization of the target.

\subsection{One-pair integrality and global finiteness}

\begin{lemma}[One colliding pair]\label{L:statement:11.1}
\label{L:src:one-pair-finite}
After adjoining the unordered particle support polynomials to the target
ring, the morphism $\sigma_{\mathfrak p}$ is finite over the open set
where at most one pair of particle positions coincides.
\end{lemma}

\begin{proof}
First isolate the pair and work on the ordered support cover.  For two
different nonproportional types with levels $r,s$, selected ambient
degree distinguishes the two occupancies $a,b$.  An ambient residue
with dressing $1$ supplies
$t^{-gab}v_1^av_2^b$, up to a nonzero constant, where $t=x-y$.
The actual source generator is $t^{-E(a,b)}v_1^av_2^b$.  Besides
\eqref{L:src:lower-exponent-bound} one has
\begin{equation}
 E(a,b)\leq g\min(sa,rb).
 \label{L:src:upper-exponent-bound}
\end{equation}
Write $A=a/r$, $B=b/s$.  The four nonnegative numbers
\[
 \mu_{11}=\min(A,B),\quad
 \mu_{10}=(A-B)_+,\quad
 \mu_{01}=(B-A)_+,\quad
 \mu_{00}=1-\max(A,B)
\]
sum to $1$ and express $(a,b)$ as their combination of the four
full/empty corners.  The resulting pole order is
$g\min(sa,rb)$.  All four corner functions belong to the target image.
After clearing denominators, a positive power of a source generator is
a product of these corner functions times the nonnegative power
$t^{N(g\min(sa,rb)-E(a,b))}$.  It is therefore integral over the
target ring.  The inverse full generator is also in the image, since
full maps to full.

Different proportional non-null types have level one.  Their four
corner degrees are still distinct, so the same argument applies.
For two occurrences of the same non-null type the level is one.  The
middle selection algebra is spanned by $1,e$. Ambient dressings $1$
and the first power sum of $F_i$ divided by $\lambda_{j,i}$, for any
$\lambda_{j,i}\ne0$, pull back to these two elements.  Empty and full
give the other sectors.  The residue pairing thus supplies every
source degree-one function in this pair chart.

Pairs on one primitive null ray are different.  By
Corollary~\ref{L:src:pure-null} and the binomial coefficient calculation
in \eqref{L:src:finite-dual-expansion}, their map is the weighted cycle map
\begin{equation}
 \prod_r\Sym^{d_r}(S)\longrightarrow\Sym^N(S),\qquad
       (C_r)_r\longmapsto\sum_r rC_r,
 \quad N=\sum_r rd_r.
 \label{L:src:weighted-cycle}
\end{equation}
It is finite onto its image.  On a labelled cover, every coordinate of
a contributing point is a root of the monic coordinate polynomial of
the weighted output.  The same is true for the inverse phase coordinate
on $S=\A^1\times\Gm$.  The labelled source algebra, and then its finite
permutation invariant algebra, is integral over the image.  This proves
finiteness for repeated levels as well as different ones.

It remains to keep spectators.  For separated support blocks $P,Q$ set
\begin{equation}
 G_{j,Q}(z)=\prod_kD_{k,Q}(z)^{
                    r_k(\lambda_j\cdot\lambda_k)-\mathbf1_{j=k}}.
 \label{L:src:spectator-polynomial}
\end{equation}
Negative powers, if present, are units on this disjoint-support locus.
Multiplication by
$\prod_j\Res(F_{j,P},G_{j,Q})$ is an invertible action on the actual
contracted module. After finite duality it multiplies the packet
parameter at $x_a$ by $G_{j(a),Q}(x_a)$.  This is valid through all
collisions inside $P$.  Multiplicativity in $Q$ gives the cocycle identity
on triple splittings.  These unit corrections extend the one-pair
calculations with arbitrary separated spectators.  Finiteness descends
from the finite faithfully flat ordered support cover.
\end{proof}

\begin{theorem}[Finite ordinary comparison]\label{L:statement:11.2}
\label{L:src:ordinary-comparison}
The morphism
\begin{equation}
 \sigma_{\mathfrak p}:
   \widetilde Z_{\mathfrak p}^{\circ}\longrightarrow Y_{\mathfrak p}
 \label{L:src:finite-comparison-map}
\end{equation}
is finite, surjective, birational, and globally Poisson.  The source and
target have the same function field and the same normalization.
\end{theorem}

\begin{proof}
Put $A_0=\cO(Y)$, $B_0=\cO(X)$.  On the separated-particle locus the
partition, its supports and its phases are recovered uniquely, modulo
permutations within equal types.  Thus the generic formula gives
$A_0\subset B_0\subset K$ with common function field $K$.
Adjoin to $A_0$ the coefficients of the particle support polynomials $D_j$,
obtaining $A_1$.  This extension is finite since individual particle positions
satisfy the ambient monic support equations, so their symmetric
polynomials are integral.  Let $C_0$ be the normalization of $A_0$ in
$K$.  It is finite over $A_0$, contains $A_1$, and is also the
normalization of $A_1$.

By Lemma~\ref{L:src:one-pair-finite}, every element of $B_0$ is integral
over $A_1$ on the one-pair open of the particle support base.  The complement
of that open has dimension at most $m-2$.  The independent ambient
estimate of Corollary~\ref{L:pi:fiber-bound} gives
$\dim Y_h\leq m$.  Since $\Spec C_0\to Y$ is finite, the inverse
image of the omitted part of the particle support base has dimension at most $2m-2$ in the
$2m$-dimensional $\Spec C_0$.  Every height-one point of $\Spec C_0$
therefore lies over the one-pair open.

For $b\in B_0$, local integrality and normality give $b\in(C_0)_{\mathfrak q}$
at every height-one prime $\mathfrak q$ of $C_0$.  The normal-domain
intersection formula yields
\begin{equation}
 A_0\subset B_0\subset C_0\subset K.
 \label{L:src:finite-ring-inclusions}
\end{equation}
As a submodule of the finite $A_0$-module $C_0$, the ring $B_0$ is finite
over $A_0$.  Its dominant integral map is surjective, and the common
function field proves birationality and equality of normalizations.
Notice that Hartogs was applied to $C_0$, not to $B_0$ or an ordered
base-change of $B_0$.

The source bracket is global by Theorem~\ref{L:src:adjoint-comparison}.
In the physical parameters \eqref{L:src:physical-phase} its split form is
\begin{equation}
 \{x_a,v_b\}=\delta_{ab}\frac{v_b}{r_a},\qquad
 \{v_a,v_b\}=q_{j(a)j(b)}\frac{v_av_b}{x_a-x_b},\qquad
 \{x_a,x_b\}=0.
 \label{L:src:physical-bracket}
\end{equation}
For an oriented cross edge this follows from
\eqref{L:src:torus-bracket} and its Euler factor.  For equal types the
raw coefficient is $-2\ell_j/r_j$. Dividing by the two support
derivatives adds $2/r_j$.  The result is $q_{jj}/r_j=q_{jj}$, because
$r_j>1$ implies $q_{jj}=0$.
The ambient raw primitive coefficient for two packets is
$q_{jk}-2\lambda_j\cdot\lambda_k$.  Multiplying their physical phases
by the two factors in \eqref{L:src:particle-expansion} subtracts precisely
$2\lambda_j\cdot\lambda_k$.  Thus the generic brackets agree.
Both sides are regular functions in the actual source ring, so their
equality on the dense split locus proves the global Poisson assertion.
\end{proof}

\subsection{Block factorization and rank}

\begin{lemma}[Separated blocks]\label{L:statement:11.3}
\label{L:src:block-rank}
In a factorization chart with disjoint block supports, the source
characteristic distribution is the direct sum of the block distributions.
In particular the ranks add.  The spectator corrections in
\eqref{L:src:spectator-polynomial} preserve the block leaves.
\end{lemma}

\begin{proof}

On ordered disjoint support blocks, coprime factorization splits both
the finite selection ring and the auxiliary selection ring. The
auxiliary ideal is the external product of the two block ideals
times a unit. Contraction commutes with this product. Indeed, for subspaces
$A_i,J_i\subseteq V_i$ over $\C$,
$(A_1\otimes A_2)\cap(J_1\otimes J_2)
=(A_1\cap J_1)\otimes(A_2\cap J_2)$ in $V_1\otimes V_2$, by choosing
adapted bases in each factor. Localization at cross resultants is exact.
Finite presentations and flat base change over $\C$ identify the finite
dual of the external product with the external product of the finite
duals. The separated Segre family and its schematic closure on the
ordinary charts factor accordingly because the coordinate ring of the product
of the block closures embeds in that of the product of their dense
open charts, by exactness of tensor products over $\C$.
The cross units act as in \eqref{L:src:spectator-polynomial}.

The polynomial kernel $1/(z-w)$ is regular modulo the two block support
polynomials because their resultant is invertible.  Polynomial
interpolation expresses the mixed bivector in
\eqref{L:src:physical-bracket} as a sum of wedges of Hamiltonians of
block support moments.  This proves the formula through internal
collisions by density, not only at separated individual roots.

The span of these Hamiltonian vectors is isotropic for the product
symplectic form, since support functions Poisson commute.  On a product
of block leaves, write the mixed correction as $Q$ and the product
bivector as $P$.  The tangent endomorphism $QP^{-1}$ has image in that isotropic
span and vanishes on it. Hence $(QP^{-1})^2=0$.  Therefore $P+Q$ has
the same characteristic distribution and the same rank as $P$.

At a fixed support fibre, choose a logarithm of a spectator unit in the
finite algebra of jets at the support and interpolate it by a polynomial $h(z)$.
If $H'=h$, the Hamiltonian
$r_j\sum_{a:j(a)=j}H(x_a)$ has time-one flow multiplying $v_a$ by
$\exp h(x_a)$.  It is the required unit correction.  Equality of these
infinitesimal actions extends from split roots to the smooth collision
chart.  Thus this correction preserves each block leaf.
\end{proof}

\subsection{Strict multiple fibres do not meet the source top}

Write $S_{\mathfrak p}=X^{\topl}$ for the smooth nondegeneracy locus of
the global source bracket.  It is a connected dense open symplectic leaf,
since $X$ is irreducible and its generic bracket is symplectic.

\begin{proposition}[Strict-block exclusion]\label{L:statement:11.4}
\label{L:src:strict-exclusion}
Let a block contain at least two current particles, with total ambient
degree $\gamma=\sum_a r_a\lambda_{j(a)}$.  Suppose $\gamma$ is a
non-null bubble satisfying
\begin{equation}
 d_\gamma(\eta):=-\eta^tC(\gamma-\eta)\geq2
 \quad(0<\eta<\gamma).
 \label{L:src:strict-cut}
\end{equation}
No point above its centered bubble surface is in the source top locus.
\end{proposition}

\begin{proof}
On the actual levelled source, simultaneous curve scaling acts on all
the auxiliary polynomial factorizations. The selected-degree
components carry the characters of the current colour torus. The
resultants and discriminants are homogeneous, so the addition map,
the contracted ideal, its finite dual and finite pushforward inherit
linearizations. The separated Segre--Veronese family, its schematic
closure, and the two nonvanishing charts are stable. As on the ordinary
ambient space in Theorem~\ref{L:loc:grading}, combine scaling with a colour
character (the same for all occurrences of each current type) to
give the block support variables weight $2$ and its physical phases weight
\begin{equation}
 w_j=-\lambda_j^tC(\gamma-\lambda_j).
 \label{L:src:block-weights}
\end{equation}
Equivalently the raw parameter $u_a$ has weight $w_{j(a)}+2(d_{j(a)}-1)$
within this block.  The construction defines a global action on the contracted ideal and its finite dual.  In the expansion formula the
ambient selected degree $\eta=\sum_a k_a\lambda_{j(a)}$ has weight
$d_\gamma(\eta)$, plus twice the dressing degree.  The identity uses
$q_{jj}k_a(k_a-1)=0$, which holds since either $r_j=1$ or $q_{jj}=0$.
The comparison is equivariant and the bracket has weight $-2$.
The finite fibre over any centered strict-bubble point is fixed
pointwise by this connected grading torus.

For a degree-one source section write its split value as a sum of
coefficients times $\prod_av_a^{k_a}$, with $0\leq k_a\leq r_a$.
At a different-type divisor the coefficient has order at least
$-E_{jk}(k_a,k_b)$.  At an equal-type divisor it has order at least
$q_{jj}k_ak_b$. At level one this follows directly from the two
residue denominators and the selected self-discriminant, while for a
high null level it follows from Lemma~\ref{L:src:null-dvr}.
After dividing by these specified factors, the coefficient is polynomial
on the ordered normal support base.  Thus every homogeneous term has
weight at least
\begin{equation}
 \sum_aw_{j(a)}k_a
   +2\sum_{\substack{a<b\\j(a)=j(b)}}q_{j(a)j(a)}k_ak_b
   -2\sum_{\substack{a<b\\j(a)\ne j(b)}}
                E_{j(a)j(b)}(k_a,k_b).
 \label{L:src:weight-lower-bound}
\end{equation}

If no interacting pair has both levels greater than one, then
$E_{jk}(a,b)=g_{jk}ab$, and
\eqref{L:src:weight-lower-bound} is $d_\gamma(\eta)$.
Only empty and full have weight zero, and the coefficient of the full
generator in minimal weight is constant.  On the ordinary chart this
gives $B_0=\C[U^{\pm1}]$ and $B_1=0$.  At a smooth grading-fixed point
the weight-zero cotangent space has dimension at most one.  A nonzero
Poisson pairing pairs weights summing to $2$. Its rank is therefore at
most two, less than the generic block rank.

It remains to treat interacting high-level colours.  For one such pair
write $r=hf$, $s=hf'$ and $g=g_{jk}$.  Its contribution, including the
linear terms in \eqref{L:src:block-weights}, is
\begin{equation}
 hg\sum_{v=1}^h
       \bigl[A_v(f'-B_v)+B_v(f-A_v)\bigr],
 \label{L:src:high-high-energy}
\end{equation}
for maximizing profiles in \eqref{L:src:matching-exponent}.
It is zero or at least two.  If $h\geq2$ this follows from its integral
factor $hg$. If $h=1$, a nontrivial cut of the complete bipartite graph
with $f,f'\geq2$ has at least two edges.  Vanishing requires each
matching subblock to be empty or full on both sides and gives
$k_a/r=k_b/s$.

After removing all high--high pair contributions, aggregate low-level
occurrences by type and retain high-level occurrences separately.
Let $M$ be the resulting symmetric matrix and $n$ its capacity vector.
The remaining expression is $-k^tM(n-k)$.  Its off-diagonal entries are
nonpositive.  At a low type the cut at $\lambda_j$ gives
$(Mn)_j\leq q_{jj}-2\leq0$. At a high occurrence the diagonal is zero
and all remaining entries are nonpositive.  Thus $Mn\leq0$.
Writing $h_i=k_i/n_i$, we obtain
\begin{equation}
 -k^tM(n-k)
  =\sum_{i<i'}(-M_{ii'})n_in_{i'}(h_i-h_{i'})^2
      -\sum_i n_i(Mn)_ih_i(1-h_i)\geq0.
 \label{L:src:remainder-energy}
\end{equation}
This proves nonnegativity of the grading on all ordinary generators.

Choose two interacting high types $j,l$, with total capacities
$n_j=r_jd_j$, $n_l=r_ld_l$.  Every degree-one generator of grading
weight zero or one has total selected charges $s_j,s_l$ satisfying
$s_j/n_j=s_l/n_l$, by \eqref{L:src:high-high-energy} for every pair of
their occurrences.  The same holds for the full inverse.
Consequently the nontrivial colour torus with weights $(n_l,-n_j)$
acts trivially on $B_0$ and $B_1$ and fixes every grading-fixed point.
If such a point were symplectic, its nonnegative cotangent weights
could only be $0,1,2$.  The colour torus is already trivial in weights
$0,1$ and is trivial in weight $2$ by the nondegenerate pairing with
weight $0$.  Hence it acts trivially on the entire cotangent space.

A torus fixing a smooth point and acting trivially on its cotangent
space acts trivially on every finite local jet because the associated graded
is the symmetric algebra of that cotangent space and torus
representations are semisimple.  It acts trivially on the completed
local ring, and injectivity of the local ring into its completion makes
the action trivial on the irreducible source.  This contradicts its
nontrivial action on the separated phase parameters.  The high--high
case is excluded as well.  This proof permits extra weight-zero
functions and a finite fibre with several points.
\end{proof}

\subsection{Null fibres and the diagonal to remove}

\begin{proposition}[Null rank calculation]\label{L:statement:11.5}
\label{L:src:null-fiber}
Suppose a target bubble block has degree $N\delta$, with $\delta$
primitive null.  A multiple source block over it can meet the source
top locus precisely when it consists of one occurrence of each of
several distinct levels on this same null ray.  At such a point all
physical surface coordinates coincide.
\end{proposition}

\begin{proof}
On the connected support of $\delta$, the matrix $C$ is positive
semidefinite with kernel $\mathbb R\delta$. Indeed the identity
\[
 z^tCz=\sum_{i<i'}(-C_{ii'})\delta_i\delta_{i'}
              (z_i/\delta_i-z_{i'}/\delta_{i'})^2
\]
follows from $C\delta=0$.  A non-elementary strict constituent has
$C\lambda\leq0$ and hence lies in this kernel.  Thus the constituents
off the null ray are elementary, of total degree $M\delta$ for some
$M\geq0$.  They have no interactions with the ray types, nor do
different ray types interact with one another.  If $M>0$, the support
of $\delta$ has more than one vertex, and each of its original diagonal
entries is $2$ since a loop would make the null-vector equation incompatible
with a neighboring positive coefficient.  The elementary part of the
source is therefore the original symmetric space $Z^{M\delta,\circ}$.
The whole block source is
\begin{equation}
 Z^{M\delta,\circ}\times\prod_{r:d_r>0}\Sym^{d_r}(S_r),
 \label{L:src:null-product}
\end{equation}
with the first factor omitted when $M=0$.

The connected relative null torus fixes a target bubble point.  By
equivariance and finiteness it fixes every point above it.  Theorem
\ref{L:pi:null-fixed} puts the elementary factor in its reduced fixed
sector $\Sym^M(S)$.  On this product the comparison is
\begin{equation}
 (C_0,(C_r)_r)\longmapsto C_0+\sum_r rC_r.
 \label{L:src:null-cycle-comparison}
\end{equation}
On separated primitive clusters the formula follows from
$(1+vT)^r$ in \eqref{L:src:finite-dual-expansion}, including dressed
support evaluations.  The two linear spectator exponents cancel the
Euler/residue factors between a primitive cluster and a level-$r$
packet. The remaining quadratic exponent is $\delta^tC\delta=0$.
The sign normalization also agrees on this product. If the elementary
part is present, its capacities and surviving selected degrees have the
form $n_i=M\delta_i$ and $s_i=k_0\delta_i$. For each ray type $j$ the
mixed part of the exponent of $C_{\mathbf n}$ is
$k_0(s_j-r_jd_j)\sum_i\delta_iD_{ij}=0$, since the current cross terms
vanish and the ambient sum is $\chi(\delta,\delta)=0$.
The elementary subquiver has the inherited orientation, and two ray
types have zero Euler difference. A one-vertex null block has only ray
types. Thus the displayed unsigned cycle formula holds in the common
block frame. Both sides are regular on the reduced fixed product, so
they agree everywhere by density.

Above $N[(c,v)]$ the unique closed point has
$C_0=M[(c,v)]$ and $C_r=d_r[(c,v)]$.  Its rank is
\begin{equation}
 2\left(\mathbf1_{M>0}+\#\{r:d_r>0\}\right),
 \label{L:src:null-special-rank}
\end{equation}
whereas the generic block rank is
$2(M|\delta|+\sum_r d_r)$.
For the elementary factor, this point lies on the punctual ambient
leaf $S^{M\delta,\circ}$ of Theorem~\ref{L:pi:particle-theorem}, so its
ambient rank is two.  For each symmetric power the rank is twice the
number of distinct surface points.  The ranks add by
Lemma~\ref{L:src:block-rank}.
Equality is possible exactly when $M=0$ and every $d_r=1$.
Since the original partition is unmarked, a level occurs as one
current colour on this ray.  This is precisely the stated condition.
\end{proof}

For two distinct current colours $j,l$ of levels $r_j\ne r_l$ on a
common primitive null ray, consider the factorization family in which
one occurrence of each has the same point of $\A^1\times\Gm$, and
all other supports are distinct and disjoint from it.  Both selected
occurrences are singletons within their current colours in this local
block, so this family lies in $S_{\mathfrak p}$.
Denote this family by $\mathcal D_{jl}\subset S_{\mathfrak p}$ and define
\begin{equation}
 F_{\mathfrak p}
  =\bigcup_{\substack{j,l\text{ on one primitive null ray}\\r_j\ne r_l}}
       \bigl(\overline{\mathcal D_{jl}}^{\,S_{\mathfrak p}}\bigr)_{\red}.
 \label{L:src:original-deletion}
\end{equation}
We have defined~$F_{\mathfrak p}$ by factorization families and their reduced closures in the source top. The next theorem identifies this locus with the part of the source top that maps to lower ambient leaves.

\begin{theorem}[The actual source-top comparison]\label{L:statement:11.6}
\label{L:src:top-comparison}
For the original unmarked partition $\mathfrak p$,
\begin{equation}
 \sigma_{\mathfrak p}^{-1}(L_{\mathfrak p})
       =S_{\mathfrak p}\setminus F_{\mathfrak p},\qquad
 \sigma_{\mathfrak p}:
       S_{\mathfrak p}\setminus F_{\mathfrak p}
             \xrightarrow{\sim}L_{\mathfrak p}.
 \label{L:src:source-top-isomorphism}
\end{equation}
In a pair chart with common support $c$, raw parameters $p,q$, and
separated spectators, the deleted equality is
\begin{equation}
 \frac{p}{D_{j,\mathrm{out}}(c)}
       =\frac{q}{D_{l,\mathrm{out}}(c)},
 \label{L:src:deleted-phase-equation}
\end{equation}
together with equality of the supports.  Thus it is equality of
physical phases, not generally equality of raw finite-dual parameters.
\end{theorem}

\begin{proof}
First take a source-top point whose image lies in the separated
particle part of a lower ambient leaf.  Its source supports split into
blocks over the distinct target sites.  All these blocks are top by
Lemma~\ref{L:src:block-rank}.  At least one block is multiple.
Proposition~\ref{L:src:strict-exclusion} excludes a strict multiple block,
and Proposition~\ref{L:src:null-fiber} makes every remaining multiple
block a complete coincidence of distinct levels on one null ray.
Choose a pair in one such block.  In its product of null surfaces, keep
this pair equal and separate all other sites.  With the spectator
corrections restored, this deforms the given point into the family in
\eqref{L:src:original-deletion}.  The point is therefore in
$F_{\mathfrak p}$.

For an arbitrary source-top point over a lower leaf, take local ambient
Hamiltonians spanning the tangent of that leaf at its image.  Their
pullbacks have regular Hamiltonian fields on the actual source, by
Theorem~\ref{L:src:ordinary-comparison}.  Starting at the given smooth
point, their local flows preserve source rank and project to the
ambient flows.  They give a local submersion onto the ambient leaf.
The separated particle part is dense there, so points of the preceding
kind approach the given point.  Closedness in
\eqref{L:src:original-deletion} proves the same inclusion at this point.

Conversely, each pair family maps, by the null cycle formula, into the
lower ambient leaf obtained by merging that pair.  Its closure maps
into the corresponding lower Poisson closure, by
Theorem~\ref{L:loc:ambient-leaves}.  Hence no point of
$F_{\mathfrak p}$ maps to $L_{\mathfrak p}$.

The target leaf is a smooth open subspace of its reduced closure $Y$.
The finite birational comparison is an isomorphism over this normal
open because localization in \eqref{L:src:finite-ring-inclusions} makes
the first and last rings equal.  Its full inverse image is smooth and
symplectic and therefore belongs to $S_{\mathfrak p}$.  The two
inclusions just proved give \eqref{L:src:source-top-isomorphism}.

Finally \eqref{L:src:physical-phase} at the chosen pair becomes
$v_a=p/D_{j,\mathrm{out}}(c)$ and
$v_b=q/D_{l,\mathrm{out}}(c)$.
On passing from total capacities $\mathbf n$ to the block capacities
$\mathbf n^B$, the constant frame change is
$a_j(\mathbf n)/a_j(\mathbf n^B)$. It is the same for the two ray types because
their $\lambda$-group is consecutive, $D$ vanishes inside the group,
and their $D$-rows agree against every outside type. The cross terms
of $Q(\mathbf s^B+\mathbf s^{\rm out})$ give exactly the pair signs
already accounted for in \eqref{L:src:particle-expansion}.
Their ambient spectator factors have the same numerator
$\prod_{b\in\mathrm{out}}(c-x_b)^{r_b(\delta\cdot\lambda_{j(b)})}$.
Equality of the primitive surface phases is therefore exactly
\eqref{L:src:deleted-phase-equation}.
\end{proof}

\subsection{The open leaves of the two sources}\label{L:exp:both-tops}

\begin{theorem}\label{L:statement:11.7}\label{L:exp:top}
For an unmarked partition put $S_{\allp}=(Z_{\allp}^\circ)^{\topl}$.
The first finite map satisfies
\[
 f^{-1}(S_{\allp})=S_{\mathfrak p},\qquad
 f:S_{\mathfrak p}\xrightarrow{\sim}S_{\allp}.
\]
The second satisfies
\[
 e^{-1}(L_{\mathfrak p})=S_{\allp}\setminus f(F_{\mathfrak p}),
 \qquad
 e:S_{\allp}\setminus f(F_{\mathfrak p})
       \xrightarrow{\sim}L_{\mathfrak p}.
\]
\end{theorem}
\begin{proof}
First consider $z\in S_{\mathfrak p}$ with
$\sigma_{\mathfrak p}(z)\in\Sigma_{\mathfrak q}$ for some
$\mathfrak q$. Group the source particles by their common target
position. By Lemma~\ref{L:src:block-rank} each group has full source
rank. Proposition~\ref{L:src:strict-exclusion} excludes every
multiple group of strict total degree, and
Proposition~\ref{L:src:null-fiber} puts every multiple group on
one primitive null ray. Within such a group $q_{jk}=0$ for
every pair. Across the groups the resultants are units. After
separating the groups by an \'etale support base change, the two
auxiliary ideals coincide locally and the same is true after
contraction. The linear systems, their closures and their ordinary
opens therefore agree there. This gives an isomorphism near the
point, over a neighborhood of its image under $f$.

To extend the conclusion along an entire target leaf, write
\[
 A=\cO(Y_{\mathfrak p})\ \subseteq\
 B=\cO(Z_{\allp}^\circ)\ \subseteq\
 R=\cO(Z_{\mat}^\circ),\qquad
 \mathfrak c=\operatorname{Ann}_{B}(R/B).
\]
These are finite extensions in a common function field.
The closed set $V(\mathfrak c)$ is the complement of the largest
open over which $f$ is an isomorphism. For $a\in A$, $b\in\mathfrak c$
and $r\in R$, Poisson compatibility gives
\[
        \{a,b\}r=\{a,br\}-b\{a,r\}\in B .
\]
Thus $\mathfrak c$ and $\mathfrak cR$ are stable under the
Hamiltonians lifted from $Y_{\mathfrak p}$. Their zero loci are
preserved by the corresponding local analytic flows, since any
finite list of ideal generators satisfies a homogeneous linear
differential system along such a flow.

If $V(\mathfrak cR)$ met the source top at $z$, choose the leaf
$L_{\mathfrak q}$ through $\sigma_{\mathfrak p}(z)$. Hamiltonians
of regular target functions span its tangent space. Compose their
lifted local flows starting from $z$. The projected map of time
parameters has surjective differential along the leaf at time zero.
Its image contains an analytic neighborhood, hence meets the dense
open $\Sigma_{\mathfrak q}$. The lifted point stays on the top
and in $V(\mathfrak cR)$, contradicting the preceding local
calculation. It follows that $f$ is locally an isomorphism over
the image of the entire source top. This image lies in $S_{\allp}$.
Conversely a finite birational morphism is an isomorphism over a
normal target open, in particular over $S_{\allp}$. There it is a
Poisson isomorphism, so its inverse takes values in $S_{\mathfrak p}$.
The last assertions follow from surjectivity of $f$,
$\sigma_{\mathfrak p}=e f$ and Theorem~\ref{L:src:top-comparison}.
\end{proof}

\begin{example}[A raw-coordinate distinction]\label{L:statement:11.8}
\label{L:src:raw-coordinate-example}
For the Jordan null ray and partition $\{\delta,\delta,2\delta\}$,
the source and comparison are
\[
 \Sym^2S\times S\longrightarrow\Sym^4S,
       \quad([P_1,P_2],Q)\longmapsto P_1+P_2+2Q.
\]
Take the candidate pair at $c=2$ and the other level-one support at $0$.
If its raw parameters are $p=q=1$, the physical phases are $1/2$ and
$1$, so this pair is not deleted.  If $p=2,q=1$, both physical phases
are $1$, and the point maps to the lower merged leaf.
\end{example}

\begin{remark}[Normality is not an input]\label{L:statement:11.9}
\label{L:src:nonnormal-example}
The distinction between the source and its normalization is already
visible for one particle of level $2$ and one of level $3$, with one
standard $2\times3$ matching block.  In a pure torus frame the
charge-$(a,b)$ module has factor $t^{p_{2,3}(a,b)}$, where
\eqref{L:src:loss-contraction} gives $p_{2,3}(1,1)=1$ and
$p_{2,3}(2,2)=0$.  Thus $w=\tau_1\tau_2$ is absent from the actual
ring although $w^2$ belongs to it.  The full shift does not remove this
obstruction, since $p_{2,3}(a+2,b+3)=p_{2,3}(a,b)$.
All the preceding comparisons, Poisson brackets, cloning statements,
and the deletion \eqref{L:src:original-deletion} use this actual ring.
\end{remark}

\section{The order on leaf closures}\label{L:section:12}\label{L:order:closure}

A specialization can bring several support positions together at once.
The closure order records which sums of their coloured degrees can occur
as the degrees of the resulting punctual leaves. The condition that a
lift remain in the smooth symplectic locus of the intrinsic source is
stronger, as in Theorem~\ref{L:src:top-comparison}.

\subsection{The coloured support and its finite presentation}

Keep the notation $\mathfrak p=\{\beta_j^{d_j}:j\in J\}$ of
\eqref{L:src:particle-data}. Write $H_{\mathfrak p}$ for the support
base $H$ of its intrinsic source and put
\begin{equation}\label{L:order:support}
 \begin{aligned}
 g_{\mathfrak p}:H_{\mathfrak p}
   =\prod_{j\in J}\Sym^{d_j}\A^1
       &\longrightarrow H_I^\alpha,\\
 (D_j)_j&\longmapsto\sum_j\beta_jD_j,\qquad
 B_{\mathfrak p}=\im(g_{\mathfrak p})_{\red}.
 \end{aligned}
\end{equation}
Here the $i$-th divisor of the image has monic polynomial
$\prod_j D_j(z)^{\beta_{j,i}}$. Let $H_{\mathfrak p}^{\mathrm{sep}}$
be the locus where all $m(\mathfrak p)$ positions are distinct, also
across different $j$.

\begin{lemma}\label{L:statement:12.1}\label{L:order:support-finite}
The morphism $g_{\mathfrak p}$ is finite and birational onto
$B_{\mathfrak p}$. The latter is the closure of
$\pi_\alpha(\Sigma_{\mathfrak p})$ and of
$\pi_\alpha(L_{\mathfrak p})$. If $\widetilde\pi_{\mathfrak p}$
denotes the intrinsic support map, then
\begin{equation}\label{L:order:commute}
 \pi_\alpha\sigma_{\mathfrak p}
   =g_{\mathfrak p}\widetilde\pi_{\mathfrak p}.
\end{equation}
\end{lemma}

\begin{proof}
Order the roots of the $D_j$. Each root of $D_j$ satisfies the monic
ambient support polynomial of any colour $i$ with $\beta_{j,i}>0$.
Thus the ordered polynomial ring is integral and finite over the
image of the ambient coefficient ring. Its subring of invariants under
$\Gamma_{\mathfrak p}$ is finite over the same Noetherian ring.
This proves finiteness and closedness of the image.

Over $g_{\mathfrak p}(H_{\mathfrak p}^{\mathrm{sep}})$ there are
$m(\mathfrak p)$ distinct positions. The coloured multiplicity vector
at each position specifies its unique type $j$. These positions
therefore recover the tuple $(D_j)_j$ uniquely. This open set is dense,
and characteristic zero gives birationality. It is precisely
$\pi_\alpha(\Sigma_{\mathfrak p})$, since every punctual surface
projects onto the curve. Density in
Proposition~\ref{L:loc:poisson-closure} gives the assertion for the leaf.
Finally \eqref{L:order:commute} holds on the separated chart by the
expansion of Proposition~\ref{L:src:regular-expansion} and extends by
density on the integral source.
\end{proof}

There are two different finite maps here. The map $g_{\mathfrak p}$
remembers the possible distributions of supports. The finite
birational morphism $\sigma_{\mathfrak p}$ of
Theorem~\ref{L:src:ordinary-comparison} also compares the phase
coordinates and is an isomorphism over $L_{\mathfrak p}$.
The ambient support projection of $\Sigma_{\mathfrak p}$ itself has
fibre $(\Gm)^{m(\mathfrak p)}$ after the positions have been ordered,
by the disjoint product of punctual surfaces.

Let $\mathfrak q$ be another bubble partition of $\alpha$, with
occurrences $\gamma_1,\ldots,\gamma_s$ in some order. We call
$\mathfrak q$ a \emph{coarsening} of $\mathfrak p$ if there are
integers $n_{aj}\geq0$ with
\begin{equation}\label{L:order:allocation}
 \sum_{a=1}^s n_{aj}=d_j \quad(j\in J),\qquad
 \sum_{j\in J} n_{aj}\beta_j=\gamma_a\quad(1\leq a\leq s).
\end{equation}
Equivalently, one groups the occurrences of $\mathfrak p$ into
nonempty parts whose sums form $\mathfrak q$. Only the final sums
are required to be bubbles.

For distinct $c_1,\ldots,c_s$, the geometric points of the fibre of
$g_{\mathfrak p}$ over $\sum_a\gamma_a[c_a]$ correspond exactly to the
matrices in \eqref{L:order:allocation}, by
\[
 D_j=\sum_a n_{aj}[c_a].
\]
Indeed positivity of every $\beta_j$ in at least one coordinate
excludes additional positions. The sites $c_a$ distinguish the rows
even when $\gamma_a=\gamma_b$. A simultaneous relabeling of the sites
and rows changes only the notation. Within a column equal occurrences
have already been unordered. This description counts points of a
support fibre and makes no assertion about its scheme multiplicities.

\subsection{Specialization to a single bubble}

\begin{lemma}\label{L:statement:12.2}\label{L:order:one-block}
Let $\mathfrak b$ be any bubble partition of a bubble degree $\gamma$.
Then $S^{\gamma,\circ}\subset Y_{\mathfrak b}$ in $Z^{\gamma,\circ}$.
\end{lemma}

\begin{proof}
A closed Poisson subvariety is preserved by the local flows of ambient
Hamiltonians, since they preserve its ideal. It therefore contains
every leaf it meets. By Proposition~\ref{L:loc:poisson-closure} and
Theorem~\ref{L:pi:particle-theorem} it suffices to exhibit one point in
$Y_{\mathfrak b}\cap S^{\gamma,\circ}$.

Suppose first that $\gamma$ is strict. The grading
\eqref{L:pi:D-grading} gives a conformal Poisson action by
\eqref{L:pi:D-bracket}. It permutes the finitely many ordinary leaves
of Theorem~\ref{L:loc:ambient-leaves} and preserves each of them.
Indeed, if $h$ is the exponent of the finite permutation group, every
element of $\C^\times$ is an $h$-th power, so its permutation is
trivial. Thus $Y_{\mathfrak b}$ is stable under the action.

By Lemma~\ref{L:pi:zero-degree} the ambient algebra is nonnegatively
graded with degree-zero part $\C[U,U^{-1}]$. For any
$x\in\Sigma_{\mathfrak b}$ the orbit extends to $\A^1$ by sending a
homogeneous function $f$ of degree $k$ to $t^kf(x)$. At $t=0$ the
support is centered, all proper minuscule classes vanish by
\eqref{L:pi:D-generators}, and the full coordinate is $U(x)\ne0$.
The restriction formula \eqref{L:pi:strict-q} and ordinary localization
identify this point with $(0,U(x))$ on $S^{\gamma,\circ}$. It belongs
to $Y_{\mathfrak b}$ by closedness.

Now let $\gamma=N\delta$ be null with $\delta$ primitive. Use the
whole block source in \eqref{L:src:null-product}. In the decomposition
of Proposition~\ref{L:src:null-fiber}, the elementary constituents off
the ray have total degree $M\delta$, and there are $d_r$ occurrences
of $r\delta$ on the ray, with $M+\sum_r rd_r=N$. For a point
$P=(c,v)\in S^{\delta,\circ}$ use the cycle $C_0=M[P]$ in the
fixed sector of the elementary factor from
Theorem~\ref{L:pi:null-fixed}, omitting this factor if $M=0$.
Use $C_r=d_r[P]$ in each ray factor. By
\eqref{L:src:null-cycle-comparison} their image is
\[
 C_0+\sum_r rC_r=N[P],
\]
the desired point of $S^{N\delta,\circ}$. This construction allows
repeated levels and an elementary factor because the point is taken
in the full ordinary source. The singleton case is immediate.
\end{proof}

\subsection{The closure criterion}

\begin{theorem}[Closure order]\label{L:statement:12.3}\label{L:order:main}
For bubble partitions $\mathfrak p,\mathfrak q$ of $\alpha$, the
following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item $\mathfrak q$ is a coarsening of $\mathfrak p$.
 \item $B_{\mathfrak q}\subseteq B_{\mathfrak p}$.
 \item $L_{\mathfrak q}\cap Y_{\mathfrak p}\ne\varnothing$.
 \item $L_{\mathfrak q}\subseteq Y_{\mathfrak p}$.
 \item $Y_{\mathfrak q}\subseteq Y_{\mathfrak p}$.
\end{enumerate}
The same order governs inclusions of the positive closures
$Z_\kappa^\alpha(\mathfrak p)$ and of the projective closures
$X_\kappa^\alpha(\mathfrak p)$.
\end{theorem}

\begin{proof}
By Poisson stability, (iii) implies (iv). Taking closures gives (v),
which in turn implies (iii) and, by Lemma~\ref{L:order:support-finite},
(ii). For (ii) choose a support of $\Sigma_{\mathfrak q}$ with
distinct sites. A preimage under $g_{\mathfrak p}$ gives exactly the
matrix \eqref{L:order:allocation}, proving (i).

Assume (i) and write $\mathfrak b_a$ for the partition of $\gamma_a$
specified by row $a$. Work over the open $D$ of mutually disjoint
block supports in \eqref{L:loc:cross-discriminant}. Under the original
locality map \eqref{L:loc:original-map}, followed by forgetting the
ordering, the product
\[
 \left(\prod_a\Sigma_{\mathfrak b_a}\right)_D
\]
maps into $\Sigma_{\mathfrak p}$ by associativity of disjoint
factorization. It is dense in
$(\prod_a Y_{\mathfrak b_a})_D$. The inverse image of
$Y_{\mathfrak p}$ is closed, so it contains this whole product of
closures. By Lemma~\ref{L:order:one-block} it contains in particular
$(\prod_a S^{\gamma_a,\circ})_D$. The image of the latter product is
$\Sigma_{\mathfrak q}$. This gives (iii).

The ordinary locus is open in the positive and projective spaces,
and $\Sigma_{\mathfrak p}$ is dense in each of its closures by
Proposition~\ref{L:loc:poisson-closure}. Taking closures of (v) or
intersecting the larger closures with the ordinary locus proves the
last assertion. All these closed subschemes are reduced, so the
inclusions hold scheme-theoretically. For $\alpha=0$ there is only
the empty partition.
\end{proof}

Consequently the underlying ordinary closure is the disjoint union
\[
 Y_{\mathfrak p}=\coprod_{\mathfrak q\ \mathrm{coarsening}\ \mathfrak p}
                  L_{\mathfrak q},\qquad
 \operatorname{codim}_{Y_{\mathfrak p}}L_{\mathfrak q}
    =2\bigl(m(\mathfrak p)-m(\mathfrak q)\bigr).
\]
The dimension statement follows from Theorem~\ref{L:loc:ambient-leaves}.

\begin{example}[A cover relation of codimension four]\label{L:statement:12.4}\label{L:order:triangle}
Take three loopless vertices with one edge between each pair. For
$\delta=e_1+e_2+e_3$ one has $C\delta=0$. Thus
$\{e_1,e_2,e_3\}$ admits the coarsening $\{\delta\}$. For any pair
$i\ne j$ the degree $e_i+e_j$ has a cut of value one and its
restricted Cartan matrix is nonsingular. No two of the three
occurrences can merge to form an intermediate bubble. The two leaves
have dimensions six and two, with no intermediate leaf closure.
\end{example}

\begin{example}[Equal output degrees at distinct sites]\label{L:statement:12.5}
For the one-loop vertex with primitive null degree $\delta$, take
$\mathfrak p=\{\delta,\delta,2\delta\}$ and
$\mathfrak q=\{2\delta,2\delta\}$. Over distinct $c_1,c_2$ the two
support allocations, with columns indexed by $\delta,2\delta$, are
\[
 \begin{pmatrix}2&0\\0&1\end{pmatrix},
 \qquad
 \begin{pmatrix}0&1\\2&0\end{pmatrix}.
\]
For distinct cylinder points $P_1,P_2$ over these sites, the cycle
$2[P_1]+2[P_2]$ has the two lifts
$(2[P_1],[P_2])$ and $(2[P_2],[P_1])$ under
\eqref{L:src:weighted-cycle}. In both lifts two occurrences of the
same current colour coincide, so neither belongs to the source top
by Proposition~\ref{L:src:null-fiber}. This is a closure relation which
contributes no such packet to the deletion in the source top.
\end{example}
\clearpage\endgroup
\begingroup
\newcommand{\CC}{\mathbb C}
\newcommand{\cH}{\mathcal H}
\newcommand{\rT}{\mathcal T}
\newcommand{\rI}{\mathcal I}
\newcommand{\siml}{\mathrm{sim}}
\newcommand{\sym}{\operatorname{Sym}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Particle}{\mathfrak p}
\newcommand{\Target}{\mathfrak q}
\newcommand{\fus}{\rightsquigarrow}
\newcommand{\cl}[1]{\overline{#1}}
\startchapter{F}{Leaf closures and the Higgs branch}{Leaf closures and the Higgs branch}
\section{Particles and distinguished Higgs leaves}\label{F:section:1}

In the ordinary chart of $\mathbb P_{\mathrm{loc}}(V^\alpha)$,
merging particles gives the closure order of \chapref{S}.
When every particle has level one, each merger corresponds on the
Higgs branch to a specialization of a simple preprojective module
to a direct sum. The two closure orders run in opposite directions.
The same simple modules also recover the pairings that define the
local line of the intrinsic source, through their extension spaces.

The two interpretations differ when a simple dimension occurs several times and the simples of that dimension vary in a family. For the closure order we allow the summands to vary independently. To recover the source quiver we take several copies of the same simple. Section~\ref{F:section:5} illustrates the distinction for two copies of a null root.

We work over~$\CC$ with a finite unframed quiver~$Q$ on a vertex set~$I$. We allow loops and multiple edges throughout this chapter. If~$t_i$ is the number of loops at~$i$ and~$g_{ij}$ the number of edges between distinct vertices~$i,j$, put~$C_{ii}=2-2t_i$, $C_{ij}=-g_{ij}$ for~$i\ne j$ and~$(u,v)=u^{t}Cv$. For a dimension vector~$\alpha$, the Higgs branch at zero moment and stability parameters is
\[
 X(\alpha)=\mu_\alpha^{-1}(0)\mathbin{/\mkern-6mu/}
                 \prod_{i\in I}\GL_{\alpha_i}.
\]
Here \(\mu_\alpha\) is the moment map on the representation space of the
doubled quiver. Closed points of \(X(\alpha)\) are isomorphism classes
of semisimple modules over the preprojective algebra \(\Pi^0(Q)\).
Let \(\Sigma_0\) be the set of nonzero dimension vectors of its simple
modules, and let \(X(\lambda)^{\siml}\) denote the simple locus.

The symplectic leaves of~$X(\alpha)$, called \emph{Higgs leaves}, are the representation-type strata~\cite[Theorem~1.9]{BS}. Write a semisimple module as~$M=\bigoplus_i U_i^{\oplus m_i}$, where the~$U_i$ are pairwise nonisomorphic simples. Its type is the unordered list of pairs~$(\dim U_i,m_i)$. For example, two nonisomorphic simples of dimension~$\delta$ give a direct sum of type~$((\delta,1),(\delta,1))$. Two copies of the same simple give type~$((\delta,2))$ and hence a different leaf.

Write \(L^C_{\Particle}\) for the leaf indexed by the particle
partition \(\Particle\) of \(\alpha\) in the ordinary chart
\(Z^{\alpha,\circ}\) of \chapref{L}. The superscript \(C\) refers
to the identification of this chart with the unframed Coulomb branch.
The gauge group is the same product of general linear groups, with
one bifundamental for each edge between distinct vertices and one
adjoint for each loop.
Theorem~\ref{L:statement:3.2} determines the possible degrees of individual particles, and Theorem~\ref{L:statement:7.7} classifies the leaves by their particle partitions. Write~$\Particle\fus\Target$ if the occurrences in~$\Particle$ can be grouped into disjoint blocks whose total degrees are the particles of~$\Target$. By Theorem~\ref{L:statement:12.3}, this is equivalent to~$L^C_{\Target}\subseteq\cl{L^C_{\Particle}}$. All closures are Zariski closures.

A \emph{particle of degree \(\beta\)} is the punctual factor in
the classification of Theorem~\ref{L:main:ambient}. Its support is given by a single point
\(c\), with coloured divisor \((\beta_i[c])_{i\in I}\).
For a null degree, write \(\beta=r\delta\), where \(\delta\) generates
the positive integral kernel of \(C\) on that support. The integer
\(r\) is the \emph{level} of this single particle. All strict
(non-null) particles are assigned \(r=1\). For the two-arrow
Kronecker quiver, \(\delta=(1,1)\). At total degree \((2,2)\),
\(\{\delta,\delta\}\) has two particles, each of level one, whereas
\(\{2\delta\}\) has one particle of level two. We compare closures
for partitions in which \emph{every} particle has level one.

For a multiset~$\Particle=\{\lambda_1,\ldots,\lambda_s\}$ in~$\Sigma_0$ with sum~$\alpha$, let~$\cH_{\Particle}\subseteq X(\alpha)$ consist of the semisimple modules whose simple dimensions, counted with multiplicity, form~$\Particle$. We call~$\Particle$ the \emph{dimension profile}. It forgets whether two summands of the same dimension are isomorphic.

Within~$\cH_{\Particle}$ we distinguish the stratum~$\rT_{\Particle}$ as follows. For each dimension~$\lambda$ occurring~$d$ times, take~$d$ pairwise nonisomorphic simples if the simple locus has positive dimension. If the simple of that dimension is unique, take~$d$ copies of it. Proposition~\ref{F:prop:degrees} and its proof describe these two cases, including vertices with loops.

\begin{theorem}\label{F:statement:1.1}\label{F:thm:main}
The degrees of level-one particles in \(Z^{\alpha,\circ}\),
as \(\alpha\) varies, are precisely \(\Sigma_0\).
For each fixed \(\alpha\), the assignment
\(L^C_{\Particle}\mapsto\rT_{\Particle}\) is an order-reversing
bijection from the leaves indexed by partitions into particles of level one onto these
distinguished Higgs leaves, with the closure orders induced from the
two branches. More precisely,
\begin{equation}\label{F:eq:reverse}
 L^C_{\Target}\subseteq\cl{L^C_{\Particle}}
 \quad\Longleftrightarrow\quad
 \Particle\fus\Target
 \quad\Longleftrightarrow\quad
 \rT_{\Particle}\subseteq\cl{\rT_{\Target}} .
\end{equation}
The whole Higgs closure, including its other representation types, is
\begin{equation}\label{F:eq:profile}
 \cl{\rT_{\Target}}
    =\bigsqcup_{\substack{\Particle\ \text{with all levels }1\\
                    \Particle\fus\Target}}\cH_{\Particle}.
\end{equation}
\end{theorem}

The proof compares the numerical tests for particle degrees and simple dimensions, then realizes~$\cl{\rT_{\Target}}$ as the image of a direct-sum map with one factor for each occurrence in~$\Target$. Separate factors allow one summand to specialize while the others stay fixed. Proposition~\ref{F:prop:ext} explains why the intrinsic source quiver instead uses the isotypic sum~$U^{\oplus d}$ for a repeated degree.

\section{Particle degrees and simple dimensions}\label{F:section:2}

For \(0\leq\eta\leq\beta\) coordinatewise, put
\[
 p(\beta)=1-\tfrac12(\beta,\beta),\qquad
 d_\beta(\eta)=-(\eta,\beta-\eta).
\]
We write \(0<\eta<\beta\) when both \(\eta\) and \(\beta-\eta\) are
nonzero. Expanding the form gives
\[
 p(\beta)-p(\eta)-p(\beta-\eta)=d_\beta(\eta)-1 .
\]
Crawley-Boevey's zero-parameter criterion
\cite[Theorem~1.2 and Corollary~5.7]{CBmoment} gives the equivalence
\begin{equation}\label{F:eq:cut}
 \beta\in\Sigma_0
 \quad\Longleftrightarrow\quad
 \beta\ne0\ \text{ and }\ d_\beta(\eta)\geq2
                 \ \text{ for every }0<\eta<\beta .
\end{equation}
The quantifier here runs over all integral subvectors. For
\(\beta\in\Sigma_0\), \(X(\beta)\) is irreducible and
\(X(\beta)^{\siml}\) is dense open of dimension \(2p(\beta)\)
\cite[Theorems~1.3, 6.7 and Corollary~1.4]{CBmoment}.

\begin{proposition}\label{F:statement:2.1}\label{F:prop:degrees}
The complete list of particle types is
\[
 \{(\lambda,1):\lambda\in\Sigma_0\}\ \sqcup\
 \{(\delta,r):\delta\in\Sigma_0,\ (\delta,\delta)=0,\ r\geq2\}.
\]
The total degree of \((\delta,r)\) is \(r\delta\).
Each isotropic \(\delta\) in this list is primitive on its support.
The rigid simples are exactly the vertex simples at vertices without loops.
\end{proposition}
\begin{proof}
The support of a vector satisfying~\eqref{F:eq:cut} is connected, since a cut separating two support components would give~$d_\beta(\eta)=0$. For non-null degrees Theorem~\ref{L:statement:3.2} gives exactly the test~\eqref{F:eq:cut}, which is vacuous for a vertex vector. On a connected affine support or a single vertex with one loop, the same theorem gives a particle for each positive multiple of the primitive null vector. We determine which multiples satisfy~\eqref{F:eq:cut}.

Let \(S\) be such a support and let \(C_S\delta=0\), with
\(\delta_i>0\) on \(S\) and \(\gcd_{i\in S}\delta_i=1\). For \(z\)
supported on \(S\),
\[
 (z,z)=\sum_{\substack{i<j\\i,j\in S}}g_{ij}\delta_i\delta_j
     \left(\frac{z_i}{\delta_i}-\frac{z_j}{\delta_j}\right)^2 .
\]
Connectedness implies that the kernel on~$S$ is the line through~$\delta$. Since~$\delta$ is primitive, no integral~$0<\eta<\delta$ lies on that line. Hence~$d_\delta(\eta)=(\eta,\eta)$ is positive and, since the diagonal entries of~$C$ are even, at least two. For~$r\geq2$, the cut~$\eta=\delta$ gives~$d_{r\delta}(\delta)=0$.

Conversely, suppose~$\beta\in\Sigma_0$ is not a vertex vector. The cuts~$\eta=e_i$ give~$(C\beta)_i\leq C_{ii}-2=-2t_i$ for every supported~$i$. Consequently~$(\beta,\beta)\leq0$ and~$p(\beta)\geq1$. If~$(\beta,\beta)=0$, each~$(C\beta)_i$ vanishes on the support and every supported vertex is loop-free. The displayed formula, with~$\beta$ in place of~$\delta$, shows that the form on this connected support is positive semidefinite with one-dimensional radical. Thus the support is of affine Dynkin type. A nonprimitive~$\beta$ would split along that radical and fail~\eqref{F:eq:cut}.

For a vertex vector~$e_i$, each of the~$2t_i$ loops of the doubled quiver at~$i$ acts by a scalar on~$\CC$. The moment relation is automatic and conjugation is trivial, so~$X(e_i)=X(e_i)^{\siml}=\mathbb A^{2t_i}$. Thus~$e_i$ is isotropic precisely for~$t_i=1$. For~$t_i=0$ the unique simple of dimension~$e_i$ is rigid. Every other simple dimension has~$p(\beta)>0$, hence a positive-dimensional simple locus and nonzero self-extensions by the extension formula in Proposition~\ref{F:prop:ext}.
\end{proof}

\section{The closure of a Higgs leaf}\label{F:section:3}

Let~$\tau=((\lambda_i,m_i))_{i=1}^s$ be a representation type and~$H_\tau$ its leaf. In a module~$M=\bigoplus_i U_i^{\oplus m_i}$ of type~$\tau$, distinct indices label nonisomorphic simples even if their dimensions~$\lambda_i$ agree. To describe the closure of~$H_\tau$, we allow each~$U_i$ to degenerate to a semisimple module, keeping its~$m_i$ copies together.

\begin{lemma}\label{F:statement:3.1}\label{F:lem:finite}
For nonzero dimension vectors \(\gamma_j\), positive integers \(n_j\)
and \(\alpha=\sum_{j=1}^t n_j\gamma_j\), the morphism
\[
 a:\prod_{j=1}^t X(\gamma_j)\longrightarrow X(\alpha),\qquad
 ([N_j])_j\longmapsto \left[\bigoplus_jN_j^{\oplus n_j}\right]
\]
is finite. If \(\upsilon=((\gamma_j,n_j))_j\) is a nonempty
representation type, its leaf closure is \(\operatorname{im}(a)\).
\end{lemma}
\begin{proof}
Block direct sum respects the preprojective relation and descends to the affine quotients. Scaling all arrows gives nonnegative gradings with degree-zero part~$\CC$ on the target ring~$A$ and the source ring~$B$. The origin~$o_\eta\in X(\eta)$ represents the sum of the vertex simples with multiplicities~$\eta_i$ on which every arrow, including every loop, acts by zero. If the direct sum represents~$o_\alpha$, each constituent of each~$N_j$ is one of these vertex simples. Thus the fibre over~$o_\alpha$ consists set-theoretically of the single tuple~$(o_{\gamma_j})_j$.

It follows that~$\sqrt{A_{+}B}=B_{+}$, so~$B/A_{+}B$ is finite-dimensional. Lift a homogeneous basis of this quotient to~$B$. To express a homogeneous element of~$B$ in terms of these lifts, first subtract a linear combination of lifts of the same degree. The remainder lies in~$A_{+}B$, where the coefficients from~$B$ have strictly smaller degree. Induction on degree proves finiteness, and hence the image is closed.

For a nonempty type~$\upsilon$, the tuples of pairwise nonisomorphic simples form a nonempty open subset of the product. Each factor is irreducible by~\cite[Corollary~1.4]{CBmoment}, so this open subset is dense. Its image is~$H_\upsilon$. Continuity and closedness now give~$\cl{H_\upsilon}=\operatorname{im}(a)$.
\end{proof}

\begin{proposition}[Closure criterion for representation types]\label{F:statement:3.2}
\label{F:prop:matrix}
Let \(\tau=((\lambda_i,m_i))_i\) and \(\upsilon=((\gamma_j,n_j))_j\)
be nonempty types of total dimension \(\alpha\). Then
\(H_\tau\subseteq\cl{H_\upsilon}\) if and only if there are
nonnegative integers \(k_{ij}\) such that
\begin{equation}\label{F:eq:matrix}
 \gamma_j=\sum_i k_{ij}\lambda_i\quad\text{for every }j,\qquad
 m_i=\sum_j n_j k_{ij}\quad\text{for every }i .
\end{equation}
\end{proposition}
\begin{proof}
Fix \(M=\bigoplus_i U_i^{\oplus m_i}\) of type \(\tau\).
By Lemma~\ref{F:lem:finite}, membership in \(\cl{H_\upsilon}\) is
equivalent to a decomposition \(M\simeq\bigoplus_j N_j^{\oplus n_j}\)
with \(N_j\) semisimple of dimension \(\gamma_j\). Write \(k_{ij}\)
for the multiplicity of \(U_i\) in \(N_j\). Dimensions and
multiplicities give \eqref{F:eq:matrix}. Conversely, given the matrix,
take \(N_j=\bigoplus_i U_i^{\oplus k_{ij}}\). This works for each
choice of the \(U_i\), and proves the assertion for the entire leaf.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{F:thm:main}]
Proposition~\ref{F:prop:degrees} identifies the level-one particle degrees with the simple dimensions. List the occurrences in~$\Target$ as~$\gamma_1,\ldots,\gamma_t$. Take the direct-sum map~$a_{\Target}:\prod_j X(\gamma_j)\to X(\alpha)$ with each multiplicity equal to one. In the product of the simple loci, remove the diagonals between occurrences of the same nonrigid dimension. The resulting set is dense open, since a positive-dimensional simple locus admits any finite number of distinct points and each rigid factor is a point. Its image is~$\rT_{\Target}$. By finiteness in Lemma~\ref{F:lem:finite}, the image of the whole product is~$\cl{\rT_{\Target}}$.

Let~$M$ have dimension profile~$\Particle$. A preimage of~$M$ under~$a_{\Target}$ divides its simple summands into blocks of dimensions~$\gamma_j$. Conversely, any grouping~$\Particle\fus\Target$ gives a preimage by taking the sum of the indicated summands in each block. This proves~\eqref{F:eq:profile}. Since the profile sets are disjoint and~$\rT_{\Particle}$ is nonempty, we obtain the last equivalence in~\eqref{F:eq:reverse}. The first follows from Theorem~\ref{L:statement:12.3}. Distinct profiles give distinct leaves, proving the bijection.
\end{proof}

For a single block \(\beta\in\Sigma_0\), the direct-sum map in this
proof is the identity of \(X(\beta)\). Every prescribed semisimple
sum of dimension \(\beta\) is consequently in the closure of the
simple leaf. For several blocks the weights in \eqref{F:eq:matrix}
record which summands are required to specialize together.

\subsection*{Recovering the distinguished stratum from the dimension profile}
The following consequence of~\eqref{F:eq:profile} characterizes~$\rT_{\Particle}$ without choosing representatives of the simple summands.

\begin{corollary}\label{F:statement:3.3}\label{F:cor:unique}
Among the Higgs leaves in \(\cH_{\Particle}\), the unique one dense
in \(\cH_{\Particle}\) is \(\rT_{\Particle}\).
In the induced closure order every other leaf of that profile
lies strictly below it.
\end{corollary}
\begin{proof}
The grouping of \(\Particle\) into its own individual occurrences
in \eqref{F:eq:profile} gives
\(\cH_{\Particle}\subseteq\cl{\rT_{\Particle}}\).
If a different leaf has this profile, it must use a repeated simple
at a nonrigid dimension. In its type \(\upsilon\) one of the
corresponding \(n_j\) is greater than one. Suppose
\(\rT_{\Particle}\subseteq\cl{H_\upsilon}\).
Both types have the same number of simple factors counted with
multiplicity, so summing \eqref{F:eq:matrix} gives
\[
 \sum_j n_j\Bigl(\sum_i k_{ij}-1\Bigr)=0.
\]
Each column represents a nonzero module. Thus every column has
exactly one entry equal to one and all others zero. The repeated
nonrigid column would force a multiplicity at least two in
\(\rT_{\Particle}\) at that same dimension, contradicting its
definition. This proves both assertions.
\end{proof}

\section{The quiver of the intrinsic source}\label{F:section:4}

We now allow arbitrary particle levels. Write
\[
 \Particle=\{(\lambda_a,r_a)^{d_a}\}_{a\in J},\qquad
 \alpha=\sum_a d_a r_a\lambda_a,\qquad
 \bar\alpha=\sum_a d_a\lambda_a ,
\]
with one index per distinct pair~$(\lambda_a,r_a)$. In the quiver
$Q_{\Particle}$ of Section~\ref{L:src:partsec}, each particle type
$a$ gives one vertex of rank $d_a$, the number of its occurrences.
The gauge group is $\prod_a\GL_{d_a}$.

The intrinsic source starts with the pullback of the local line
along $F\mapsto\sum_a\lambda_a F_a$ on selected divisors
(Section~\ref{L:exp:line}). The pairings
$q_{ab}=(\lambda_a,\lambda_b)$ in \eqref{L:src:pairing-data}
determine the loops and edges. We recover these pairings from
extensions of simple modules, keeping the multiplicities $d_a$
separate from the levels $r_a$.

Choose pairwise nonisomorphic simples~$U_a$ of dimensions~$\lambda_a$. Equal dimensions at different indices occur only for distinct levels on a null ray. Then~$p(\lambda_a)=1$, so the simple locus has dimension two and admits the required number of distinct choices. Put
\[
 M_{\Particle}=\bigoplus_{a\in J}U_a^{\oplus d_a}
                 \ \in X(\bar\alpha).
\]
Thus each particle type gives one isotypic summand. When all levels are one, $M_{\Particle}$ lies in~$X(\alpha)$. Denote its Higgs leaf by~$\rI_{\Particle}$. For a repeated nonrigid dimension, this construction puts all copies of one simple together, whereas~$\rT_{\Particle}$ uses pairwise nonisomorphic simples.

\begin{proposition}\label{F:statement:4.1}\label{F:prop:ext}
The undoubled Ext-quiver at \(M_{\Particle}\) has vertex dimensions
\(d_a\), loop numbers \(\ell_a\) and edge multiplicities \(g_{ab}\)
given by
\begin{equation}\label{F:eq:graph}
 \ell_a=1-\tfrac12(\lambda_a,\lambda_a),\qquad
 g_{ab}=-(\lambda_a,\lambda_b)\quad(a\ne b).
\end{equation}
At level one these data recover~$Q_{\Particle}$ with its ranks. For arbitrary levels they recover the graph and ranks computed from the labels~$\lambda_a$. The matching construction of the intrinsic source also uses the level~$r_a$ of each vertex.
\end{proposition}
\begin{proof}
For two preprojective modules \(U,V\), the extension formula
\cite[Lemma~1]{CBext} is
\[
 \dim\Ext^1(U,V)=\dim\Hom(U,V)+\dim\Hom(V,U)
                    -(\dim U,\dim V).
\]
For distinct simples~$U_a,U_b$, Schur's lemma gives~$\dim\Ext^1(U_a,U_b)=-(\lambda_a,\lambda_b)$. For a single simple it gives~$\dim\Ext^1(U_a,U_a)=2-(\lambda_a,\lambda_a)$. The local model is the doubled quiver reduction for the stabilizer~$\prod_a\GL_{d_a}$ by~\cite[Theorem~3.3 and Corollary~3.4]{BS}. For~$a\ne b$, the two opposite extension spaces are paired, so each undoubled edge contributes one arrow in each direction. A loop contributes two self-arrows. This gives~\eqref{F:eq:graph}.

These are exactly the loop and edge counts in~\eqref{L:src:pairing-data} of Section~\ref{L:src:partsec}, where the multiplicity~$d_a$ is the rank of the corresponding vertex. The Higgs point used for the computation has total degree~$\bar\alpha$, which equals~$\alpha$ precisely when all levels are one.
\end{proof}

The same calculation describes the one-block degeneration in the local quiver. Let~$M=\bigoplus_a U_a^{\oplus d_a}$ be a semisimple module of dimension~$\beta=\sum_a d_a\lambda_a\in\Sigma_0$, where the~$U_a$ are pairwise nonisomorphic simples of dimensions~$\lambda_a$. Its local Cartan matrix has entries~$C^M_{ab}=(\lambda_a,\lambda_b)$, including the diagonal entries~$2-2\ell_a$. For~$0<e<d$, set~$\eta=\sum_a e_a\lambda_a$. Then~$0<\eta<\beta$, so~\eqref{F:eq:cut} gives
\[
 -e^t C^M(d-e)=-(\eta,\beta-\eta)\geq2 .
\]
Crawley-Boevey's criterion~\eqref{F:eq:cut} applies also to the loops of the local quiver. Thus~$d$ is a simple dimension vector for that quiver. If~$x$ is a simple tuple of local arrow maps, then~$tx$ satisfies the homogeneous moment equation, remains simple for~$t\ne0$ and specializes to the origin at~$t=0$. On the original Higgs branch, the one-block case of Theorem~\ref{F:thm:main} already places~$M$ in the closure of the simple leaf.

\section{Two copies of the null root}\label{F:section:5}

Let \(Q\) be the two-arrow Kronecker quiver and
\(\delta=e_1+e_2=(1,1)\). At total dimension \(2\delta\), consider
two partitions into particles of level one,
\[
 \Particle=\{\delta,e_1,e_2\},\qquad \Target=\{\delta,\delta\}.
\]
Fusing \(e_1\) and \(e_2\) gives \(\Particle\fus\Target\).
On the Higgs side, direct sum gives the affine-quiver
symmetric-product description \cite[Example~1.3 and Theorem~3.4]{CBdecomp}
\[
 X(2\delta)=\sym^2 X(\delta),\qquad
 X(\delta)\simeq \CC^2/\{\pm1\}.
\]
Write \(o\) for the origin. The only nonsimple semisimple module
of dimension \(\delta\) is the sum of the two vertex simples, so
it represents \(o\). Every \(P\ne o\) represents a simple of
dimension \(\delta\). In the symmetric product we have
\begin{align*}
 \rT_{\Particle}=\rI_{\Particle}&=\{P+o:P\ne o\},\\
 \rT_{\Target}&=\{P_1+P_2:P_1,P_2\ne o,\ P_1\ne P_2\},\\
 \rI_{\Target}&=\{2P:P\ne o\}.
\end{align*}
The stratum~$\rT_{\Target}$ is dense open. Letting one point tend to~$o$ while holding the other at~$P\ne o$ gives~$P+o$, as~\eqref{F:eq:reverse} predicts. By Lemma~\ref{F:lem:finite} with multiplicity two, the closure of~$\rI_{\Target}$ is the small diagonal~$\{2P:P\in X(\delta)\}$. It contains no such~$P+o$. Thus replacing~$\rT_{\Target}$ by~$\rI_{\Target}$ in~\eqref{F:eq:reverse} fails already in degree~$2\delta$.

The original Kronecker quiver has two vertices, two arrows and no loops. The partition~$\Target=\{\delta,\delta\}$ has a single type of multiplicity two, so~$Q_{\Target}$ has one vertex of rank two and, by~\eqref{F:eq:graph}, one loop. On the Higgs side, if~$P\ne o$ represents~$U$, then~$2P$ represents~$U^{\oplus 2}$. Its stabilizer is~$\GL_2$ and~$\dim\Ext^1(U,U)=2$, giving the same single undoubled loop. In contrast, a point~$P_1+P_2$ of~$\rT_{\Target}$ has two vertices of rank one, each with one loop and no edge between them since~$(\delta,\delta)=0$.

More generally, a particle partition~$\{(\delta,r)^{d_r}\}_{r\geq1}$ on a null ray determines the partition~$\nu_\delta=(1^{d_1}2^{d_2}\cdots)$ of the null multiplicity. By Theorem~\ref{L:statement:12.3}, two particles of levels~$m,n$ can merge into a particle of level~$m+n$. But for~$r>1$, Proposition~\ref{F:prop:degrees} excludes~$r\delta$ as a simple dimension. This explains the level-one restriction in Theorem~\ref{F:thm:main}. In the affine symmetric-product cases discussed by Nakajima~\cite[Question~2.1(3) and \S5(ii), following (5.7)]{Nak}, the condition~$d_r=0$ for~$r>1$ gives the partition with all parts equal to one that he singles out for special leaves.

\paragraph{The three-arrow quiver.}
For three arrows take total degree $(2,2)$.
With \(ab=(a,b)\), successive mergers on the Coulomb side give
\[
 \{10,10,01,01\}\longrightarrow\{11,10,01\}
   \longrightarrow\{11,11\}\longrightarrow\{22\}.
\]
All particles in these four partitions have level one, so the distinguished Higgs leaves specialize from right to left. At~$\{11,11\}$ the distinguished leaf consists of sums of two nonisomorphic simples of dimension~$\lambda=(1,1)$. To recover the intrinsic source, take~$U^{\oplus2}$ for a single simple~$U$ of that dimension. Since~$(\lambda,\lambda)=-2$, we obtain~$\dim\Ext^1(U,U)=4$. Formula~\eqref{F:eq:graph} gives one vertex of rank two with two loops. For three copies of the same simple, the loop number is
unchanged and the vertex dimension is three. The one-loop and
two-loop sources thus obtained for two and three arrows will give
different counts in Section~\ref{M:kronecker}.

In the terminology of Nakajima's Question~2.1~\cite{Nak}, the classification gives finitely many ordinary Coulomb leaves at fixed~$\alpha$, and~\eqref{F:eq:reverse} reverses the induced closure orders on the level-one Coulomb leaves and the distinguished Higgs leaves. Proposition~\ref{F:prop:ext} identifies the intrinsic quiver with the undoubled Ext-quiver at the isotypic point. Exchanging the gauge theories of leaves and transverse slices would further require a geometric identification of the slices.
\clearpage\endgroup
\begingroup
\newcommand{\mtC}{\mathbb C}
\newcommand{\mtA}{\mathbb A}
\newcommand{\mtG}{\mathbb G_m}
\newcommand{\mtM}{\operatorname{Maps}}
\newcommand{\mtTop}{\mathrm{top}}
\newcommand{\mtSep}{\mathrm{sep}}
\newcommand{\mtE}{\mathbf e}
\newcommand{\mtZ}{\mathbb Z}
\newcommand{\mtQ}{\mathbb Q}
\newcommand{\mtX}{\mathsf X}
\newcommand{\mtH}{\mathcal H}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\QM}{{\operatorname{QMap}_{\mathrm{Pl}}}}
\newcommand{\Aff}{\operatorname{Aff}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Res}{\operatorname{Res}}
\renewcommand{\partband}{\paperpart{Two}{Central fibres and representations}}
\startchapter{A}{Based maps, affinization and exact defect}{Based maps and exact defect}
\section{Three comparisons}\label{A:section:1}

The open leaf in \chapref{L} was defined by the Poisson bracket.
We now compare it with the space of based maps in the classical
description of Zastava. The comparison serves two purposes. For
generation we prove in Lemma~\ref{B:lem:dense} that the map locus
meets every top-dimensional component of the ordinary central
fibre. For the orbit count in Section~\ref{D:sec:gk} we must know
all the points of the open leaf. These requirements differ at
unequal levels.

Over a divisor of distinct points, the local projective space
$\mathbb P_{\mathrm{loc}}(V^\alpha)$ of \chapref{L} has one projective
line for each point. Its ordinary chart retains the nonzero finite
phase on each line. For a quiver without loops these phases, in the
coordinates of \eqref{A:mt:phases}, specify a based map to the thick
full flag. The support points are the simple poles of the fractions
$R_i/Q_i$. Which points of the ordinary chart still describe maps
when the poles collide?

We study this question for symmetrizable Cartan matrices. First we
determine the image of the space of honest maps by following simple
root actions through collisions. In the symmetric case the image
fills the open leaf. An example at unequal levels shows that even
smoothness of the ordinary chart does not suffice for this conclusion.
Second, a codimension-one calculation determines which functions
extend from the map locus. Third, in the symmetric case the same
root actions detect the common divisors of the Pl\"ucker coordinates
and hence the fibres of the morphism to quasimaps.

For symmetric loopless data, the zero-fibre comparison in
Section~\ref{A:a:arithmetic} identifies the top-leaf counts of
\chapref{D} and \chapref{E} with counts of semi-infinite orbit
intersections under the flag conventions specified there.

\paragraph{The ordinary chart.}
Fix a symmetrizable generalized Cartan matrix $C=(c_{ij})_{i,j\in I}$
with $I$ finite and $c_{ii}=2$. Work over $\mtC$. Let $\alpha\in\mathbb N^I$,
$N=\sum_i\alpha_i$, and $H_\alpha=\prod_i\operatorname{Sym}^{\alpha_i}\mtA^1$.
For the thick Kashiwara full flag $\mathcal B$ use the highest-line
convention and the corresponding base flag $b$. Set
\[
 \mtM^\alpha=
 \operatorname{Maps}_{*}^{\sum_i\alpha_i\beta_i^\vee}
 ((\mathbb P^1,\infty),(\mathcal B,b)),
\]
where $\beta_i^\vee$ are the simple coroots. We use a realization with
fundamental weights. A map here is defined at every point of the curve.

On each connected component put $r_i=\operatorname{lcm}_j(d_j)/d_i$,
where $d_i c_{ij}=d_j c_{ji}$ and the $d_i$ are positive integers.
Use the standard matching of the auxiliary layers in
Definition~\ref{B:def:Z}. The projective family $Z_C^\alpha$ is the
schematic closure of the Segre product of the one-particle curves.
At colour $i$ this curve is a projective line embedded by the
Veronese map of degree $r_i$. For symmetric $C$ every $r_i$ is one and we
recover $\mathbb P_{\mathrm{loc}}(V^\alpha)$ for the quiver with
$-c_{ij}$ edges between distinct vertices.

Write $Z_\alpha^+=Z_C^{\alpha,+}$ for the chart where the empty
selection is nonzero and $X_\alpha=Z_C^{\alpha,\circ}$ for its
open subset where the full selection is also nonzero.
Proposition~\ref{B:prop:comparison} identifies $X_\alpha$ with
the unframed Coulomb branch of \cite[\S 2(ii)]{NW} for the gauge
group $\prod_i\mathrm{GL}_{\alpha_i}$, retaining the common scalar.
The multiplicities in $H_\alpha$ count physical particles. We denote the
locus of Poisson rank $2N$ by $X_{\alpha,\mtTop}=O_\alpha$.
It contains the dense separated chart and is the open symplectic
leaf by the \hyperref[ranktest]{full-rank criterion} in Section~\ref{L:pi:setup}.

\begin{theorem}\label{A:statement:1.1}\label{A:mt:main}
For the ordinary chart and flag chosen above, the identification
\eqref{A:mt:phases} over pairwise distinct supports extends uniquely
to an open immersion over $H_\alpha$
\[
 j_\alpha:\mtM^\alpha\longrightarrow X_{\alpha,\mtTop}.
\]
Its image is the union of the translates of the distinct-support chart
under finite words in the positive simple root actions. If $C$ is symmetric,
$j_\alpha$ is an isomorphism for every $\alpha$. For
\[
 C=\begin{pmatrix}2&-2&-3\\-1&2&0\\-1&0&2\end{pmatrix},
 \qquad \alpha=(1,1,1),
\]
the ordinary chart is smooth symplectic and the complement of the image
is $\mtA^1\times\mtG$, supported over the small diagonal.
\end{theorem}

For the symmetric assertion, the issue is to move a full-rank point
away from a collision at which every elementary motion of support
vanishes. We first find a weighted limit with a nonempty block of
smaller degree and a nonzero defect. Rank can drop in the limit. We
translate the block away from the defect along the entire arc, then
put the equation of the resulting arc in a form that gives the required
vanishing in smaller degree. The proof uses no point-count identity.

\paragraph{Regular functions and defects.}
Write $X_\alpha^\nu$ for the normalization of $X_\alpha$.
We first extend regular functions from the map locus to $X_\alpha^\nu$.
For symmetric $C$ we then extend the individual Pl\"ucker
coefficients across the boundary of $X_\alpha$ in $Z_\alpha^+$.

\begin{theorem}\label{A:statement:1.2}\label{A:af:main}
The comparison on the separated chart induces an isomorphism
\[
       \Aff(\mtM^\alpha):=\operatorname{Spec}
       \Gamma(\mtM^\alpha,\OO)\ \simeq\ X_\alpha^\nu .
\]
It also identifies this normalization with the normal model of
\cite[Appendix C]{NW} whenever that model is flat over $H_\alpha$
and has the same disjoint factorization and normalized charts over
single pair collisions. In the symmetric case the ordinary ring
is normal. For a general symmetrizer one cannot omit normalization.
\end{theorem}

\begin{theorem}\label{A:statement:1.3}\label{A:af:qmain}
Suppose $C$ is symmetric. The comparison on the separated chart
extends uniquely to a morphism
\[
      \Pi_\alpha:Z_\alpha^+\longrightarrow\QM^\alpha
\]
to normalized based Pl\"ucker quasimaps. It is surjective on geometric
points and is an isomorphism over the defect-free locus. On the
reduced stratum of exact defect degree $\delta$ the target is
$\mtM^{\alpha-\delta}\times H_\delta$. For a fixed point $(f,D)$
of this stratum the reduced fibre is isomorphic, after a choice of
separating translate, to
\[
                 \prod_{c\in |D|}K^+_{\delta(c)} .
\]
The punctual factors are given by equations in
Section~\ref{A:af:fibres}. On $X_\alpha$ replace each factor by its
ordinary open. These opens may be empty.
\end{theorem}

The exact-defect stratification and the symplectic stratification answer
different questions. On the generic disjoint part of a leaf the
nonsimple particles account for the entire defect. On its closure
they still give a divisor of the defect on the marked support space.
We will see precisely what can happen to the remaining particles.

\paragraph{Geometric inputs.}
For maps we use the reduced irreducible based-map space, its normalized
Pl\"ucker coordinates and disjoint-support factorization
\cite[\S 2]{BFG}, \cite[\S 4.2]{BV}. For $X_\alpha$ we use its
oriented localization and pure-gauge injections,
as in \cite{BFN2,NW,Symm}. We record where these descriptions enter
the proofs.
\begin{itemize}
\item Section~\ref{A:mt:chart} identifies the separated charts.
On maps we split the fractions $R_i/Q_i$ by partial fractions,
keeping the simple-pole residues unchanged. The principal-parts
construction in the proof of Lemma~\ref{A:af:split} extends the
splitting across collisions within each cluster. For honest maps
it uses only the successive central quotients of the negative
pro-unipotent group and is independent of the comparison morphism.
Lemma~\ref{A:mt:split} gives the corresponding splitting on the
ordinary chart for symmetric $C$ and the change of coordinates that makes
it Poisson. Translation of the support line acts on both spaces.
For one colour both spaces parametrize coprime pairs of polynomials.
\item On $X_\alpha$ the elementary numerator coefficients of
Section~\ref{A:mt:chart} are regular. In each polarization the coordinate
ring embeds as a Poisson subalgebra of the product-model ring of the
pure gauge factors with their indicated bracket. Edge reversals
preserve the signed numerator values. In the abelian example we use
the charge formula written in Section~\ref{A:mt:example}.
\item For symmetric $C$, Section~\ref{A:mt:positive} derives flatness
and the generators of the positive chart from
Lemma~\ref{L:src:bounded-generation} and
Theorem~\ref{L:src:adjoint-comparison}. Lemma~\ref{A:mt:defect}
then describes the boundary of the ordinary chart by defects.
\end{itemize}
The proof of Theorem~\ref{A:mt:main} uses no classification of lower
symplectic leaves.

For Theorem~\ref{A:af:main} we use the weighted box description of
\cite{Symm}, recalled in the proof of Proposition~\ref{B:prop:comparison}.
The finite locally free pieces and generation in degree one give a
flat chart of finite type over $H_\alpha$. The ordinary chart is
obtained by inverting the full shift and is integral by the
pure-gauge injection. The same proof gives disjoint factorization.
At a collision of two adjacent colours we use the rank-one lattice
formula of \cite[Lemma~9.1]{Symm}.

For Theorem~\ref{A:af:qmain} we use the positive chart of
Section~\ref{A:mt:positive}. The target is the
coefficient scheme defined in Section~\ref{A:af:extension}. Strata and
fibres are compared with their reduced structures. The application
to individual leaves in Section~\ref{A:af:leaf} uses the punctual and
disjoint descriptions in Theorems~\ref{L:statement:3.2} and~\ref{L:statement:7.7}.

\paragraph{Organization of the proofs.}
Proposition~\ref{A:mt:open} gives the common starting point.
Sections~\ref{A:mt:positive}--\ref{A:mt:example} determine the image of
the immersion. The argument for affinization in
Sections~\ref{A:af:para}--\ref{A:af:normal} needs only the immersion
and the two-colour charts. In particular it does not rely on a
product presentation for degree-one maps to a partial flag.
Sections~\ref{A:af:extension}--\ref{A:af:affine} treat the contraction
to quasimaps and give examples. Appendix~\ref{A:app:plcas} compares
a bracket on the Pl\"ucker presentation with the bracket from
ADHM reduction on an affine degree-one family.

\section{Simple root actions and the open immersion}\label{A:section:2}\label{A:mt:chart}

Write $p_i(z)$ for the Pl\"ucker polynomial in the fundamental module
$V(\omega_i)$, normalized by the highest vector at infinity. Calculations
can be made in the weight completion. For the highest-component
functional $\lambda_i$ and the simple raising operator $e_i$ put
\[
 Q_i(z)=\lambda_i(p_i(z)),\qquad R_i(z)=\lambda_i(e_i p_i(z)).
\]
The polynomial $Q_i$ is monic of degree $\alpha_i$, and
$\deg R_i<\alpha_i$. On the ordered separated chart write $w_a$ for
a root of colour $i(a)$ and $y_a=R_{i(a)}(w_a)$. The simple-pole
residue is $y_a/Q'_{i(a)}(w_a)$. The ordered supports and the invertible
$y_a$ give the coordinates of this chart on the map side.

On $X_\alpha$ choose an orientation, grouping parallel arrows,
and signed pure phases $\tau_a$. In the chart comparison we use
\begin{equation}\label{A:mt:phases}
 y_a=\tau_a\prod_{j\to i(a)}Q_j(w_a)^{-c_{j,i(a)}},
 \qquad
 \{w_a,\tau_b\}=\delta_{ab}\tau_b/r_{i(a)} .
\end{equation}
All brackets among supports and among pure phases vanish. The
product ranges over distinct incoming colours. The exponent a
single charge at $i$ sees from an incoming $j$ is
$g_{ij}f_{ji}=-c_{ji}$, where
$g_{ij}=\gcd(|c_{ij}|,|c_{ji}|)$ and $f_{ji}=|c_{ji}|/g_{ij}$.
This convention fixes the labelling for unequal levels.

\begin{lemma}\label{A:statement:2.1}\label{A:mt:shear}
For each active colour $i$ the action of $\exp(v e_i)$ on maps
agrees on the separated chart, wherever both sides are separated,
with a regular Poisson additive action $g_i(v)$ on $X_\alpha$.
On both sides
\[
 Q_i\longmapsto Q_i+vR_i,\qquad R_i\longmapsto R_i,
 \qquad Q_j\longmapsto Q_j \quad (j\ne i).
\]
\end{lemma}
\begin{proof}
The highest components give the displayed transformations since
$\lambda_i e_i^2=0$ and $\lambda_j e_i=0$ for $j\ne i$. At a $j$-root
$w$ with $j\ne i$, the flag belongs to the opposite simple Bruhat cell
labelled by $s_j$. Indeed the unique vanishing principal component
forces the Weyl element to fix every $\omega_k$ with $k\ne j$ and
to move $\omega_j$. In a representative $u^-\dot s_j b$ the simple
$i$-coordinate of $u^-$ is $R_i(w)/Q_i(w)$. The vector $f_jv_{\omega_j}$
is $i$-highest of weight $-c_{ij}$. Other terms of $u^-$ involving
a lowering operator of a different colour cannot return to this weight
under $e_i$. The rank-one string therefore gives
\begin{equation}\label{A:mt:mult}
 R_j(w)\longmapsto R_j(w)
       \left(\frac{(Q_i+vR_i)(w)}{Q_i(w)}\right)^{-c_{ij}}.
\end{equation}

Choose all incident arrows pointing out of $i$. In the pure $i$-factor
$R_i(w_a)=\tau_a$, and the Hamiltonian for the convention
$\mtX_f(h)=\{h,f\}$ is
\[
 -r_i[z^{\alpha_i-1}]R_i
      =-r_i\sum_{i(a)=i}\frac{\tau_a}{Q_i'(w_a)} .
\]
Differentiating the interpolation equations gives
$\dot w_a=-\tau_a/Q_i'(w_a)$ and
$\dot\tau_a=-\tau_aR_i'(w_a)/Q_i'(w_a)$ in that colour.
Thus $\dot Q_i=R_i$ and $\dot R_i=0$. The shear preserves coprimality
on the pure factor, so the derivation is locally nilpotent on the
pure product ring. By the Hamiltonian formula it preserves the
subalgebra $\mtC[X_\alpha]$ and hence integrates there. The other pure factors stay fixed, giving exactly
\eqref{A:mt:mult} by \eqref{A:mt:phases}.
\end{proof}

\begin{proposition}\label{A:statement:2.2}\label{A:mt:open}
The translates of the separated chart cover $\mtM^\alpha$ and give
the open immersion in Theorem~\ref{A:mt:main}. A translate can be
chosen so that its supports avoid any prescribed finite subset of
$\mtA^1$.
\end{proposition}
\begin{proof}
In a simple-root orbit minimize
$\sum_{i<j}\deg\gcd(Q_i,Q_j)$. For a general parameter, one shear
creates no new common root of different colours and cannot increase
an old common order. Minimality forces each old common order to
persist. Applying the argument successively to a fixed word with
independent generic parameters shows that a common root $c$ would
persist for every such word. For either participating colour $i$,
$Q_i(c;gf)$ then vanishes identically in the parameters of each word $g$.
Derivatives at zero give the functionals
$\lambda_i e_{j_1}\cdots e_{j_h}$ on $p_i(c)$. By the nondegenerate
contravariant form these span the restricted dual and separate the
weight completion. This contradicts $p_i(c)\ne0$.

Once the colours have disjoint supports the simple cell at each
$i$-root gives $R_i(w)\ne0$, even for a repeated root. A general member
of $Q_i+vR_i$ has simple roots by separability in characteristic zero
and avoids the other colours. Since $Q_i$ and $R_i$ have no common
zero at this stage, each point of a prescribed finite set rules out
at most one value of $v$. Applying this to one colour at a time
separates all roots while avoiding the given set.

On each translate define the map by $g_X^{-1}j_{\mtSep}g_{\mtM}$.
Lemma~\ref{A:mt:shear} proves agreement on the dense open where all
intermediate steps are separated. Irreducibility and separatedness
give agreement on overlaps, also for the local inverses. The maps
glue over $H_\alpha$ and their images have full Poisson rank. The
same dense-open argument gives compatibility with any disjoint-support
factorization in the residue frame on both sides.
\end{proof}

\section{The symmetric positive chart}\label{A:section:3}\label{A:mt:positive}

From here through Section~\ref{A:mt:arc} take $C$ symmetric and write
$m_{ij}=-c_{ij}$ for $i\ne j$. Let $Z_\alpha^+$ be the positive chart,
with $X_\alpha=D(U)$ for the full charge $U$. Set $s_a=y_a/Q'_{i(a)}(w_a)$.
For a subset $S$ of the labelled roots write $\deg S$ for its colour
multiplicities. The coordinate presentation we use is
\begin{equation}\label{A:mt:sel}
 M_\eta(f)=\sum_{\deg S=\eta} f(w_S,w_{S^c})
      \prod_{a\in S}s_a
      \prod_{\{a,b\}\subset S}(w_a-w_b)^{c_{i(a)i(b)}} .
\end{equation}
Fix the order of a difference of distinct colours once and for all.
Signs depending only on the selected degree can be fixed consistently,
so $U=M_\alpha(1)$ is the product of all $\tau_a$ up to sign.
The insertion $f$ is polynomial, symmetric separately within
the selected and unselected roots of each colour. The factors for
two selected roots of the same colour cancel the two internal tangent
denominators. For different colours they cancel the internal arrows.

The support coefficients and the functions \eqref{A:mt:sel} generate
the Poisson algebra of $Z_\alpha^+$. This chart is integral, flat over
$H_\alpha$ and of dimension $2N$. To see this, apply
Lemma~\ref{L:src:bounded-generation} and
Theorem~\ref{L:src:adjoint-comparison} to the partition into simple
degrees, with $\alpha_i$ particles of colour $i$. All levels are one,
so the first box gives precisely the selections in \eqref{A:mt:sel}.
Flatness passes from the graded pieces to the empty chart by
homogeneous localization and taking degree zero. The separated
chart gives the dimension. Since the selection correspondence is
finite over the support base, finitely many homogeneous insertions
suffice.
Identities of regular functions can be checked on the ordered
separated chart.

\begin{lemma}\label{A:statement:3.1}\label{A:mt:split}
Over the base of an ordered splitting into two disjoint clusters $A,B$,
a Poisson product chart is given by
\begin{equation}\label{A:mt:cluster}
 s'_a=s_a\quad(a\in A),\qquad
 s'_b=s_b\prod_{a\in A}(w_b-w_a)^{c_{i(a)i(b)}}\quad(b\in B).
\end{equation}
It allows collisions within either cluster. The full coordinate is a
unit precisely when both full coordinates are units.
\end{lemma}
\begin{proof}
For $a\ne b$ the bracket
$\{\log s_a,\log s_b\}=c_{i(a)i(b)}/(w_a-w_b)$ follows from
\eqref{A:mt:phases}. Logarithms in brackets denote division by a unit.
The change \eqref{A:mt:cluster} eliminates the mixed brackets. A selection
term becomes a product of selection terms times the unit
\[
 \prod_{a\in A\setminus S,\ b\in B\cap S}
              (w_b-w_a)^{-c_{i(a)i(b)}}
\]
up to sign. Over the coprime splitting, the selection algebra decomposes
according to the two selected degrees. Its idempotents isolate each
pair of degrees, and multiplication of the insertion by the inverse
unit recovers the product generators. This proves the assertion after
the indicated base change. The full selection has no residual factor.
\end{proof}

For comparison with maps one may also retain $s_b$ unchanged in
both clusters. This gives a product of schemes by the same calculation
with the cross factors left in the insertion. To compare the two
products, freeze the divisor of $A$. On $B$ the change in
\eqref{A:mt:cluster} then multiplies each residue by a unit depending
only on its own root and colour. This gives an automorphism on the
open set avoiding the frozen divisor. Multiplying the insertion by
the product of these units on the selected roots proves regularity,
including at repeated roots, and the reciprocals give the inverse.
It is Poisson on $B$ by the separated brackets. Thus the full-rank
locus in the residue frame is exactly the product of the two full-rank
loci over disjoint supports. The map comparison uses this consequence
of \eqref{A:mt:cluster}, while the differential equation below uses the
Poisson product itself.

For $\gamma+\delta=\alpha$ and a coloured divisor $D$ of degree $\delta$
let $g_D$ adjoin $D$ with zero phases. On supports this adds $D$ and on
regular functions it satisfies
\begin{equation}\label{A:mt:growth}
 g_D^*M_\eta(f)=
 \begin{cases}
 M_\eta(f(L,M+D)),&\eta\le\gamma,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
Here $L,M$ denote the two divisors of selected and remaining roots in
degree $\gamma$. These formulas follow on the disjoint chart by setting
all nonempty selections in the second cluster to zero. Varying $D$
and using density extends the relations and the Poisson identity, with
zero bracket on the divisor parameter. For fixed $D$, monic division
recovers the old support and the remaining divisor of every selection,
so this is a closed embedding. With $D$ variable the same argument
gives a closed embedding after base change by addition of divisors.
The union of the images is closed since addition is finite.

\begin{lemma}\label{A:statement:3.2}\label{A:mt:defect}
On the zero-support fibre there is a disjoint decomposition of sets
\[
 (Z_\alpha^+)_0=\coprod_{\gamma+\delta=\alpha}
       g_{\delta[0]}((X_\gamma)_0).
\]
For a point in the indicated piece, $\gamma$ is the unique largest
degree of a nonzero selection, and $M_\gamma(1)$ restricts to $U_\gamma$.
\end{lemma}
\begin{proof}
Each component of $V(U)$ has dimension $2N-1$. By flatness a component
that misses distinct support must dominate a collision divisor and
contain a component of its generic fibre. Near a single collision use
Lemma~\ref{A:mt:split}. For distinct interacting colours the two-particle
equation is $ab=h^m U'$ with support difference $h$, multiplicity
$m>0$, and full coordinate $U'$. On each branch at $h=0$, $U'$ is
free. Without interaction $U'=ab$. For a same-colour collision write
$Q=(z-c)^2-h$, $R=a+b(z-c)$, so $U'=a^2-hb^2$ up to sign.
These formulas follow from \eqref{A:mt:sel} and exclude a vertical
component in all cases. On distinct support $U=0$ removes at least
one empty particle. The closed-image assertion for \eqref{A:mt:growth}
extends this removal to the whole divisor. Iteration and
\eqref{A:mt:growth} give the claim.
\end{proof}

\section{A reflection identity at coincident roots}\label{A:section:4}

Suppose $j_\alpha$ fails to be surjective. Choose a degree $\alpha$
of minimal height $N$ for which this happens and a full-rank point
$x$ outside the image.
By factorization its support is concentrated at one point, since two
disjoint clusters would each have full rank and hence come from maps
by minimality. The one-colour comparison is the usual
description by coprime pairs, so at least two colours are active.
Translate the common position to zero. Every translate by simple
actions is still a counterexample. Each elementary step leaves another
active colour fixed, so the position remains zero throughout. The
active graph is connected. Indeed, different connected components
give a Poisson product without a disjointness restriction by
\eqref{A:mt:sel}. By minimality a word acting on one component could
separate its roots, or move its sole root if it has degree one,
while leaving all other components fixed. Applying one more shear
now shows that for every word $g$,
\begin{equation}\label{A:mt:static}
                 Q_i(z;gx)=z^{\alpha_i},\qquad R_i(z;gx)=0 .
\end{equation}
Call such an orbit stationary in support.

Write $\eta^2=\eta^{\mathsf T}C\eta$. Give $w_a$ weight $2$ and $s_a$
weight $2+\ell_{i(a)}$ with $\ell$ rational. Denote by $W_\ell$ the
weight or its Euler derivation. For homogeneous $f$ of degree $j$,
\begin{equation}\label{A:mt:weight}
 W_\ell(M_\eta(f))=\eta^2+2j+\ell\cdot\eta,\qquad
 e(M_\eta(f))=W_0(M_\eta(f))=\eta^2+2j .
\end{equation}
Indeed each selected pair contributes twice its Cartan entry. These
gradings on the positive ring lower the weight of a bracket by two
relative to the sum of the input weights.

\begin{lemma}\label{A:statement:4.1}\label{A:mt:refl}
Fix $\eta$ and a colour $i$ with $(C\eta)_i>0$. Put
$n=\alpha_i$, $m=\eta_i$, $b=\sum_{j\ne i}m_{ij}\eta_j$.
At a point where $R_i=0$ the following hold.
If $m>b$, then $M_\eta(1)=0$. If $m\le b$, put $s=b-m<m$ and
$\eta'=\eta-(m-s)\mtE_i$. Then
\[
           [v^{m-s}]M_{\eta'}(1)(g_i(v)x)=\pm M_\eta(1)(x).
\]
\end{lemma}
\begin{proof}
Write $Q=Q_i$, $R=R_i$, orient all incident arrows out of $i$, and
fix the selected set $J$ of other colours. Set
$P(z)=\prod_{a\in J}(z-w_a)^{m_{i,i(a)}}$, of degree $b$.
For a polynomial $B$ use $B_{[l,h)}$ for the columns
$z^lB,\ldots,z^{h-1}B$. Put
\[
 D_k=\det[\,P_{[0,n-k)},R_{[0,k)}\,]\pmod Q
\]
where the columns are first reduced modulo $Q$ and then written in
the power basis. Up to a fixed sign, $M_{\eta+(k-m)\mtE_i}(1)$ is
$\sum_J W_JD_k$, where $W_J$ depends only on the other pure factors.
To see this, evaluate the columns at the roots of $Q$, expand in
the rows $S$ of the $R$ columns, and divide by the Vandermonde.
The result is, up to sign,
\[
 \sum_{|S|=k}
  \frac{\prod_{a\in S}R(w_a)\prod_{c\notin S}P(w_c)}
       {\prod_{a\in S,\,c\notin S}(w_a-w_c)} .
\]
The sets in this display run only over colour $i$. The $P$ factors are
the contributions of the outgoing edges that survive cancellation by
the selected mixed pairs. Changing the monomial powers in either set
of columns adds alternating determinants divided by their respective
Vandermondes, hence symmetric polynomial insertions. After summation
against $W_J$, also with any polynomial in the coefficients of $P$,
such determinants are regular by \eqref{A:mt:sel}. This observation
allows the passage to $R=0$ even at collisions.

If $m>b$, all $P$ columns in $D_m$ have degree less than $n-1$.
Let $A$ denote the matrix, $A_l$ its $l$-th column, $e$ the top
coefficient functional $[z^{n-1}]$, and $v=z^{n-1-b}P$. Since
$e(v)=1$, the adjugate identity gives
\[
 D_m=e A\operatorname{adj}(A)v
     =\sum_l e(A_l)\det(A\text{ with column }l\text{ replaced by }v).
\]
Only the shifted $R$ columns contribute. Their extracted coefficients
$e(A_l)$ depend on $Q,R$ alone and vanish at $R=0$. Each replacement
determinant is of the preceding regular type after summation over $J$,
with one fewer selected root of colour $i$. The identity for the sum
is essential here, since $v$ can have nonzero lower coefficients.

Now let $m\le b$. Under the shear the other pure variables and $R$
stay fixed. By monic division the determinant for $D_s$ modulo
$Q+vR$ equals, up to sign, the determinant of order $n+m$ with columns
\[
 [\,P_{[0,n-s)},R_{[0,s)},(Q+vR)_{[0,m)}\,].
\]
The first $s$ columns of the last group have their $v$ terms repeated
in the $R$ group. Extracting $v^{m-s}$ and reordering gives
\[
 [\,P_{[0,n-m)},R_{[0,m)},Q_{[0,s)},P_{[n-m,n-s)}\,].
\]
The last group is monic in degrees $n+s,\ldots,n+m-1$. Eliminate those
rows of the $R$ columns with this group. The elimination coefficients
are linear in the coefficients of $R$ and polynomial in those of $P$.
Delete the highest rows and the last group, then reduce modulo $Q$.
The term without corrections is $D_m$. Each other term has an extracted
$R$ coefficient and a determinant with shifted $P,R$ columns. The
regularity observation applies also when the number of $R$ columns
decreases, with the correspondingly smaller selected degree at $i$.
Summing first and specializing second leaves exactly the desired term.
\end{proof}

\begin{corollary}\label{A:statement:4.2}\label{A:mt:nonpositive}
On an orbit stationary in support, $M_\eta(1)=0$ for $\eta^2>0$.
All nonzero homogeneous selection values there have $e\le0$.
\end{corollary}
\begin{proof}
If $\eta^2>0$, some active row of $C\eta$ is positive. The reflection
in Lemma~\ref{A:mt:refl} preserves the norm and decreases height whenever
the reflected degree is effective. Induct on height over the whole
orbit, using the first case of that lemma if the reflection leaves
the positive cone.

If the second assertion fails, take the largest
$\mu=e(M_\eta(f))/|\eta|>0$ among nonzero values of nonempty selections.
One can use finite homogeneous generators of each selection module
over the support ring, including every $M_\eta(1)$, since all positive
support degrees vanish at zero. Choose $\ell_i=-\mu$. After clearing
denominators, the limit as the scaling parameter tends to infinity
exists on the positive chart, and some nonempty selection survives.
By Lemma~\ref{A:mt:defect}, $M_\gamma(1)$ survives for some $\gamma\ne0$.
It was nonzero initially, of weight zero for $W_\ell$, giving
$\gamma^2=\mu|\gamma|>0$, a contradiction.
\end{proof}

\section{Producing a proper residual degree}\label{A:section:5}

For every $0<\beta<\alpha$ in the componentwise order with
$|\beta|\ge2$, the induction hypothesis and Proposition~\ref{A:mt:open}
give an open cover of $X_{\beta,\mtTop}$ by nonvanishing loci of
support coefficients pulled back by words in the simple actions.
Indeed distinct roots cannot all be zero. Choose finite subcovers.
The chosen functions have strictly positive $e$-weight, since each
simple Hamiltonian has $e$-weight two. Each term obtained by iterated
Hamiltonian differentiation has colour charge in $\mathbb N^I$
since the simple Hamiltonian has charge $\mtE_i$. Only finitely many
terms occur by local nilpotence. Thus some $0<\varepsilon<1$ satisfies
\begin{equation}\label{A:mt:test}
 \ell_i>-\varepsilon\ \text{for all }i
 \quad\Longrightarrow\quad
 \text{all homogeneous terms of every chosen test have } W_\ell>0 .
\end{equation}
These covers persist under extension of the ground field.

\begin{lemma}\label{A:statement:5.1}\label{A:mt:limit}
Up to replacing the minimal counterexample by a simple translate,
there is a rational $\ell$ satisfying the inequalities in
\eqref{A:mt:test} such that $W_\ell(U)<0$ and the maximum of
$W_\ell$ among nonempty selections nonzero at $x$ is zero.
\end{lemma}
\begin{proof}
By Corollary~\ref{A:mt:nonpositive}, $\alpha^2\le0$. Starting with all
$\ell_i$ strictly between $-\varepsilon$ and zero makes every nonempty
selection nonzero at $x$ have negative weight. It suffices to find a
second vector with negative full weight and one positive weight among
these selections. Move along the segment to the first zero. All
conditions are finite and rational as in the preceding proof.

If $(C\alpha)_i>0$, apply Lemma~\ref{A:mt:refl} with $\eta=\alpha$.
Since $U\ne0$, after a shear $M_\rho(1)\ne0$ for
$\rho=s_i\alpha$, where $0<\rho<\alpha$ and $\rho^2=\alpha^2$.
Take $\ell_i=-a$, $0<a<\varepsilon$, and the other entries nonnegative
with
\[
 -\alpha^2+a\rho_i<\sum_{j\ne i}\ell_j\alpha_j
                         <-\alpha^2+a\alpha_i .
\]
This is possible since there is another active colour. It gives the
required two signs.

Suppose now $C\alpha\le0$, restricting the matrix to the active support.
Put $p_i=\eta_i/\alpha_i$. Direct expansion gives
\begin{equation}\label{A:mt:cut}
 d_\alpha(\eta)=-\eta^{\mathsf T}C(\alpha-\eta)
  =\sum_{i<j}m_{ij}\alpha_i\alpha_j(p_i-p_j)^2+
    \sum_i\alpha_i(-(C\alpha)_i)p_i(1-p_i).
\end{equation}
If $\alpha^2<0$, connectedness and a strictly negative row give
$d_\alpha(\eta)>0$ for every nonempty proper selection. At $\ell=-C\alpha$
the weight is $d_\alpha(\eta)+2\deg f$. If any proper selection is
nonzero, slightly decrease the scale of this vector. Its full weight
becomes negative while a proper positive weight persists.

Still assuming $\alpha^2<0$, suppose every nonempty proper selection
vanishes at $x$.
Take a minimal nonzero $\nu\le\alpha$ with $\nu^2\le0$. Its height is
at least two. Every nonempty proper subdegree has positive even norm,
so for such $\xi$,
\[
 d_\nu(\xi)=\tfrac12\big(\xi^2+(\nu-\xi)^2-\nu^2\big)\ge2.
\]
Contract a separated point of $X_\nu$ to zero support with
$\ell=-C\nu$ and parameter tending to zero. The full coordinate has
weight zero and all remaining nonconstant generators, apart from its
inverse, have weight at least two. At the limit a bracket can be nonzero
only if it involves the full coordinate or its inverse. Hence the rank
is at most two. Add the remaining particles at disjoint positions.
The rank is now strictly less than $2N$. Adjust the full coordinate to
$U(x)$ by the colour torus. By \eqref{A:mt:cut} the contraction with
$\ell=-C\alpha$ tends to $x$, since the full value determines the point
when all other nonempty proper selections and support coefficients
vanish. This contradicts closedness of the locus of rank less than $2N$.

Finally, if $C\alpha=0$, the quadratic form on the active graph is
positive semidefinite with kernel spanned by $\alpha$, by
\eqref{A:mt:cut}. Write $\alpha=n\delta$ with $\delta$ primitive.
All $e$-weights are nonnegative even integers. The only nonconstant
selection generators of weight zero are $M_{k\delta}(1)$,
$1\le k\le n$. By Corollary~\ref{A:mt:nonpositive} a nonzero bracket
at $x$ can pair only weights zero and two. Including $U^{-1}$ does
not enlarge the span of the weight-zero differentials. The rank is at
most $2n<2N$, again impossible.
\end{proof}

Choose a positive integer $L$ clearing denominators and let $\lambda$
act with weights $LW_\ell$. The arc $x(u)=\lambda(u^{-1})x$ extends
across zero in $Z_\alpha^+$. Lemmas~\ref{A:mt:defect} and \ref{A:mt:limit}
give
\begin{equation}\label{A:mt:arcstart}
 x(0)=g_{\delta[0]}(y_*),\qquad
 y_*\in(X_\gamma)_0,\qquad \gamma+\delta=\alpha,\quad 0<\gamma<\alpha.
\end{equation}
The weight of $M_\gamma(1)$ is zero. Since $2+\ell_i>0$,
$|\gamma|\ge2$. By \eqref{A:mt:growth} the point $y_*$ is fixed for
the corresponding action. We have made no assertion about its rank.

\section{A Poisson change of arc}\label{A:section:6}\label{A:mt:arc}

Near $x(0)$ the function $H=M_\gamma(1)$ is invertible. Consider
$V=\mtX_{\log H}$, or $V(f)=\{f,H\}/H$. This regular Poisson vector
field has a local analytic flow $\phi_a$ for small complex time $a$.
At a singular point one can lift the vector field to a smooth ambient
chart. Its derivation preserves the defining ideal, so along the flow
a finite set of generators of this ideal satisfies a homogeneous
linear differential system. The flow therefore preserves the space,
with inverse $\phi_{-a}$, and preserves the bracket by the derivation
identity.

By \eqref{A:mt:growth} the restriction of the flow to the residual block
is that of $\mtX_{\log U_\gamma}$, which translates all supports by $a$
and fixes the pure phases. Write this simultaneous translation as
$\theta_a$. Choose a small fixed $a\ne0$. The limiting point now has
clusters at $a$ and at zero. Use \eqref{A:mt:cluster} with the first
cluster at $a$, and then centre this cluster at zero. On a small disc
we have
\[
 \phi_a(x(u))=(\theta_a y(u),z(u)),\qquad
 y(0)=y_*,\qquad z(0)=o_\delta ,
\]
where $o_\delta$ denotes pure defect. The coprime splitting exists
analytically by choosing disjoint discs about the two positions. For
$u\ne0$ the left side has rank $2N$ because the grading rescales the
Poisson tensor by a nonzero scalar and the flow is Poisson. By the
product chart the rank of $y(u)$ is $2|\gamma|$. Since
$U_\gamma(y_*)\ne0$, the whole residual arc, after shrinking the disc,
lies in $X_\gamma$. Among the finitely many maximal rank minors of its
Poisson matrix on algebra generators at least one has a nonzero
analytic germ. Its Taylor series is nonzero over $\mtC((u))$.

Put $W=W_\ell$. Since $W(H)=0$ and the bracket lowers weight by two,
$[W,V]=-2V$, hence $(\phi_a)_*W=W-2aV$. In the first cluster the
variables $s'_b$ are unchanged from $s_b$ in \eqref{A:mt:cluster}.
After replacing $w_b$ by $w_b-a$, the first projection of $W$
becomes $W_\ell^\gamma+2a\mtX_{\log U_\gamma}$.
Write $H_a(y,z)=H(\theta_a y,z)$ in the product chart.
Then $H_a(y,o_\delta)=U_\gamma(y)$, by the choice of the first
cluster and \eqref{A:mt:growth}. This is an identity as $y$ varies
near $y_*$, since adjoining the empty second cluster is precisely the
fixed growth map there. The original arc solves $u\partial_u x=-LW(x)$.
In the translated, centred product the first component of $V$ is the
Hamiltonian field of $\log H_a$ in the $y$ variables. Thus projecting
$-L(W-2aV)$ gives
\begin{align}
 u\frac{d}{du}f(y(u))
   &=\big(-LW_\ell^\gamma f+\{f,K(u)\}\big)(y(u)),\label{A:mt:ode}\\
 K(u)&=2La\log\frac{H_a(y,z(u))}{U_\gamma(y)}.\nonumber
\end{align}
Here the bracket is in the $y$ variables, with $z(u)$ a parameter.
Put $R=\widehat{\mathcal O}_{X_\gamma,y_*}$. In the completed product
ring $H_a-U_\gamma$ belongs to the ideal of the second base point
$o_\delta$. Substitution of $z(u)$ alone carries that ideal into
$uR[[u]]$. Hence the formal logarithm gives $K(u)\in uR[[u]]$ before
substitution of $y(u)$. Equation \eqref{A:mt:ode} extends from local
coordinates to all of $R$ by continuity.

\begin{lemma}\label{A:statement:6.1}\label{A:mt:formal}
Let $R$ be the completed local ring of an affine complex Poisson
variety at a fixed point of a one-parameter group. Let $D$ be its
integer weight derivation, and let the bracket lower weight by $b$.
Suppose an arc $T:R[[u]]\to\mtC[[u]]$, centred at that point and fixing
$\mtC[[u]]$, satisfies
\[
 u\partial_u\circ T=T\circ\mathcal D,\qquad
 \mathcal D=u\partial_u-D+\mtX_{K(u)},\qquad K(u)\in uR[[u]].
\]
There is an arc $T'$ at the same point with the same generic Poisson
rank for which
\begin{equation}\label{A:mt:homogeneous}
 Df=wf \quad\Longrightarrow\quad [u^n]T'(f)=0
                  \quad\text{unless } n=-w .
\end{equation}
\end{lemma}
\begin{proof}
If $Dg=wg$, then
\[
 [u\partial_u-D,u^k\mtX_g]=(k-w+b)u^k\mtX_g .
\]
At step $k\ge1$, write the order-$k$ Hamiltonian as $f_k$.
Conjugate the current operator by
$\psi_k=\exp(u^k\mtX_g)$, using $\psi_k^{-1}\mathcal D\psi_k$.
For $w\ne k+b$ set $g_w=-(f_k)_w/(k-w+b)$, and set $g_{k+b}=0$.
The only terms left at this order have Hamiltonian of weight $k+b$.
No lower term changes, and all new higher-order contributions are
Hamiltonian by the Jacobi identity.

For mixed positive and negative weights carry out the weight divisions
on each finite-dimensional vector space $R/\mathfrak m^d$. They commute
with the quotient maps and thus give a well-defined $g$ in the limit.
The quotients are used solely to decompose weights. A derivation
$\mtX_g$ is continuous and loses at most one order in $\mathfrak m$.
The exponentials and the product $\Psi=\psi_1\psi_2\cdots$ therefore
define continuous Poisson automorphisms over $\mtC[[u]]$ by $u$-adic
convergence, also continuous in the $(\mathfrak m,u)$-adic topology.

Set $T'=T\Psi$. The transformed operator is
$u\partial_u-D+\sum_{k\ge1}u^k\mtX_{h_k}$, with $Dh_k=(k+b)h_k$.
For $f$ of weight $w$, comparison of coefficients gives
\[
 (n+w)[u^n]T'(f)=\sum_{k=1}^n[u^{n-k}]T'(\mtX_{h_k}f).
\]
Each $\mtX_{h_k}f$ has weight $w+k$. If $n+w\ne0$, every summand
vanishes by induction on $n$. This proves \eqref{A:mt:homogeneous},
including the effect of resonant Hamiltonians.

To compare ranks, choose algebra generators of the affine variety,
centred at the point. The bracket matrix of any finite collection
of formal functions evaluated on $T$ is obtained by multiplying
the original matrix on both sides by the formal Jacobian and its
transpose. This follows by lifting to a power series ring and using
the chain rule. After evaluation all centred coordinates have positive
$u$-order, so the differentiated series converge. Applying this to
the images of the generators under $\Psi$ and using preservation of
the bracket bounds the rank on $T'$ by that on $T$. The inverse
automorphism gives the reverse inequality.
\end{proof}

\begin{proof}[Proof of the symmetric assertion of Theorem~\ref{A:mt:main}]
Apply Lemma~\ref{A:mt:formal} to \eqref{A:mt:ode} with
$D=LW_\ell^\gamma$ and $b=2L$. We obtain a formal arc whose generic
point has full rank in degree $\gamma$ and on which every strictly
positive-weight function vanishes. Since $2\le|\gamma|<N$,
\eqref{A:mt:test} forces all the tests of the smaller full-rank cover
to vanish simultaneously. This is impossible over $\mtC((u))$ as
well as over $\mtC$. Indeed the nonvanishing loci of Poisson minors
are covered by the test opens, and this inclusion of opens is preserved
by field extension. This excludes a minimal counterexample.
\end{proof}

\subsection{A common arithmetic model for the comparison}\label{A:a:arithmetic}
Over a finite field we count points of the specialization of the
open leaf constructed in characteristic zero. We choose a common
arithmetic model for any fixed finite range of degrees.

\begin{proposition}[Comparison on the zero fibre]\label{A:statement:6.2}\label{A:a:pointmatch}
Suppose $C$ is symmetric and loopless. Fix a finite set of degrees.
Over a localization of the ring of integers of a number field, take
models of finite presentation of the based-map spaces and the open
leaves, together with their support maps, whose complex fibres are
those of Theorem~\ref{A:mt:main}. After a common finite extension
of the number field and removal of finitely many places, for every
chosen degree and every finite extension $k$ of a remaining residue
field there is a bijection
\[
 \mtM^\alpha_0(k)\ \simeq\
   \bigl(X_{\alpha,\mtTop}\cap\pi_\alpha^{-1}(\alpha[0])\bigr)(k).
\]
Here $\pi_\alpha$ is the support morphism and the subscript $0$
on maps denotes the fibre of the same coloured divisor. If only
the reduced zero fibres have been fixed over the arithmetic base,
it suffices to compare those fibres over $\mtC$.
\end{proposition}
\begin{proof}
The morphism of Theorem~\ref{A:mt:main} and its inverse commute with
support. Indeed, the two support maps agree on the dense separated
open, and the support base is separated. In particular both maps
restrict to the specified fibres, including their reductions.

The isomorphism may initially be defined only over $\mtC$. Descend
both arrows, the identities for their two compositions and their
compatibility with support to a finitely generated subalgebra of
$\mtC$ over the chosen number field. This is finite-presentation descent, applied
on finite affine covers including the gluing identities. Specialize
at a closed point of this algebra. The residue field is a finite
extension, and both compositions are still identities. Spread the
finite diagram out over a localization of its ring of integers.
If fixed models of the fibres were used, apply the same construction
to their reductions. Nilpotents do not affect field-valued points.
Use one field and one localization for the finite list of degrees.
Base change now proves the assertion. No choice of a generic
translation over $k$ is required.
\end{proof}

\begin{corollary}[Semi-infinite intersections]\label{A:statement:6.3}\label{A:a:orbit}
In Proposition~\ref{A:a:pointmatch} take the simply connected root
datum and the based-map model of
\cite[Sections~2.1, 2.3 and 2.6]{BFK}. Identify its base flag and
labelled boundary divisors with those of $\mathcal B$, exchanging
the Borel conventions. With $\gamma=\sum_i\alpha_i\beta_i^\vee$
and the orbit conventions of \cite{BFK}, one has
\begin{equation}\label{A:a:gkbridge}
 \#\bigl(T^{-\gamma}\cap S^0\bigr)
   =\#\mtM^\alpha_0(k)
   =\#\bigl(X_{\alpha,\mtTop}\cap\pi_\alpha^{-1}(\alpha[0])\bigr)(k).
\end{equation}
\end{corollary}
\begin{proof}
Write $K=k((z))$ and $\mathcal O=k[[z]]$. In the quotient
$\widehat G(K)/\widehat G(\mathcal O)$ in the conventions of
\cite{BFK}, the two sets are the orbits of $z^{-\gamma}$ under
$U^-(K)$ and of the unit under $\widehat U(K)$, respectively.
The pullback of the boundary divisor labelled $i$ is the zero
divisor of the fundamental coefficient $Q_i$. These divisors give
precisely the support used in Proposition~\ref{A:a:pointmatch}.
Thus the fibre consists of based maps whose restriction away from
zero lands in the big cell. Theorem~2.7 of \cite{BFK}
identifies its $k$-points with the indicated intersection.
Proposition~\ref{A:a:pointmatch} gives the other equality.
This is an identification of sets before any normalization of counts.
\end{proof}

One may instead work throughout with the realization and the integral
models of \cite[Section~4.2]{BV}. In those conventions interchange
the two distinguished points of the source by inversion.
The proof of \cite[Proposition~4.2.6]{BV} identifies the reduced
intersection $S_\gamma\cap T_0$ with the reduced central map fibre.
Finite type over the integers follows from
\cite[Proposition~4.2.7]{BV}.
Translation by $z^{-\gamma}$ shifts both indices by $-\gamma$.
This gives the analogous point equality within that realization
when the complex map fibre is the one in Theorem~\ref{A:mt:main}.
This argument compares neither arbitrary group completions nor
different integral realizations with one another.

\section{Three unequal levels}\label{A:section:7}\label{A:mt:example}

We finish the proof of Theorem~\ref{A:mt:main} by computing the example.
For the indicated matrix the levels are $(6,3,2)$. Let the supports
be $a_1=a,a_2,a_3$ and put $h_j=a_j-a$ for $j=2,3$.
Use torus characters $\tau^k$ for $k\in\mtZ^3$. With edges pointing
out of the centre, the degree-$k$ piece of the ordinary coordinate ring
over $\mtC[a,h_2,h_3]$ is generated by
\begin{equation}\label{A:mt:charge}
 h_2^{(2k_2-k_1)_+} h_3^{(3k_3-k_1)_+}\tau^k,
 \qquad b_+=\max(b,0).
\end{equation}
This is the one-particle charge formula of the matching model
\cite{Symm,NW}. On the edge of width $p=2$ or $3$ at the centre and
width one at the other end the sum giving the exponent is
$\sum_{b=0}^{p-1}(k_j-\lfloor(k_1+b)/p\rfloor)_+$.
The floors take at most two consecutive integer values and sum to
$k_1$, so the sum of positive parts equals $(pk_j-k_1)_+$. Each edge
satisfies the hypothesis of \cite[Theorem C.7]{NW}.

The forms $k_1-2k_2$ and $k_1-3k_3$ give a surjection
$\mtZ^3\to\mtZ^2$. Lifts of the standard basis and the primitive
generator of the kernel are
\[
 b_2=(3,1,1),\qquad b_3=(4,2,1),\qquad r=(6,3,2).
\]
Put $z_j=\tau^{b_j}$, $w_j=h_j/z_j$, $U=\tau^r$.
Here $w_j$ is a transverse coordinate, not a support root.
By \eqref{A:mt:charge} the ring is polynomial in $a,z_2,w_2,z_3,w_3$
and Laurent polynomial in $U$, with $h_j=z_jw_j$. Indeed writing
$k$ in the displayed lattice basis expresses every generator as a
monomial in these variables. Their algebraic independence follows
after inverting $h_2h_3$. The brackets satisfy
\[
 \{a,U\}=U,\qquad
 \{z_j,w_k\}=\delta_{jk}/6,\qquad
 \{U,z_j\}=\{U,w_j\}=\{w_2,w_3\}=\{z_2,z_3\}=0 .
\]
This proves full rank everywhere, regardless of the brackets of $a$
with the transverse coordinates.

The three simple numerator values in \eqref{A:mt:phases} are
\[
 R_1=z_2z_3/U,\qquad R_2=Uw_2^2,\qquad R_3=U^2w_3^3 .
\]
In fact $\mtE_1=b_2+b_3-r$, $\mtE_2=r-2b_2$ and
$\mtE_3=2r-3b_3$. Substitution in the simple transformations gives
\begin{align*}
 g_1(v)&:\quad a\mapsto a-vz_2z_3/U,\qquad
              (w_2,w_3)\mapsto(w_2,w_3)+v(z_3,z_2)/U,\\
 g_2(v)&:\quad z_2\mapsto z_2-vUw_2,\\
 g_3(v)&:\quad z_3\mapsto z_3-vU^2w_3^2 ,
\end{align*}
with all omitted coordinates fixed. These polynomial transformations
can be checked on distinct supports.

When all four transverse coordinates vanish, every simple action
fixes the point and the supports coincide. Otherwise, applying
$g_2$ or $g_3$ if necessary, we may arrange that $z_j\ne0$ for some
$j\in\{2,3\}$. For the other index $k$, the action $g_1$ can now
make $w_k$ nonzero, and $g_k$ can then make $z_k$ nonzero. With
both $z$'s nonzero, a general $g_1(v)$ makes both $w$'s nonzero.
The actions $g_2$ and $g_3$ now vary $z_2$ and $z_3$ independently,
so $h_2$ and $h_3$ can be made distinct and nonzero.
Proposition~\ref{A:mt:open} proves
\[
 X_\alpha\setminus j_\alpha(\mtM^\alpha)
    =\{z_2=w_2=z_3=w_3=0\}\simeq\mtA^1\times\mtG .
\]

\begin{corollary}\label{A:statement:7.1}
On compatible split good reductions of this example, with $F_\alpha$
the zero-support fibre, the geometric open loci satisfy
\[
 \# F_\alpha(\mathbb F_q)=(q-1)(2q-1)^2,\qquad
 \#\mtM^\alpha_0(\mathbb F_q)=4q(q-1)^2 .
\]
\end{corollary}
\begin{proof}
Set $a=0$ and $z_jw_j=0$ for $j=2,3$. Each pair contributes $2q-1$
choices and $U$ contributes $q-1$. The excluded set has $q-1$ points.
Here the map locus is the reduction of the open set just identified.
The orbit argument only takes place over the algebraic closure.
\end{proof}

The omitted cylinder has codimension four in this example. To
compute the affinization in arbitrary degree we now turn to the
codimension-one boundary of the map locus. The relevant local model
comes from two colours on the full flag.

\section{Degree one on a partial flag}\label{A:section:8}\label{A:af:para}

Consider the symmetric matrix with off-diagonal entries $-m$, $m\ge3$.
Let $P$ be the stabilizer of the highest line for $\omega_1$, with
semisimple Levi at vertex 2. Write $B_m$ for the based degree-one
map space to $G/P$, allowing the pole to move. Set
$V_m^\times=(\A^2\setminus0)/\mu_m$ for the scalar action. The
first string gives a useful coordinate on $B_m$. It does not
trivialize the other directions.

\begin{proposition}\label{A:statement:8.1}\label{A:af:notproduct}
For the thick partial flag, the degree-one map space $B_m$ is not
isomorphic to
$V_m^\times\times\A^m$. In particular the affine cone product
$(\A^2/\mu_m)\times\A^m$ cannot describe the space of honest maps.
\end{proposition}
\begin{proof}
Let $v$ be a highest vector. Normalize the degree-one polynomial
as $(z-a)v+u$, with $u$ having zero highest component. The grade-one
part of $u$, for the coefficient of the first simple root, belongs to
the vertex-2 string through $f_1v$, a copy of $\Sym^m\C^2$.
We check that it is a nonzero pure power.

At $a$ the highest component has a simple zero. On the cell through
$\dot s_1P$ for the opposite parabolic, its grade-one vector is a
Levi translate of $f_1v$ up to scalar, since the opposite radical
strictly increases the grade. The identity cell has nonzero highest
component. All other minimal double coset representatives start
with $s_1s_2s_1$. Write
$\omega_1-w\omega_1=n\beta_1+k\beta_2$. The reduced-word expansion
has nonnegative terms, and the indicated prefix contributes $m^2$
to $n$. By Weyl invariance the norm squared of this difference is
$2n>2$. It cannot be a root. The differential of the highest
coordinate at the extremal line therefore vanishes, by the root
description of the tangent space. Vanishing holds on the entire
opposite parabolic orbit since that coordinate is semi-invariant.
Such a point cannot yield a simple zero on a smooth curve.
This proves the assertion and gives a morphism $B_m\to V_m^\times$.

The orbit of $zv+f_1v$ under the vertex-2 Levi gives a section.
It is the homogeneous space of $\mathrm{SL}_2$ with stabilizer
a maximal unipotent group extended by $\mu_m$. Compute the tangent
of $B_m$ along this orbit at the indicated map $f_0$. Its image
curve is the vertex-1 Schubert line. In the tangent bundle restricted
to this line, the part of second-root coefficient zero is $\OO(2)$.
For coefficient one the full vertex-1 string loses its extremal
line in the parabolic quotient, giving
\[
        0\longrightarrow\OO(-m)\longrightarrow
        \OO^{m+1}\longrightarrow E\longrightarrow0.
\]
For a fixed second coefficient $k\ge2$ the strings are full
$\mathfrak{sl}_2$-modules, hence give trivial bundles. Indeed
no root $k\beta_2$ occurs, and reflection in vertex 1 bounds the
first coefficient by $mk$. The calculation is valid weight by
weight in the completion. Twisting by $-\infty$ removes all trivial
summands. Thus
\[
 T_{f_0}B_m=H^0(\OO(1))\oplus H^1(\OO(-m-1)).
\]
Here the displayed decomposition is for the stabilizer torus of
order $m$. It centralizes the first $\mathrm{SL}_2$ and acts
trivially on the first summand and by $t^{-2}$ on each of the $m$
dimensions of the second. The determinant character is trivial,
also on the unipotent part.

If the punctured product description held, $B_m$ would be smooth
and its canonical line would restrict trivially to the orbit by the
determinant calculation. The Picard group of $V_m^\times$ and of
its product with $\A^m$ is $\ZZ/m$, by descent along the free scalar
cover, whose source has trivial Picard group and constant units.
The section makes restriction onto the Picard group of the orbit
surjective, hence an isomorphism in the purported product.
But the canonical line of that product has character $2$ up to
sign, nontrivial for $m\ge3$. This is impossible. The affine cone
product has trivial Picard group by the affine toric description,
which already contradicts the section.
\end{proof}

This obstruction concerns maps to a partial flag. The cyclic
surface in the full-flag calculation below occurs transversally
in an affinization and has a different role.

\section{Full-flag charts at one collision}\label{A:section:9}

Return to a symmetrizable matrix. By Lemma~\ref{A:mt:shear} the
simple translation at $i$ changes $Q_i$ to $Q_i+vR_i$, and acts
on the lower component at a separated $j$-root by
\eqref{A:mt:mult}. We use these two formulas to compute the rings
on the two full-flag charts.
For adjacent $i,j$ take $\alpha=e_i^{\rm deg}+e_j^{\rm deg}$, where
$e_i^{\rm deg}$ denotes one particle of colour $i$. Put
\[
 p=-c_{ij},\quad q=-c_{ji},\quad
 Q_i=z-a,\quad Q_j=z-b,\quad t=b-a,\quad R_i=x,\quad R_j=y .
\]
All other fundamental lines are constant. On the open $t\ne0$
the coordinates $x,y$ are invertible.
\begin{lemma}\label{A:statement:9.1}\label{A:af:rings}
The two opens $D(x)$ and $D(y)$ in the map space have rings
\[
 \C[b,t,x^{\pm1},(y/t^p)^{\pm1}],\qquad
 \C[b,t,y^{\pm1},(x/t^q)^{\pm1}].
\]
Their union contains all codimension-one points.
\end{lemma}
\begin{proof}
On $D(x)$ the action sends $t$ to $t+vx$. Take $v=(1-t)/x$
to reach the section $t=1$. The inverse shear provides an inverse
map on this open. On the separated locus the transformed $y$ is
$y/t^p$ by the string calculation. The other open follows by
exchange of vertices. The constant sign can be absorbed in a unit.
Both functions vanish only at a collision. A divisor in the
complement would be a component of $t=0$. At a general point of
it each elementary motion keeps $t=0$. The image of the product of
the divisor with the parameter line is irreducible, contains the
divisor and is contained in $t=0$, so each simple action preserves
the divisor. This contradicts Proposition~\ref{A:mt:open}.
\end{proof}

Normality of the map space follows here already from its cover by
simple translates of the smooth separated chart. For
$B=\C[b,t]$ use lattice coordinates $x=u_{1,0}$ and
$y=t^p u_{0,1}$, with $u_{k,l}u_{k',l'}=u_{k+k',l+l'}$.
Intersecting the two Laurent rings gives
\begin{equation}\label{A:af:sat}
       \Gamma(\mtM^\alpha,\OO)
       =\bigoplus_{k,l\in\ZZ} B\,t^{(pl-qk)_+}u_{k,l}.
\end{equation}
Indeed $t^h x^k y^l$ is regular exactly when
$h+pl\ge0$ and $h+qk\ge0$. Distinct monomials remain distinct
in either chart. Here $s_+=\max(s,0)$.

\section{Normalization and the global extension}\label{A:section:10}\label{A:af:normal}

Write $p=gf$, $q=gf'$, $\gcd(f,f')=1$. In the same polarization
the ramified rank-one formula of \cite[Lemma 9.1]{Symm} gives
\[
 R=\bigoplus_{k,l\in\ZZ} B\,t^{gP(k,l)}u_{k,l},\quad
 P(k,l)=\sum_{a=0}^{f-1}\sum_{b'=0}^{f'-1}
 \left(\left\lfloor\frac{l+b'}{f'}\right\rfloor
      -\left\lfloor\frac{k+a}{f}\right\rfloor\right)_+ .
\]
All charges are integral, with negative charges allowed.
\begin{proposition}\label{A:statement:10.1}
The integral closure of $R$ is \eqref{A:af:sat}. Equality before
normalization holds precisely when $\min(f,f')=1$.
\end{proposition}
\begin{proof}
The sum of positive parts is at least the positive part of the sum,
giving $P(k,l)\ge(fl-f'k)_+$. For $N$ divisible by $f$ and $f'$
all floors within each family at $(Nk,Nl)$ are constant and equality
holds. Every displayed monomial in \eqref{A:af:sat} has its $N$th
power in $R$. The larger ring is normal and inverting $t$ identifies
the fraction fields. When one index is 1 the two families consist
of a single integer and at most two consecutive integers. All
differences have one weak sign. When both exceed 1,
$P(1,1)=f-1>(f-f')_+$.
\end{proof}

For $(p,q)=(2,3)$ one has $u_{1,1}\notin R$ while
$t u_{1,1},u_{1,1}^2\in R$. For arbitrary $(p,q)$ choose
$f l_0-f'k_0=1$. The character $u_{f,f'}$ is a unit in the
normalization. With $z_+=t^g u_{k_0,l_0}$ and
$z_-=u_{-k_0,-l_0}$ the normalized space is
\[
    \A^1_b\times\Gm\times
    \operatorname{Spec}\C[t,z_+,z_-]/(z_+z_--t^g).
\]
Up to units $x$ and $y$ are respectively $z_-^{f'}$ and $z_+^f$.
Thus the two opens of Lemma~\ref{A:af:rings} miss at most a
codimension-two locus on the normalization.

\begin{proof}[Proof of Theorem~\ref{A:af:main}]
The map chart of Proposition~\ref{A:mt:open} is a smooth open, hence it
lifts isomorphically over its image to the normalization. Restrict
the support base to separated configurations and to configurations
with at most one pair colliding. Its complement has codimension at
least two, as is seen on the finite ordered cover. Flatness and
finite normalization give the same lower bound upstairs. Over the
remaining base use the disjoint factorization charts. Different
adjacent colours have just been treated. Disconnected colours give
a product. Two particles of one colour give the coprime-polynomial
chart. Normalization is compatible with these \'etale splittings
and smooth factors. Hence the complement of the lifted open has
codimension at least two. Extension of functions on a normal affine
variety proves the claim. The same calculation on the normal
Appendix C model, using its pair formula and the specified
codimension bound, identifies both rings in the separated field.
\end{proof}

In particular no dimension estimate on a punctual map fibre via a
parabolic degree-one product is needed. Even when the smooth top
contains additional points, codimension two is invisible to this
calculation.

\section{Extension of all Pl\"ucker coefficients}\label{A:section:11}\label{A:af:extension}

Assume henceforth that $C$ is symmetric. We spell out which quasimap
space we use. Write $V_i=V(\omega_i)$, $\widehat V_i$ for the product
of its weight spaces and $v_i$ for the highest vector. A tuple
\[
 p_i(z)=z^{\alpha_i}v_i+\sum_{k<\alpha_i}p_{ik}z^k,
 \qquad p_{ik}\in\widehat V_i ,
\]
satisfies the Pl\"ucker relations if its lines over the function
field give a point of the thick flag. Equivalently impose the
coefficient equations of the flag multicone. We use the reduced
based scheme of these tuples, denoted $\QM^\alpha$, with morphisms
specified on restricted-dual coefficients. Its highest polynomials
are monic. The use of a completed representation need not make
this coefficient algebra finitely generated.

\begin{proposition}\label{A:statement:11.1}\label{A:af:coeff}
Each restricted-dual coordinate of a normalized Pl\"ucker polynomial
extends to $Z_\alpha^+$. If $g$ is any word in the simple positive
subgroups, the highest coordinate of $g p_i(z;x)$ is $Q_i(z;gx)$.
\end{proposition}
\begin{proof}
Let $R_i(z)$ be the elementary interpolation numerator on $X_\alpha$. The Hamiltonian $-[z^{\alpha_i-1}]R_i$ belongs to
the positive algebra by the singleton selections. For a missing
colour use the zero Hamiltonian. Its derivation preserves the
positive algebra by the Poisson property. It is locally nilpotent
after inverting the full selection, by the pure-gauge calculation
of Lemma~\ref{A:mt:shear}. The positive ring injects into that localization, so
the derivation is locally nilpotent on the positive ring itself.
This constructs the simple translations on the whole chart.

For a word with independent parameters form $Q_i(z;gx)$.
Take its derivatives at the origin in parameter space. On the
honest locus these give the coordinates
$\lambda_i e_{j_1}\cdots e_{j_l} p_i(z)$ in the indicated order.
They span the restricted dual, as in Proposition~\ref{A:mt:open}.
All linear dependencies, the coefficient form of the Pl\"ucker
equations, normalization and equivariance hold on a dense open.
They therefore hold on the integral positive chart. This proves
existence and uniqueness of the morphism, coefficient by coefficient.
\end{proof}

At $x$ let $D_i(z;x)$ be the monic greatest common divisor of the
coordinates of $p_i$. In particular $D_i\mid Q_i$. We use the
same symbol for the corresponding effective divisor. We have
\begin{equation}\label{A:af:min}
  \operatorname{mult}_c D_i(x)
   =\min_g\ord_{z=c}Q_i(z;gx).
\end{equation}
Indeed evaluation at parameters and coefficient extraction span the
same space of functionals on polynomials of bounded multidegree for
each fixed word. The union over words spans the restricted dual.
A common power of $z-c$ in all evaluations is thus a common power
in every coordinate. The converse is immediate. In particular the
divisor is unchanged by every simple translation.

\begin{lemma}\label{A:statement:11.2}\label{A:af:def}
On the reduced locally closed locus with $\deg D_i=\delta_i$ the
operation $p_i\mapsto (p_i/D_i,D_i)$ is regular, with inverse
multiplication. Pullback to $Z_\alpha^+$ defines the corresponding
locally closed loci there.
\end{lemma}
\begin{proof}
In the free module $\OO[z]/Q_i$ take the ideal of the coordinate
remainders. Its codimension in a geometric fibre is $\delta_i$.
It is spanned by the remainders multiplied by the powers
$1,z,\ldots,z^{\alpha_i-1}$. Minors detect each rank, even if
the set of columns is infinite. On the reduced constant-rank
locus a nonzero maximal minor supplies a basis locally. In the
quotient the first $\delta_i$ powers of $z$ form a basis, by the
description over a field. The relation for $z^{\delta_i}$ recovers
the monic generator $D_i$. This also covers zero quotient by taking
$D_i=1$. Division by the monic polynomial is regular. The divided
lines have no base point, hence define an honest map with the
required normalization. On the Noetherian source only finitely many
columns are needed.
\end{proof}

For $D=(D_i)$ on the support line write $g_D$ for adjoining a
divisor with empty selection, as in \eqref{A:mt:growth}. Then
\begin{equation}\label{A:af:growth}
       \Pi_{\gamma+\delta}(g_D x)_i=D_i\,\Pi_\gamma(x)_i .
\end{equation}
Indeed $g_D^*Q_i=D_iQ_i$. The top coefficient of the elementary
numerator is a singleton selection with constant insertion, which
restricts to the same Hamiltonian on the smaller space, or zero if
the colour disappears. Growth is Poisson with the divisor as a
parameter, so one can differentiate the identity for $Q_i$ by
any word. Proposition~\ref{A:af:coeff} proves \eqref{A:af:growth}.
In particular $g_Dj_\gamma(f)$ lies over $(f,D)$ even at a collision
between the map and the defect.

\section{Disjoint poles and the fibres}\label{A:section:12}\label{A:af:fibres}

We now construct a factorization that keeps the simple-pole residues
$s_a=R_{i(a)}(w_a)/Q_{i(a)}'(w_a)$ unchanged in both clusters.
Here $w_a$ is a labelled simple root of a support polynomial, of
colour $i(a)$. This is an isomorphism of schemes. To make the
product Poisson one changes the residues of one cluster by units,
as in \eqref{A:mt:cluster}.

\begin{lemma}\label{A:statement:12.1}\label{A:af:split}
For an ordered disjoint splitting of the support into $A$ and $B$,
the residue-preserving splitting of the positive chart intertwines
$\Pi$ with gluing of the two normalized Pl\"ucker tuples. It preserves
the ordinary condition factor by factor. The defects of the two tuples
add with their multiplicities.
\end{lemma}
\begin{proof}
By \eqref{A:mt:sel}, a selection term for $S$ is, up to a fixed sign, an insertion times
\[
 \prod_{a\in S}s_a
 \prod_{\{a,b\}\subset S}(w_a-w_b)^{c_{i(a)i(b)}} .
\]
In the disjoint splitting all cross differences are units, even
when roots coincide within one cluster. On the finite selection
algebra the degrees selected in each cluster determine open and
closed summands by coprimality. On each summand the cross product
and its inverse are regular insertions. Multiplying by them in the
two directions identifies the two generated algebras. The full
selection is a product times a unit.

For clarity, the flag gluing can be performed in the negative
pro-unipotent group $N_-$ of the big cell. Off the support a
normalized tuple is given by $p_i/Q_i=n(z)v_i$ with $n(\infty)=1$.
Given $n_A,n_B$, prescribe a unique $n$ with poles only at the
two divisors and with $n n_A^{-1}$ regular along $A$ and
$n n_B^{-1}$ regular along $B$. Work successively modulo roots of
height greater than $h$. At the next height the kernel is a central
vector group. In ordered polynomial coordinates choose a lift of
the preceding solution. The remaining equations prescribe the
principal parts of an additive correction, with value zero at
infinity. Partial fractions give that correction uniquely. The
algorithm is regular over the coprime base, since inversion of the
opposite support polynomial modulo a power of the given one uses
only an invertible resultant. This also constructs the inverse
splitting, by prescribing one set of principal parts at a time.
All operations at a fixed weight use finitely many heights.

The glued vector $Q_i^AQ_i^B n v_i$ near $A$ is
$Q_i^B(n n_A^{-1})p_i^A$, an invertible regular transformation
times a unit. This proves polynomiality and preservation of local
common factors at $A$, and likewise at $B$. Regularity at infinity
gives the degree bound and normalization. At height one the
principal parts simply add. Thus on the separated honest open this
is the splitting with precisely the indicated residues. Both
constructions there agree with $\Pi$. Density proves the assertion
for the entire split positive chart.
\end{proof}

Put $F_\eta^+$ equal to the fibre over $\eta[0]$, and define the
reduced punctual loci
\[
 K_\eta^+=
 \{x\in F_\eta^+\mid Q_i(z;gx)=z^{\eta_i}
             \text{ for every }i,g\},\qquad
 K_\eta^\circ=K_\eta^+\cap X_\eta .
\]
These are closed in their respective fibres. Equivalently all
non-highest Pl\"ucker coefficients vanish. The empty point belongs
to $K_\eta^+$. Empty products are points.
\begin{proof}[Proof of Theorem~\ref{A:af:qmain}]
Only the fibre description and the defect-free assertion remain.
Translate the residual map by Proposition~\ref{A:mt:open} so its support
is separated and avoids $|D|$. Equivariance gives an isomorphism
of fibres, since the defect is fixed. Split the support by
Lemma~\ref{A:af:split}. At each defect point the entire local degree
is defect, so the local map is the constant based map. Translation
of the support identifies its inverse image with $K^+_{\delta(c)}$.
At every remaining point the simple coefficient is nonzero and
there is exactly one lift, already on the ordinary separated chart.
The inverse splitting proves the product assertion. In the absence
of defect the inverse is $j_\alpha$ on each separated translate,
so it is a morphism. Restricting the full selection to be a unit
gives the ordinary version.
\end{proof}

In particular the following diagram describes a contraction on
every exact-defect piece. Division retains the coloured divisor.
\[
 \Pi_\alpha^{-1}({\QM}^\alpha_{\delta})_{\rm red}
    \xrightarrow{\ \Pi_\alpha\ }
 {\QM}^\alpha_{\delta}
    \xrightarrow[\sim]{\text{division}}
 \mtM^{\alpha-\delta}\times H_\delta .
\]
Over the central fibre all coordinates of $D$ are forced to be
at zero. The residual map then belongs to the degree
$\alpha-\delta$ central fibre of the honest maps. One must
distinguish $K_\eta^\circ$ from the whole ordinary central fibre.

\section{What happens to a symplectic leaf}\label{A:section:13}\label{A:af:leaf}

Let $\mathfrak p$ be a particle partition as in Theorem~\ref{L:statement:7.7}. Denote the
sum of its simple particles by $\gamma$. If the nonsimple
particles have degrees $\beta_s$ and positions $c_s$, put
\[
          D_{\rm bub}=\sum_s\beta_s[c_s] .
\]
At collisions take the closure of the disjoint marked locus in
$X_\alpha$ times the finite space of splittings of its support
into the indicated divisors. We call this the marked closure.
It maps onto the unmarked closure by finiteness.

\begin{proposition}\label{A:statement:13.1}\label{A:af:bub}
On the disjoint part of the leaf the defect is exactly
$D_{\rm bub}$. On the marked closure $D_{\rm bub}\le D(x)$.
For a partition without simple particles the image consists of
the constant based map with this prescribed divisor. The same
rules hold after adjoining any extra empty divisor by growth.
\end{proposition}
\begin{proof}
A nonsimple particle for a loopless symmetric quiver has at least
two colours. Its isolated leaf stays over the small diagonal,
by Theorem~\ref{L:statement:3.2}. Each simple shear acts
within the leaf, since it is Hamiltonian, and fixes the support
polynomial of a different active colour. Consequently the common
position cannot change. All support polynomials stay fixed under
every word, so \eqref{A:af:min} gives the full local defect.
A simple ordinary point has invertible first lower coordinate
and contributes none. Disjoint gluing proves equality there.
On the marked closure the remainders of each coordinate on
division by the indicated monic factors still vanish by density.
The equality when $\gamma=0$ follows by degree. Finally use
\eqref{A:af:growth}.
\end{proof}

\subsection*{A degree jump inside a single leaf}

Consider the three-arrow Kronecker quiver in degree $(2,1)$.
Write $c$ for the second support and $w=z-c$. The change of
gauge variables $(g,h)\mapsto(h^{-1}g,h)$ splits off a factor
$T^*\Gm$ with coordinates $(c,U)$, $U\ne0$. The remaining
framed $\mathrm{GL}_2$ space has the matrix description
of \cite[Proposition 2.17 and Theorem 3.10]{BFNQ}
\[
 \begin{pmatrix}Q&R\\ S&L\end{pmatrix},\qquad
 Q\text{ monic of degree }2,\quad
 \deg R,\deg S<2,\qquad QL-RS=w^3 .
\]
Here $Q_1=Q$, $Q_2=w$. The numerator of colour 1 is $R$.
The colour-2 Hamiltonian is up to sign $U\Res(Q,S)$. Indeed,
on the separated locus with roots $w_j$ of $Q$ one has
$R(w_j)=u_j$, $S(w_j)=-w_j^3/u_j$,
$U=u_0\prod u_j$ and $R_2=\pm u_0\prod w_j^3$ in oriented
abelian coordinates. Regularity gives the identity everywhere.

After eliminating $L$ by monic division, the Jacobian has image
the ideal of $L,R,S$ modulo $Q$. Hence the singular locus is
where all four entries have a common factor, necessarily $w$.
The reduced singular locus has the exact parametrization
\begin{equation}\label{A:af:kr}
      Q=w(w+xy),\qquad R=xw,\qquad S=yw,\qquad L=w .
\end{equation}
It is invariant under Hamiltonian flows, so its reduced ideal is
Poisson. The first shear changes $y$ to $y+s$ and fixes $x$,
by the first-column operation $Q\mapsto Q+sR$,
$S\mapsto S+sL$. Its Hamiltonian is $\pm x$, giving
$\{x,y\}=\pm1$. Together with the independent scalar pair this
makes the entire connected locus a single four-dimensional leaf.
The second Hamiltonian restricts to zero and its flow there is
trivial. Consequently the greatest common divisor of all
translates of $Q$ is $w$ for $x\ne0$ and $w^2$ for $x=0$.
Thus
\[
\begin{array}{c|c|c}
 & (D_1,D_2)&\deg f_{\rm residual}\\ \hline
 x\ne0 &(w,w)&(1,0)\\
 x=0 &(w^2,w)&(0,0)
\end{array}
\]
Even imposing $c=y=0$ leaves both cases on the central fibre.
The partition is $\{(1,1),(1,0)\}$, as seen when $xy\ne0$.
This proves strictness of the divisibility assertion at a collision.

\section{The smallest affine contraction}\label{A:section:14}\label{A:af:affine}

Take the two-arrow quiver in degree $(1,1)$. Write $d=b-a$,
$B=\C[a,b,x,y,U]/(xy-d^2 U)$ for its positive ring and
$A\subset B$ for the image of the quasimap coefficient ring.
The shears change $d$ by $sx$ or $-sy$ and keep $U$ fixed.
For example the first fixes $x$ and sends
$y$ to $y+2sdU+s^2xU$. Therefore
\[
 A=\C[a,b]+(d,x,y)B
  =\C[a,b,xU^r,yU^r,dU^r\mid r\ge0].
\]
Indeed the right side contains the highest coefficients and is
stable under both shears. Conversely the linear and quadratic
terms of the first shear on $yU^r$ recover $dU^{r+1}$ and
$xU^{r+1}$, and the other shear recovers $yU^{r+1}$.
Now apply Proposition~\ref{A:af:coeff}.
The contracted locus $d=x=y=0$ has free coordinate $U$.
We have $A[d^{-1}]=B[d^{-1}]$, $A\ne B$ and $d(B/A)=0$.
The last equality concerns the quotient $B/A$ as an $A$-module.
It does not identify the two special fibres.
The ideal $(d,x,y)$ is Poisson for the bracket on $Z_\alpha^+$, as follows
from the two shears, the support brackets and
$\{a,U\}=\{b,U\}=U$. The expression for $A$ therefore also proves
its Poisson stability. This calculation alone does not identify
any independently defined bracket on a flag quasimap space.

\LocalAppendix
\section{The Pl\"ucker bracket and the degree-one affine calculation}\label{A:section:A}
\label{A:app:plcas}

A Poisson bracket on the coefficients of a quasimap can be defined directly
from highest-weight modules. We compare it with the bracket from ADHM
reduction on a degree-one family for the partial flag of affine
$\mathfrak{sl}_2$. The two brackets differ even on the open set of this
family where the nilpotent matrix is nonzero.

\subsection{The bracket on the Pl\"ucker presentation}

Fix a symmetrizable Kac--Moody algebra of finite rank with a nondegenerate
invariant form on its full realization. For a standard parabolic with Levi
nodes $J$, take $\lambda$ in the monoid generated by the fundamental
weights outside $J$. Write $V_\lambda=L(\lambda)$, let $v_\lambda$ be its
highest vector and set $d_\lambda=\langle\lambda,\alpha\rangle$ for the
given effective degree. Use the product completion over the weight spaces
and the direct sum of their duals as restricted dual. Let $R_{\rm Pl}$ be
the algebra of restricted-dual coefficients of polynomials
$\Phi_\lambda(u)\in\widehat V_\lambda[u]$ of degree $d_\lambda$, with
$\Phi_0=1$, leading coefficient $v_\lambda$, and relations
\[
 i_{\lambda,\mu}\Phi_{\lambda+\mu}(u)
   =\Phi_\lambda(u)\otimes\Phi_\mu(u).
\]
Here $i_{\lambda,\mu}$ is the Cartan inclusion taking the highest vector to
$v_\lambda\otimes v_\mu$. All tensor equalities below are read on
restricted-dual test vectors.

\begin{proposition}\label{A:statement:A.1}
Let $\Omega$ be the canonical tensor of the form and write
$C_{\lambda,\mu}=\Omega_{\lambda,\mu}-(\lambda,\mu)\mathrm{id}$.
The following prescription defines a Poisson bracket on $R_{\rm Pl}$,
where the tensor bracket pairs the coefficients of the two polynomials.
\begin{equation}\label{A:eq:plcas}
 \{\Phi_\lambda(u)\overset{\otimes}{,}\Phi_\mu(v)\}_{\rm Pl}
 =
 \frac{C_{\lambda,\mu}
       (\Phi_\lambda(u)\otimes\Phi_\mu(v))}{u-v}.
\end{equation}
\end{proposition}

\begin{proof}
For two fixed output weights, a positive root in the canonical tensor
must be bounded by the difference between a highest weight and the
corresponding output weight on the factor on which the negative root acts.
Only finitely many terms contribute. Invariance and evaluation on the
highest tensor give $C_{\lambda,\mu}i_{\lambda,\mu}=0$. Hence the
numerator vanishes at $u=v$. Division by $u-v$ is exact over any
coefficient ring and lowers the degree bound in each variable by one.
This preserves the based condition, including the case of degree zero.

To check the relations, bracket both sides of the Cartan inclusion with
$\Phi_\nu(w)$ and multiply by $u-w$. The two results agree by
\[
 (i_{\lambda,\mu}\otimes 1)C_{\lambda+\mu,\nu}
 =(C_{\lambda,\nu}^{13}+C_{\mu,\nu}^{23})(i_{\lambda,\mu}\otimes 1).
\]
This follows from the diagonal Lie action and bilinearity of the scalar
shift. The tensor is symmetric, giving skew symmetry of the bracket.
For Jacobi, set $r_{ij}=C^{ij}/(u_i-u_j)$ on the three modules. By
Leibniz the Jacobi identity on generators follows from
\[
 [r_{12},r_{13}]+[r_{12},r_{23}]+[r_{13},r_{23}]=0 .
\]
Indeed the scalar shifts drop out and the identity follows by clearing
denominators and using $[\Omega^{12},\Omega^{13}+\Omega^{23}]=0$
and its permutations. Clearing spectral differences is injective on
the polynomial ring.
\end{proof}

This proves the assertion for the stated presentation. For a geometric
model imposing further equations one must also check its defining ideal.
We do this for the coefficient image of the following family.

\subsection{A degree-one family for the affine Grassmannian of
\texorpdfstring{$\mathrm{SL}_2$}{SL2}}

Use $X[p]=Xt^p$, the trace form on $\mathfrak{sl}_2$, and dual central
and degree elements $K,d$ with $[d,X[p]]=pX[p]$. Write $\mathbf v$ for
the vacuum of $L(\Lambda_0)$, with $\Lambda_0(K)=1$ and
$\Lambda_0(d)=0$. Here the allowed weights are $k\Lambda_0$ of
degree $k$. The source coordinate is $u$, the loop variable is $t$,
and $a,z$ are parameters. Put
\[
 n=Ee+Hh+Ff=\begin{pmatrix}H&E\\ F&-H\end{pmatrix},
 \qquad B_{\rm par}=\mathbb C[a,z,E,H,F]/(H^2+EF),
 \qquad n_r=z^r n .
\]
Use $X_r=z^rX$ for $X=E,H,F$ and $r\geq 0$. Expanding the loop
$1+n/((u-a)(t-z))$ at $t=\infty$ gives the basic polynomial
\begin{equation}\label{A:eq:vacpol}
 \Phi(u)=u\mathbf v+\psi,\qquad
 \psi=-a\mathbf v+\sum_{p\geq 1}n_{p-1}[-p]\mathbf v .
\end{equation}

Here is a verification of the truncation in \eqref{A:eq:vacpol}.
On the induced level-one vacuum module the derivation
$[T,X[p]]=-pX[p-1]$, $[T,K]=0$, $T\mathbf v=0$ is well defined
because it preserves the inducing relations. It raises energy by one.
If $M$ is the maximal proper graded submodule then $M+TM$ is a
graded submodule missing the vacuum, so $TM\subset M$. Thus $T$ acts
on the simple quotient. Apply $\exp(zT)$ to the integrability relation
$e[-1]^2\mathbf v=0$. This gives
\[
 \left(\sum_{p\geq1}z^{p-1}e[-p]\right)^2\mathbf v=0.
\]
Conjugating by the constant group gives the same identity for every
nilpotent $n$, hence over the reduced nilcone. For
$A=\sum_{p\geq1}n_{p-1}[-p]$, the vector
$(u-a)\exp(A/(u-a))\mathbf v$ is therefore \eqref{A:eq:vacpol}.
All exponentials here are defined degree by degree in energy.
The diagonal action on tensor powers shows that $\Phi(u)^{\otimes k}$
lies in the completed Cartan component, giving the required polynomials
for $k\Lambda_0$.

The coefficient image is precisely
\[
 R_{\rm mode}=\mathbb C[a,E_r,H_r,F_r\mid r\geq0]
             =\mathbb C[a]+(E,H,F)B_{\rm par}.
\]
Indeed $Y[p]X[-p]\mathbf v=p(Y,X)\mathbf v$ for $p>0$ recovers
the three coordinates at each energy, and the higher Cartan powers
add no generators. The second equality follows by taking monomials.
The variable $z$ is recovered on the open set $n\ne0$ by mode ratios.
It is not integral over $R_{\rm mode}$, since reducing a monic equation
modulo $(E,H,F)B_{\rm par}$ would make $z$ integral over $\mathbb C[a]$.

\subsection{The shift and the comparison}

\begin{proposition}\label{A:statement:A.2}
The bracket \eqref{A:eq:plcas} descends to $R_{\rm mode}$. For
$r,s\geq 0$ its values are
\begin{gather}
 \{a,X_r\}_{\rm Pl}=(r+1)X_r \qquad (X=E,H,F),\label{A:eq:plshift}\\
 \{H_r,E_s\}_{\rm Pl}=E_{r+s+1},\quad
 \{H_r,F_s\}_{\rm Pl}=-F_{r+s+1},\quad
 \{E_r,F_s\}_{\rm Pl}=2H_{r+s+1}.\nonumber
\end{gather}
Brackets between modes of the same type vanish.
\end{proposition}

\begin{proof}
Here $(\Lambda_0,\Lambda_0)=0$. Expanding the diagonal identity
$C(\Phi(u)\otimes\Phi(u))=0$ shows that the quotient in
\eqref{A:eq:plcas} equals $C(\mathbf v\otimes\psi)$. For trace-dual
bases $(x_i)=(e,h,f)$ and $(x^i)=(f,h/2,e)$, this is
\[
 \mathbf v\otimes d\psi+
 \sum_{p\geq1,i}x_i[-p]\mathbf v\otimes x^i[p]\psi .
\]
The affine commutator gives, for $p>0$,
\[
 d\psi=-\sum_{q\geq1}q n_{q-1}[-q]\mathbf v,\qquad
 Y[p]\psi=p(Y,n_{p-1})\mathbf v+
          \sum_{q\geq1}[Y,n_{p+q-1}][-q]\mathbf v .
\]
The vacuum term on the first factor gives the bracket with $a$.
For energies $(p,q)=(r+1,s+1)$, the tensor of coefficients is
$\sum_i x_i\otimes[x^i,n_{r+s+1}]$. Reading its entries gives the
three displayed current brackets and the vanishing assertions.

To check descent, equip $B_{\rm par}$ with the bracket
\[
 \{a,z\}=z,\quad \{a,X\}=X,\quad \{z,X\}=0,\quad
 \{H,E\}=zE,\quad \{H,F\}=-zF,\quad \{E,F\}=2zH .
\]
On $z,E,H,F$ this is the Lie--Poisson bracket multiplied by the
central variable $z$. The Euler derivation on these four variables
preserves it, so adjoining $a$ as above preserves Jacobi. The nilcone
equation is a Casimir on these four variables and has Euler weight two.
These formulas restrict to the computed brackets on every coefficient
of \eqref{A:eq:vacpol}, including the zero coefficients. The Cartan
relations then give agreement on every higher power as well. Thus the
kernel of the coefficient map is Poisson.
\end{proof}

In charge one the ADHM variables consist of a scalar pair $a,z$, a row
$I$ and a column $J$ of length two. Take $\{a,z\}=1$,
$\{I_i,J_j\}=\delta_{ij}$, and all other independent brackets zero.
The equation $IJ=0$ and the scalar quotient give the invariant matrix
$n=JI$ of trace and determinant zero. Indeed equal numbers of $I$ and
$J$ in an invariant monomial give products of the entries of $n$, and
every such nilpotent matrix occurs. The entry bracket is
\[
 \{n_{ij},n_{kl}\}_{\rm ADHM}
   =\delta_{jk}n_{il}-\delta_{il}n_{kj}.
\]
Consequently the pullbacks along $(a,z,n)\mapsto(a,n,zn,z^2n,\ldots)$
satisfy
\begin{gather*}
 \{a,X_r\}_{\rm ADHM}=rX_{r-1} \quad (0\text{ if }r=0),\\
 \{H_r,E_s\}_{\rm ADHM}=E_{r+s},\quad
 \{H_r,F_s\}_{\rm ADHM}=-F_{r+s},\quad
 \{E_r,F_s\}_{\rm ADHM}=2H_{r+s}.
\end{gather*}
Thus the ADHM bracket also preserves $R_{\rm mode}$. It gives a second
bracket there. The comparison map fails to be Poisson for the
Pl\"ucker bracket, even up to nonzero scalar rescaling, since
$\{a,E_0\}_{\rm ADHM}=0$ and $\{a,E_0\}_{\rm Pl}=E_0$.
This comparison concerns the indicated coefficient image. It requires
neither a presentation of the entire partial quasimap scheme by this
family nor an extension of the second bracket to other degrees.
\clearpage\endgroup
\begingroup
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\G}{\mathbb G_m}
\newcommand{\LL}{\mathbb L}
\newcommand{\IC}{\mathrm{IC}^0}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\rem}{\operatorname{rem}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\kk}{\overline{\mathbb Q}_{\ell}}
\newcommand{\nn}{\mathfrak n}
\newcommand{\ee}{\mathbf e}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\HH}{\mathcal H}
\newcommand{\Prim}{\operatorname{Prim}}
\newcommand{\Mp}{\mathrm{Maps}}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\key}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbb P}
\newcommand{\Aff}{\mathbb A}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Proj}{\operatorname{Proj}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Seg}{\operatorname{Seg}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\calR}{\mathcal R}
\startchapter{B}{Central fibres and the positive half of~a~Borcherds~Lie~algebra}{Central fibres and the positive half}
\pdfbookmark[2]{The character and the multiplication}{centraltheorems}
\section*{The character and the multiplication}\phantomsection\label{B:opening}

The based-map comparison gives access to components of the
central fibre through simple root actions. To define a product on
their dual classes we return to the projective family. The two
extreme charts supply the two factors of the product.

At level one the fibre of $\PP_{\mathrm{loc}}(V^\alpha)$ over a
divisor of distinct points is a product of projective lines.
The levelled version $Z_C^\alpha$ embeds each line by the Veronese
map of the corresponding degree. What becomes of this product when
all the particles coincide at the origin? We study the fibre over $\alpha[0]$ in two
charts. In the ordinary chart the number of top-dimensional
components gives a weight multiplicity in an enveloping algebra.
In the positive chart their dual classes carry a multiplication.
We construct it by interpolation on $Z_C^\alpha$ itself. For symmetric quivers, \chapref{R} uses this multiplication
to impose the highest-weight relations at real and imaginary vertices.

Let $C=(c_{ij})_{i,j\in I}$ be symmetrizable, with $I$ finite, $c_{ii}=2-2\ell_i$ and $\ell_i\ge0$ integral. The off-diagonal entries are nonpositive integers. Use $g_{ij}=\gcd(|c_{ij}|,|c_{ji}|)$ for an edge. Use the standard matching of levels $r_i$ with
$r_i/|c_{ij}|=r_j/|c_{ji}|$ on each edge. For a symmetrizer $d_i c_{ij}=d_j c_{ji}$ the primitive choice is $r_i=\operatorname{lcm}_j(d_j)/d_i$ on each component. We retain the inherited levels on a subgraph, even if they have a common factor. Put
\[
 A=C^{\mathsf T},\qquad N=|\alpha|=\sum_i\alpha_i .
\]
A particle of colour $i$ has $r_i$ layers. Fixing one layer at $i$
and counting the layers it meets at $j$ with their multiplicities
gives $-c_{ji}$. This number governs the length of a reflection
string and the exponent in a Serre relation, which explains the
transpose.

In the projective family of Definition~\ref{B:def:Z} we write
\[
 X_\alpha=Z_C^{\alpha,\circ}\ \subset\
 Z_\alpha=Z_C^{\alpha,+}\ \subset\ Z_C^\alpha .
\]
The positive chart $Z_\alpha$ is the nonvanishing locus of the empty
coordinate. On the ordinary chart $X_\alpha$ the full coordinate is
also nonzero. At level one $Z_C^\alpha=\PP_{\mathrm{loc}}(V^\alpha)$
identifies with $X_\kappa^\alpha$ of \chapref{L} by the change of frame
in Appendix~\ref{B:sec:symmetric}. The multiplicity $\ell_i$ is denoted
by $g_i$ in \chapref{L}.

Write $F_\alpha\subset F_\alpha^+$ for the respective fibres of
$X_\alpha\subset Z_\alpha$ over $\alpha[0]$. The ordinary fibre can
meet several symplectic leaves, but only the open leaf contains a dense
open subset of a component of dimension $N$, by the dimension bound
of Section~\ref{B:section:2}. On a fibre the IC complex denotes the
star restriction of the ambient complex, normalized to degree zero on
the smooth locus. Put $k_\alpha=\#\Irr_N F_\alpha$.
Write $\nn_A^+$ for the positive subalgebra of the ordinary Borcherds Lie algebra with one simple generator at each vertex and $m_\rho=\dim\mathfrak g(A)_\rho$. For Hopf algebras we use the rational form defined by the Chevalley generators. All series identities hold coefficientwise.

\begingroup
\renewcommand{\thetheorem}{\thechapter.\Alph{theorem}}
\begin{theorem}[Central fibres]\label{B:statement:A}\label{B:thm:pbw}
For the standard matching model of Section~\ref{B:sec:model} over $\C$,
\[
 H^j_c(F_\alpha^+,\IC_{Z_\alpha})=0\quad(j\ne 2N),
\]
\[
 \dim H^{2N}_c(F_\alpha^+,\IC_{Z_\alpha})
 =\#\Irr_N(F_\alpha)=\dim U(\nn_A^-)_{-\alpha}.
\]
For any fixed finite degree range, on a common split model at sufficiently good places as in Section~\ref{B:section:7}, with geometric Frobenius and alternating traces,
\[
 \boxed{\displaystyle
 \sum_\alpha q^{-|\alpha|}
 \Tr\!\left(\mathrm{Fr}_q\mid R\Gamma_c(F_\alpha,\IC_{X_\alpha})\right)x^\alpha
 =\prod_{\rho>0}\left(\frac{1-q^{-1}x^\rho}{1-x^\rho}\right)^{m_\rho}.}
\]
\end{theorem}

The two halves of the enveloping algebra have the same dimensions in opposite degrees by the Chevalley involution. The multiplication below is oriented towards the positive half. Put
\[
  \HH_\alpha=H_c^{2|\alpha|}(F_\alpha^+,\Q),\qquad
  \HH=\bigoplus_\alpha \HH_\alpha .
\]
Here we use constant coefficients. Interpolation on $Z_C^\alpha$
gives the product, and locality for disjoint supports gives the
coproduct. Denote the single-particle class by $u_i\in\HH_{\ee_i}$.

\begin{theorem}[Generation and the dual positive half]\label{B:statement:B}\label{B:thm:hopf}
For every symmetrizable Borcherds--Cartan matrix $C$ as above,
with the interpolation product and coproduct of
Section~\ref{B:sec:dg}, $\HH$ is a connected graded cocommutative
Hopf algebra. The one-particle classes give an isomorphism
of graded Hopf algebras
\[
       U(\nn^+_A)\xrightarrow{\ \sim\ }\HH,\qquad e_i\longmapsto u_i.
\]
\end{theorem}
\endgroup

\key{How the proof treats imaginary vertices}
For a fixed degree, label the occurrences of each imaginary colour.
This gives a loopless auxiliary quiver. Pullback along the finite
quotient sends a word to the sum of all its labellings. Averaging
therefore transfers generation from the auxiliary quiver to the
original quiver, as proved in
Sections~\ref{B:sec:mixed}--\ref{B:sec:descent}.
For purely imaginary data, Section~\ref{B:sec:imag} also computes
the product directly in a basis of words modulo commutations.

For a loopless graph, Section~\ref{B:sec:generation} uses the open immersion of
Theorem~\ref{A:mt:main}. Even when its image is smaller than the open
leaf, it meets every top-dimensional component of $F_\alpha$
(Lemma~\ref{B:lem:dense}). At unequal levels the component count
comes from \cite[Theorem~4.3.1]{BV}, proved using the Satake
transform on functions. No tensor equivalence of sheaf categories
is needed.

\key{How to distinguish the transpose}
Take $C=\left(\begin{smallmatrix}2&-1\\-2&2\end{smallmatrix}\right)$. At the first vertex the reflection bound is $2\alpha_2$. At the second it is $\alpha_1$. Section~\ref{B:section:6} gives $k_{11}=2$, $k_{21}=3$, $k_{12}=2$, where $k_\alpha=\#\Irr_N(F_\alpha)$. The extra positive root is $(2,1)$. With $u=1-q^{-1}$, the two normalized traces in degrees $(2,1)$ and $(1,2)$ are $u+2u^2$ and $2u^2$, respectively.

\key{Strategy}
Keep the series of component counts unknown. The defect calculation gives its reciprocal as a single weight coefficient of the global cohomology of $X_\alpha$. This determines initial values on the fundamental cone. Two Hamiltonian flows determine all other coefficients.
To recover the multiplication we use only the first of the two flows, together with the second evaluation of the Drinfeld--Gaitsgory interpolation. They describe the same subspace of $\HH_\alpha$ by two different methods.

The local calculation behind labelling compares an adjoint
contribution with arrows between copies of one colour.
Appendices~\ref{B:app:local}--\ref{B:app:rees} establish the
finite-dual and weighted Rees comparison for arbitrary loop
multiplicities.

\section{The standard matching model}\label{B:section:1}\label{B:sec:model}
The support base is $H_\alpha=\prod_i\Sym^{\alpha_i}\A^1$, with
monic polynomials $Q_i$. Write $w_a$ for their labelled roots and
$i(a)$ for their colours. To construct $V^\alpha$ one selects a
subdivisor on each layer and adds the selections of each colour.
On the finite scheme of these sums let $J^\alpha$ be the contraction
of the product of the resultant and discriminant ideals of
Appendix~\ref{B:app:local}. If $q$ forgets the selection, then
\[
 V^\alpha=q_*J^\alpha,\qquad I^\alpha=(V^\alpha)^\vee,\qquad
 \PP(V^\alpha)=\underline{\Proj}_{H_\alpha}\Sym I^\alpha .
\]
Thus $I^\alpha$ supplies the linear coordinates on lines in $V^\alpha$.

Over the ordered separated locus, locality identifies the fibre of
$V^\alpha$ with a tensor product. For a particle of colour $i$ the
factor has one coordinate for each selected length from $0$ to $r_i$.
The line $\PP^1$ maps to this factor's projectivization by
$[s:t]\mapsto[s^{r_i}:s^{r_i-1}t:\cdots:t^{r_i}]$. The Segre product of these
Veronese curves descends to the separated locus. Its scheme-theoretic
closure in $\PP(V^\alpha)$ is $Z_C^\alpha$. For $r_i>1$ the curve
is a proper subvariety of the one-particle projective space $\PP^{r_i}$.
Each particle thus contributes just one parameter at every level.

For the Poisson bracket and the current calculations we use
Proposition~\ref{B:prop:comparison}. It identifies $Z_C^\alpha$
with the weighted Rees compactification of the unframed Coulomb
branch of \cite[Sections~2, 5]{NW} with $\ell_i$ adjoint factors at
$i$, extending the comparison of \cite{Symm}. We retain the common
scalar of the gauge group. A choice of orientation gives pure phase
coordinates $\tau_a$ on the ordinary chart over the ordered
separated locus. We record the properties used below.
\begin{itemize}
\setlength\itemsep{2pt}
\item In the Rees presentation the positive chart allows nonnegative charges. Its degree-$m$ filtration term is the box $0\le\lambda_{ia}\le m r_i$. The bounded orbit filtration is free over the support base, with polynomial dressings. The first box generates the Rees algebra. The full coordinate $U$ gives $X_\alpha=Z_\alpha[U^{-1}]$. Common factors of the active levels may be removed on $X_\alpha$, with the corresponding change of full power.
\item We use oriented disjoint-support factorization including internal collisions, and the Poisson brackets on the positive and ordinary charts. On separated ordered roots the pure phases and support coordinates satisfy
\[
 \{w_a,\tau_b\}=\delta_{ab}\tau_b/r_{i(a)},\qquad
 \{w_a,w_b\}=\{\tau_a,\tau_b\}=0,\qquad U=\prod_a\tau_a^{r_{i(a)}} .
\]
For the shear we use the zero-section injection into the product of the pure gauge coordinate algebras in either orientation, and the elementary current formulas displayed in Section~\ref{B:section:6}.
\item For empty growth and the reduced boundary we use
\cite[Sections~2--3]{SymHopf}, as recalled in
Section~\ref{B:section:2}. Section~\ref{B:section:4}
computes the first-box degrees. On a null support we use the
primitive cylinder and its symmetric powers from \cite{SymLeaves}
in Section~\ref{B:section:5}. Translation and support dilation
act on the support polynomials and the homogeneous Euler factors
and commute with the colour torus.
\end{itemize}
Flatness and the separated chart give $\dim X_\alpha=\dim Z_\alpha=2N$ and support fibres of dimension $N$.

\key{Common factors of the levels}
On a connected component replace the primitive levels $r_i$ by
$h r_i$. The reduced edge widths
$r_i/\gcd(r_i,r_j)$ and $r_j/\gcd(r_i,r_j)$ are unchanged.
The box in degree $m$ for the new levels is the old box in
degree $hm$. Hence the new graded algebra is the $h$th Veronese
and the full section is $U^h$. Its nonvanishing locus and the
empty chart are unchanged. The separated bracket is divided by
$h$, hence so is its extension by density. In particular, the
rank test and the open immersion of \chapref{A} for a loopless
graph can be applied after this reduction. We keep the original
normalization when comparing Poisson brackets in a common ambient
space.

\key{Finite leaves}
We recall the argument of \cite{SymLeaves}. On the normalization of $X_\alpha$ the generic form is, up to sign, $\omega=\sum_a r_{i(a)}\,dw_a\wedge d\log\tau_a$. At any divisorial valuation on a resolution, pass to a finite extension splitting the roots. Each $w_a$ is integral. Group the roots by equal residue $c_B$. The separated-block chart has a unit $U_B=\prod_{a\in B}\tau_a^{r_{i(a)}}$. Hence $\omega$ has at most a logarithmic pole, with residue up to sign
\[
 \sum_B\left(\sum_{a\in B}r_{i(a)}\ord(\tau_a)\right)dc_B=0.
\]
Regularity descends along the finite extension in characteristic zero. The Poisson tensor extends to the normalization \cite{KaledinNorm}, so the extended form is its inverse on the smooth locus. Kaledin's theorem \cite[Theorem~2.3]{Kaledin} gives finitely many leaves there and on the whole normalization.

For a closed irreducible Poisson subvariety of $X_\alpha$, take a dominating component of its reduced preimage. At a general point the map on that component is \'etale onto its image and the component lies generically in one leaf. Lifted Hamiltonians are tangent to it and their differentials span its cotangent space. Pairing with the leaf form shows that these Hamiltonians span its tangent space. The image is therefore generically symplectic. Iterating on the closed rank-drop and singular loci gives finite leaves on $X_\alpha$ itself.

\section{Isotropy and collisions with a defect}\label{B:section:2}
\key{Half dimension}
If $L\subset X_\alpha$ is a leaf of dimension $2l$, then $\dim(L\cap F_\alpha)\le l$. Indeed, take a smooth general germ $V$ of a component of this intersection. In local Darboux--Weinstein coordinates, translate the leaf variable along an arc while moving the transverse variable off the discriminant. The restriction of the symplectic form in the $V$ directions is independent of the arc parameter. After a Puiseux extension at the generic point of $V$, write $w_a\in sK[[s]]$ and $\tau_a=s^{m_a}h_a$ with $h_a$ a unit. Keeping $s$ fixed, every $d_Vw_a\wedge d_V\log \tau_a$ has zero constant term. Thus $V$ is isotropic. The factors $r_{i(a)}$ do not affect the argument.

Here one may work on the original chart. The finite-leaf argument above shows that a lower-dimensional singular locus can contribute no full-dimensional component of the central fibre. In particular we do not identify the components of a nonnormal fibre with those of its normalization without proof.

\key{Adding an empty particle}
We recall the construction of \cite[Section~2]{SymHopf}, since the
behaviour on the collision divisor is also used in \chapref{D}.
Mark one particle of colour $i$ at $z$. In the separated chart
retain the constant term in its phase. For an old root $w$ of
charge $a\ge0$, the exponent contributed by the new line to the
leading term is $ea$ for an integer $e$. Indeed, in a cross-colour
Euler factor one of the shifts is zero and the others are
nonnegative, so summing the positive differences gives either zero
or a fixed multiple of $a$. For a root of the same colour,
the tangent denominator and the $\ell_i$ adjoints give
$e=\ell_i-1$. Multiply the old phase by $(w-z)^{-e}$ with the
orientation sign. The new Euler factors cancel. All charges in
the box are nonnegative, so taking the constant term respects
multiplication.

This restriction is regular in every Rees degree. By local
freeness it suffices to check a single collision at a time.
For two different colours the cancellation just described applies
to each individual charge. For two roots of colour $i$ put
$u=w-z$ and denote the phases by $v_1,v_2$. When $\ell_i=0$
the width-one lattice has generators
\[
 1,\quad (v_1-v_2)/u,\quad (wv_1-zv_2)/u,\quad v_1v_2 .
\]
The substitution $v_2=0$, $v_1=uv$ gives $1,v,wv,0$.
For $\ell_i>0$ the two-particle calculation of
Appendix~\ref{B:app:rees} gives the factor
$u^{(\ell_i-1)|a-b|}$ on charges $(a,b)$. On setting $v_2=0$
the surviving terms have $b=0$, so $v_1=u^{1-\ell_i}v$ cancels
this factor. Width-one generation gives the result for all
widths. At a collision of two old roots the correcting factors
are units. For equal colours they are values of the same regular
function of the two roots, so they preserve divided differences.

To see surjectivity on a box, append a zero to the desired
dominant charge at $i$ and sort. Its leading orbit restricts to
the desired orbit with coefficient one, since permutations of
equal zero charges are already divided out. Appending zero
preserves and reflects the dominance order, so surviving lower
terms have strictly lower charge. The power sums dressing the old
zero-charge group lift by subtracting $z^k$ from its enlarged
$k$th power sum. All other groups keep their dressings. Induction
on the filtration gives surjectivity over the support ring.
Relative $\Proj$ gives a closed embedding on the marked base.
Successive additions of empty particles commute by the separated
formula and density.

\key{Exact defect}
The consecutive box quotients are flat over the support base,
so the Rees boundary of the empty chart is the closure of its
restriction to separated supports. There it is the union of
the full one-particle faces, with multiplicity $r_i$ on a face
of colour $i$. Complementing the charges exchanges empty and
full, as detailed in Section~\ref{B:sec:dg}. Thus the vanishing
of the full section in the positive chart is covered, after
reduction, by the empty one-particle faces. Iterating the
closed embeddings at zero gives the reduced stratification
\begin{equation}
 F_\alpha^+=\coprod_{\gamma+\eta=\alpha}g_{\eta[0]}F_\gamma .
 \label{B:hopf:eq1}
\end{equation}
Here $g_{\eta[0]}$ adds the empty divisor $\eta[0]$. The largest nonvanishing first-box multicharge on the displayed piece is $(r_i\gamma_i)_i$. Larger charges vanish on restriction and a lift of the full coordinate of $\gamma$ is nonzero. This recovers $\gamma$ and the closed embedding recovers the residual point.

The correction to each old phase depends only on its own position and
the added divisor. We will use this dependence in the collision
argument. The cases $\gamma=0$ and $\eta=0$ are immediate.

\begin{lemma}[Collision with a pure defect]\label{B:statement:2.1}\label{B:lem:collision}
Write $\mathcal I_\beta=\IC_{Z_\beta}$ and let $o_\eta$ be the pure defect at zero. On the indicated ordinary fibre one has
\begin{equation}
 (g_{\eta[0]}|_{F_\gamma})^*\mathcal I_\alpha
 \simeq \mathcal I_\gamma|_{F_\gamma}\otimes(\mathcal I_\eta)_{o_\eta}.
 \label{B:hopf:eq2}
\end{equation}
\end{lemma}
\begin{proof}
Consider $a(z,t)=g_{\eta[0]}(\theta_tz)$ with $\theta$ simultaneous translation, and put $\mathcal K=a^*\mathcal I_\alpha$. On $t\ne0$, factorization gives the right side pulled back from $F_\gamma$. Indeed, on each residual phase the growth correction is a unit depending on its own root and the added divisor. Such a rescaling and its inverse are regular off the added support, including repeated roots, by the oriented localization formula.

For $t$ near zero, choose a positive-chart lift $H$ of $U_\gamma$ under fixed growth. Growth is Poisson, as is checked on separated residual coordinates by the one-variable phase corrections and then by density. Since $\{f,U_\gamma\}=U_\gamma\partial_{\rm tr} f$, the local analytic flow of $\{-,H\}/H$ moves $a(z,0)$ to $a(z,t)$. Consequently the underlying complex is a product locally near $t=0$. The factor $r_i$ in $U_\gamma$ cancels the $1/r_i$ in the bracket.

\noindent
Let $p:F_\gamma\times\A^1\to F_\gamma$ and denote the sections by $i_t$. Use the two algebraic evaluation maps
\[
 i_0^*\mathcal K\ \longleftarrow\ Rp_*\mathcal K\
 \longrightarrow\ i_1^*\mathcal K .
\]
On a sufficiently small analytic neighbourhood in $F_\gamma$, cover the parameter line by a disc about zero and the punctured line. On the punctured line restriction to the punctured disc is an isomorphism after ordinary pushforward, by the product description and homotopy equivalence. Mayer--Vietoris thus reduces the first evaluation to the disc. For the other evaluation compare a small nonzero parameter with $1$ along the punctured line. Both algebraic maps are isomorphisms by conservativity of the Betti realization. The same maps, defined over a field of definition of the model, may be tested by comparison after embedding it in $\C$. No proper base change for $p$ is required.
\end{proof}
\section{Concentration and the series of components}\label{B:section:3}

\begin{proposition}\label{B:statement:3.1}\label{B:prop:IC}
The group $H_c^j(F_\alpha^+,\IC_{Z_\alpha})$ vanishes unless $j=2N$. In that degree it is the permutation space on $\Irr_N F_\alpha$, with Tate twist $-N$.
\end{proposition}
\begin{proof}
The IC complex is locally constant along each leaf in cohomology, by local Hamiltonian flows. On a non-open leaf of dimension $2l$ its stalk degrees satisfy $a<2N-2l$ by strict support. The half-dimensional bound shows that the intersection contributes in degrees $<2N$. At $o_\eta$ with $|\eta|>0$ the largest possible stalk degree is $2|\eta|-2$, by translation along a one-dimensional family. Thus \eqref{B:hopf:eq1}--\eqref{B:hopf:eq2} bound all positive-defect contributions by $2N-2$.

Take inverse support scaling combined with a sufficiently positive colour cocharacter. Nonconstant homogeneous support generators have negative weight, and all nonempty positive charge generators have positive weight. The fixed point is $o_\alpha$, the attractor is $F_\alpha^+$ and the repeller is the pure defect section. Over $l$ distinct support positions on the repeller, factorization bounds the stalk degree by $2N-2l$. Both compactly supported cohomologies thus vanish above $2N$. Braden's theorem \cite{Br} and duality pair degrees $j$ and $4N-j$, proving vanishing below $2N$ for the attractor.

Every full-dimensional component of $F_\alpha$ meets the open leaf. Take disjoint smooth dense opens in these components. The complement contributes nothing in degree $2N$, and its connecting map from degree $2N-1$ to the top classes vanishes by weights. Hence over a field of definition the top group is the permutation representation on the components, twisted by $-N$. In particular over $\C$ it is $\Q(-N)^{k_\alpha}$.
\end{proof}

\key{Weight notation}
Let $\wt V(v)=\sum_{a,j}(-1)^j\dim\operatorname{Gr}^W_a H^j(V)v^{a/2}$. Put
\[
 K=\sum_\alpha k_\alpha x^\alpha,\qquad
 J=\sum_\alpha v^{-N}\wt R\Gamma_c(F_\alpha,\IC_{X_\alpha})x^\alpha .
\]
The only input on $K$ at this stage is its geometric definition. Empty degree contributes $1$.

The two actions used here have different purposes. For the preceding localization the support variables have negative weight, so only the central fibre is attracted to the origin. For the contraction used next, the sign of the support scaling is reversed, and the positive colour weights are chosen anew. Then every nonconstant generator has positive weight and the whole positive chart contracts. In both cases only finitely many inequalities on a generating set must be satisfied.

\section{The reciprocal series and the layer graph}\label{B:section:4}
For $f$ with zero constant term set $\Exp(f)=\exp(\sum_{a\ge1}f(x^a,v^a)/a)$ and let $\Log$ be its inverse. If $H$ is a normalized single-support series, integration along the support line gives $\Exp(v\Log H)$. On an ordered configuration one has a constant external product by translation and factorization. Descent uses the signed permutation action. For a symmetric algebra on a single graded generator this assertion follows from $\Sym^a\A^1=\A^a$. Combining configurations at coincident points gives multiplicativity, hence the assertion for virtual coefficients by formal factorization.

\key{Removing the pure defect}
The normalized compactly supported series on $Z_\alpha$ is $\Exp(v\Log K)$. Positive support scaling with sufficiently positive colour weight contracts $Z_\alpha$ to $o_\alpha$. Contraction and duality therefore give $\Exp(v^{-1}\Log K)$ for the normalized stalk series there. Applying \eqref{B:hopf:eq1}--\eqref{B:hopf:eq2} and then integrating on the support line gives
\begin{align}
 K&=J\,\Exp(v^{-1}\Log K),\qquad J=\Exp((1-v^{-1})\Log K),\label{B:hopf:eq3}\\
 \sum_\alpha v^{-N}\wt R\Gamma_c(X_\alpha,\IC_{X_\alpha})x^\alpha
 &=\Exp((v-1)\Log K).\label{B:hopf:eq4}
\end{align}
The right side of \eqref{B:hopf:eq4} at $v=0$ is $K^{-1}$, since $K$ is independent of $v$. On the left use Verdier duality and $\dim X_\alpha=2N$. Thus
\begin{equation}
 \boxed{\displaystyle [x^\alpha]K^{-1}=[v^N]\wt R\Gamma(X_\alpha,\IC_{X_\alpha}).}
 \label{B:hopf:eq5}
\end{equation}

\key{The fundamental cone}
Work on a connected active support and divide its levels by their common factor. For each edge set $g=\gcd(|c_{ij}|,|c_{ji}|)$ and $f_{ij}=|c_{ij}|/g$. In the standard matching, groups of $f_{ij}$ and $f_{ji}$ layers are joined by a complete bipartite graph of edge weight $g$. The layer matrix $\widetilde C$ has diagonal $2-2\ell_i$. Put $\widetilde\alpha_{i,p}=\alpha_i$. Then
\[
 (\widetilde C\widetilde\alpha)_{i,p}
 =c_{ii}\alpha_i+\sum_{j\ne i} c_{ji}\alpha_j=(A\alpha)_i .
\]
The layer graph is connected after the division. Indeed, at a generic $t\in(0,1)$ the layers of all colours containing $t$ in their equal subdivisions are connected. At each internal breakpoint at least one colour stays in the same layer.

For a bounded charge let $\eta_{i,p}$ count the entries at least $p$, and put $s_a=\eta_a/\widetilde\alpha_a$ on layer vertices. The lowest degree on this orbit is
\[
 -\eta^t\widetilde C(\widetilde\alpha-\eta)
 =\sum_{a<b}(-\widetilde C_{ab})\widetilde\alpha_a\widetilde\alpha_b(s_a-s_b)^2
 -\sum_a \widetilde\alpha_a(\widetilde C\widetilde\alpha)_a s_a(1-s_a).
\]
Positive-degree dressings increase this by twice their degree. In particular $A\alpha\le0$ gives a nonnegative grading on $X_\alpha$.

\section{Vanishing on the fundamental cone}\label{B:section:5}

\begin{proposition}\label{B:statement:5.1}\label{B:prop:cone}
If $N>1$, $A\alpha\le0$ and the active support is connected, all weights of $R\Gamma(X_\alpha,\IC_{X_\alpha})$ are strictly less than $2N$.
\end{proposition}
\begin{proof}

\key{A strictly negative active row}
Only empty and full charges have degree zero. Hence scaling contracts to the primitive full torus $\G$. Its translates under common position and phase form a two-dimensional family. Strict support gives stalk degrees $a<2N-2$. After a finite power cover of $\G$, colour scaling trivializes the restriction in cohomology. Stalk weights are at most $a$ and the torus adds at most two. This proves the claim, including the case of a cut of degree one.

\key{Null support}
An active imaginary vertex in a connected null support forces a single Jordan vertex. Its open space is $\Sym^N(\A^1\times\G)$, a finite quotient with constant normalized IC. Its cohomology has weights at most $2$ by the invariants of the exterior algebra of the permutation representation. Otherwise write $\alpha=n\delta$ for primitive $\delta$ in the kernel of $A$ on the support. Then $n<N$.

Equality in the sum of squares forces $\eta_{i,p}=k\delta_i$ for all layers. The cylinder calculation of \cite{SymLeaves} gives a Poisson map $\Sym^n(\A^1\times\G)\to X_{n\delta}$ with phases $u_a$. In degree zero the $k$-block classes restrict, up to nonzero constants, to $e_k(u_1,\ldots,u_n)$. Indeed, in the separated product of primitive cylinders each block is either empty or full. No lower orbit can contribute to these extremal charges. The exponent between a full and an empty block is $-\widetilde\delta^t\widetilde C\widetilde\delta/2=0$. The orbit filtration gives generation, and restriction gives independence. Thus scaling contracts to $W=\Sym^n\G$, with section at zero position.

\key{The extra character in the symmetrizable case}
The weight of a primitive phase is $(r_i\delta_i)_i$. Even for primitive $\delta$, its gcd $h$ can exceed one. For example $C=\left(\begin{smallmatrix}2&-4\\-1&2\end{smallmatrix}\right)$ gives $r=(4,1)$, $\delta=(1,2)$ and $h=2$. Work on the ordered cover $u_j=v_j^h$ of a stratum with $l$ distinct phases. A colour cocharacter of pairing $h$ trivializes one primitive phase along this cover. For a block of repeated equal primitive points it acts simultaneously on that block.

A lift of $\sum f(u_j)$, with repetitions included, moves each position with velocity proportional to $u_j f'(u_j)$ and fixes the phases. Interpolation separates the $l$ positions independently. Thus the IC cohomology sheaves are locally constant on the ordered family of distinct phases with varying positions. They become constant after the power cover on the open of separated positions, hence everywhere by surjectivity on fundamental groups. For Hodge structures use the evaluation from global sections of the constant local system. A nonzero stalk degree $a$ persists in a $2l$-dimensional family, so $a+2l<2N$ by strict support (for $a=0$ use $l\le n<N$).

Use ordinary cohomology of the extension by zero from each stratum. The map
\[
 T=(\G)^l\longrightarrow W,\qquad (v_j)\longmapsto\sum_j k_j[v_j^h]
\]
for the corresponding multiplicities $k_j$ is finite. Over the open stratum of this type its inverse image $T^\circ$ is a finite \'etale cover. Transfer makes the cohomology of the extension by zero a summand of $H^\bullet(T,T\setminus T^\circ)\otimes V_a$, with $V_a$ the pulled-back fibre of weight at most $a$. The complement is a union of $v_i=\zeta v_j$ with $\zeta^h=1$. Intersections are unions of tori or empty. The closed-cover sequence and the relative sequence bound the first factor's weights by $2l$. Filtering by strata and cohomology sheaves proves the claim.
\end{proof}

Consequently, on nonempty connected support in the fundamental cone,
\begin{equation}
 [x^\alpha]K^{-1}=
 \begin{cases}-1&\alpha=\ee_i,\ c_{ii}\le0,\\0&\text{otherwise}.\end{cases}
 \label{B:hopf:eq6}
\end{equation}
The single vertex in degree one has one component. Disconnected supports give products.

\section{Two shears and the transposed Cartan matrix}\label{B:section:6}
Fix a real vertex $i$ and the remaining multiplicities. Write $n=\alpha_i$, $b=\sum_{j\ne i}(-c_{ji})\alpha_j$. With arrows directed out of $i$ and fixed signs, write $Q=Q_i$ for its monic support polynomial and take the two elementary current numerators of degree $<n$:
\[
 E(w_a)=\tau_a,\qquad F(w_a)=-P(w_a)/\tau_a,\qquad
 P=\prod_{j\ne i}Q_j^{-c_{ji}},\qquad QD=P+EF.
\]
These are the minuscule formulas of \cite{SymLeaves}. The exponent is the loss $g f_{ji}=|c_{ji}|$ of a single step at $i$ in the opposite orientation. The polynomial identity follows by interpolation, including repeated roots by regularity. We work at $n>0$.

For an explicit check of orientation, write $h_e(a,b)$ for the directed Euler exponent on an edge of block sizes $f_{ij}, f_{ji}$. Reversing the edge changes its exponent by the linear form $g(f_{ji}a-f_{ij}b)$ when $i$ was the source. This follows by subtracting the two positive-part sums in the matching blocks. In pure coordinates the new $i$-phase is therefore the old one divided by the neighbouring support difference to power $g f_{ji}$. Multiplying over neighbours gives the formula for the inverse phase in $F$.

\key{Global regularity of the first shear}
The Hamiltonian $H=-r_i[z^{n-1}]E$ is regular on $X_\alpha$. Set $\partial=\{-,H\}$. Lagrange interpolation gives
\[
 [z^{n-1}]E=\sum_a\frac{\tau_a}{Q'(w_a)},\qquad
 \partial w_a=-\frac{\tau_a}{Q'(w_a)},\qquad
 \partial\tau_a=-\frac{\tau_a E'(w_a)}{Q'(w_a)} .
\]
Here primes denote $z$ derivatives and $a$ runs through the roots of colour $i$. For the last formula differentiate the interpolant with respect to $w_a$ keeping its prescribed values fixed. Its variation vanishes on the other roots and has value $-E'(w_a)$ at $w_a$. Thus $\partial Q=E$, $\partial E=0$ and the other pure variables are fixed.

Use the injection of the oriented coordinate ring into the product-model ring of pure gauge factors. The pure $i$-factor is the space of monic $Q$ and polynomial $E$ invertible modulo $Q$. On that ring $\partial$ is the infinitesimal translation $Q\mapsto Q+sE$, since the resultant $\Res(Q+sE,E)$ is constant in $s$. The computation on the common separated chart identifies the derivations on the embedded subring. Indeed, the two derivations agree after passing to the rational function field. The pure one is regular on the whole larger ring. In particular $\partial$ is locally nilpotent there because it preserves that subring by the Poisson bracket, and every element is killed by a power in the pure ring. This step uses no normality of the subring. Exponentiating gives
\begin{equation}
 Q_s=Q+sE,\qquad E_s=E,\qquad F_s=\rem_{Q_s}(F+sD).
 \label{B:hopf:eq7}
\end{equation}
Indeed $E(F+sD)=Q_sD-P$. For the other shear use the opposite orientation and inverse pure phases, for which $F$ is the elementary numerator up to sign. Its Hamiltonian has the opposite sign convention. This interchanges $E$ and $F$ in \eqref{B:hopf:eq7} and again fixes all other supports.

\key{Why phases on a separated factor are enough}
When a pure $i$-block is separated, the displayed $E$ is obtained by restricting the interpolant modulo the two coprime support factors. The same holds for $F$ on the residual block, since all other colours remain there. On the pure block one must retain the known unit $P$ in the relation $EF=-P$ modulo its support. Thus a prescribed unit residue of either signed current determines the entire pure point, even for repeated roots.

\subsection*{Decomposing the central fibre}
In the central fibre $Q=z^n$, $P=z^b$. Write $k(n)=k_\alpha$ and let $a(n),c(n)$ count full-dimensional components after imposing $E=0$ and $E=F=0$, respectively. At $n=0$ use $a(0)=c(0)=k(0)$. Full dimension always refers to the current degree.

\key{First partition}
If $\ord_0 E=r<n$, write $E=z^r H$ with $H(0)\ne0$. Take $s=1$ in \eqref{B:hopf:eq7}. The new support is $z^r T$, $T=z^{n-r}+H$. The separated factor is determined by $E\equiv-z^n\bmod T$, while the residual degree $r$ has $E=0$. Conversely, combine the two points by factorization and apply the inverse shear. The free parameter $H$ ranges over $\G\times\A^{n-r-1}$. The stratum $E=0$ supplies $a(n)$. The strata are locally closed, so the closures of distinct full-dimensional pieces cannot coincide. Thus
\[
 k(n)=\sum_{r=0}^n a(r).
\]

\key{Second partition}
On $E=0$ one needs $n\le b$ and $D=z^{b-n}$. Put $m=b-n$. Write $s=\ord_0 F$, using $s=n$ for $F=0$. When $s>m$, the first shear adds an arbitrary coefficient at $z^m$ without changing $Q$ or $E$. The parameter can be read back, so this locus has dimension at most $N-1$. For $s\le m$ and $s<n$ apply the opposite shear to $F=z^sH$. The new support $Q_*=z^sT$ has $T=z^{n-s}+H$, and $E_*=\rem_{Q_*}z^m$. The residual block has both currents zero. On $T$, $F\equiv-z^n$ is a unit and forces $E_*\equiv z^m$. Conversely these congruences prescribe the global $E_*$, and
\[
 E_*-\frac{z^b+E_*F}{Q_*}
 =\frac{z^n(E_*-z^m)}{Q_*}\equiv0\pmod {z^n}.
\]
Hence inverse shear restores $E=0$. The case $s=n\le m$ contributes $c(n)$ directly. This proves
\begin{equation}
 k(n)-k(n-1)=a(n)=
 \begin{cases}\displaystyle\sum_{s=0}^{\min(n,b-n)}c(s)&0\le n\le b,\\0&n>b.\end{cases}
 \label{B:hopf:eq8}
\end{equation}
Here $k(-1)=0$. All product decompositions preserve the Galois action on components. Indeed the parameters are geometrically irreducible and defined over the base. After fixing their values, the residual point and the separated pure point reconstruct the whole point by the disjoint-support isomorphism. This is why only the two elementary currents enter the recurrence even when other bounded charges are non-minuscule.

\key{Uniqueness}
Equation \eqref{B:hopf:eq8} makes $(1-x_i)K$ invariant under $s_i\lambda=\lambda-(A\lambda)_i\ee_i$. For $\Delta=K^{-1}$ this gives $s_i\Delta=-x_i^{-1}\Delta$. Equivalently $d_{s_i\lambda+\ee_i}=-d_\lambda$ for its coefficients. A row equal to one forces zero, a row greater than one lowers height, and a negative coordinate contributes zero. Together with \eqref{B:hopf:eq6} this uniquely characterizes $\Delta$.

\section{The denominator and the arithmetic trace}\label{B:section:7}
The ordinary Weyl--Kac--Borcherds denominator formula \cite{Bor} reads
\[
 \prod_{\rho>0}(1-x^\rho)^{m_\rho}
 =\sum_{w,J}(-1)^{\ell(w)+|J|}
 x^{\varrho-w(\varrho-\epsilon_J)} .
\]
Here $J$ runs over subsets of mutually orthogonal imaginary simple vertices, $\epsilon_J=\sum_{j\in J}\ee_j$, and $\varrho$ pairs to one with each real simple coroot. Pairing terms by left multiplication gives the preceding shifted sign rule. If $w\ne1$, a left descent $i$ makes $w^{-1}h_i$ a negative real coroot. The $i$-row of the exponent is at least two. Only $w=1$ contributes in the fundamental cone, giving \eqref{B:hopf:eq6} and its disconnected products. Thus $\Delta$ equals the displayed product. Taking the reciprocal and applying PBW proves the dimension claim. Equation \eqref{B:hopf:eq3} gives the desired weight polynomial.

In particular the Euler product for $K$ is
\begin{equation}
          K=\prod_{\rho>0}(1-x^\rho)^{-m_\rho}. \label{B:hopf:eq9}
\end{equation}

\key{Keeping Frobenius}
Work first in the Grothendieck ring of continuous $\ell$-adic representations of a number field of definition, using alternating classes, $\LL=[\kk(-1)]$ and
$\mathcal K=\sum_\alpha[\kk[\Irr_N(F_{\alpha,\overline K})]]x^\alpha$. Here $\overline K$ denotes an algebraic closure of the field of definition. By the algebraic evaluation maps in Section~\ref{B:section:3} and comparison, \eqref{B:hopf:eq3}--\eqref{B:hopf:eq4} hold with $\mathcal K,\LL$ in place of $K,v$. Permutation representations are self-dual. The symmetric powers in the configuration argument use the signed commutativity constraint, so Adams operations act also on Frobenius eigenvalues.

Fix a finite degree box closed under componentwise decrease. Exclude finitely many primes so the finitely many sheaves, comparisons and strata used in it have good reduction as specified below. At a good place work with virtual Frobenius representations before taking traces. Write $\mathcal K_q$ for the specialized permutation series. The weight-zero part of the right side of \eqref{B:hopf:eq4} is exactly $\mathcal K_q^{-1}$ because $\mathcal K_q$ has weight zero, and $\LL$ has weight two. The left side in degree $\alpha$ is $\LL^N[R\Gamma(X_\alpha,\IC_{X_\alpha})]^\vee$. On connected fundamental-cone supports with $N>1$, Section~\ref{B:section:5} bounds the weights of this ordinary cohomology strictly below $2N$. Hence the weight-zero part vanishes.

This proves the same initial conditions in the representation ring. The locally closed product decompositions in Section~\ref{B:section:6} are defined over the split base, so \eqref{B:hopf:eq8} holds for the component permutation representations. The uniqueness argument works there as well since the additive Grothendieck group is torsion-free. Consequently $\mathcal K_q=K\mathbf1$, without assuming that Frobenius fixes each component. Substitution into \eqref{B:hopf:eq3} and taking traces gives the asserted product, with $\LL$ evaluated at $q$. The same argument gives all powers of Frobenius.

\key{A check on the weight extraction}
Write $M=\Log\mathcal K_q$. Its coefficients are virtual representations of weight zero. Adams operations preserve this property. In the symmetric-power ring the expression in \eqref{B:hopf:eq4} factors as
\[
 \Exp((\LL-1)M)=\Exp(\LL M)\,\mathcal K_q^{-1}.
\]
Every nonconstant coefficient of the first factor has strictly positive weights. The second has only weight zero. This proves the extraction before taking numerical traces and does not substitute a formal variable into a dimension formula. The finite-image representations can be taken over $\kk$, so a permutation representation with class equal to its dimension times the unit is actually trivial.

\key{Good reduction for a fixed box}
Here are the comparison requirements in the arithmetic argument. All algebraic data and arrows are taken first over a common number field. Spread out the finite list of ambient spaces, their open loci, support fibres, and the complexes $\IC$. For each ambient space take a finite smooth stratification adapted to the complex, its dual, and the restrictions and corestrictions. Refine and shrink the arithmetic base so that strata are relatively smooth of constant dimension. Generic base change for the direct images and duality, applied to this finite list, give fibre compatibility for the restrictions and corestrictions. Shrink again for their cohomology sheaves to be lisse on the strata. The dense smooth restriction is constant and the strict support and cosupport inequalities on the boundary persist, since the forbidden cohomology sheaves vanish on the generic fibre. These properties characterize the normalized middle extension on every remaining fibre. This step concerns ambient IC before restriction to a central fibre.

The same spreading applies to the contraction section, the ordered phase strata, their power covers and the finitely many maps used to identify local systems on them. Exclude residue characteristics dividing the relevant cover degrees. For a geometrically constant pulled-back cohomology sheaf the evaluation from its fibre can be checked after geometric base change. Equivalently, use the evaluation from the ordinary direct image to the field of definition and spread this isomorphism by generic base change. Thus the ordered power covers in Section~\ref{B:section:5} still give geometrically constant systems of weights at most $a$, by the bound for the star restriction of pure normalized IC. The relative-torus argument works with $\ell$-adic coefficients, including the case where roots of unity are permuted by Frobenius. The contraction comparison for ordinary direct image is spread using its algebraic evaluation map. Finally use base change for compact supports and shrink for the resulting complexes on the arithmetic base to be lisse. The good open can depend on the box. This argument gives no uniform claim over all degrees in a fixed characteristic.

This proves Theorem~\ref{B:thm:pbw}. The trace in the theorem includes the contributions of the lower leaves. For symmetric quivers, including those with loops, \chapref{E} separates those contributions using the stalks of \chapref{C}. \chapref{D} computes the count on the open leaf directly, using extension by zero. For the multiplication, by contrast, we need only the top components.

\section{Two operations on the central fibres}\label{B:section:8}\label{B:sec:dg}

Write $\overline F_\alpha$ for the fibre of $Z_C^\alpha$ over $\alpha[0]$.
Its empty and full charts $F_\alpha^+,F_\alpha^-$ meet in $F_\alpha$. We take ordinary rational cohomology with compact supports and use reduced spaces. Let $a_B$ be the vector dual to the fundamental cycle of $B\in\Irr_N F_\alpha$. A boundary of dimension at most $N-1$ does not affect these vectors. Extension by zero identifies the groups in degree $2N$ for all four spaces. In particular, we identify the two charts by the same component closures. The complement involution used to exchange the two charts can permute these labels.

\subsection*{Relative growth}
We explain how the empty growth of Section~\ref{B:section:2}
gives full growth on the same marked base \cite[Sections~2--3]{SymHopf}.
In Rees degree $m$, complement each charge $a$ of colour $i$ to
$mr_i-a$. For an oriented edge write $r_i=hf$, $r_j=hf'$ with
$f,f'$ coprime. With the difference of shifts taken in the order $j$ minus $i$,
as in Section~\ref{D:sec:tree}, its Euler exponent $p_e$ satisfies
\[
 p_e(mr_i-a,mr_j-b)-p_e(a,b)=g_{ij}(f'a-fb).
\]
Indeed, after reversing the residues each shift $X$ becomes
$mh-X$. The equality follows from
$(X-Y)_+-(Y-X)_+=X-Y$. This linear change is absorbed by
support differences in the inverted phases. The overall monomial
in degree $m$ is the $m$th power of the full section. The map
is involutive since $r_i f'=r_j f$. At equal colours the
difference of two charges changes sign, preserving its absolute
value. In the pure width-one calculation inversion followed by
multiplication by $v_1v_2$ exchanges the empty and full classes
and preserves the divided-difference lattice. Width-one generation
and the height-one comparison therefore extend the involution
across collisions.

Conjugating empty growth by this involution gives full growth.
The maps are equivariant closed embeddings, compose by addition
of the marked divisors and commute with disjoint factorization.
These identities hold on the separated loci and extend by
flatness of the sources. Each extreme chart has complement covered
by the opposite one-particle faces. Each such face in the central
fibre has dimension at most $N-1$.

On the positive chart all nonconstant phase generators have strictly positive weights for a fixed strictly positive colour cocharacter $\nu$, and on the negative chart they have negative weights. The statements concern physical particles, so the full weight of one particle of colour $i$ is $r_i\ee_i$.

The fixed points are $p_\beta$, obtained by setting $\beta$ particles full and the others empty, for $0\le\beta\le\alpha$. In fact, the positive chart contracts to $p_0$. Every other fixed point lies on a full face. Remove a full particle and induct. The colours' full weights distinguish the resulting labels. Choices of labels within one colour give the same point since the growth sections agree on the separated locus and extend across collisions. The same induction gives
\[
 (\overline F_\alpha)^+_{p_\beta}=G^+_\beta(F^+_{\alpha-\beta}),
 \qquad
 (\overline F_\alpha)^-_{p_\beta}=G^-_\beta(F^-_\beta),
\]
where $G^+_\beta$ adds $\beta$ full particles and $G^-_\beta$ adds $\alpha-\beta$ empty particles. Indeed, a point flowing to $p_\beta$ for $\beta\ne0$ lies on a closed full face containing $p_\beta$. Removing that particle reduces the label and preserves the limit. The inverse flow gives the other equality. Removing both sets of prescribed particles also gives
\begin{equation}
 (\overline F_\alpha)^+_{p_\gamma}\cap
 (\overline F_\alpha)^-_{p_\beta}
 \simeq
 \begin{cases}
 F_{\beta-\gamma},&\gamma\le\beta,\\
 \varnothing,&\text{otherwise}.
 \end{cases}                                                     \label{B:hopf:eq10}
\end{equation}
The bounds on the colour weights in the two faces force $\gamma\le\beta$. On removing the full face first, the remaining point belongs to the positive chart and its negative limit is $p_{\beta-\gamma}$. Pulling back along empty growth gives the intersection of the two remaining charts.

\subsection*{Interpolation and separation}
For the Drinfeld--Gaitsgory interpolation $Y_\alpha\to\A^1_a$ of $\overline F_\alpha$ with respect to $\nu$ write $p_1,p_2$ for the two evaluations \cite{Dr}. For $a\ne0$ one has $p_2=\nu(a)p_1$. At zero the first evaluation is attracting and the second repelling. Thus the reduced special fibre is
\[
      \coprod_{0\le\beta\le\alpha} F^+_{\alpha-\beta}\times F^-_\beta .
\]
Cospecialization of $R\pi_!\Q$ from zero to one for this family gives
$m_{\alpha-\beta,\beta}\colon\HH_{\alpha-\beta}\otimes\HH_\beta\to\HH_\alpha$.
In the support family with divisor $\beta[0]+\gamma[z]$, cospecialization from $z=0$ to $1$ gives $\Delta_{\beta,\gamma}\colon\HH_{\beta+\gamma}\to\HH_\beta\otimes\HH_\gamma$. The trivializations away from zero come from the first evaluation in one case and from factorization and translation in the other.

\begin{proposition}\label{B:statement:8.1}\label{B:prop:bialg}
These maps make $\HH$ a connected graded cocommutative Hopf algebra.
\end{proposition}
\begin{proof}
We spell out the compatibilities because the two identifications of extreme charts give different conventions for component labels. In a coordinate quadrant with a complex constructible for its open faces, the two cospecializations from the vertex to the interior through the adjacent axes coincide. Indeed, the two paths are homotopic through paths that move only into larger faces. Restriction of $R\pi_!$ to a face is computed by the restricted family by base change with compact supports.

For associativity use the two-parameter family
\[
          Y_\alpha\times_{p_2,\overline F_\alpha,p_1} Y_\alpha .
\]
The three evaluations can be rescaled so the two successive ratios vary independently. This gives equivariance for the coordinate faces. By \eqref{B:hopf:eq10} the blocks over the origin are
\[
 F^+_{\alpha-\beta}\times F_{\beta-\gamma}\times F^-_\gamma,
             \qquad \gamma\le\beta\le\alpha .
\]
On the first zero axis fix $\beta$. The middle point lies in the closed empty-growth image from $\overline F_\beta$. Its flow stays there, and at zero the last label $\gamma\le\beta$ gives the same inclusion by composition of empty growth. Thus the second segment over this axis is the interpolation for $\overline F_\beta$ restricted to the open on which its initial point is in $F^-_\beta$. Indeed a map from the hyperbola, or from the two lines of the special hyperbola, lands in the closed image if its evaluations and their orbits do. The open restriction induces top-degree isomorphisms on both fibres. At the special fibre it replaces a positive factor by its ordinary open, and at a general fibre it removes a boundary. Consequently this axis first multiplies the last two factors. Full growth along the other axis gives the first two factors instead. The quadrant comparison proves associativity. The extreme charts give the two unit identities by contraction to their fixed points.

For the bialgebra identity use relative interpolation over $\beta[0]+\gamma[z]$ with parameters $(z,a)$. Independent support and interpolation scaling give constructibility on coordinate faces. At $a=0$ the fixed sections have labels $\eta_1\le\beta$, $\eta_2\le\gamma$ away from $z=0$. Their limits have label $\eta_1+\eta_2$. Restrict to each closed section for the common fixed-point evaluation. On this section, full and empty growth give the product over the base of the two support families of degrees
\[
                 (\beta-\eta_1,\gamma-\eta_2),\qquad(\eta_1,\eta_2)
\]
in their respective extreme charts. The closed growth images exhaust the required open charts on each reduced fibre by factorization off zero and the attracting description at zero. Naturality of cospecialization for restriction to the closed sections accounts separately for each split of a limiting label. The sections are disjoint over $z\ne0$. Summing the restrictions and comparing the two orders of cospecialization proves
\[
               \Delta m=(m\otimes m)(1\otimes\tau\otimes1)
                                      (\Delta\otimes\Delta)
\]
with $\tau$ the middle flip. Finally use three labelled supports in a real chamber with the two consecutive differences as coordinates. Factorization trivializes the cohomology on each face, so the two orders give coassociativity. Exchanging the labels gives cocommutativity, with positive even top degrees. The empty configuration gives the counit, and connectedness supplies the antipode.
\end{proof}

\subsection*{Primitive dimensions and relations}
Set $\mathfrak p=\Prim\HH$. The Cartier--Milnor--Moore theorem in characteristic zero gives $U(\mathfrak p)=\HH$. The PBW filtration identifies its associated graded algebra with $\Sym(\mathfrak p)$. In particular right multiplication by any nonzero element is injective. Comparing the PBW Euler product with \eqref{B:hopf:eq9}, inductively by height, gives
\begin{equation}
                    \dim\mathfrak p_\rho=m_\rho.                \label{B:hopf:eq11}
\end{equation}
The classes $u_i$ are primitive by their degrees. For real $i$ and $j\ne i$ the degree $(1-c_{ji})\ee_i+\ee_j$ lies beyond the real simple root string of $A$. The commutator $(\ad u_i)^{1-c_{ji}}u_j$ is primitive of that degree, hence vanishes. For two distinct orthogonal imaginary vertices the same argument in degree $\ee_i+\ee_j$ gives $[u_i,u_j]=0$. These are the defining relations of the positive half, so they give the claimed Hopf map. Equal primitive dimensions alone do not imply that the $u_i$ generate.

\section{Right multiplication and generation}\label{B:section:9}\label{B:sec:generation}

\begin{lemma}[The image of multiplication]\label{B:statement:9.1}\label{B:lem:image}
For a real vertex $i$ with $n=\alpha_i>0$, write $E_i(z)$ for the positive current numerator in Section~\ref{B:section:6}. The other vertices can be real or imaginary. With the attracting factor first and the repelling factor second, one has
\begin{equation}
             \HH_{\alpha-\ee_i}u_i
                =\bigoplus_{B\in\Irr_NF_\alpha,\ E_i|_B\not\equiv0}
                       \Q a_B.                                  \label{B:hopf:eq12}
\end{equation}
\end{lemma}
\begin{proof}
In the positive chart let $V$ be the open set on which $[z^{n-1}]E_i\ne0$. On the special summand $F^+_{\alpha-\ee_i}\times F^-_{\ee_i}$ of the interpolation, $p_2$ adds all other particles as empty. On the one-particle ordinary open with phase $\tau$ its current is
\[
                            E_i(z)=\pm z^{n-1}\tau .
\]
Indeed, orienting the edges out of $i$ removes contributions from other empty colours. An empty root $c$ of the same colour multiplies the old numerator by $z-c$ to cancel the tangent denominator, and gives zero at $c$. Compute first off the diagonals and specialize. This uses one physical particle at a time, regardless of its level.

Thus $p_2^{-1}(V)$ contains $F^+_{\alpha-\ee_i}\times\G$ on this summand. Its complement there has dimension less than $N$, so every top class of the summand is obtained by extension by zero from the open, taking zero on the other open and closed summands. Cospecialization commutes with this extension. On the general fibre the image therefore comes from $p_2^{-1}(V)$, which meets only components on the right in \eqref{B:hopf:eq12}. Here $\nu$ preserves each component and acts on the numerator through a single character. This proves inclusion.

Here $E_i|_B\not\equiv0$ means that at least one coefficient is generically nonzero. For the inclusion we used only the leading coefficient. The first partition in Section~\ref{B:section:6} gives the dimension of the right side as $k(n)-a(n)=k(n-1)$, where $a(n)$ counts the components with $E_i=0$. The same dimension on the left follows by injectivity of multiplication by $u_i$. In particular, the dimension comparison also shows that the leading coefficient is generically nonzero on every component on the right.
\end{proof}

This gives a precise reduction for mixed data. Let $I_{\rm re}(\alpha)$ denote the active real vertices. The quotient
\[
   \HH_\alpha\bigg/\sum_{i\in I_{\rm re}(\alpha)}
                          \HH_{\alpha-\ee_i}u_i
\]
has a basis indexed by the components on which every active real current vanishes identically. To prove generation by induction it suffices to span this quotient by projections of products ending in an imaginary simple class. Formula \eqref{B:hopf:eq11} computes the primitive dimensions. The labelled words in Theorem~\ref{B:mix:main} give this spanning statement.

\subsection*{Meeting the locus of honest maps}
Now suppose every $c_{ii}=2$. Let $G$ have a free, cofree, simply connected realization of $C$, with simple roots $\beta_i$ and simple coroots $\beta_i^\vee$. Our convention is $c_{ij}=\beta_j(\beta_i^\vee)$. In the dual root datum the simple root labelled $i$ is $\beta_i^\vee$ and its coroot is $\beta_i$. Thus, with $\check\alpha=\sum_i\alpha_i\beta_i^\vee$,
\[
     a_{ij}=\beta_i(\beta_j^\vee)=c_{ji},\qquad
     \beta_i(\check\alpha)=(A\alpha)_i,\qquad
     s_i\check\alpha=\check\alpha-(A\alpha)_i\beta_i^\vee .
\]
This is exactly the reflection of Section~\ref{B:section:6}. Its coefficient is $2n-b$ in the notation of the two shears. In particular, the simple degree in the comparison is one coroot, independently of the level $r_i$.

Denote by $\Mp^\alpha$ the based maps to the thick Kashiwara flag of degree $\check\alpha$, with base point at infinity, and by $\Mp^\alpha_0$ the fibre with support concentrated at zero. By Theorem~\ref{A:statement:1.1} and Section~\ref{A:section:2}, the identification on the separated locus extends to an open immersion over the support base
\[
                      j_\alpha\colon\Mp^\alpha\hookrightarrow X_\alpha
\]
whose image consists of the points movable to entirely distinct supports by the positive simple flows.

The polynomial $R_i$ of \chapref{A} is $E_i$ here. On the separated open the $i$-th root group sends $Q_i$ to $Q_i+sE_i$. At a root $w$ of a neighbouring colour $j$ it multiplies $E_j(w)$ by
\[
                   \left(\frac{(Q_i+sE_i)(w)}{Q_i(w)}\right)^{-c_{ij}} .
\]
The exponent is the $i$-weight of $f_jv_{\omega_j}$. With arrows directed out of $i$ the same factor occurs in the shear on $X_\alpha$. This calculation concerns the numerator at $j$, whereas the exponent $-c_{ji}$ in Section~\ref{B:section:6} comes from the opposite current at $i$. These equivariances allow one to glue translates of the separated open. The argument for general levels uses only the open immersion and movability.

\begin{lemma}\label{B:statement:9.2}\label{B:lem:dense}
Every $B\in\Irr_N F_\alpha$ meets $j_\alpha(\Mp^\alpha_0)$.
\end{lemma}
\begin{proof}
For a symmetric loopless quiver with levels one there is a direct argument.
Theorem~\ref{L:main:ambient} gives finitely many leaves.
Every leaf other than the open one has dimension at most $2N-2$,
so its intersection with $F_\alpha$ has dimension at most $N-1$
by Proposition~\ref{L:pi:fiber-isotropy}. Their union cannot contain
$B$. By Theorem~\ref{A:mt:main} the open leaf over $\alpha[0]$
is exactly $j_\alpha(\Mp^\alpha_0)$.

For general levels the immersion need not cover the open leaf.
Choose an integral dominant coweight $\lambda$ with $\langle\beta_i,\lambda\rangle>2N$ for every $i$, and put $\xi=\lambda-\check\alpha$. Such a coweight exists since the simple roots are linearly independent in the chosen realization. The bound also makes $\xi$ dominant. Use the polynomial loop Grassmannian of \cite{BV} with loop coordinate $t$. Write $S_\mu=t^\mu\Gr_{U^+}$ and $T_\mu=t^\mu\Gr_{U^-}$ for the semi-infinite orbits. All intersections below are taken with their reduced structures over $\C$.

The open cover of the spherical orbit $\Gr^\lambda$ in \cite[(3.4.8)]{BV} has charts $w(\Gr^\lambda\cap S_\lambda)$. By \cite[Lemma~4.3.3(b)]{BV} such a chart can meet $T_\xi$ only if $w\lambda\ge\xi$. For a nonempty reduced expression $w=s_{i_1}\cdots s_{i_d}$ one has
\[
   \lambda-w\lambda=
   \sum_{a=1}^d \langle\beta_{i_a},\lambda\rangle
       s_{i_1}\cdots s_{i_{a-1}}\beta_{i_a}^\vee .
\]
All the displayed coroots are positive. The sum has height greater than $N$, which excludes $\lambda-w\lambda\le\check\alpha$. Only the identity chart contributes. We obtain locally closed embeddings
\begin{equation}
    \Gr^\lambda\cap T_\xi\ \subset\
    S_\lambda\cap T_\xi\ \simeq\
    S_{\check\alpha}\cap T_0\ \hookrightarrow\ \Mp^\alpha_0.       \label{B:hopf:eq13}
\end{equation}
The middle isomorphism is translation by $t^{-\xi}$. For the last arrow use the closed immersion in the proof of \cite[Proposition~4.2.7, equation~(4.2.7)]{BV} into the reduction of
\[
         \Gr_B^{\check\alpha}\times_{\Gr_G}\Gr_{U^-}.
\]
By \cite[Corollary~4.2.3, (4.2.4), Proposition~4.2.6(a)]{BV}, this is the central fibre of a space of based maps to the thick flag. In the left-quotient convention of that paper the support polynomial of colour $i$ comes from the principal coefficient $\langle v_i^\vee,g v_i\rangle$. Passing to the highest-line convention by the contravariant pairing preserves this coefficient. Its divisor has degree $\langle\omega_i,\check\alpha\rangle=\alpha_i$. The divisor in (4.2.4) is supported at infinity and the base point is zero. Inverting the source coordinate exchanges them. We need only the inclusion in \eqref{B:hopf:eq13}.

Let $\rho_G$ pair to one with every simple coroot of $G$. By \cite[Theorem~4.3.1]{BV}, the left side of \eqref{B:hopf:eq13} has dimension $\langle\rho_G,\lambda-\xi\rangle=N$ and its number of top components is
\[
        \dim L_{G^\vee}(\lambda)_\xi
              =\dim U(\nn^-_A)_{-\alpha}= k_\alpha .
\]
Indeed $\lambda$ and $\xi$ are weights of $G^\vee$, with difference the sum of simple roots of $G^\vee$ of content $\alpha$. In the Verma module of highest weight $\lambda$ the kernel of the integrable quotient is generated by the singular vectors $f_i^{\langle\beta_i,\lambda\rangle+1}v_\lambda$. Every weight $\eta$ in this kernel has $\operatorname{ht}(\lambda-\eta)>N$, so the weight space under consideration is unchanged. The last equality follows from \eqref{B:hopf:eq9}.

Composing \eqref{B:hopf:eq13} with $j_\alpha$, each top component has closure a component of $F_\alpha$. Two distinct top components cannot have the same closure, since their images would contain a common dense open of dimension $N$ while the original components intersect in smaller dimension. Equality of the two finite counts proves the lemma.
\end{proof}

\begin{remark}\label{B:statement:9.3}
The input from \cite[Sections~4.3.6--4.3.8]{BV} is the leading coefficient of a count. The Satake transform on functions and the Macdonald formula give
\[
     \lim_{q\to\infty}q^{-N}
          \#(\Gr^\lambda\cap T_\xi)(\mathbb F_q)
          =\dim L_{G^\vee}(\lambda)_\xi .
\]
This result concerns the spherical intersection. It gives no equality between the counts of the open symplectic leaf and of honest maps. Theorem~\ref{B:thm:pbw} already gives the PBW count of components of $F_\alpha$. The general component-count argument uses neither a geometric Satake equivalence nor an identification of the two open loci.
\end{remark}

\begin{proof}[Generation in the real case]
Take $N\ge2$ and $B\in\Irr_NF_\alpha$. If every $E_i$ vanished identically on $B$, each positive shear would map $\A^1\times B$ into $F_\alpha$. The closure of its image is irreducible and contains $B$, hence equals $B$. Every word would preserve $B$. Lemma~\ref{B:lem:dense} gives an honest map in $B$, and a word moves it to separated support. This contradicts $N\ge2$. Thus \eqref{B:hopf:eq12} gives
\[
                  \HH_\alpha=\sum_{i:\alpha_i>0}
                                 \HH_{\alpha-\ee_i}u_i .
\]
The degree-one case is immediate, so induction proves generation. Equation \eqref{B:hopf:eq9} makes the resulting surjection an isomorphism in each degree. In particular this argument allows points of the open symplectic leaf outside the image of honest maps.
\end{proof}

\begin{example}\label{B:statement:9.4}
For $C=\left(\begin{smallmatrix}2&-1\\-2&2\end{smallmatrix}\right)$ one has $P_1=Q_2^2$ and $P_2=Q_1$. The identification upgrades the unequal dimensions in degrees $(2,1)$ and $(1,2)$ to a statement about actual products. The real root string through the second simple root gives
\[
     (\ad u_1)^2 u_2\ne 0,\qquad
     (\ad u_1)^3 u_2=0,\qquad
     (\ad u_2)^2 u_1=0 .
\]
Here the nonvanishing uses generation and the isomorphism. The two vanishings already follow from primitive dimensions.
\end{example}

\begin{example}[Meeting every component without filling the open leaf]\label{B:statement:9.5}
For the levels $(6,3,2)$ and $\alpha=(1,1,1)$ in Section~\ref{A:section:7}, the ordinary space is symplectic everywhere and its central fibre is
\[
     F_\alpha=\G\times
       \{z_2w_2=0\}\times\{z_3w_3=0\}.
\]
The honest maps omit precisely the common $\G$ where all four transverse coordinates vanish. All four three-dimensional components therefore meet the image. The simple numerators, with $U$ the invertible coordinate, are $z_2z_3/U$, $Uw_2^2$ and $U^2w_3^3$. Formula \eqref{B:hopf:eq12} puts the component with $w_2=w_3=0$ in the image of right multiplication by $u_1$. Every other component lies in the image for $u_2$ or $u_3$. Thus the omitted points have no effect on generation, although they change the finite-field count by $q-1$.
\end{example}

\section{The case of imaginary simple vertices}\label{B:section:10}\label{B:sec:imag}

We next prove generation when every $\ell_i\ge1$. For a word $w$ in the colours, identify words that differ by exchanging adjacent distinct letters with no edge between them. Write $w|_S$ for the subword in a set $S$ of positions.

\begin{proposition}\label{B:statement:10.1}\label{B:prop:words}
The components of $F_\alpha$ are indexed by the resulting word classes of content $\alpha$. With $a_w$ the component-dual basis,
\[
       m(a_u\otimes a_v)=a_{uv},\qquad
       \Delta a_w=\sum_{S\subseteq\{1,\ldots,|w|\}}
                    a_{w|_S}\otimes a_{w|_{S^c}} .
\]
\end{proposition}

\key{The labelled chart}
Let $P$ be the set of labelled particles, $R_p=r_{i(p)}$, $B=\C[x_p:p\in P]$, and $W=\prod_i\mathfrak S_{\alpha_i}$. The cancellation of one root denominator against one adjoint gives the orbit-sum presentation of \cite[Sections~4--6]{SymHopf}. In Rees degree $n$ its labelled module has a $B$-basis of monomials
\[
      M_k z^n=\tau^k z^n\prod_{e:p\to q}(x_q-x_p)^{p_e(k)},
                         \qquad 0\le k_p\le nR_p .
\]
The unlabelled algebra is the $W$-invariant algebra. For a same-colour pair its height is $(\ell_i-1)|k_p-k_q|$, accounting for the root denominator. For an edge of distinct colours let $R_p=hf$, $R_q=hf'$ with $f,f'$ coprime and $g=g_{i(p)i(q)}$. Its height is
\[
 p_e(k)=g\sum_{a=0}^{f-1}\sum_{b=0}^{f'-1}
      \left(\left\lfloor\frac{k_q+b}{f'}\right\rfloor
               -\left\lfloor\frac{k_p+a}{f}\right\rfloor\right)_+ .
\]
In particular, the remaining same-colour exponent is nonnegative.
One can also recover this presentation by the two-particle lattice
comparison of Lemma~\ref{B:mix:inv} with every colour split.

\begin{proof}
Replace each cross-colour height by $h_e(k)=g(fk_q-f'k_p)_+$. Convexity gives $p_e(k)\ge h_e(k)$. For every integral $k$, $p_e(mk)=m h_e(k)$ for all sufficiently large $m$. Indeed unequal slopes eventually separate all floors, and equal slopes force $k_p/f=k_q/f'$ integral. Thus each monomial generator $y$ of the enlarged algebra has both $y^m$ and $y^{m+1}$ in the old one. This proves finiteness and uniqueness of the residue-field lift by taking the ratio when $y^m$ is nonzero. The induced finite universal homeomorphism descends through $W$, relative Proj and the two open charts.

It also induces a homeomorphism on the interpolation spaces. For a discrete valuation ring $R$ and parameter $a$, the source of a family of equivariant maps is $\operatorname{Spec}R[x,y]/(xy-a)$. If $a\ne0$ it is normal by the hypersurface criterion, so a generic lift along a finite morphism extends uniquely. For $a=0$ extend on the two normal branches separately and glue by separatedness. The same argument on geometric fibres gives bijectivity, and uniqueness preserves equivariance. The valuative criterion and quasi-finiteness give the assertion. We may therefore calculate the cohomological operations in the enlarged model.

In the labelled central fibre the residue classes of the free basis survive. Their product is the basis element of the sum exactly when every edge compares the slopes $k_p/R_p,k_q/R_q$ in the same weak order for the two inputs. Otherwise it is zero. Here we include a same-colour edge when $\ell_i>1$. Each closed full-dimensional chamber of these comparisons gives a domain quotient by setting all other basis elements to zero. The monomial basis embeds the ring into the product of the quotients. A multiple of a rational interior point provides a monomial supported on just one chamber. This proves that the chambers index the components. Each contains the empty and full vertices. Passing to the reduced unlabelled fibre amounts to taking the finite quotient, since the vanishing of all elementary symmetric support functions forces every support to be zero. The chambers correspond to acyclic orientations by increasing slope. Linear extensions of a fixed orientation differ by interchanges of adjacent incomparable particles. After forgetting same-colour labels this gives precisely the asserted word classes.

Fix a subset $S$ of full particles and let $T=P\setminus S$. A chamber contains this vertex precisely when every crossing edge points from $T$ to $S$. Localizing the vertex monomial gives the product of the positive cone on $T$ and negative cone on $S$. Indeed, relative to a sufficiently large multiple of the vertex, the allowable shifts have signs $+$ on $T$, $-$ on $S$, and crossing comparisons are fixed. On the second factor one subtracts the same normalized full degree from each slope, preserving the internal order. For coordinates of positive weight $d$, the interpolation has equation $f_2=a^df_1$ and for negative weight $-d$ it has $f_1=a^df_2$. Thus each prescribed pair of internal chambers comes from their unique concatenation, with multiplicity one.

To descend the multiplicity, let $H$ stabilize a labelled total chamber and $K$ stabilize its cut. All cuts giving the two specified word classes form one $H$-orbit. Any pair of colour-preserving identifications of the two restrictions glues since all crossing edges point forward. The labelled component has generic degree $|H|$ over its quotient, and each of the $|H|/|K|$ cuts has degree $|K|$ over the product. Proper pushforward of specialized cycles gives coefficient one. For this argument one can take graph closures in the product of compactifications. At a generic special pair above the given cut the two lifts have the same full subset. Indeed, vertex coordinates of equal colour weight are proportional on the two evaluations in the generic graph, and the corresponding minors still vanish on the closure. Each of the two limits has exactly one nonzero vertex coordinate of that weight. Thus the local calculation accounts for all lifts.

This proves concatenation on the component-dual basis. Since the letters are primitive and the coproduct is multiplicative, expanding it on a word gives the sum over all subsets, including repetitions.
\end{proof}

Concatenation proves Theorem~\ref{B:thm:hopf} in the purely imaginary case. For example, in one imaginary colour $\Delta_{a,b}(a_{i^{a+b}})=\binom{a+b}{a}a_{i^a}\otimes a_{i^b}$. In two joined imaginary colours the difference $a_{ij}-a_{ji}$ is a nonzero primitive class. These examples depend only on the zero pattern of the off-diagonal entries. The real-vertex strings in Section~\ref{B:section:6} distinguish the Cartan matrix from its transpose.

\section{Generation for mixed Borcherds data}\label{B:section:11}\label{B:sec:mixed}
Fix $\alpha$ and let $J=\{i:\ell_i\ge1\}$ be the set of imaginary vertices. The homomorphism of Theorem~\ref{B:thm:hopf} is
\[
 \Phi:U(\mathfrak n^+_{C^{\mathsf T}})\longrightarrow
       \bigoplus_\gamma\HH_\gamma,\qquad e_i\longmapsto u_i.
\]
To show that $\Phi$ is surjective in all degrees it suffices to establish
\begin{equation}\label{B:mix:gen}
 \HH_\alpha=\sum_{\alpha_i>0}\HH_{\alpha-\ee_i}u_i
 \qquad (|\alpha|>0).
\end{equation}
This assertion concerns the multiplication. The PBW series alone
does not determine the Lie bracket of the primitive subspace.

\paragraph{The three steps used in the reduction.}
The labelled quiver in the next section is
again a standard matching with the inherited levels. The following
facts apply in all its subdegrees.
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=3em]
\item Apply Sections~\ref{B:sec:model} and~\ref{B:sec:dg} to the original
model and to the labelled models. The weighted box comparison of
Proposition~\ref{B:prop:comparison} allows arbitrary loop
multiplicities, so the relative growth construction of
\cite[Sections~2--3]{SymHopf} applies to both. In particular
each bounded Rees module is locally free over its support base and has the
oriented separated comparison and disjoint factorization. Use the same
positive cocharacter on all copies of a given colour, the relative
empty and full growth maps in the oriented phase normalization, and the
description of the interpolation special fibre by these growth maps.
\item Apply Lemma~\ref{B:lem:saturation} and the two-particle calculation in the proof of Proposition~\ref{B:prop:comparison}. For one $\mathrm{GL}_2$ with $\ell$ adjoints we use the
width-one minuscule formula below and generation of the box of width
$M$ by products of $M$ width-one classes \cite[\S4.4, Lemma~6]{Dong}. In torus rank two use the
ordinary arrow Euler factors. We allow orientation reversal of these
ordinary arrows with the induced change of phase coordinates.
\item The labelled graphs have diagonal entries two. Section~\ref{B:sec:generation} therefore proves generation on each such graph.
We use only the spanning of top cohomology by words. The
open immersion in Theorem~\ref{A:mt:main} and the component
argument in Lemma~\ref{B:lem:dense} apply to these graphs after
removing any common factor of their levels.
\end{enumerate}

\begin{theorem}[Generation by labelling]\label{B:statement:11.1}\label{B:mix:main}
For a standard matching with both real and imaginary simple
vertices, the words in the $u_i$ of content $\alpha$ span
$\HH_\alpha$. Consequently $\Phi$ is a graded Hopf isomorphism.
\end{theorem}
Only the labelled graphs in \textup{(H3)} need a flag comparison.
The next section constructs the quotient over the support base.
Section~\ref{B:sec:descent} then proves that the multiplication
descends through it.

\section{A finite quotient before specializing the support}\label{B:section:12}
For each $i\in J$ replace $i$ by the set $P_i$ of $\alpha_i$ distinct
real vertices of dimension one. A spare vertex of dimension zero can
be retained for an inactive colour. Keep the original real vertices
with their original dimensions. Denote by $\rho$ the map to old
colours, by $\widetilde\alpha$ the new dimension vector, and put
$W=\prod_{i\in J}\mathfrak S(P_i)$. A labelled subdegree $b\le\widetilde\alpha$
uses a subset at each split vertex. Its old degree is $\rho_*b$.
Keep the levels and symmetrizer of the original colours. The expanded
matrix has diagonal 2. On distinct vertices $p,q$ put
\[
 \widetilde c_{pq}=
 \begin{cases}
 c_{\rho(p),\rho(q)}&\rho(p)\ne\rho(q),\\
 -2(\ell_i-1)&\rho(p)=\rho(q)=i .
 \end{cases}
\]
The inherited symmetrizer symmetrizes this matrix. The same
replacement of imaginary indices by real ones occurs in Ishii's
path model \cite[Section~4.1]{Ishii}. Here we need a finite
quotient of the geometric spaces and its compatibility with
multiplication. Between copies
of one colour choose $L_i=\ell_i-1$ arrows in each direction. Copy all
other oriented data unchanged. The choice of both directions makes
the permutation symmetry visible. For a fixed pair of equal-level
vertices, replacing these arrows by $2L_i$ parallel arrows changes
the difference exponent by a linear function of the charges and is
absorbed in the separated phases.

\begin{lemma}\label{B:statement:12.1}\label{B:mix:inv}
The two bounded Rees algebras over the old support base satisfy
$\calR_\alpha=(\widetilde{\calR}_{\widetilde\alpha})^W$ under the separated
identification. In particular the projective family $Z_C^\alpha$ and
both extreme open charts admit finite quotient maps from their labelled
counterparts. Over the central support the quotient assertion holds
after reduction.
\end{lemma}
\begin{proof}
The labelled support cover is finite free, with the old support base
as permutation quotient. In each fixed Rees degree the invariant
module is a direct summand of a locally free module over that base.
By reflexivity it suffices to compare the lattices at height one.
Splitting off the spectators reduces to one colliding pair.
Different original colours and two particles of a real colour give
the original pair data. The only new comparison is a repeated
imaginary colour $i$.

Set $\Delta=x_1-x_2$, $L=\ell_i-1$. Write $\tau_1,\tau_2$ for the
pure phases, and $M=nr_i$ in Rees degree $n$. For charges $a,b$ in
$[0,M]$ the labelled torus factor, up to sign, is
\[
 \Delta^{L(a-b)_+}(-\Delta)^{L(b-a)_+}\tau_1^a\tau_2^b .
\]
The absolute exponent is $L|a-b|$. On the original side the
width-one lattice over the symmetric support ring is spanned by
$1$, $U=\tau_1\tau_2$ and
\[
 T(f)=\Delta^L f(x_1)\tau_1+(-\Delta)^L f(x_2)\tau_2 ,
 \qquad f(X)=1,\ X .
\]
Indeed the adjoint Euler factors contribute $\ell_i$ powers of the
difference and the tangent denominator removes one. Coefficients of
$f$ can be symmetric in $x_1,x_2$, which allows any dressing since
$x_1$ satisfies its monic quadratic. In particular $L=0$ is allowed.

Each product of $M$ width-one classes lies in the labelled invariant
lattice by the triangle inequality for the difference exponents.
Conversely, for $a>b$ a prescribed dressed orbit of $(a,b)$ occurs
as the extreme terms of
\[
       U^b T(f)T(1)^{a-b-1}1^{M-a}.
\]
The remaining terms have the same total charge, smaller absolute
difference, and the required divisibility. Equal charges use
$U^a1^{M-a}$ with symmetric coefficients. Induction on $|a-b|$
proves equality of the two lattices. The product comparison on the
separated locus gives equality as graded algebras. Finite group
invariants give the asserted finite map on relative Proj, as may be
checked on invariant homogeneous opens. At zero support the inverse
image has all labelled positions zero set-theoretically. Taking
invariants is exact over $\Q$ or $\C$, and passing to reductions
gives the last assertion. No flatness of the quotient on the central
fibre is needed.
\end{proof}

Write $\pi_b$ for the resulting maps on either extreme chart and
on the compactification in labelled subdegree $b$, with target degree
$\rho_*b$. Growth commutes with these maps. In fact imposing the
empty coordinate on an added particle gives the same phase correction
in both models. For an old copy of charge $a$ and a new copy of
charge zero the extra exponent on both sides is $L_i a$.
For a full copy in a box of width $M$ it is $L_i(M-a)$.
These are precisely the phase and homogeneous frame corrections
of the empty and full restrictions. The other pairs are unchanged.
This verifies compatibility on separated support. The relative
growth maps in (H1) agree everywhere by flatness of their sources
over the marked support base and separatedness of the target.

\section{Descent of the multiplication}\label{B:section:13}\label{B:sec:descent}
\begin{lemma}\label{B:statement:13.1}\label{B:mix:proper}
A finite equivariant morphism $X'\to X$ of projective varieties induces
a proper map of their Drinfeld--Gaitsgory interpolations.
\end{lemma}
\begin{proof}
Use the equivariant-map description of interpolation
\cite{Dr}. The interpolation spaces here are separated and of finite
type. For a DVR $R$ with fraction field $K$ and parameter $a\in R$,
put $T=\operatorname{Spec} R[x,y]/(xy-a)$. A lift of the map
$T\to X$ over $K$ is a section over $T_K$ of a finite morphism to
$T$. If $a\ne0$, $T$ is normal. It is a hypersurface and is regular
in codimension one, since the locus $x=y=0$ has codimension at least
two when nonempty. The generic section extends uniquely by integral
closedness on affine opens. If $a=0$, extend separately on the two
normal branches and glue along $\operatorname{Spec}R$, where the
extensions agree by separatedness. Equivariance follows by equality
on the schematically dense generic fibre. This proves the valuative
criterion.
\end{proof}

By the finite quotient and rational coefficients,
\[
 \pi_{\widetilde\alpha}^*:\HH_\alpha
       \xrightarrow{\ \sim\ }(\widetilde{\HH}_{\widetilde\alpha})^W .
\]
Indeed the invariant part of the finite direct image of the constant
sheaf is constant, since each geometric fibre is a single orbit.
The same holds for the extreme negative chart. We use the common
top-cohomology identification via the ordinary overlap, whose
complement in either chart has smaller dimension by (H1).

\begin{lemma}\label{B:statement:13.2}\label{B:mix:sum}
For $v\in\HH_\beta$, $w\in\HH_\gamma$, $\beta+\gamma=\alpha$,
\[
 \pi_{\widetilde\alpha}^*(v w)
   =\sum_{\substack{b+c=\widetilde\alpha\\\rho_*b=\beta,\ \rho_*c=\gamma}}
         \widetilde m_{b,c}\big(\pi_b^*v\otimes\pi_c^*w\big).
\]
\end{lemma}
\begin{proof}
Proper pullback on compactly supported cohomology is natural for
cospecialization. Explicitly the unit of the proper map of
Lemma~\ref{B:mix:proper} induces a morphism of the two direct images with
compact support over the parameter line, and proper base change
identifies the maps on stalks. On the general fibre the map is
$\pi_{\widetilde\alpha}^*$. On the special fibre, growth compatibility
identifies the inverse image of the component of the disjoint union
indexed by $(\beta,\gamma)$ with the union of the summands indexed by
$(b,c)$ in the formula, on reduced spaces. Each such summand maps by
$\pi_b\times\pi_c$. Pullback restricts to each summand once.
Cospecializing gives the sum.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B:mix:main}]
For a word $u_{i_1}\cdots u_{i_N}$, iteration of Lemma~\ref{B:mix:sum}
gives the sum of the labelled words over all bijections from the
occurrences of each imaginary colour to its labels. A single-particle
pullback preserves the canonical top class. Thus for any one labelling
$\widetilde w$ of that word,
\[
     \pi_{\widetilde\alpha}^*(u_{i_1}\cdots u_{i_N})
            =\sum_{\sigma\in W}\sigma\widetilde w .
\]
The sum includes repeats even when two words represent the same
cohomology class. By (H3) the labelled words span. Averaging them
therefore spans the invariant part. Since $|W|$ is invertible,
pullback proves \eqref{B:mix:gen}. Since $\alpha$ was arbitrary, the equality of graded dimensions in Theorem~\ref{B:thm:pbw} makes the Hopf map an isomorphism. This completes the proof of Theorem~\ref{B:thm:hopf}.
\end{proof}

For a real vertex $i$ and an imaginary vertex $j$ with two particles,
the word $u_j u_i u_j$ pulls back to
$u_{j_1}u_i u_{j_2}+u_{j_2}u_i u_{j_1}$. When $\ell_j=1$ the copies
are disconnected from each other but retain all their edges to $i$.
For $\ell_j=2$ one arrow in each direction is needed between the copies.
In particular the proof uses the entire collection of labelled words,
without a claim that taking invariants of an arbitrary algebra preserves
generation by invariant elements.

\LocalAppendix

\section{The local projective space with loops}\label{B:section:A}\label{B:app:local}
We give the local construction used in Sections~\ref{B:sec:model} and~\ref{B:sec:mixed}. The addition algebra, the rank-one formulas for distinct colours and the weighted box filtration are those of \cite{Symm}. The extra calculation needed for loops concerns saturation at a same-colour collision. Appendix~\ref{B:sec:symmetric} explains the diagonal change of frame at level one. Appendix~\ref{B:app:rees} treats arbitrary widths and loop multiplicities.

Work over $\mathbb C$, on the curve $\Aff^1$. Let $C=(c_{ij})$ have $c_{ii}=2-2\ell_i$ with $\ell_i\in\mathbb Z_{\ge0}$, $c_{ij}\in\mathbb Z_{\le0}$ for $i\ne j$, and $d_ic_{ij}=d_jc_{ji}$ for positive integers $d_i$. On each connected component $I_0$ choose the primitive symmetrizer, put $D_{I_0}=\operatorname{lcm}_{j\in I_0}d_j$, and set $r_i=D_{I_0}/d_i$ for $i\in I_0$. Fix an orientation of the edges between distinct vertices. For $\alpha=(v_i)$ write $H_\alpha=\prod_i\Sym^{v_i}\Aff^1$.

\paragraph{Symmetric convention.} When $C$ is symmetric, $r_i=1$. Write
\[
                   \kappa=C-2\,\mathrm{Id}.
\]
This is the signed matrix for the matter contribution in ordered pair coordinates. On a pair of selected particles the effective ideal has order $-\kappa_{ij}$ along $x-y=0$, including a pair of different particles of the same colour. In the notation of the published symmetric construction \cite[\S\S3.5--3.7, Remark 9]{Dong}, the coefficient matrix of its Hilbert line is
\[
    \kappa^{\rm Adv}_{ii}=1+\kappa_{ii}/2=c_{ii}/2,\qquad
    \kappa^{\rm Adv}_{ij}=\kappa_{ij}=c_{ij}\quad(i\ne j).
\]
A reduced same-colour discriminant on the unordered base pulls back with multiplicity two. Appendix~\ref{B:sec:symmetric} gives the isomorphism with that construction.

\paragraph{The ambient sheaf.} A point of the finite scheme $\widetilde A^\alpha$ over $H_\alpha$ consists of $D=(D_i)$ and $r_i$ ordinary sub-divisors $E_{i,a}\subset D_i$ for each $i$. The morphism $\rho$ sends these sub-divisors to $F_i=\sum_a E_{i,a}\subset r_iD_i$. Let $A^\alpha$ be its scheme-theoretic image and let $q:A^\alpha\to H_\alpha$ forget $F$. On the source take the product $\widetilde J$ of the following Cartier ideals.
\begin{itemize}
\item For an edge $i-j$ put $g=\gcd(|c_{ij}|,|c_{ji}|)$, $f=|c_{ij}|/g$, $f'=|c_{ji}|/g$. Group the $r_i$ and $r_j$ levels into corresponding consecutive blocks of sizes $f$ and $f'$. For each pair of levels in corresponding blocks include the resultant ideal of their selected divisors to power $g$.
\item For each level $(i,a)$ include the ordinary discriminant ideal of $E_{i,a}$ to power $\ell_i$. The discriminant of a divisor of length zero or one is a unit. Distinct levels of a single colour carry no edge between them.
\end{itemize}
Define the contraction and the two dual sheaves by
\begin{align}
 J^\alpha&=\ker\!\left(\OO_{A^\alpha}\longrightarrow
                  \rho_*(\OO_{\widetilde A^\alpha}/\widetilde J)\right),\nonumber\\
 V^\alpha&=q_*J^\alpha,\qquad I^\alpha=(V^\alpha)^\vee .                 \label{B:eq:V}
\end{align}
Finite duality identifies $I^\alpha$ with $q_*\mathcal Hom_{A^\alpha}(J^\alpha,\omega_{A^\alpha/H_\alpha})$. Proposition~\ref{B:prop:dual} gives $V^\alpha=(I^\alpha)^\vee$ canonically. We use the convention of lines for projective spaces, with ambient scheme $\PP(V^\alpha)=\underline{\Proj}_{H_\alpha}\Sym I^\alpha$. The degree-one comparison below proves local freeness of $I^\alpha$ and $V^\alpha$.

\paragraph{One original particle.} At a point $p$ of colour $i$, let
\[
 U_p=L_\emptyset^\vee\oplus L_p^\vee
\]
be the ordinary one-level space. Here $L_\emptyset$ and $L_p$ are the one-level lines at the empty and selected sub-divisors. The effective ideals above give each a canonical unit frame. There are no collision divisors at one particle. A source state is a subset $S$ of the $r_i$ levels, and its image under $\rho$ is the divisor $|S|[p]$. Pullback of functions sends the indicator of the $k[p]$ branch to the sum of the indicators of the subsets with $|S|=k$. Consequently
\begin{equation}
 V^{e_i}_p=(U_p^{\otimes r_i})^{\mathfrak S_{r_i}}\simeq\Sym^{r_i}U_p
 =\bigoplus_{k=0}^{r_i}
 (L_\emptyset^\vee)^{\otimes(r_i-k)}\otimes(L_p^\vee)^{\otimes k}.
 \label{B:eq:sym}
\end{equation}
Here we use symmetrization in characteristic zero. The distinguished curve in $\PP(V^{e_i}_p)$ is the image of $\nu_{r_i}:\PP(U_p)\to\PP(V^{e_i}_p)$, $[u]\mapsto[u^{\otimes r_i}]$. In the subset-orbit-sum basis just described its coordinates are $[X^{r_i}:X^{r_i-1}Y:\cdots:Y^{r_i}]$. For example, a single particle of level two gives the conic $[X^2:XY:Y^2]$.

\begin{definition}[Regular image and its closure]\label{B:statement:A.1}\label{B:def:Z}
Let $H_\alpha^{\rm reg}$ be the locus on which all original particles have pairwise distinct underlying points, including particles of different colours. Let $\pi:\widehat H_\alpha^{\rm reg}\to H_\alpha^{\rm reg}$ order the particles of each colour, and write $p$ for a labelled particle and $r_p$ for its level. Over this cover the unit ideals and the disjoint-support decomposition of selected divisors give
\[
 \mu_\alpha:\bigotimes_p V_p^{e_{i(p)}}\xrightarrow{\ \sim\ }\pi^*V^\alpha .
\]
All one-particle bundles in this formula are pulled back by their corresponding evaluation maps. Define the morphism over the ordered regular base by
\[
 \iota_\alpha:\prod_p\PP(U_p)
 \xrightarrow{\ \prod_p\nu_{r_p}\ }\prod_p\PP(V^{e_{i(p)}}_p)
 \xrightarrow{\ \Seg\ }\PP\!\left(\bigotimes_p V^{e_{i(p)}}_p\right)
 \xrightarrow{\ \PP(\mu_\alpha)\ }\pi^*\PP(V^\alpha).
\]
Its image is closed over the regular base, and permutations of like-coloured particles preserve it. Let $Y^\alpha_{\rm reg}\subset\PP(V^\alpha)|_{H_\alpha^{\rm reg}}$ be the descent of this image. Define the levelled version of the local projective space by
\[
 Z_C^\alpha=\overline{Y^\alpha_{\rm reg}}^{\,\rm sch}
             \ \subset\ \PP(V^\alpha).
\]
When all $r_i=1$, this is precisely $\PP_{\mathrm{loc}}(V^\alpha)$
of \cite[Section~2.5]{Dong}. At higher levels the Veronese curves
replace the full factors $\PP(V^{e_{i(p)}}_p)$ in the Segre product.
The ideal sheaf of $Z_C^\alpha$ is the kernel of $\OO_{\PP(V^\alpha)}\to j_*\OO_{Y^\alpha_{\rm reg}}$, with $j:Y^\alpha_{\rm reg}\to\PP(V^\alpha)$ the composite immersion. Each labelled point $p$ contributes one parameter $[u_p]$,
regardless of its level $r_p$. The empty and full selections give
the two extreme homogeneous coordinates. Their respective
nonvanishing loci are the positive and negative charts, and their
intersection is the ordinary chart $Z_C^{\alpha,\circ}$.
\end{definition}

\section{The pushforward and the symmetric comparison}\label{B:section:B}\label{B:sec:symmetric}
\begin{proposition}\label{B:statement:B.1}\label{B:prop:dual}
There are canonical identifications $I^\alpha\simeq
q_*\mathcal Hom_{A^\alpha}(J^\alpha,\omega_{A^\alpha/H_\alpha})$ and $(I^\alpha)^\vee\simeq q_*J^\alpha$.
\end{proposition}
\begin{proof}
Work on an affine open $\Spec B$ of the smooth base. Write $R,S$ for its finite target and source algebras. Then $\omega_{R/B}=\Hom_B(R,B)$ and evaluation at $1$ identifies $\Hom_R(J,\omega_{R/B})$ with $\Hom_B(J,B)$. The inverse sends $g$ to $j\mapsto[r\mapsto g(rj)]$.

The target is finite flat by the addition-algebra calculation of \cite[Corollary~6.3]{Symm}. The source is a fibre product of ordinary finite flat sub-divisor schemes. The source ideal is invertible because the local equation pulled back from each discriminant or resultant is a unit on the generic fibre, and $S$ is torsion free over $B$. Thus $R$ and $\widetilde J$ are finite projective over $B$. The contraction fits into
\[
 0\longrightarrow J\longrightarrow R\oplus\widetilde J
       \xrightarrow{\ (f,g)\mapsto f-g\ } S .
\]
The image of the last arrow is torsion free. The depth lemma gives depth at least two for $J$ at every prime of height at least two. Hence $J$ is torsion free and satisfies $S_2$, so it is reflexive on the normal base. This proves the second identification.
\end{proof}
Formula \eqref{B:eq:V} defines the geometric space by a pushforward. Its dual supplies the linear homogeneous coordinates. Under the addition-algebra identification with bounded equivariant cohomology, finite Kronecker duality puts these coordinates in the same equivariant homology module as the Coulomb zero-section map.

\paragraph{Identification at level one.}
For symmetric $C$ each level is one and $\rho$ is the identity. In a selected-length component write $D_i=F_iG_i$ as a product of monic polynomials for the selected and complementary divisors. In the trace identification the relative dualizing module of $(F_i,G_i)\mapsto F_iG_i$ is the inverse different $\Res(F_i,G_i)^{-1}\OO$. Indeed the differential is $(\dot F_i,\dot G_i)\mapsto G_i\dot F_i+F_i\dot G_i$, whose determinant in coefficient coordinates is the resultant up to sign. The source and target are smooth, and the relative canonical line in the trace frame is the inverse of that determinant. Define $\disc(F_i)$ up to the conventional constant sign. The same-colour parts of the old and new degree-one coordinate lattices are respectively
\[
 \disc(F_i)^{1-\ell_i}\OO,\qquad
 \disc(F_i)^{-\ell_i}\Res(F_i,G_i)^{-1}\OO.
\]
The distinct-colour factors already agree. On the split locus, multiplication on the selected branch by $\prod_i\prod_{x\in F_i}D_i'(x)^{-1}$ identifies the two lattices over the entire base, since $\prod_{x\in F_i}D_i'(x)=\pm\disc(F_i)\Res(F_i,G_i)$. This operation scales the selected coordinate of each particle separately on the regular locus. Its projective dual therefore identifies the Segre images and their scheme-theoretic closures. Thus Definition~\ref{B:def:Z} recovers $Z^\alpha_{\kappa^{\rm Adv}}$,
the local projective space denoted by $X_\kappa^\alpha$ in \chapref{L}.

\paragraph{A single vertex in degree two.}
Write $D=[x]+[y]$, $B=\mathbb C[x,y]$, $t=x-y$, and $m=(x+y)/2$. For one vertex $r=1$. The three selected lengths give
\[
 q_*J=B\ \oplus\ B[e]/((e-x)(e-y))\ \oplus\ t^{2\ell}B .
\]
The middle summand chooses one root. The last summand selects both and records the unordered discriminant. In the basis $1$, $\{1,e-m\}$, $t^{2\ell}$ of these summands, use projective coordinates $[A:B_0:B_1:C_0]$. The four branch values over $t\ne0$ are
\[
          A,\quad B_0+\tfrac t2 B_1,\quad B_0-\tfrac t2 B_1,\quad t^{2\ell}C_0.
\]
Definition~\ref{B:def:Z} imposes the Segre determinant. Its schematic closure over the ordered base is
\begin{equation}
                 B_0^2-\tfrac{t^2}{4}B_1^2=t^{2\ell}A C_0 .
                 \label{B:eq:quad}
\end{equation}
The equation is monic in $B_0$, so its quotient is $B$-flat and already saturated along $t=0$. Over $D=2[p]$ it gives the quadric cone $B_0^2=A C_0$ for $\ell=0$, and the double plane $B_0^2=0$ for $\ell\ge1$. This example also exhibits the finite dual: in the middle summand the functional dual to $e-m$ is $(\mathrm{ev}_x-\mathrm{ev}_y)/t$.

\section{Extension of the Coulomb comparison}\label{B:section:C}\label{B:app:rees}
Use the valued edge spaces of Nakajima--Weekes \cite[\S2(ii)]{NW}. At vertex $i$ adjoin $\ell_i$ copies of the ordinary adjoint on its own disc $\Spec\mathbb C[[z_i]]$. Each adjoint is required to extend on both lattices, just as for an ordinary loop. Denote by $\mathcal F_m$ the equivariant Borel--Moore homology in the positive box $0\le\lambda_{i,p}\le mr_i$. All statements below concern the classical weighted Rees algebra of these data.

\begin{proposition}\label{B:statement:C.1}\label{B:prop:comparison}
For arbitrary widths $r_i$ arising from the symmetrizer and arbitrary $\ell_i\ge0$, the comparison of the two degree-one lattices extends to the above data. It identifies $Z_C^\alpha$ with $\Proj\bigoplus_{m\ge0}\mathcal F_m t^m$ over $H_\alpha$ and identifies their positive charts and ordinary overlaps.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{B:prop:comparison}, first step]
We first compare two maps into bounded pure Grassmannian homology.
For monic polynomials take $\Res(F,G)=\prod_{F(x)=0}G(x)$ with roots counted with multiplicity. Keep the oriented full--selected cross-colour resultant $U_{\rm cross}$ of \cite{Symm}. On the finite addition target set
\[
 W=U_{\rm cross}\prod_{i:v_i>0}\Res(F_i,D_i')^{\ell_i}.
\]
Signs of individual linear coordinates may also be fixed by replacing $D_i'$ with $(-1)^{v_i-1}D_i'$. For any selected factor $E$ on one level write $D_i=EG$. Then $\Res(E,D_i')=\Res(E,E')\Res(E,G)$. The first factor generates the selected discriminant ideal up to sign. Multiplicativity in $F_i=\prod_a E_{i,a}$ and the cross-colour divisibility of \cite[Lemma~10.1]{Symm} give $W\in J$. Over the ordered base the two injections into the bounded pure Grassmannian homology are
\[
 \Hom_B(J,B)\xrightarrow{m_W}\Hom_B(R,B)
        \xleftarrow{\ z^*\ } \mathcal F_1\otimes_{B^{\mathfrak S}} B,
 \qquad (m_Wg)(f)=g(Wf).
\]
Here $\mathfrak S=\prod_i\mathfrak S_{v_i}$. The first injection follows from generic invertibility of $W$. The second is the extension-condition pushforward followed by inverse Thom. Its generic Euler factors are nonzero and its bounded source is torsion free by the orbit filtration. The distinct-colour height-one calculation of \cite[Sections~5, 9 and 10]{Symm} applies, since all same-colour resultants are units there. The following argument supplies the integral calculation at a same-colour prime.

\renewcommand{\qedsymbol}{}\end{proof}
\begin{lemma}[Reduction of a two-particle lattice to width one]\label{B:statement:C.2}\label{B:lem:saturation}
Over the ordered DVR at the collision of two particles of the same colour, write $r$ for their common width. In the split pure-Grassmannian algebra the local image of $m_W$ for this pair in width $r$ is the span of the products of $r$ width-one images, with total selected length fixed.
\end{lemma}
\begin{proof}
First isolate the two particles. Write $B_0$ for the DVR, $K_0$ for its fraction field, and translate their roots to $t,0$. Fix total length $s$. Let $R_s\subset S_s$ be the target and source rings on that component and $M_s\subset S_s$ the product of the levelwise discriminant ideals. In the split generic fibre the subspace $(R_s)_{K_0}$ consists of functions of the single occupancy $a$ at the first root. The other occupancy is $s-a$. We claim
\begin{equation}
                     S_s\cap (R_s)_{K_0}=R_s .                  \label{B:eq:sat}
\end{equation}
Set $h=\max(0,s-r)$ and $n=s-2h$. Use the source component with $h$ fully selected levels, $n$ singleton levels, and the remaining levels empty. On it $a$ runs over every integer from $h$ to $s-h$. Its ring is
\[
 T=B_0[u_1,\ldots,u_n]/(u_b(u_b-t):1\le b\le n).
\]
The restriction of a function on the left of \eqref{B:eq:sat} belongs to $T^{\mathfrak S_n}$. Square-free monomials form a basis of $T$. Their orbit sums are the elementary symmetric functions $e_j(u)$. Writing $H=\sum_bu_b$ gives
\[
                j!\,e_j(u)=\prod_{k=0}^{j-1}(H-kt).
\]
This follows by evaluation on the generic branches, and $T$ is torsion free. Consequently $T^{\mathfrak S_n}=B_0[H]$. The total selected first power sum restricts to $ht+H$, so the restriction is represented by an element of $R_s$. Since this component sees every occupancy, that element agrees with the given function on every generic branch. This proves \eqref{B:eq:sat}, also for $n=0$.

Now $J_s=R_s\cap M_s=(R_s)_{K_0}\cap M_s$, because $M_s$ is the unit ideal over $K_0$. Thus $J_s\hookrightarrow M_s$ has torsion-free cokernel over the DVR. The cokernel is free and restriction $M_s^\vee\twoheadrightarrow J_s^\vee$ is surjective. Each source component is a tensor product of width-one rings, and on it $M_s$ is the external tensor product of the width-one ideals. The dual restriction on split evaluations sends the tensor of the individual evaluations to evaluation at the sum of their charges. Multiplication by the resultant commutes with this operation because the self-resultant of $\prod_a E_a$ is the product of their resultants. In localized pure Grassmannian homology the fixed charge classes satisfy $\xi_{\lambda}\xi_{\mu}=\xi_{\lambda+\mu}$. The preceding surjection gives the asserted equality of integral spans.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{B:prop:comparison}]
\emph{The two-particle Coulomb lattice.}
In width one the empty and full sectors are central. In the full sector the self-resultant and the ideal both have order $2\ell$ at $t=0$, and their quotient is a unit. The middle Grassmannian sector is $\PP^1$ and its dual evaluation lattice is $\Hom_{B_0}(B_0[e]/(e(e-t)),B_0)$. Each adjoint cuts out one root direction over this orbit. At the two fixed points its Euler factors are the two opposite root weights. Capping with the $\ell$-th power of this Euler class multiplies the two components by $t^\ell,(-t)^\ell$ up to one common sign. These are the values of the self-resultant on the singletons. Hence the images of $z^*$ and $m_W$ coincide on the full middle lattice, including its divided difference.

For the ordinary one-vertex $\GL_2$ quiver with $\ell$ loops, the ordinary box Rees algebra is generated in degree one \cite[\S4.4, Lemma 6]{Dong}. Localizing the ordered base preserves this surjection. In total charge $s$, its width-$r$ module is the span of the products of $r$ width-one modules with total charge $s$. The zero-section map on gauge-equivariant algebras commutes with convolution. Thus the width-one calculation and Lemma~\ref{B:lem:saturation} identify the two images for every $r,s,\ell$, including $r>1$ and $\ell>1$.

\paragraph{Spectators and descent.}
At the chosen same-colour prime the ordered support splits into this pair and the other distinct points. On the addition side this splits the source and target by ordinary disjoint-support factorization. Discriminant and resultant factors between different groups are units. The external factors in $W$ are units on the target selection scheme. Multiplication by such a unit preserves $J^\vee$ as an $R$-module.

On the homology side let $K$ be the kernel of the colliding root and $j_X:X^K\hookrightarrow X$ the inclusion in the bounded Grassmannian sector. Its centralizer has one $\GL_2$ block and torus factors. Restriction $j_X^*$ on equivariant cohomology agrees with the disjoint-support decomposition of the finite selection algebra after localization. Indeed both maps evaluate the same tautological divisor polynomials on every split charge, and the target is torsion free. Under finite Kronecker duality the transpose is the proper pushforward $(j_X)_*$. Thus the finite selection and homology decompositions use the same map to the common target.

For clarity, first restrict the full extension-condition space to $X^K$. Its proper pushforward to the original space is a localization isomorphism at the prime since the complement has no $K$-fixed points. On $X^K$ split the matter into fixed and moving directions. Forgetting the extra moving extension conditions gives a closed inclusion into the fixed-matter model times the ambient moving bundle over the fixed base. Follow its pushforward by inverse Thom for that bundle. On each coweight stratum the map is multiplication by the Euler class of the moving quotient, which is invertible after localization because all its weights are nontrivial on $K$. The closed-stratum exact sequences give an isomorphism on the bounded modules. Supported zero-section pullback factors through this map by multiplicativity of Thom classes. It also commutes with the proper pushforward over $j_X$. The fixed matter consists of the adjoints on the two-particle block and unrestricted weight-zero endomorphisms on spectator lines. Pushing the two-particle equality into the common target by $(j_X)_*$ therefore proves the desired lattice equality with spectators. At primes off the diagonals the regular calculation applies directly.

The extra adjoint quotients are vector bundles on every coweight orbit, with even Thom shifts. The orbit-filtration proof of finite local freeness of each $\mathcal F_m$ therefore applies. For degree-one generation in the weighted box use the clipped dominant layers of \cite[Proposition~8.8]{Symm}. For a same-colour pair all differences of its entries in successive layers have one weak sign. Each adjoint has zero excess in the leading convolution term. The original edge calculation and the generation of the dressing rings give the stated surjection $\Sym^m\mathcal F_1\twoheadrightarrow\mathcal F_m$.

The source ideal and its relabelling are also compatible with permutations of the auxiliary levels: the new factors are the same discriminant on every level of a given vertex. The two degree-one images are reflexive, so equality at height one gives equality over the entire ordered base. Both maps were defined over the unordered base and their equality descends by faithful flatness. This also gives the usual locality on any disjoint decomposition $D=D_1+D_2$. At height one at most one block has an internal collision, while all factors joining the blocks are units. The regular block is split on the ordered cover, so contraction and duality give the tensor product there. Local freeness on both sides extends this isomorphism uniquely. Associativity follows on the dense regular locus. Under the resulting comparison, a raw branch evaluation of $I$ maps in the split pure target to $W_{\mathbf k}\xi_{\mathbf k}$. For fixed original divisor $W_{\mathbf k}$ is multiplicative in the individual selected occupancies, so this rescales the one-particle parameters in Definition~\ref{B:def:Z}. The split Coulomb image in that target is given by the degree-box monomials. Thus the regular projective images agree as schemes. The graded pieces of the Coulomb Rees algebra are flat over the base, and its projective charts are flat. A flat closed extension coincides with the schematic closure of its restriction to the dense regular base. This proves the projective assertion of Proposition~\ref{B:prop:comparison}. The empty chart is the positive algebra, and the full shift $(r_i)_i$ is central and has zero loss for every adjoint. Its inversion on the positive chart gives the ordinary overlap as in \cite[Section~15]{Symm}.

\end{proof}
\clearpage\endgroup
\begingroup
\newcommand{\A}{\mathbb A}
\newcommand{\G}{\mathbb G_m}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\Hh}{\mathcal H}
\newcommand{\Ff}{\mathcal F}
\newcommand{\Uu}{U(\mathfrak n^-)}
\newcommand{\IC}{\mathrm{IC}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rem}{\operatorname{rem}}
\newcommand{\eps}{\varepsilon}
\newcommand{\op}{\mathrm{op}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\startchapter{R}{Framed attractors and highest weights}{Framed attractors}
\section{The restriction map}\label{R:section:1}

Let $F_v^+$ be the central fibre of the positive chart of
$\mathbb P_{\mathrm{loc}}(V^v)$. By \chapref{B}, the sum over $v$
of its top compactly supported cohomology realizes
$U(\mathfrak n^+)$ for the corresponding Borcherds Lie algebra.
A framing singles out a closed subvariety of $F_v^+$, the
attractor of the framed Coulomb branch. Restriction to the attractor
gives the highest-weight quotient after reversing the order of
the generators. At a real vertex the framing bounds the power of
the generator acting on the highest-weight vector. At an imaginary
vertex the defining ideal depends only on whether the framing is zero.

Let $Q$ be a finite quiver with vertex set $I$, allowing loops and multiple arrows.
Write $C$ for its symmetric Borcherds--Cartan matrix, with
$c_{ii}=2-2\ell_i$ at a vertex with $\ell_i$ loops. All levels
are one. Put $I_{\rm re}=\{i:\ell_i=0\}$ and
$I_{\rm im}=I\setminus I_{\rm re}$. Write $\mathfrak g$ for the
ordinary Borcherds Lie algebra. We use a Cartan realization in which the
simple roots $\alpha_i$ are linearly independent, as are the simple
coroots $h_i$. Choose a dominant weight $\lambda$ with
nonnegative integral values on all $h_i$. For $v\in\N^I$ put
\begin{equation*}
w_i=\langle h_i,\lambda\rangle,\qquad \mu=\lambda-\sum_i v_i\alpha_i,\qquad N=|v|=\sum_i v_i\,.
\end{equation*}
We work over~$\C$ at zero mass and use the rational Chevalley form on cohomology. The framed Coulomb branch~$X_v^w$ has gauge group~$\prod_i GL(V_i)$ and matter space the direct sum of the arrow spaces and the spaces~$\operatorname{Hom}(W_i,V_i)$, where~$\dim V_i=v_i$ and~$\dim W_i=w_i$. Choose the cocharacter~$\chi$ for which a positive monopole of charge~$m$ scales by~$t^{|m|}$. Its attractor and repeller are
\begin{equation*}
A_v^w=\{x\in X_v^w:\lim_{t\to0}\chi(t)x\text{ exists}\},\qquad R_v^w=\{x\in X_v^w:\lim_{t\to\infty}\chi(t)x\text{ exists}\}\,.
\end{equation*}
We give the fixed locus, the attractor, the repeller and all fibres their reduced structures.

In the unframed local projective space let $Z_v^+$ be the chart
where the empty coordinate is nonzero and $X_v^0$ the ordinary
chart where both extreme coordinates are nonzero. These are
$Z_\alpha$ and $X_\alpha$ of \chapref{B} with $\alpha=v$.
Their fibres over $v[0]$ are $F_v^+$ and $F_v$, respectively.
Let $p_+\colon X_v^w\to Z_v^+$ be the positive projection.
We construct it by monopoles in Section~\ref{R:section:2} for
loopless quivers and by descent in Section~\ref{R:section:7}
in general. Put
\begin{equation*}
\Hh_v=H_c^{2N}(F_v^+,\Q),\qquad \Hh=\bigoplus_v\Hh_v,\qquad u_i\in\Hh_{\eps_i}\,,
\end{equation*}
where~$\eps_i$ is the $i$th coordinate vector and~$u_i$ is dual to the one-particle component. The interpolation product of Section~\ref{B:section:8} takes the attracting factor first and the repelling factor second. Applying the Chevalley involution and passing to the opposite product in Theorem~\ref{B:statement:B} gives
\begin{equation}\label{R:eq:reverse}
\theta\colon\Uu\xrightarrow{\ \sim\ }\Hh^{\op},\qquad
\theta(f_{i_1}\cdots f_{i_s})=u_{i_s}\cdots u_{i_1}\,.
\end{equation}
Word reversal preserves the Serre relations and gives the left-module convention below.

\begin{theorem}[The Borcherds highest-weight quotient]\label{R:statement:1.1}\label{R:th:main}
For every such $Q$, the map~$p_+$ restricts to a closed embedding~$j_v\colon A_v^w\hookrightarrow F_v^+$. The graded map
\[
 r_\lambda\colon\Uu\xrightarrow{\theta}\Hh
       \xrightarrow{\oplus_v j_v^*}\bigoplus_v H_c^{2|v|}(A_v^w,\Q)
\]
is surjective, with kernel
\begin{equation}\label{R:eq:kernel}
 \ker r_\lambda
 =\sum_{i\in I_{\rm re}}\Uu f_i^{\,w_i+1}
     +\sum_{\substack{j\in I_{\rm im}\\ w_j=0}}\Uu f_j .
\end{equation}
Thus the target identifies with~$V(\lambda)$, the map sends~$x$ to~$xv_\lambda$ for a highest-weight vector~$v_\lambda$, and the summand at~$v$ is the weight space~$V(\lambda)_\mu$. The reduced fixed locus is a point if~$V(\lambda)_\mu\ne0$ and is empty otherwise. Every nonempty intersection of the attractor or repeller with a symplectic leaf is Lagrangian in that leaf. The compactly supported hyperbolic restriction of the perversely normalized intersection complex of~$X_v^w$ is concentrated in degree zero, where it is isomorphic to~$H_c^{2N}(A_v^w,\Q)$.
\end{theorem}

\paragraph{Proof strategy.}
Sections~\ref{R:section:2}--\ref{R:section:6} prove the loopless case,
giving the weight-space statement of
\cite[Conjecture~3.25 and Remark~3.26(1)]{BFNQ}.
On a component of maximal dimension we detect the attractor using
only the simple negative currents. Their pole orders measure left
divisibility by powers of the $u_i$. Word reversal puts the powers
on the right in \eqref{R:eq:kernel}. In Section~\ref{R:section:7}
we apply this calculation to a labelled quiver and take the finite
quotient. This last step gives the imaginary summands in the kernel.

Two unframed results apply throughout, including to the quiver
$\widetilde Q$ obtained by adjoining a vertex of dimension one
with $w_i$ arrows from it to $i$. Theorem~\ref{L:main:ambient}
gives finitely many leaves, and Proposition~\ref{L:pi:fiber-isotropy}
gives isotropy on each leaf. The dimension bound of
Corollary~\ref{L:pi:fiber-bound} is attained by the calculation
in Section~\ref{B:sec:model}.

\section{Two projections and the common scalar}\label{R:section:2}
For the proof through Section~\ref{R:section:6} let $Q$ be loopless.
The simple root calculation then applies at every vertex.

Write~$Q_i(z)=\prod_{a=1}^{v_i}(z-x_{ia})$ for the support polynomials. A dressed fundamental monopole~$M_m^\pm(b)$ sums over selections of~$m_i$ roots at each vertex, with a polynomial~$b$ symmetric separately in selected and unselected roots. The support coefficients and these monopoles generate the coordinate ring, by~\cite[Proposition 3.1 and Remark 3.3]{Weekes} and~\cite[\S3.2.3]{MW}. In the torus coordinates of~\cite[(2.19)--(2.20)]{MW}, the framed formulas, up to constant signs, are
\begin{equation}\label{R:eq:FMO}
 M_m^{+,w}(b)=M_m^{+,0}(b),\qquad
 M_m^{-,w}(b)=M_m^{-,0}\left(b\prod_i\prod_{a\ {\rm selected\ at}\ i}x_{ia}^{w_i}\right).
\end{equation}
The new dressing is polynomial. Thus the identities in the common rational function field give an inclusion~$\C[X_v^w]\subseteq\C[X_v^0]$ and hence a morphism~$X_v^0\to X_v^w$.

The opposite chart $Z_v^-$ of the unframed local projective space
is obtained by setting the full coordinate equal to one. Its ring
is generated by the negative monopoles and the support coefficients. The opposite projection~$p_-\colon X_v^w\to Z_v^-$ pulls back each negative monopole to its framed counterpart. On the locus of distinct nonzero roots it multiplies each inverse phase by~$x_{ia}^{w_i}$. Each factor is a unit depending only on the corresponding root, so this change of variables is Poisson and invertible there. It identifies the relations among the framed negative generators with the unframed relations. The projection~$p_+$ leaves the phases unchanged. Since the generators are regular and the separated locus is dense, both projections are Poisson on the whole branch.

Write~$U_v^\pm$ for the full selection in each of the two charts. In the unframed ordinary ring the two are reciprocal up to sign. Inverting~$U_v^+$ in the inclusions
\begin{equation*}
 \C[Z_v^+]\ \subseteq\ \C[X_v^w]\ \subseteq\ \C[X_v^0]=\C[Z_v^+][(U_v^+)^{-1}]
\end{equation*}
makes both inclusions equalities. In particular~$p_+$ is an isomorphism over the entire ordinary chart, including coincident roots. Exchanging signs gives the corresponding assertion for~$p_-$.

\begin{lemma}\label{R:statement:2.1}\label{R:lem:charts}
The fixed locus has at most one closed point. Both~$A_v^w$ and~$R_v^w$ lie over~$v[0]$. The map~$j_v$ is a closed embedding. On the framed central fibre the attractor is exactly the fibre of~$p_-$ over the pure defect~$o_v^-$, where every nonempty negative selection vanishes.
\end{lemma}
\begin{proof}
Suppose the support of a fixed point contains a nonzero position. Factorization separates the roots at this position from the remaining roots. The framing Euler factors are units on the first block, so its branch is unframed. Its full monopole is invertible and has nonzero~$\chi$-weight, a contradiction. The factorization used here follows from~\eqref{R:eq:FMO} by splitting selections between disjoint blocks, as detailed in the proof of Lemma~\ref{R:lem:fibres}. Hence the support of any fixed point is~$v[0]$. The support coefficients are now prescribed and every nonzero-charge generator vanishes. These values determine at most one point.

The support is invariant under~$\chi$, so both~$A_v^w$ and~$R_v^w$ lie over~$v[0]$. In the affine embedding given by finitely many homogeneous generators, the limit as~$t\to0$ exists exactly when all negative-weight generators vanish. On the central fibre this is the condition~$p_-(x)=o_v^-$. All remaining coordinates come from the positive chart, so the pullback on coordinate rings from~$F_v^+$ to~$A_v^w$ is surjective.
\end{proof}

\paragraph{The extra vertex.}
Write~$\infty$ for the added vertex of~$\widetilde Q$, with~$w_i$ arrows~$\infty\to i$.
Let $\widetilde X^0_{(v,1)}$ be the ordinary chart of its local
projective space and $\widetilde F_{(v,1)}$ its central fibre.
The change of coordinates on the gauge group
\begin{equation*}
 ((g_i),s)\longmapsto ((s^{-1}g_i),s)
\end{equation*}
makes the last factor act trivially on matter. The convolution construction for a product splits by the external product, and the pure~$GL_1$ ring is~$\C[c,U^{\pm1}]$ with~$\{c,U\}=U$. Hence there is a Poisson product
\begin{equation}\label{R:eq:star}
 \widetilde X^0_{(v,1)}\simeq X_v^w\times T^*\G,\qquad
 \widetilde F_{(v,1)}\simeq \Ff_v^w\times\G\,,
\end{equation}
where~$\Ff_v^w$ is the framed central fibre. Indeed, the support coordinates in the product are~$x_{ia}-c$ and~$c$, where~$c$ is the support at~$\infty$. The central fibre of the enlarged quiver therefore imposes~$c=0$ and~$x_{ia}-c=0$ for all~$i,a$.

Since~$T^*\G$ is a single symplectic leaf, the leaves of the enlarged branch are precisely the products~$L\times T^*\G$ with~$L$ a leaf of~$X_v^w$. Each meets the central fibre in~$(\Ff_v^w\cap L)\times\{c=0\}$, where~$\{c=0\}$ is a Lagrangian curve in~$T^*\G$. The unframed results of Section~\ref{R:section:1} now give finitely many leaves on~$X_v^w$, $\dim\Ff_v^w=N$, and
\begin{equation}\label{R:eq:upper}
 \Ff_v^w\cap L\text{ is isotropic},\qquad
 \dim(\Ff_v^w\cap L)\le \tfrac12\dim L
\end{equation}
for each leaf~$L$.

\section{Purity on individual leaves}\label{R:section:3}

On the closure of a leaf of dimension~$2d$, the attractor and the repeller both have dimension at most~$d$ by~\eqref{R:eq:upper}. The closure of the graph of the action relates the two bounds. Its fibre at zero, when nonempty, has pure dimension~$2d$, forcing every component on either side to attain its bound.

\begin{lemma}\label{R:statement:3.1}\label{R:lem:graph}
Let~$Y$ be an irreducible affine variety of dimension~$2d$ with a~$\G$-action. Let~$A$ and~$R$ be the sets of points in~$Y$ whose limits exist as~$t\to0$ and~$t\to\infty$, respectively. Suppose both have dimension at most~$d$. If~$A$ is nonempty, both sets are pure of dimension~$d$.
\end{lemma}
\begin{proof}
Let~$\Gamma$ be the reduced closure of~$\{(t,x,t\cdot x):t\ne0\}$ in~$\A^1\times Y\times Y$. It is irreducible of dimension~$2d+1$. The fibre at zero is nonempty since it contains~$(0,x,\lim_{t\to0}t\cdot x)$ for every~$x\in A$. Every component of this fibre has dimension~$2d$ by the principal ideal theorem.

For a homogeneous coordinate of weight~$a$ with~$f(t\cdot x)=t^af(x)$, the graph satisfies~$f(y)=t^af(x)$ if~$a>0$ and~$f(x)=t^{-a}f(y)$ if~$a<0$. These equations persist on the closure. At zero they imply~$\Gamma_0\subseteq A\times R$. Each component of~$\Gamma_0$ is contained in some product~$B\times D$ of components of~$A$ and~$R$. The dimension bounds force equality and~$\dim B=\dim D=d$. The first projection covers~$A$ by the limit curves already used. The second covers~$R$ by~$(t,t^{-1}\cdot y,y)$. This proves the claim.
\end{proof}

Each leaf is invariant since the torus is connected and the leaf set is finite. Take~$Y=\overline L$. Every limit of a point of~$Y$ remains in~$Y$, even if it leaves~$L$. Thus the two sets in Lemma~\ref{R:lem:graph} are~$A_v^w\cap Y$ and~$R_v^w\cap Y$. Both satisfy the required bounds by~\eqref{R:eq:upper} and the finite leaf decomposition of~$Y$. If either set is nonempty, its limit points are fixed and belong to both. Restricting the purity conclusion to the open subset~$L$ of~$Y$ and using isotropy gives the Lagrangian assertion. Taking~$Y=X_v^w$ shows that~$A_v^w$ itself is pure of dimension~$N$ whenever nonempty. In particular
\begin{equation}\label{R:eq:nonempty}
 A_v^w\ne\varnothing\quad\Longleftrightarrow\quad
 H_c^{2N}(A_v^w,\Q)\ne0\,.
\end{equation}

\paragraph{Hyperbolic restriction.}
Let~$P=\IC_{X_v^w}$ with the perverse normalization, so that its restriction to the smooth locus is~$\Q[2N]$. This shifts the normalization of \chapref{B} by~$2N$. Local Hamiltonian flows make the cohomology sheaves of~$P$ locally constant along each symplectic leaf. On a non-open leaf~$L$ of dimension~$2d$, strict support gives~$\mathcal H^a(P)|_L=0$ for~$a\ge-2d$. By~\eqref{R:eq:upper}, compactly supported cohomology on~$A_v^w\cap L$ adds at most~$2d$ to the degree. Thus every such leaf contributes to~$R\Gamma_c(A_v^w,P|_{A_v^w})$ only in degrees~$<0$. The smooth open leaf contributes in degrees~$\le0$. The same bounds hold for the repeller. Braden's theorem~\cite[Theorem 1]{Br} and Verdier self-duality of~$P$ identify the two complexes as duals, so both are concentrated in degree zero.

Let~$A^\circ$ be the intersection of~$A_v^w$ with the open leaf. To identify degree zero, consider the connecting map in the localization sequence from compactly supported cohomology in degree~$-1$ on~$A_v^w\setminus A^\circ$ with coefficients in~$P$ to~$H_c^{2N}(A^\circ,\Q)$. The source has weights at most~$2N-1$ by purity of~$P$ of weight~$2N$ and the weight bounds for star restriction and compact supports in mixed Hodge modules~\cite{Schnell}. The target is pure of weight~$2N$ by its component description, so the map vanishes. The complement has dimension~$<N$, hence extension by zero for the constant sheaf also gives an isomorphism in degree~$2N$. We obtain
\begin{equation}\label{R:eq:Phi}
 H^0\Phi_{\chi,!}(P)=H^0 R\Gamma_c(A_v^w,P|_{A_v^w})\simeq H_c^{2N}(A_v^w,\Q)\,.
\end{equation}
Here~$\Phi_{\chi,!}$ uses star restriction and compact supports. Shriek restriction and ordinary pushforward on the same attractor give the dual space. We identify the two spaces using the basis of top-dimensional components and omit Tate twists in the representation statements.

\section{When simple currents suffice}\label{R:section:4}

By Lemma~\ref{R:lem:charts}, membership in the attractor requires the vanishing of every negative monopole. On a whole component of dimension~$N$ we can test this condition using only simple charges. The type~$A_2$ example in Section~\ref{R:section:6} shows why the same test fails at an individual point.

For an active vertex~$i$ put~$n=v_i>0$. Let~$E_i(z)$ and~$F_i(z)$ be the unframed positive and negative elementary numerators of Section~\ref{B:section:6}, both of degree~$<n$. Their coefficients span the corresponding simple-charge monopoles over the support ring. Indeed, dividing by~$Q_i(z)$ and expanding at infinity gives the power dressings by partial fractions. The change of basis for the first~$n$ coefficients is triangular with diagonal~$1$ up to sign, and higher dressings reduce modulo~$Q_i$. Write~$F_i^w$ for the negative numerator on~$X_v^w$.

The key dimension estimate bounds a fibre of~$p_-$ by the size of the defect in the negative chart.

\begin{lemma}\label{R:statement:4.1}\label{R:lem:fibres}
Write~$F_v^-$ for the central fibre of~$Z_v^-$. Let~$g_{\eta[0]}$ add empty particles at zero in this chart. For~$\gamma+\eta=v$ and~$z\in F_\gamma$ viewed in the negative chart, one has
\begin{equation}\label{R:eq:bound}
 \dim p_-^{-1}\big(g_{\eta[0]}z\big)\le|\eta|\,.
\end{equation}
\end{lemma}
\begin{proof}
If~$\gamma=0$, the fibre lies in~$\Ff_v^w$, of dimension~$N=|\eta|$. Otherwise put~$y=g_{\eta[0]}z$. We move the residual support away from the defect while preserving the local dimension of the fibre. Since growth at a fixed divisor is a closed Poisson embedding, the full selection~$U_\gamma^-$ lifts to a regular function~$H$ on~$Z_v^-$. It is nonzero at~$y$. By the translation identity of Section~\ref{B:section:2} on the opposite chart, the vector field~$\{\cdot,H\}/H$ on the growth image translates all residual roots simultaneously, up to the sign of the time parameter. Writing~$\tau_t$ for translation, choose this sign so that the trajectory is
\begin{equation*}
 y(t)=g_{\eta[0]}(\tau_t z)\,.
\end{equation*}
The defect stays at zero. Since~$p_-$ is Poisson, it intertwines the vector field defined by~$p_-^*H$ with the one defined by~$H$. For each~$x$ over~$y$, the local analytic flows identify the fibre germ at~$x$ with a fibre germ over~$y(t)$ for sufficiently small~$t$. Such flows exist even on the singular locus. Locally, lifting the values of a derivation on the coordinate generators extends it to a holomorphic vector field in the ambient affine space. This field preserves the defining ideal, so its local flow and inverse preserve the variety.

For~$t\ne0$, split the support into~$\gamma[t]$ and~$\eta[0]$. The framing is confined to zero. Under disjoint factorization the projection on the first factor is the unframed open immersion~$X_\gamma^0\hookrightarrow Z_\gamma^-$. The second projection is~$X_\eta^w\to Z_\eta^-$. The first component of~$y(t)$ lies in the ordinary open, and the second is the pure defect. Therefore the first factor of the fibre contributes at most one point and the second is contained in~$\Ff_\eta^w$, of dimension~$|\eta|$.

To verify compatibility with factorization, mark the two disjoint subdivisors on the base and split each selection between them. In the monopole formulas~\cite[(2.19)--(2.20)]{MW}, differences between roots in distinct blocks are units. So are the extra factors in~\eqref{R:eq:FMO} on the nonzero block. We can absorb these units and their inverses into the dressings. Indeed, the block polynomials are coprime, so the Chinese remainder idempotents select the block of each root. Symmetrizing products of these idempotents isolates a prescribed split. Inverting the resultants between blocks suffices to invert all differences across blocks.

The resulting expressions put the joint generators in the product algebra. Selecting roots in just one block recovers its separate generators. Applying the same argument to negative generators gives the product description of~$p_-$, even for repeated roots within a block. The growth correction on the nonzero block rescales phases by units. Thus the dimension bound for the translated fibre applies to every original germ, proving~\eqref{R:eq:bound}.
\end{proof}

\begin{proposition}\label{R:statement:4.2}\label{R:prop:detect}
Let~$B$ be an irreducible subvariety of~$\Ff_v^w$ of dimension~$N$. Then
\begin{equation*}
 B\subseteq A_v^w\quad\Longleftrightarrow\quad
 F_i^w(z)|_B\equiv0\quad\text{for every active } i\,.
\end{equation*}
\end{proposition}
\begin{proof}
The forward implication follows from Lemma~\ref{R:lem:charts}. Conversely, suppose all~$F_i^w$ vanish identically on~$B$. The exact defect decomposition~\eqref{B:hopf:eq1} on the opposite chart gives
\begin{equation*}
 F_v^-=\coprod_{\gamma+\eta=v}g_{\eta[0]}F_\gamma\,.
\end{equation*}
Choose the piece containing the image under~$p_-$ of a dense open subset of~$B$. If~$\gamma\ne0$, Lemma~\ref{R:lem:fibres} gives image dimension at least~$N-|\eta|=|\gamma|$. Since growth is a closed embedding on the whole chart and~$\dim F_\gamma=|\gamma|$, removing the defect gives a dense subset of an irreducible component of~$F_\gamma$ of that dimension.

Each function of charge~$-\eps_i$ on the residual chart lifts through growth to a function of the same charge, by torus equivariance and surjectivity on coordinate rings. In the negative algebra such a lift is a linear combination of simple dressings over the support ring, since two nonzero nonpositive charges cannot sum to~$-\eps_i$. Its pullback by~$p_-$ therefore vanishes on~$B$. Hence all residual simple negative numerators vanish on the component just obtained.

This contradicts~Lemma~\ref{B:statement:9.1} and Theorem~\ref{B:statement:B} with the two charts exchanged. In fact the degree~$\gamma$ space is spanned by products ending in a simple generator, and each such image is supported on component vectors with the corresponding simple numerator generically nonzero. Charge reversal takes this statement to the negative chart. Hence~$\gamma=0$, and the whole of~$B$ maps to~$o_v^-$ by closedness. Lemma~\ref{R:lem:charts} finishes the proof.
\end{proof}

\section{The powers of a simple generator}\label{R:section:5}

We now express the order of a simple negative current in terms of the interpolation product. For~$B\in\Irr_N F_v$, let~$a_B$ be the vector dual to its fundamental cycle. These vectors form a basis of~$\Hh_v$, since the boundary of~$F_v$ in~$F_v^+$ has dimension~$<N$. For a fixed~$i$ with~$v_i>0$, put
\begin{equation*}
 s_i^-(B)=n-\ord_0(F_i|_B),\qquad n=v_i\,,
\end{equation*}
where we evaluate the order at a general point of~$B$ and assign order~$n$ to the zero polynomial. Set~$s_i^-(B)=0$ if~$v_i=0$. Since~$Q_i=z^n$ on the central fibre, $s_i^-(B)$ is the generic pole order of~$F_i/Q_i$ at zero.

\begin{lemma}\label{R:statement:5.1}\label{R:lem:powers}
In the multiplication order of Section~\ref{B:section:8}, for~$1\le m\le n$,
\begin{equation}\label{R:eq:powers}
 u_i^m\Hh_{v-m\eps_i}
   =\bigoplus_{\substack{B\in\Irr_N F_v\\s_i^-(B)\ge m}}\Q a_B\,.
\end{equation}
\end{lemma}
\begin{proof}
In the interpolation of Section~\ref{B:section:8}, consider the summand~$F_{m\eps_i}^+\times F_{v-m\eps_i}^-$ of the special fibre. The first evaluation adds full particles of total degree~$v-m\eps_i$ to the first factor. On its ordinary open the negative numerator in the target is, up to a nonzero constant,
\begin{equation*}
 z^{n-m} F_i^{(m)}(z)\,,
\end{equation*}
where~$F_i^{(m)}$ is the negative numerator for the pure block of size~$m$. To see this, exchange full and empty and invert the phases in the opposite orientation. Growth by an empty root of the same colour multiplies the simple numerator by~$z-c$ at position~$c$, while the phase correction cancels the factors of the other empty colours. Equivalently, in the partial fraction expression for the current the residues on old roots are preserved and those on new roots vanish. This identity on separated supports extends by the relative growth formula. On the ordinary pure block~$F_i^{(m)}$ is a unit modulo~$z^m$.

Let~$V$ be the open subset of the negative chart where the coefficient of~$z^{n-m}$ in~$F_i$ is nonzero. By the preceding formula, the inverse image of~$V$ under the first evaluation contains the product of the two ordinary opens in this summand. Its complement in the summand has dimension~$<N$, so every top class comes from the inverse image by extension by zero. The summand itself is open and closed in the special fibre. As in Lemma~\ref{B:statement:9.1}, cospecialization commutes with extension by zero. The resulting class is therefore a linear combination of the vectors for components of the general fibre meeting~$V$. On each such component the generic order of~$F_i$ is at most~$n-m$, so~$s_i^-\ge m$. Since~$\Hh_{m\eps_i}$ is spanned by~$u_i^m$, this proves the inclusion from left to right.

For equality, fix the other ranks and write~$k(r)$ for the number of top components at rank~$r$ at~$i$. Let~$a(r)$ count those with zero negative numerator, and set~$a(0)=k(0)$. The first shear partition in~Section~\ref{B:section:6}, with signs exchanged, gives
\begin{equation*}
 \#\{B:\ord_0(F_i|_B)=r\}=a(r),\qquad
 k(n)=\sum_{r=0}^n a(r)\,.
\end{equation*}
Indeed, for~$r<n$ write~$F_i=z^rH$ with~$H(0)\ne0$. The shear replaces~$z^n$ by~$z^r(z^{n-r}+H)$. The nonzero block is determined by its support and the prescribed unit numerator. The residual block has zero numerator and rank~$r$. The parameters~$H$ contribute~$\G\times\A^{n-r-1}$. Summing over~$0\le r\le n-m$ gives~$k(n-m)$ components with~$s_i^-\ge m$. The left side of~\eqref{R:eq:powers} has this dimension as well, since the PBW filtration makes multiplication by~$u_i^m$ injective.
\end{proof}

\section{The quotient for a loopless quiver}\label{R:section:6}

\begin{proof}[Proof of Theorem~\ref{R:th:main} for loopless quivers]
For the closed embedding~$j_v$ of Lemma~\ref{R:lem:charts}, pullback on~$H_c^{2N}$ is dual to proper pushforward on top Borel--Moore homology. Since both spaces have dimension at most~$N$, each component of dimension~$N$ in the source maps onto a component of the same dimension in the target. Thus~$j_v^*$ is onto and retains precisely the vectors for components contained in the image. Each such component meets~$F_v$, since the boundary has smaller dimension.

On~$F_v$ we may use the inverse of~$p_+$ and test the attractor in the framed central fibre. Formula~\eqref{R:eq:FMO} with one selected root gives
\begin{equation}\label{R:eq:current}
 F_i^w(z)=\rem_{z^n}\big(z^{w_i}F_i(z)\big)\,.
\end{equation}
Indeed, on distinct roots the framing multiplies the numerator value at~$x_{ia}$ by~$x_{ia}^{w_i}$. Reduction modulo the monic polynomial~$Q_i$ gives a polynomial identity on the ordinary open, which specializes to~\eqref{R:eq:current} at~$Q_i=z^n$. The remainder vanishes identically on~$B$ exactly when~$\ord_0(F_i|_B)+w_i\ge n$. By Proposition~\ref{R:prop:detect}, the class~$a_B$ survives precisely when~$s_i^-(B)\le w_i$ for every~$i$. It suffices to make this test on the ordinary open because the image of~$j_v$ is closed.

The kernel is therefore spanned by those~$a_B$ for which at least one inequality fails. Lemma~\ref{R:lem:powers} expresses each failure in the same component basis, giving
\begin{equation*}
 \ker j_v^*=\sum_i u_i^{w_i+1}\Hh_{v-(w_i+1)\eps_i}\,.
\end{equation*}
Here a summand with a negative rank is zero. Reversing words by~\eqref{R:eq:reverse} puts the powers of~$f_i$ on the right, proving~\eqref{R:eq:kernel} when $I_{\rm im}$ is empty. The defining presentation of an integrable highest-weight module~\cite[Chapters 9--10]{Kac} identifies the quotient with~$V(\lambda)$.

Explicitly, the negative generator~$f_i$ sends~$j_v^*a$ to~$j_{v+\eps_i}^*(a u_i)$. The kernel formula makes this well defined. The unit gives the highest-weight vector and the Cartan subalgebra acts by~$\mu$ in degree~$v$. The raising operators are determined by the conditions that they annihilate the unit and satisfy~$[e_i,f_j]=\delta_{ij}h_i$. The presentation guarantees their existence and the Serre relations.

Finally, a fixed point belongs to the attractor and the limit of an attracting point is fixed. Equation~\eqref{R:eq:nonempty} and the quotient just proved give the fixed-point criterion. Section~\ref{R:section:3} proves the leaf and hyperbolic assertions.
\end{proof}

\paragraph{A check in type~$A_1$.}
There is one component in every unframed degree~$n$. For~$n>0$ its negative numerator is a unit modulo~$z^n$, so~$s^-=n$. The degree~$n$ class survives precisely for~$0\le n\le w$. In degree one the framed equation is~$xy=z^w$, with~$x$ of positive weight and~$y$ of negative weight. For~$w>0$ the attractor is~$y=z=0$. For~$w=0$ the ordinary chart has~$xy=1$, so no point admits a limit as~$t\to0$, although the positive chart still has a nonempty central fibre.

\paragraph{The order of multiplication in type~$A_2$.}
Take the arrow~$1\to2$ and~$v=(1,1)$. Put~$d=x_2-x_1$. In the coordinates of~\cite[(2.19)--(2.20)]{MW} write~$E_1=d\tau_1$, $E_2=\tau_2$ and~$U=\tau_1\tau_2$. Then~$E_1E_2=dU$. At zero support the ordinary fibre is
\begin{equation*}
 F_{(1,1)}=\G\times\{E_1E_2=0\},\qquad
 F_1=\pm E_2/U,\qquad F_2=\pm E_1/U\,.
\end{equation*}
For~$w=(1,0)$, the first framed negative numerator vanishes automatically, and the second vanishes precisely when~$E_1=0$. The full negative selection vanishes because of its factor~$x_1$. The surviving component has~$E_2$ generically nonzero. Its vector spans~$\Q u_1u_2$ by Lemma~\ref{B:statement:9.1}. By~\eqref{R:eq:reverse}, the class of~$u_1u_2$ in the quotient corresponds to the nonzero vector~$f_2f_1v_\lambda$.

With~$w=(0,0)$ both simple negative numerators vanish at~$E_1=E_2=0$, yet the negative full selection is~$\pm U^{-1}$. The attractor is empty. This shows why Proposition~\ref{R:prop:detect} must be applied to entire components of the specified dimension.

\section{Descent at imaginary vertices}\label{R:section:7}
We return to a finite quiver $Q$ with loops. Fix the degree $v$.
At each imaginary vertex $j$ replace its particles by a set $P_j$
of $v_j$ distinct vertices, each of dimension one. An inactive
vertex may be omitted. Keep the real vertices and their dimensions.
Write $\rho$ for the map from the new vertices to the old ones.
Give each copy $p$ the framing $\widehat w_p=w_{\rho(p)}$.
Use the edges of Section~\ref{B:section:12}, in particular
$\ell_j-1$ arrows in each direction between two copies of $j$.
The resulting loopless quiver $\widehat Q$ has dimension vector
$\widehat v$ of total size $N$. Put $W=\prod_{j\in I_{\rm im}}
\mathfrak S(P_j)$. All the constructions below take place in this
fixed degree.

\begin{lemma}[The framed finite quotient]\label{R:statement:7.1}\label{R:lem:frquot}
The positive projections induce the commutative diagram
\[
\begin{array}{ccc}
  A_{\widehat v}^{\widehat w}&
       \xrightarrow{\ \widehat j\ }&F_{\widehat v}^{+}\\
  \big\downarrow{\scriptstyle \pi_A} &&\big\downarrow{\scriptstyle \pi_F}\\
  A_v^w&\xrightarrow{\ j_v\ }&F_v^+ .
\end{array}
\]
Here the vertical arrows are finite, and $j_v$ is a closed embedding.
The same quotient describes the repeller and the reduced fixed locus.
\end{lemma}
\begin{proof}
Adjoin the framing vertex $\infty$ to each quiver. This operation
commutes with labelling, since the new vertex has no loops and
each copy of $j$ has the same $w_j$ arrows from $\infty$.
Lemma~\ref{B:mix:inv} applied to the enlarged quivers gives the
finite quotient on their ordinary charts. Its two-particle
proof also applies if every original vertex is imaginary.

The product decomposition \eqref{R:eq:star} uses only the action
of the common scalar. It still holds because an adjoint is
unchanged by that scalar. In both products $c$ is the support
at $\infty$ and $U$ is the monopole of the simultaneous unit
shift at all vertices. The quotient preserves $c$ and $U$.
On separated supports this follows from the full selection,
whose simultaneous shift has zero Euler loss. The equality extends
by density. Permutation of the labels commutes with the change
$((g_i),s)\mapsto((s^{-1}g_i),s)$ defining the product. In
particular $W$ acts only on the framed factor.
Taking the section $c=0$, $U=1$ as a section of varieties gives
\[
              X_{\widehat v}^{\widehat w}/W\simeq X_v^w .
\]
Indeed, averaging commutes with this specialization, since the two
equations are invariant. The charge grading on the enlarged quiver
is $\sum_{p,a}m_{pa}-N m_\infty$, where the sum omits $\infty$.
It is zero on the simultaneous shift and restricts to the prescribed
grading on the framed factor. The quotient is therefore equivariant.

A lift of a fixed point is fixed because the torus is connected
and the fibre is finite. A lift of an attracting point is
attracting. Its orbit on the punctured line lies above an orbit
extending to zero, and the valuative criterion for the finite map
extends the lifted orbit across zero. The converse follows by
equivariance. The same argument with the inverse action treats the
repeller. Taking reductions gives the three asserted quotients.

By Lemma~\ref{B:mix:inv} for the original pair of quivers the
positive charts and their reduced central fibres also form finite
quotients. The labelled positive projection is $W$-equivariant, since
copies of the same colour have identical framings and the chosen
arrows between copies are permuted in pairs.
It descends to $p_+$ on $X_v^w$. On separated nonzero supports
this is the positive projection in the polarization of
\eqref{R:eq:FMO}. Indeed a positive selection has zero charge
at $\infty$ and carries no framing factor in that polarization.
The comparison with the positive chart is the one on the common
separated phases, so the diagram commutes by restriction.
The top horizontal map is a closed embedding by
Lemma~\ref{R:lem:charts}. Exactness of invariants applied to its
surjection of affine coordinate rings proves the same for $j_v$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{R:th:main}]
For each vertical arrow, invariant sections of the finite direct
image of the rational constant sheaf form the constant sheaf,
since every geometric fibre is a single orbit. Pullback thus
identifies $j_v^*$ with the map on invariants of $\widehat j^*$
in degree $2N$. The latter is surjective by the loopless result.
Averaging over $W$ gives
\[
        \pi_F^*(\ker j_v^*)=(\ker\widehat j^*)^W .
\]

Use the multiplication order in $\Hh$ before reversing words.
By Section~\ref{R:section:6} the labelled kernel is spanned by
words starting with $\widehat u_p^{\,\widehat w_p+1}$
for some vertex $p$. For an unsplit real vertex $i$ this is the
prefix $u_i^{w_i+1}$. For $p\in P_j$ the entire word contains $p$
exactly once. Such a prefix is possible precisely when $w_j=0$,
and it is then the single letter $\widehat u_p$.

For a word $a$ of content $v$, choose any bijective labelling
$\widehat a$ of its imaginary letters. In each subdegree we permute
only the labels present in that subdegree. Iterating
Lemma~\ref{B:mix:sum} gives
\[
                    \pi_F^*a=\sum_{\sigma\in W}\sigma\widehat a .
\]
This sum includes repetitions. Forgetting the labels of a spanning
word of the labelled kernel gives one of the two prefixes just
described. Conversely every labelling of a word with such a prefix
lies in the labelled kernel. The group sums of spanning words span
the invariant kernel. This proves
\[
 \ker j_v^*=
 \sum_{i\in I_{\rm re}}u_i^{\,w_i+1}\Hh_{v-(w_i+1)\eps_i}
     +\sum_{\substack{j\in I_{\rm im}\\w_j=0}}
             u_j\Hh_{v-\eps_j},
\]
with negative degrees read as zero. This argument uses labellings
of words in a fixed degree. It requires no homomorphism forgetting
labels on the entire enveloping algebra. Reversing the words
and summing over $v$ proves \eqref{R:eq:kernel}.

In the Verma module of highest weight $\lambda$ the vectors
$f_i^{w_i+1}v_\lambda$ for $i\in I_{\rm re}$ are singular by the
$\mathfrak{sl}_2$ relations. For $j\in I_{\rm im}$ with $w_j=0$,
the vector $f_jv_\lambda$ is singular since $[e_k,f_j]=\delta_{kj}h_j$.
PBW therefore identifies the quotient by the submodules they
generate with the vector space quotient in \eqref{R:eq:kernel}.
The lowest-weight presentation of
\cite[Proposition~4.1 and Corollary~4.5]{Bor} with $r=-\lambda$,
transported by the Chevalley involution, identifies this quotient
with the irreducible module $V(\lambda)$.

Finally the extra-vertex product \eqref{R:eq:star} and
Proposition~\ref{L:pi:fiber-isotropy} give \eqref{R:eq:upper}
directly for the original quiver with loops. By the finite
quotient the fixed locus has at most one point and the two limit
sets lie over zero. The graph and weight arguments of
Section~\ref{R:section:3} now apply on $X_v^w$ itself. They give
purity, the leafwise Lagrangian statement, the fixed-point criterion
and the hyperbolic restriction assertion. This completes the proof.
\end{proof}

\paragraph{One imaginary vertex.}
For a single vertex with at least one loop the negative half has
one generator $f$. If $w=0$ only degree zero survives. If $w>0$
every $f^n v_\lambda$ survives. In particular, for $w=1$ the
degree-two space has dimension one. The two labels each occur
once, so neither can supply a square in the labelled kernel.
This explains geometrically why the real-vertex power relation
cannot be imposed at a vertex with loops.
\clearpage\endgroup
\begingroup
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\overline{\mathbb Q}_\ell}
\newcommand{\G}{\mathbb G_m}
\newcommand{\ee}{\mathbf e}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Fr}{\operatorname{Fr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\rem}{\operatorname{rem}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\BB}{\mathcal B}
\newcommand{\LL}{\mathcal L}
\newcommand{\wt}{\widetilde}
\renewcommand{\partband}{\paperpart{Three}{The open leaf and the Gindikin--Karpelevich formula}}
\startchapter{D}{A Gindikin--Karpelevich formula for~Borcherds~Lie~algebras}{The open leaf by extension by zero}
\section{The normalized open-leaf series}\label{D:section:1}

We count the points of the open symplectic leaf above $\alpha[0]$
in the ordinary chart of the local projective space and its
levelled extensions. The result is a Gindikin--Karpelevich
formula for Borcherds Lie algebras. A real vertex supplies a
reflection equation. An imaginary vertex contributes to the initial
values, where a single loop and several loops lead to different
series. We use flag varieties only in the comparison with based maps.

The total trace in Theorem~\ref{B:thm:pbw} includes every leaf.
To isolate the open leaf here we extend its constant sheaf by zero.
In \chapref{E} we will isolate the same contribution for symmetric
quivers by evaluating the traces on all the other leaves.

The key step is Proposition~\ref{D:prop:inv}. Ordinary cohomology on
the whole chart, with coefficients in this extension by zero,
realizes the inverse of the normalized open-leaf series. On the fundamental cone, contraction leaves a test
for full Poisson rank. It involves the index of an integral lattice
even when each occupied vertex occurs just once. The last two examples
of Section~\ref{D:sec:examples} show how this index changes the answer.
Away from the cone, the real simple reflections determine the series
by induction on height. Section~\ref{D:sec:mac} reconstructs the Weyl
sum from the same strings and specifies the obstruction at unequal
levels. Section~\ref{D:sec:gk} applies the result to based maps.

Let $C=(c_{ij})$ be a symmetrizable integral matrix with
$c_{ii}=2-2\ell_i$, $\ell_i\ge0$, and nonpositive off-diagonal
entries. All diagrams are finite. If $d_i c_{ij}=d_j c_{ji}$ with
positive integral $d_i$, one may take $r_i=\lcm_j(d_j)/d_i$.
Fix positive integral matching levels $r_i$ with
$r_i c_{ji}=r_j c_{ij}$. Put $A=C^{\mathsf T}$. Write
$Z_C^\alpha$ for the standard matching model of
Definition~\ref{B:def:Z}. At level one this is
$\mathbb P_{\mathrm{loc}}(V^\alpha)$. At higher levels each
particle of colour $i$ contributes the Veronese curve
$\nu_{r_i}(\mathbb P^1)$ to the Segre product over distinct supports.
We take the schematic closure of this family over all supports.
In the chart where the empty coordinate is one, write
\[
 Z_\alpha=Z_C^{\alpha,+},\qquad X_\alpha=D(U_\alpha)
       =Z_C^{\alpha,\circ},\qquad
 O_\alpha=\{x\in X_\alpha:\rk\pi_{\mathrm{Pois}}(x)=2|\alpha|\}.
\]
Here $\alpha\in\mathbb N^I$ records physical multiplicities,
$N=|\alpha|=\sum_i\alpha_i$, and $U_\alpha$ is the full selection.
Proposition~\ref{B:prop:comparison} identifies these charts with
the unframed charts of \cite{NW} with the adjoint factors of
Appendix~\ref{B:section:C} and the common scalar retained.
We form $O_\alpha$ in characteristic zero and spread it out.
By the \hyperref[ranktest]{full-rank criterion} in Section~\ref{L:pi:setup}
applied to the dense symplectic chart, this is the open symplectic leaf.
The support space is $H_\alpha=\prod_i\Sym^{\alpha_i}\A^1$.
Write $F_\alpha^+$ and $F_\alpha$ for the respective fibres of
$Z_\alpha$ and $X_\alpha$ over $\alpha[0]$. Put $t=q^{-1}$, $u=1-t$ and
\[
 I_\alpha=q^{-N}\#(F_\alpha\cap O_\alpha)(\F_q),\qquad
 I=\sum_\alpha I_\alpha x^\alpha,\qquad
 J=I^{-1}=\sum_\alpha j_\alpha x^\alpha,\qquad I_0=j_0=1.
\]

The real vertices are those with $\ell_i=0$. Define the fundamental
cone $\mathcal K=\{\alpha\ge0:A\alpha\le0\}$. The imaginary rows
are automatically nonpositive. For an active support use the
underlying simple graph, retaining the values
$g_{ij}=\gcd(|c_{ij}|,|c_{ji}|)$ separately. On an oriented edge put
\[
 d_{ij}=\gcd(r_i,r_j),\qquad f_{ij}=r_i/d_{ij},\qquad
 (\partial_r k)_{ij}=f_{ij}k_j-f_{ji}k_i .
\]
Reversing an edge negates this row. Common scaling of the levels on a
component has no effect.

\begin{definition}\label{D:statement:1.1}\label{D:def:tree}
A connected active graph with an edge is admissible if it is a tree,
every edge satisfies $g_{ij}=1$ and $\min(f_{ij},f_{ji})=1$, and
$\partial_r:\Z^S\to\Z^{E(S)}$ is onto. Here $S$ is its vertex set.
\end{definition}

\begin{theorem}[The Borcherds open-leaf formula]\label{D:statement:1.2}\label{D:th:top}
For the standard matching model, the following rules determine
$I$ in every fixed finite range of degrees on a common split good
reduction and over all its finite extensions.
\begin{enumerate}
\item For $\alpha\in\mathcal K$, multiply the following answers for
the connected components of its support. On a connected support
with at least two vertices one has
\begin{equation}\label{D:eq:init}
 j_\alpha=
 \begin{cases}
 -u t^{N-1} & \alpha_i=1\text{ on }S
                    \text{ and the graph is admissible},\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}
For a single imaginary vertex the series of initial coefficients is
\[
 \sum_{n\ge0}j_{n\ee_i}z^n=
 \begin{cases}
 1-u z/(1-tz^2)&\ell_i=1,\\
 1-u z&\ell_i\ge2 .
 \end{cases}
\]
\item Fix a real vertex $i$ and the other multiplicities. Set
$b=\sum_{j\ne i}(-c_{ji})\alpha_j$. With $j_n$ denoting the coefficient
with $\alpha_i=n$, put
\begin{equation}\label{D:eq:reflection}
 D_n=j_n+u\sum_{a=0}^{n-1}j_a,\qquad D_n=0\ (n<0).
 \qquad D_n=D_{b-n}\quad(n\ge0).
\end{equation}
Thus whenever $2n>b$, this equation recovers $j_n$ from strictly
smaller heights. Finally
$I_\alpha=-\sum_{0<\beta\le\alpha}j_\beta I_{\alpha-\beta}$ for
$\alpha\ne0$.
\item Equivalently, if
\[
 P=\prod_{\rho\in\Phi^+_{\rm re}(A)}\frac{1-tx^\rho}{1-x^\rho},
 \qquad G=PJ ,
\]
then $I=P/G$. Here $G_0=1$, $G$ is invariant under all real simple
reflections, and the coefficients of $P^{-1}G$ on $\mathcal K$
are those of part 1. These conditions uniquely determine $G$.
\end{enumerate}
\end{theorem}

In the notation of the introduction $P=P_A$, $G=G_C$ and
$I=I_C$. The correction factor multiplying the real-root product
is $G_C^{-1}$. For instance, at a single imaginary vertex $P=1$
and part~1 gives the full reciprocal series without any reflection
step. The Kac--Moody specialization occupies
Sections~\ref{D:sec:mac} and~\ref{D:sec:gk}.

The theorem concerns the ordinary chart itself. Normalizing the
chart can change its Poisson rank along a collision. In particular
the edge condition involving $f_{ij},f_{ji}$ is essential. The
theorem makes no identification of the open leaf with the space
of honest maps for unequal levels.

\section{Geometry of the standard chart}\label{D:section:2}\label{D:sec:inputs}

We collect the three properties of the standard chart used in the
calculation. We work in characteristic zero and use the same
levels in every subdegree. For \textup{(M1)}, the bounded orbit
filtration and first-box generation are those of
\cite[Propositions~8.3 and 8.8]{Symm}. Proposition~\ref{B:prop:comparison}
extends the comparison and disjoint factorization to adjoints.
The Poisson identities on the disjoint product follow from the
separated phase coordinates by density. For \textup{(M2)} the
marked growth maps of \cite[Section~2]{SymHopf} give the reduced
decomposition \eqref{B:hopf:eq1}. Restriction to a fixed empty
particle is Poisson on the separated chart by the one-variable
phase change in Section~\ref{B:section:2}, hence everywhere by
density. For \textup{(M3)} we use the grading and current calculations
of Sections~\ref{B:section:4} and~\ref{B:section:6}, together with
the edge exponents in \cite[Lemmas~9.1 and 9.2]{Symm}.

For the symmetric loopless specialization, the positive chart
and factorization are described in Section~\ref{A:mt:positive}.
The empty growth formula \eqref{A:mt:growth} and
Lemma~\ref{A:mt:defect} give the central decomposition in
\textup{(M2)}. The two shears are those of Section~\ref{B:section:6}.
The argument requires no description of a lower leaf by an auxiliary
quiver.

\begin{enumerate}[label=\textup{(M\arabic*)},leftmargin=3em]
\item The finite-dual and weighted Rees descriptions give integral
affine charts of dimension $2N$, the separated oriented phase chart,
and Poisson factorization over disjoint clusters, allowing collisions
within a cluster. Translation of supports and the colour torus preserve
the Poisson structure. In pure phases one has
$\{w_a,\tau_b\}=\delta_{ab}\tau_b/r_{i(a)}$ with the other like
brackets zero and $U_\alpha=\prod_a\tau_a^{r_{i(a)}}$ up to a
constant. First-box generators and their polynomial dressings
generate the positive algebra over the support ring. Their
nonempty phase degrees are positive under a strictly positive
colour cocharacter. Support dilation admits the compatible gradings
of Section~\ref{D:sec:cone}. At one Jordan vertex use the usual
$\Sym^n(\A^1\times\G)$ chart.
\item Empty growth $g_D$ is a closed Poisson embedding for a fixed
added divisor $D$, with the reduced central decomposition
\[
 F_\alpha^+=\coprod_{\gamma+\eta=\alpha}g_{\eta[0]}(F_\gamma).
 \tag{M2}
\]
On disjoint supports growth is insertion of the empty section, with
at most a rescaling of each old phase by a unit depending on its own
root and $D$. This description extends across internal collisions.
For clarity, the boundary covering used here removes an empty particle
from the complement of $D(U_\alpha)$ until one reaches the ordinary
chart. The largest surviving multicharge in the first box is
$(r_i\gamma_i)_i$, giving uniqueness. The reduction discards the multiplicities of the boundary faces.
\item At every real vertex use the two globally regular elementary
Hamiltonian flows, the determinant identity, and the pure-block
comparison of Section~\ref{B:section:6}, recalled in
Section~\ref{D:sec:reflection}. We also use the first-box weight formula
and the rank-one charge formula on each edge in Sections~\ref{D:sec:cone}
and~\ref{D:sec:tree}. On the ordinary chart the common factor of
the levels of a connected active component may be removed. This
replaces the full coordinate by a primitive one, a power of which is
the former coordinate, with a common scalar rescaling of the bracket.
\end{enumerate}

All varieties in point counts may be reduced. We use $\Q$-complexes
with geometric Frobenius and alternating traces, with no perverse
shift. For a fixed bound on height there are finitely many charts,
correspondences and constructible complexes to consider. One may
work first over a common number field. We use comparison with Betti
realizations to test algebraically defined maps and then spread out
over a common open of the arithmetic base. More explicitly, one
may first take all compactly supported cohomology classes in
\eqref{D:eq:inv} over the number field. The ordinary classes on the
right over the cone are computed there by contraction. To specialize,
shrink the arithmetic base so that the finitely many cohomology sheaves
of the compactly supported direct images of the top loci are lisse.
Their stalks compute the corresponding fibre cohomology by base
change for $!$. Equality of the generic virtual representations
then gives equality of Frobenius traces, including all powers.
This procedure does not require a specialization theorem for
ordinary direct images at the boundary.

\section{A reciprocal identity for the open leaf}\label{D:section:3}\label{D:sec:inverse}

Let $k_\alpha:O_\alpha\hookrightarrow X_\alpha$ and
$j_\alpha^{\,o}:X_\alpha\hookrightarrow Z_\alpha$ denote the two open
immersions. We write $j^{\,o}$ to distinguish this immersion from
the scalar coefficient $j_\alpha$. Define
\[
 \LL_\alpha=k_{\alpha,!}\Q,\qquad
 \mathcal J_\alpha=Rj^{\,o}_{\alpha,*}\LL_\alpha,\qquad
 V_\alpha=R\Gamma(X_\alpha,\LL_\alpha).
\]
In degree zero use the constant complex on a point. Extension by
zero removes the lower leaves of $X_\alpha$. The subsequent direct
image to $Z_\alpha$ recovers $V_\alpha$ at the empty point
by Lemma~\ref{D:lem:van}.

\begin{proposition}\label{D:statement:3.1}\label{D:prop:inv}
In the Grothendieck group of Galois representations, with products
given by tensor product, one has
\begin{equation}\label{D:eq:inv}
 \left(\sum_\gamma [R\Gamma_c(F_\gamma\cap O_\gamma,\Q)]x^\gamma\right)
 \left(\sum_\eta [V_\eta]x^\eta\right)=1.
\end{equation}
In particular $j_\alpha=q^{-N}\Tr(\Fr_q\mid V_\alpha)$.
\end{proposition}

We give the three steps of the proof. For a contraction $p:Y\to S$
with fixed section $i$ we use the two equivariant contraction
identities
\[
 Rp_!\mathcal E\simeq i^!\mathcal E,\qquad
 Rp_*\mathcal E\simeq i^*\mathcal E .
\]
In all applications $Y$ is affine with a nonnegative grading and
$S$ is its degree-zero base. Choose finitely many positive homogeneous
generators over that base. They give a closed equivariant embedding
in a vector bundle of positive weights. Apply the linear contraction
lemma \cite[Lemma 2.19]{Rich} to the closed direct image, using
the inverse action for the ordinary pushforward. The identities
pass from torsion coefficients to constructible $\ell$-adic complexes.

\begin{lemma}\label{D:statement:3.2}\label{D:lem:van}
For $\alpha\ne0$,
$R\Gamma_c(F_\alpha^+,\mathcal J_\alpha|_{F_\alpha^+})=0$.
If $o_\alpha$ is the empty point over zero, then
$(\mathcal J_\alpha)_{o_\alpha}\simeq V_\alpha$.
\end{lemma}
\begin{proof}
The strictly positive phase action contracts $Z_\alpha$ to the
empty section $i:H_\alpha\hookrightarrow Z_\alpha$ over the support
map $p$. It preserves both opens, so $\mathcal J_\alpha$ is equivariant.
The empty section lies in the complement of $j^{\,o}$ for $\alpha\ne0$.
Consequently $i^!Rj^{\,o}_*=0$ by the localization triangle, and
$Rp_!\mathcal J_\alpha=0$. Take the stalk at the zero divisor. This
argument takes the direct image on the full family before taking
the fibre. It requires no commutation of $Rj^{\,o}_*$ with restriction
to the central fibre.

For the second statement combine a positive support dilation with a
sufficiently large positive phase cocharacter. All nonconstant
generators now have positive weights. This contracts $Z_\alpha$
to $o_\alpha$ and again preserves both opens, since dilation scales
the bracket by a nonzero scalar. Ordinary contraction gives
$(\mathcal J_\alpha)_{o_\alpha}=R\Gamma(Z_\alpha,\mathcal J_\alpha)=V_\alpha$.
\end{proof}

\begin{lemma}[Collision with the empty divisor]\label{D:statement:3.3}\label{D:lem:coll}
For $g=g_{\eta[0]}$,
\[
 (g|_{F_\gamma})^*\mathcal J_\alpha
       \simeq \LL_\gamma|_{F_\gamma}\otimes V_\eta .
\]
The isomorphism is needed on the entire ordinary fibre, including
its rank-deficient points.
\end{lemma}
\begin{proof}
The two endpoint cases follow from Lemma~\ref{D:lem:van} and restriction
to the ordinary open. Otherwise, let $\theta_s$ translate the residual
supports by $s$ and set $a(y,s)=g(\theta_s y)$ on
$F_\gamma\times\A^1$. Write $\mathcal E=a^*\mathcal J_\alpha$ and
$p$ for projection to $F_\gamma$.

On the punctured parameter line use disjoint factorization.
The full selection is a product up to a unit. On the ordinary
product the top rank condition holds exactly when it holds on
both factors. Extension by zero and the ordinary open direct
image thus give the external product, by the constructible
K\"unneth theorem. In the residual factor the phase change of
\textup{(M2)} preserves the two opens. Indeed multiplying each
phase by a unit of its own root is Poisson in separated
coordinates, with regular inverse across internal collisions.
Consequently over the punctured line $\mathcal E$ is the pullback of
$\LL_\gamma|_{F_\gamma}\otimes V_\eta$, canonically for the constant
coefficients used here.

Near any $a(y,0)$ choose a lift $H$ of $U_\gamma$ under the closed
growth embedding. On $H\ne0$ use the Poisson vector field
$\{-,H\}/H$. Since $\{f,U_\alpha\}=U_\alpha\partial_{\rm tr}f$
by (M1) and density, this field preserves the ideal of $U_\alpha$.
Its local analytic flow therefore preserves the ordinary open and
its full rank locus. On the growth image the field is simultaneous
translation, by the Poisson property and the same identity for
$U_\gamma$. The local flow sends $a(y,0)$ to $a(y,s)$.
It exists also at singular points by lifting a derivation to a smooth
ambient chart and using preservation of the defining ideal.
The flow, with its parameter retained, identifies the pairs of opens
in ambient product neighbourhoods. Pullback along projection to the
ambient chart commutes with the open direct image by smooth base change.
Only after this identification do we restrict to the growth image.
The Betti complex $\mathcal E$ is therefore a product locally near
$F_\gamma\times\{0\}$.

To obtain the comparison over the field of definition use the
algebraic restriction maps for the two sections $i_0,i_1$ of $p$, given by
\[
 i_0^*\mathcal E\ \longleftarrow Rp_*\mathcal E
                         \longrightarrow i_1^*\mathcal E .
\]
Both are isomorphisms. This can be tested in the Betti topology
locally on $F_\gamma$. Cover the line by a disc at zero and the
punctured line. Restriction from the punctured line to the punctured
disc gives an isomorphism after projection by the product description.
Mayer--Vietoris reduces evaluation at zero to the disc. A small
nonzero evaluation compares the result with evaluation at one.
This proves the claim with descent, without assuming proper base
change for $p$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{D:prop:inv}]
Take compact supports on (M2) with coefficients in $\mathcal J_\alpha$.
Additivity and Lemma~\ref{D:lem:coll} identify the result in the
Grothendieck group with the coefficient of the product in
\eqref{D:eq:inv}. Lemma~\ref{D:lem:van} makes it zero in positive degree.
At degree zero it is the unit. Taking traces and replacing
$x_i$ by $q^{-1}x_i$ proves the normalized identity.
\end{proof}

\section{Contraction on the fundamental cone}\label{D:section:4}\label{D:sec:cone}

Products of disconnected active graphs separate even at common
support, as there is no matter between them. Thus the ordinary
spaces, their top loci and the complexes in Proposition~\ref{D:prop:inv}
factor. We may work on one connected active support $S$ and divide
its levels by their common divisor.

\subsection{The degree and the fixed locus}
Form a symmetric matrix $B$ with vertices $a=(i,p)$,
$1\le p\le r_i$, diagonal $2-2\ell_i$, and no edges within a colour.
For an edge $ij$ split the two ordered sets of layers into $d_{ij}$
successive groups of respective lengths $f_{ij},f_{ji}$. Join
corresponding groups by all possible edges of multiplicity $g_{ij}$.
For $a\ne b$ the entry $B_{ab}$ is minus the multiplicity. Put
$b_{i,p}=\alpha_i$. Thus
\[
 (B b)_{i,p}= (A\alpha)_i,
 \qquad |c_{ji}|=g_{ij} f_{ji}.
\]
This graph is connected. Subdivide $(0,1)$ into $r_i$ equal intervals
for each $i$. At a generic parameter the intervals containing it are
connected across the colours. At an interior breakpoint some colour
stays in the same interval, since the common divisor is one. This
connects successive sets of intervals.

We recall the grading of Section~\ref{B:section:4}. The support coordinates
have degree two and the Poisson bracket has degree $-2$. For a first-box
charge $0\le k_{i,a}\le r_i$ set
$\eta_{i,p}=\#\{a:k_{i,a}\ge p\}$. Up to permutations within colours
this determines the charge. Put $s_a=\eta_a/b_a$ and $z=-Bb$.
On this orbit the undressed generator has degree
\begin{equation}\label{D:eq:cost}
 d(\eta)=-\eta^{\mathsf T}B(b-\eta)
 =\sum_{a<a'}(-B_{aa'})b_ab_{a'}(s_a-s_{a'})^2
       +\sum_a b_a z_a s_a(1-s_a).
\end{equation}
Here the first equality is the first-box formula of (M3). Each
matched pair contributes the number of selected--unselected pairs
in its two directions, with multiplicity. The contribution at a
single layer is $(2\ell_i-2)\eta_a(b_a-\eta_a)$. The second equality
is expansion. Dressings add twice their polynomial degree, with one
constant dressing per orbit in the orbit filtration. We shall also
apply the right hand side to integral vectors in the box that need
not arise from charges.

Suppose $\alpha\in\mathcal K$. Since $z\ge0$, all degrees are
nonnegative, including after inversion of the full selection $U$ of
degree zero. With $R=\mathcal O(X_\alpha)$ set
$W=\Spec R_0$, embedded by setting positive degrees to zero.
The grading contracts $X_\alpha$ onto $W$. The top locus is stable
under nonzero dilation, so contraction gives
\begin{equation}\label{D:eq:contract}
 V_\alpha=R\Gamma(W,\LL_\alpha|_W).
\end{equation}
At any point of $W$ a bracket of homogeneous functions can be nonzero
only for degrees $(0,2),(2,0)$ or $(1,1)$. In particular, if there
are at most $h$ generators of degree zero up to inversion and none
of degree one, the rank there is at most $2h$. This follows by
computing the bracket matrix on generators. It does not require
smoothness of $W$ or $X_\alpha$.

\begin{lemma}\label{D:statement:4.1}\label{D:lem:strict}
If some active row of $A\alpha$ is strictly negative then
$W=\G$. In this case
\[
 j_\alpha=
 \begin{cases}
 -ut^{N-1}& O_\alpha=X_\alpha,\\
 0& X_\alpha\setminus O_\alpha\ne\varnothing .
 \end{cases}
\]
When $N>1$, absence of a cut $0\le\eta\le b$ of degree one
implies the second case.
\end{lemma}
\begin{proof}
In degree zero all $s_a$ are equal by connectivity. A strict
row forces the common value to be zero or one. The first box thus
gives only $1$ and $U$, with $U$ invertible and nonconstant on the
separated chart. The colour torus acts transitively on $\Spec
\mathbb C[U,U^{-1}]$. The closed rank-deficient locus, if nonempty,
specializes to $W$ and consequently contains all of $W$. Otherwise
$\LL_\alpha|_W$ is constant. In ordinary cohomology the alternating
trace on the split torus $\G$ is $1-q$, giving
$q^{-N}(1-q)=-ut^{N-1}$. The rank bound for $h=1$ gives the last
assertion.
\end{proof}

\begin{lemma}\label{D:statement:4.2}\label{D:lem:null}
If $|S|>1$ and $A_S\alpha_S=0$, then $W$ is disjoint from $O_\alpha$
and $j_\alpha=0$. Here $A_S$ denotes the principal submatrix.
\end{lemma}
\begin{proof}
Write $\alpha_S=n\delta$ with $\delta$ primitive. The active rows
are all real, since an imaginary vertex with a neighbour would give
a negative row. In degree zero the common fraction condition says
$\eta_{i,p}=k\delta_i$ for an integer $0\le k\le n$. Thus degree
zero is generated by at most $n$ nonconstant classes and the inverse
of the full one. All first-box degrees are even, since
$d(\eta)=\eta^{\mathsf T}B\eta$ and $B$ is even. The rank is at most
$2n<2N$ everywhere on $W$. Apply \eqref{D:eq:contract}.
\end{proof}

\subsection{A single imaginary vertex}
For $\ell_i\ge2$ one can take $r_i=1$. In dimension $n>1$ all
proper nonzero cuts have degree $2(\ell_i-1)k(n-k)\ge2$. In
dimension one the ordinary space is $\A^1\times\G$ with full rank.
This gives $1-uz$ for the inverse series. For $\ell_i=1$ the
ordinary space is $\Sym^n(\A^1\times\G)$. Its top locus consists
of unordered configurations of distinct pairs. Indeed at a repeated
pair the differentials of invariant functions lie in the fixed
cotangent subspace of the stabilizer, and off the diagonals the
quotient is \'etale. The central top locus therefore parametrizes
squarefree effective divisors on $\G$. If
$Z_{\G}(y)=(1-y)/(1-qy)$ is the divisor series, its squarefree
part is $Z_{\G}(y)/Z_{\G}(y^2)$ by separating the even part of
each multiplicity. Substitute $y=tz$ and invert to obtain
$1-uz/(1-tz^2)$.

\subsection{Eliminating repeated colours}

A rank-deficient point in any subdegree $0<\beta\le\alpha$ gives a
rank-deficient point in $X_\alpha$. Add the missing particles at
mutually distinct new support points and use Poisson factorization.
Here it is essential that the test in Lemma~\ref{D:lem:strict} takes
place on the entire ordinary space.

\begin{lemma}[An integral cut]\label{D:statement:4.3}\label{D:lem:fold}
Let $B$ be the symmetric matrix of a connected loopless multigraph
with diagonal two. Suppose $b>0$ is integral, $z=-Bb\ge0$ is
nonzero, and no two vertices of multiplicity one are adjacent.
If some integral $0\le\eta\le b$ has $d(\eta)=1$, a connected
component $H$ of the induced graph on $\{a:b_a\ge2\}$ admits
an integral vector $0<h_H\le b_H/2$ with $B_Hh_H=0$.
\end{lemma}
\begin{proof}
Replace each $\eta_a$ by $\min(\eta_a,b_a-\eta_a)$. Folding the
fractions at $1/2$ is $1$-Lipschitz and preserves $s(1-s)$, so
\eqref{D:eq:cost} does not increase. The result cannot be zero. In
that case the original cost would count crossing edges with weights
$b_ab_{a'}$, and cost one would require two adjacent multiplicity-one
vertices. Every nonzero vector in the half box has positive cost
by connectivity and $z\ne0$. Choose a nonzero integral $h\le b/2$
of cost one minimal in the componentwise order. Its support $H$ is
connected by additivity over separated components.

We have $1=h^{\mathsf T}Bh+z^{\mathsf T}h$, so $z^{\mathsf T}h$ is odd.
For each unit of $z$ on $H$ the second sum in \eqref{D:eq:cost}
costs $h_a(1-h_a/b_a)\ge1/2$. If there are at least two such
units, equality forces all fractions constant and equal to $1/2$.
Then $d(h)=-h^{\mathsf T}Bh$ is even. Hence there is precisely one
unit, at a vertex $p$. As $h_p$ is odd and $h_p/2\le1$, we have
$h_p=1$, giving $h^{\mathsf T}Bh=0$.

If $(Bh)_a>0$ on $H$, then
\[
 d(h-\ee_a)=1+2-2(Bh)_a-z_a\le1 .
\]
The new vector is nonzero, since a vector supported at one vertex
has positive square. This contradicts positive integral cost and
minimality. Thus $B_Hh_H\le0$ and the zero square forces equality.
Finally
\[
 1=h^{\mathsf T}z
   =\sum_{a\in H,\ a'\notin H} h_a(-B_{aa'})b_{a'} .
\]
There can be no outgoing edge to a vertex of multiplicity at least
two. This proves the component assertion.
\end{proof}

\begin{proposition}\label{D:statement:4.4}\label{D:prop:rep}
If $\alpha\in\mathcal K$ has connected support with an edge and
some $\alpha_i\ge2$, then $X_\alpha$ has a rank-deficient point
and $j_\alpha=0$.
\end{proposition}
\begin{proof}
The null case follows from Lemma~\ref{D:lem:null}. A repeated
imaginary vertex is settled by its subdegree $2\ee_i$ and the
single-vertex calculation. We can assume all repeated colours real.
Take one connected component $R'$ of the induced graph of repeated
colours and let $D$ be its set of immediate neighbours outside $R'$.
Each colour in $D$ occurs once. Restrict $\alpha$ to $R'\cup D$,
calling the result $\beta$. It is still in the cone. The rows on
$R'$ are unchanged, and each row on $D$ receives a negative
contribution of magnitude at least two. The support has an edge.
If $\beta$ is null we are done. If its layer matrix has no cut of
degree one, apply Lemma~\ref{D:lem:strict} to $\beta$.

In the remaining case divide the active levels for $\beta$ by their
common factor, and in its layer graph erase all edges between colours
of $D$ and all loops on $D$. Denote the modified matrix by $B'$.
The graph remains connected by the interval argument, and
$B'b\le0$ by the same row check. The cut of cost one still has cost
one. Indeed the cost can only decrease, loops on vertices of
multiplicity one contribute zero, and a proper cut of cost zero
would have constant fractions. When $D$ is nonempty the latter
is impossible because one entry of $b$ is one. When $D$ is empty
there was no change. In particular $B'b\ne0$, since in the null
case all costs would be even.

Apply Lemma~\ref{D:lem:fold} to $B'$. The component $H$ it gives
consists of layers over $R'$ and meets every colour there. In fact
every layer has a neighbour above each adjacent colour, so a path
in $R'$ can be lifted from any starting layer. Put
\[
 \lambda_i=\max_{(i,p)\in H}h_{i,p}\quad(i\in R').
\]
Then $0<\lambda_i\le\beta_i/2$. At a layer attaining the maximum,
replacing all neighbouring values by their respective maxima gives
$(A_{R'}\lambda)_i\le0$. Moreover $B'_H$ applied to the lift of
$\lambda$ is the lift of $A_{R'}\lambda$, since $H$ contains every
adjacent layer over $R'$. Pairing with $h_H>0$ gives zero by
symmetry. Thus $A_{R'}\lambda=0$. A single real vertex has no
positive null vector, so $|R'|>1$. Lemma~\ref{D:lem:null} gives the
required rank-deficient point in this subdegree. Factorization and
Lemma~\ref{D:lem:strict} finish the proof.
\end{proof}

\section{The squarefree calculation}\label{D:section:5}\label{D:sec:tree}

Assume $S$ is connected with an edge and $\alpha_i=1$ on $S$.
We compute the rank at the contracting torus directly. Write $w_i$
for the support coordinates. We write $i\to j$ when the shift
at $i$ is subtracted from the shift at $j$ in the Euler exponent.
This reverses the arrow notation of \cite[Lemma~9.1]{Symm}.
The sign of the support difference is absorbed in the scalar.
In the
rank-one gauge factors there is a single orbit at each charge
$k\in\Z^S$. The oriented charge formula of (M3) gives a free
rank-one summand over $\mathbb C[w_i:i\in S]$ generated, up to a
constant, by
\[
 M_k=\tau^k\prod_{e:i\to j}(w_j-w_i)^{p_e(k)},\qquad
 p_e(k)=g_{ij}\sum_{a=0}^{f_{ij}-1}\sum_{b'=0}^{f_{ji}-1}
                      (D^e_{ab'}(k))_+ ,
\]
where $v_+=\max(v,0)$ and
\[
 D^e_{ab'}(k)=
 \left\lfloor\frac{k_j+b'}{f_{ji}}\right\rfloor-
 \left\lfloor\frac{k_i+a}{f_{ij}}\right\rfloor .
\]
Indeed the shifts for the width $f$ lattice are the exponents
$\lfloor(k+a)/f\rfloor$, $0\le a<f$, obtained by sorting powers
according to their residues modulo $f$. For the Hom lattice the
shifts are the pairwise differences. Retaining the positive parts
gives its directed Euler factor. Same-colour adjoints impose no
condition on a rank-one factor. In this calculation the Euler
factor belongs to the original coordinate ring before normalization.

Reindexing $a$ by $f_{ij}-1-a$ and $b'$ in the same way negates
the multiset of differences on replacing $k$ by $-k$. Moreover
$\sum_{a,b'}D^e_{ab'}(k)=(\partial_r k)_e$. Give $w_i$ degree two
and give $\tau^k$ degree $-\sum_e g_{ij}(\partial_r k)_e$.
This yields the nonnegative grading
\[
 d(k)=\sum_e(p_e(k)+p_e(-k))
     =\sum_e g_{ij}\sum_{a,b'}|D^e_{ab'}(k)|.
\]
The bracket has degree $-2$. Zero cost on one edge means
$k_i/r_i=k_j/r_j$. In fact the equality of slopes forces
$k_i/f_{ij}=k_j/f_{ji}$ to be an integer by coprimality, so
all differences vanish. Connectivity and the primitive choice of
$r$ give degree-zero lattice $\Z r$ and fixed torus
$W=\Spec\mathbb C[U^{\pm1}]$ for $U=\tau^r$.

\begin{proposition}\label{D:statement:5.1}\label{D:prop:sq}
Let $m$ count the edges $e=ij$ satisfying
\[
 g_{ij}=1,\qquad \min(f_{ij},f_{ji})=1,\qquad
 \ee_e\in\partial_r(\Z^S).
\]
The Poisson rank along $W$ is $2+2m$. In particular $W$ meets the
top locus exactly for the graphs of Definition~\ref{D:def:tree}.
\end{proposition}
\begin{proof}
Degree one requires one nonzero cell of absolute value one on a
single edge with multiplicity one. If both widths exceed one, the
cell lies in a two-by-two rectangle in which the alternating sum
is zero, an impossibility. If one width is one, all entries have
a common weak sign, since the other list consists of at most two
consecutive integers. Thus the remaining condition is exactly
$\partial_r k=\pm\ee_e$. Its solutions for either sign are unique
modulo $\Z r$. Such an edge is a bridge, since slopes agree along
any alternative path.

For the two opposite charges we can choose constants with
$M_k M_{-k}=w_j-w_i$. On the separated torus,
\[
 \{M_k,M_{-k}\}=\{M_k,w_j-w_i\}/M_k
                  = k_i/r_i-k_j/r_j\ne0 .
\]
The identity extends by regularity. Distinct contributing edges
cannot pair at $W$, since their summed charge is outside $\Z r$.
Multiplication by powers of $U$ gives no new degree-one differentials
at $W$. Thus degree one contributes exactly $2m$ to the rank.
Degrees zero and two pair with rank exactly two, since
$\{w_i,U\}=U$ and $U$ generates degree zero up to inversion.
Full rank requires $|S|-1$ contributing bridges. A connected graph
with that many bridges is a tree, and the individual unit lifts on
a tree are exactly surjectivity of $\partial_r$.
\end{proof}

The contraction for this grading gives \eqref{D:eq:contract} directly,
including the null case. The computed rank is constant along $W$.
The trace is therefore either $1-q$ or zero before normalization.
Together with Proposition~\ref{D:prop:rep} and the single-vertex
calculation this proves part 1 of Theorem~\ref{D:th:top}.

\begin{remark}[Two tests over the integers]\label{D:statement:5.2}\label{D:rem:tree}
On a tree delete the column of a root $v$ in $\partial_r$ and
orient all edges away from $v$. The absolute determinant is
$\prod_{i\to j}f_{ij}$, by triangularity. By Smith normal form, surjectivity is equivalent to the gcd
of these determinants being one as $v$ varies.
Equivalently, remove an edge $ij$ and let $h_1,h_2$ be the gcds of
the levels on the two resulting trees. A slope constant on one
side ranges in $h_a^{-1}\Z$. Since
\[
 (\partial_r k)_{ij}=\lcm(r_i,r_j)(k_j/r_j-k_i/r_i),
\]
a unit jump on this edge alone exists if and only if
$\lcm(h_1,h_2)=\lcm(r_i,r_j)$. This is the test used in the
accompanying program. It works without dividing levels first.
\end{remark}

\section{Reflection and reconstruction}\label{D:section:6}\label{D:sec:reflection}

Fix a real $i$ and the multiplicities away from it. Write $n=\alpha_i$,
$b=\sum_{j\ne i}(-c_{ji})\alpha_j$, and use $I_n$ for the resulting
string of normalized counts. For $n>0$ let $Q=Q_i$ and
$P_i=\prod_{j\ne i}Q_j^{-c_{ji}}$, with $Q_j$ monic support
polynomials. With arrows oriented out of $i$ use the elementary
currents $E,F$ of degree less than $n$. In separated coordinates
they have values $\tau_a,-P_i(w_a)/\tau_a$ at the roots of $Q$.
The determinant identity and one of the flows of (M3) read
\begin{equation}\label{D:eq:shear}
 QD=P_i+EF,\qquad
 (Q,E,F)\longmapsto (Q+sE,E,\rem_{Q+sE}(F+sD)).
\end{equation}
The second flow interchanges $E,F$ in this description. They
preserve Poisson rank and the other supports. For a disjoint pure
$i$-block a prescribed invertible residue of $E$ or $F$ determines
the entire block, since $P_i$ is a known unit there. The other
current is then forced by the determinant identity. On the residual
block the currents restrict modulo the residual support polynomial.
This is the pure-block convention of Section~\ref{B:section:6}.

\begin{lemma}\label{D:statement:6.1}\label{D:lem:strings}
On the central top locus denote the normalized counts subject to
$E=0$ and $E=F=0$ by $a_n$ and $c_n$, respectively. Set
$a_0=c_0=I_0$ for the fixed other degrees. Then
\begin{align}
 I_n&=a_n+u\sum_{r<n} a_r,\label{D:eq:first}\\
 a_n&=\begin{cases}
 c_l+u\sum_{s<l}c_s,\quad l=\min(n,b-n),&0\le n\le b,\\
 0,&n>b .
 \end{cases}\label{D:eq:second}
\end{align}
The sums start at zero.
\end{lemma}
\begin{proof}
On this fibre $Q=z^n$ and $P_i=z^b$. When $\ord_0 E=r<n$
write $E=z^r H$ with $\deg H<n-r$ and $H(0)\ne0$.
Parameter one in \eqref{D:eq:shear} changes the support to $z^r T$
with $T=z^{n-r}+H$. On the factor $T$ the residue
$E\equiv-z^n$ is a unit, while on the remaining factor $E=0$.
Conversely combine these blocks, recovering $E$ by the two
congruences, and apply the inverse flow. The pure block has full
rank, including at repeated roots, by the pure gauge chart. Thus
top rank is equivalent to top rank on the residual factor. All
constructions are over the base field. There are
$(q-1)q^{n-r-1}$ choices of $H$, giving the factor $u$ after
normalization. Adding the $E=0$ locus proves \eqref{D:eq:first}.

On $E=0$ the determinant forces $n\le b$ and $D=z^{m}$ for
$m=b-n$. If $s=\ord_0 F<n$ and $s\le m$, use the opposite
flow on $F=z^s H$. Now $Q_*=z^sT$ with $T=z^{n-s}+H$ and
$E_*=\rem_{Q_*} z^m$. Both currents vanish on the residual factor.
On the pure factor $F\equiv-z^n$ forces $E_*\equiv z^m$.
Conversely these prescriptions recover the displayed polynomials.
The inverse flow restores $E=0$ since
\[
 E_*-\frac{z^b+E_* F}{Q_*}
 =\frac{z^n(E_*-z^m)}{Q_*}\equiv0\pmod {z^n}.
\]
Each such stratum contributes $u c_s$.

If $m\ge n$, include the additional stratum $F=0$ of count $c_n$.
If $0\le m<n$, the first flow on $E=0$ adds an arbitrary
multiple of $z^m$ to $F$ and preserves $Q$. On the locus
$\ord_0 F\ge m$, with $F=0$ included, all $q$ values of this
coefficient therefore have equal counts. The contribution of the
whole locus is $q/(q-1)$ times that of $\ord_0 F=m$, hence $c_m$.
This proves \eqref{D:eq:second}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{D:th:top}]
Write $p_i=(1-tx_i)/(1-x_i)$. Equations \eqref{D:eq:first} and
\eqref{D:eq:second} say that the string of $I/p_i$ at any fixed
other degree is a polynomial of degree at most $b$ invariant under
$L(x_i)\mapsto x_i^b L(x_i^{-1})$. At zero other degree it is
$1$. This property is preserved by inversion. Indeed expand
the inverse in the other variables and use additivity of $b$ on
products of strings. Consequently $p_iJ$ has the property and its
coefficient at $n$ is precisely $D_n$ in \eqref{D:eq:reflection}.
Whenever $\alpha\notin\mathcal K$ a real row has $2n>b$, and this
equation lowers the total height. Existence comes from the geometric
series already constructed. Uniqueness follows by induction, and
inversion gives part 2. In particular the recursion produces
polynomials in $t$ in each degree. The identities for distinct
lowering choices agree as polynomial identities since they hold
on all finite extensions of a common good reduction.

The simple reflection $s_i$ permutes the positive real roots of
$A$ other than $\ee_i$. Thus $P/p_i$ and its inverse have the
same string property. For fixed other degree the expansion is
finite, since each remaining real root has nonzero other degree
and its $i$-coordinate is bounded by the corresponding $b$.
Multiplying $P/p_i$ by $p_iJ$ gives an invariant series $G$
supported in the effective cone. Conversely such invariance, with
coefficients extended by zero outside that cone, implies the
string property for $G$, hence for $p_iP^{-1}G$. The same height
induction proves uniqueness. This proves part 3.
\end{proof}

\section{Comparison and examples}\label{D:section:7}\label{D:sec:examples}

\subsection{The auxiliary matrices of the symmetric problem}
The marked sources used in \chapref{E} have $A=B_0\operatorname{diag}(r)$
for an integral symmetric $B_0$. There $r_i>1$ occurs only at an
isotropic vertex. On an edge our two local tests reduce to
\[
 \min(|c_{ij}|,|c_{ji}|)
      =|(B_0)_{ij}|\min(r_i,r_j)=1 .
\]
Hence every edge is simple in $B_0$ and has a level-one endpoint.
If a higher-level vertex is internal, deleting an incident edge
leaves a level-one vertex on each side, contrary to
Remark~\ref{D:rem:tree}. Conversely if all higher-level vertices are
leaves and there is a level-one vertex, root the tree at such a
vertex. All parent levels equal one, so the corresponding minor is
a unit. This recovers the tree condition in Section~\ref{E:section:1}. For a
symmetric loopless quiver no such tree lies in the cone, since a
leaf gives a positive row. The deletion argument in \chapref{E}
also describes contributions of individual lower strata. The
present proof of the top count uses only the empty-defect
decomposition of the positive chart.

\subsection{Two incomparable widths}
Take
\[
 C=\begin{pmatrix}2&-2\\-3&2\end{pmatrix},\qquad
 r=(2,3),\qquad\alpha=(a,b).
\]
The cone is $b\le a$, $2a\le3b$. Every nonzero cone coefficient
of $J$ vanishes. In squarefree degree both reduced widths exceed
one, and all other degrees have a repeated colour. These are precisely the degrees where the reflection
recursion alone cannot lower the height. For example, $(3,2)$ lies on a wall and neither
reflection lowers its height. Inversion at smaller degrees gives
\[
 I_{2,2}=4u^2+2u^4,\qquad
 j_{3,2}=6u^2+3u^4+u^5-I_{3,2}.
\]
By Proposition~\ref{D:prop:rep} the second left hand side vanishes.
In particular the unnormalized top count in degree $(3,2)$ is
\[
 10q^5-29q^4+34q^3-22q^2+8q-1.
\]

\subsection{A tree with no level-one vertex}
Take
\[
 C=\begin{pmatrix}2&-2&-3\\-1&2&0\\-1&0&2\end{pmatrix},\qquad
 r=(6,3,2),\qquad
 \partial_r=\begin{pmatrix}-1&2&0\\-1&0&3\end{pmatrix}.
\]
The vector $\alpha=(1,1,1)$ satisfies $A\alpha=(0,0,-1)^{\mathsf T}$.
The absolute maximal minors are $6,3,2$, with gcd one. We obtain
$j_{1,1,1}=-ut^2$. There is also a direct count. Choose lifts of
the two standard basis vectors of the edge lattice. Together with
$r$ they form a lattice basis. For the two opposite pairs of
charges write $z_j,y_j$ for the corresponding generators, so
$z_jy_j=w_j-w_1$ for $j=2,3$. All other charges are products of
these and $U^{\pm1}$ since positive parts add on each orthant
of the edge lattice. There are no further relations, by restriction
to the separated torus. The whole space has full rank by
Proposition~\ref{D:prop:sq} and contraction. Hence on the central
fibre $U$ is free and nonzero, and each pair lies on the two axes.
Using the map chart computation of Section~\ref{A:section:7} we get
\[
 \#(F_\alpha\cap O_\alpha)(\F_q)=(q-1)(2q-1)^2,\qquad
 \#\operatorname{Maps}^\alpha_0(\F_q)=4q(q-1)^2 .
\]
The difference $q-1$ comes from $z_2=y_2=z_3=y_3=0$ with the
full coordinate still invertible. In particular the correction in
the top series must distinguish this example from the series of
honest maps. No Gindikin--Karpelevich formula is used in the proof.

\subsection{An index-two obstruction on the same tree}
Keep the two edges and take
\[
 C'=\begin{pmatrix}2&-2&-2\\-1&2&0\\-1&0&2\end{pmatrix},\qquad
 r'=(2,1,1),\qquad
 \partial_{r'}=\begin{pmatrix}-1&2&0\\-1&0&2\end{pmatrix}.
\]
Now $(C')^{\mathsf T}(1,1,1)^{\mathsf T}=0$. Both individual
edges pass the local tests. The two edge coordinates of an image
have the same parity, and conversely any pair of equal parity
can be obtained by choosing the central coordinate first.
The image has index two, so $j_{1,1,1}=0$.

The comparison can be made before any higher-degree computation.
For both examples the single-vertex coefficients of $J$ are $-u$.
The coefficient for the disconnected pair is $u^2$. On either
edge it is $-ut$, by reflecting the central vertex with the leaf
multiplicity fixed at one in \eqref{D:eq:reflection}. Inverting
modulo $(x_1^2,x_2^2,x_3^2)$ gives
\[
 I_{1,1,1}=-j_{1,1,1}+2(-u)(u^2-2ut)-6(-u)^3
          =4u^2-j_{1,1,1}.
\]
The count here is $4q(q-1)^2$. The two tree counts differ by
$q-1$, entirely through the initial coefficient in full support.

\paragraph{Reproduction.}
The accompanying file \texttt{NW\_Top\_Recursion.py} takes $C$ in
the displayed convention and forms $A$ internally. It evaluates
the formulas over $\Z[t]$ and checks agreement of all available
height-lowering reflections. These are polynomial checks. The
geometric proof of the initial conditions is in
Sections~\ref{D:sec:inverse}--\ref{D:sec:tree}.

\section{The Macdonald identity and the correction factor}\label{D:section:8}\label{D:sec:mac}

Assume $C$ is loopless. The root system and its Weyl group $W$
are those of $A=C^{\mathsf T}$. We first prove a statement about
the root system alone and then determine when the open leaf realizes it.

\subsection{The Weyl sum as a solution of the string equations}
Write $Q_+=\sum_i\mathbb N\ee_i$,
$\Lambda=\bigcap_{w\in W}wQ_+$ and let $[f]_\Lambda$ retain
just the terms supported in $\Lambda$. This is the positive
imaginary cone of \cite[Section~2.2]{MPW}. The fundamental cone
$\mathcal K$ lies in $\Lambda$. Indeed for antidominant $\lambda$
the difference $w\lambda-\lambda$ expands along a reduced word
as a sum of positive roots with nonnegative coefficients.
Conversely reflecting a positive simple row of a vector in
$\Lambda$ decreases its height within $\Lambda$. Thus every
orbit in $\Lambda$ meets $\mathcal K$.

Use the conventions
\[
 p(z)=\frac{1-tz}{1-z},\quad R(z)=\frac{t-z}{1-tz},\quad
 W(t)=\sum_{w\in W}t^{\ell(w)},\quad
 \mathcal N(w)=\{\rho\in\Phi^+_{\rm re}:w^{-1}\rho<0\}.
\]
In the positive chamber we use
$w(P)=P R_w$ where $R_w=\prod_{\rho\in\mathcal N(w)}R(x^\rho)$.
This is the positive expansion since $p(z^{-1})/p(z)=R(z)$.

\begin{theorem}[Weyl sum and relative inverse]\label{D:statement:8.1}\label{D:th:mac}
There is a unique $J_{\rm W}$ with constant term one satisfying
\eqref{D:eq:reflection} and having zero coefficients on
$\mathcal K\setminus\{0\}$. Its coefficients belong to $\Z[t]$.
Set $G_{\rm W}=P J_{\rm W}$ and $\mathfrak m=G_{\rm W}^{-1}$.
Then
\begin{align}
 J_{\rm W}&=\frac{\sum_{w\in W}R_w}{W(t)},&
 \mathfrak m\sum_{w\in W}w(P)&=W(t), \label{D:d:weyl}\\
 \operatorname{supp}G_{\rm W},\ \operatorname{supp}\mathfrak m
 &\subseteq\Lambda,&
 [P^{-1}G_{\rm W}]_\Lambda&=1. \label{D:d:inverse}
\end{align}
Both $G_{\rm W}$ and $\mathfrak m$ are $W$-invariant. This gives
the correction factor of Muthiah, Pusk\'as and Whitehead in
the conventions of \cite[(3.5), (3.10)--(3.11)]{MPW}.
\end{theorem}
\begin{proof}
Form the indicated quotient first in the $t$-adic topology.
At height $h$ a term of $R_w$ uses at most $h$ nonconstant
factors. Its $t$-order is at least $\ell(w)-h$, and finitely
many group elements have bounded length. Division by the
unit $W(t)$ normalizes the constant term to one. Each $R_w$
is supported in $Q_+\cap w(-Q_+)$, which meets $\Lambda$ only
at zero. Thus the quotient restricts to $1$ on $\Lambda$.

Pair $w$ with $s_iw$, choosing the member with $w^{-1}\ee_i>0$.
Then $\mathcal N(s_iw)=\{\ee_i\}\sqcup s_i\mathcal N(w)$.
Fix the other multiplicities. Use $X=x_i$ and
$b=\sum_{j\ne i}(-c_{ji})\alpha_j$ as in Theorem~\ref{D:th:top}.
Write $a(X)$ for the resulting string in $R_w$. Every root in
this product remains positive on reflection at $i$, so $a$ is
a polynomial of degree at most $b$. The partner has string
$R(X)X^b a(X^{-1})$. Multiplying the pair by $p(X)$ gives
\begin{equation}\label{D:d:pair}
 \frac{(1-tX)a(X)+(t-X)X^ba(X^{-1})}{1-X}.
\end{equation}
The numerator vanishes at $1$. The quotient is a polynomial of
degree at most $b$ fixed by $f(X)\mapsto X^b f(X^{-1})$.
Summing proves the string equations. For $2n>b$, the relation
$D_n=D_{b-n}$ determines $j_n$ from lower heights, including the
case $n>b$ where $D_{b-n}=0$. Induction gives uniqueness and
integrality in $\Z[t]$.

The strings of $P/p(x_i)$ have the same reversal symmetry since
$s_i$ permutes the other positive real roots. Additivity of $b$
gives invariance of $G_{\rm W}=(P/p(x_i))(p(x_i)J_{\rm W})$.
Its support lies in $Q_+$ and hence in $\Lambda$ by invariance.
The same holds for its inverse. Multiplying the normalized sum
by $P$ proves \eqref{D:d:weyl}. In \eqref{D:d:inverse} each coefficient
at a nonzero $\lambda\in\Lambda$ determines $(G_{\rm W})_\lambda$
from lower heights since $P^{-1}$ has constant term one. This
also proves uniqueness of the relative inverse.
\end{proof}

\subsection{When does the open leaf give the correction factor?}
\begin{corollary}\label{D:statement:8.2}\label{D:d:cmp}
For a loopless standard matching, $I=P\mathfrak m$
holds in all degrees exactly when no connected admissible tree
has squarefree degree in $\mathcal K$. In particular, for a
symmetric loopless quiver,
\begin{equation}\label{D:d:topmpw}
 I=P\mathfrak m,\qquad J=J_{\rm W},\qquad
 \mathfrak m=\frac{W(t)}{\sum_{w\in W} w(P)} .
\end{equation}
\end{corollary}
\begin{proof}
The two inverse series satisfy the same string equations.
No isolated real vertex occurs as a component in $\mathcal K$.
By \eqref{D:eq:init} the initial values agree precisely under
the stated condition. In the symmetric case every admissible tree
has simple edges and a leaf gives row $2-1=1$, excluding the tree.

If $\lambda$ is a connected exception of least height $h$, then
all smaller coefficients agree. At this degree the inverse series
differ by $-(1-t)t^{h-1}$. Inverting changes the sign of this
first difference. Thus
$[x^\lambda](I-P\mathfrak m)=(1-t)t^{h-1}$.
\end{proof}

For the example with levels $(6,3,2)$ this gives the extra $q-1$
after undoing normalization. The criterion compares series.
It gives no general identification of open sets for unequal levels.

\section{The Kac--Moody orbit formula by extension by zero}\label{D:section:9}\label{D:sec:gk}

\begin{theorem}[The central fibre of based maps]\label{D:statement:9.1}\label{D:d:gk}
Let $C$ be symmetric and loopless. Use the thick flag, base point
and support divisor of Section~\ref{A:section:1}.
Let $\mathcal M^\alpha_0$ denote the zero-support
fibre of based maps to the thick flag, with degree
$\gamma(\alpha)=\sum_i\alpha_i\beta_i^\vee$. With the orbit conventions of Corollary~\ref{A:statement:6.3}, one has
\begin{equation}\label{D:d:gkformula}
\begin{aligned}
 \sum_\alpha q^{-|\alpha|}\#(T^{-\gamma(\alpha)}\cap S^0)x^\alpha
 &=\sum_\alpha q^{-|\alpha|}\#\mathcal M^\alpha_0(\F_q)x^\alpha\\
 &=\mathfrak m(x,t)
 \prod_{\rho\in\Phi^+_{\rm re}}\frac{1-tx^\rho}{1-x^\rho},
 \qquad t=q^{-1}.
\end{aligned}
\end{equation}
The second equality needs only the based-map comparison.
For each fixed finite range of degrees use a common split good
reduction, and allow every finite extension of its residue field.
\end{theorem}
\begin{proof}
The support-preserving map of Theorem~\ref{A:statement:1.1} is an
isomorphism onto $O_\alpha$ in this case. Spread out both arrows
as in Proposition~\ref{A:statement:6.2} and restrict to $\alpha[0]$.
Thus the middle coefficient in \eqref{D:d:gkformula} is $I_\alpha$.
For the first equality use the point identification of
\cite[Theorem~2.7]{BFK}, in its compatible flag convention. It
takes place before multiplying by $q^{-|\alpha|}$. The sign in the
exponent of $T$ corresponds to $x^\alpha=e^{-\gamma(\alpha)}$.

For the second equality, Proposition~\ref{D:prop:inv} identifies the
inverse of the middle series with the trace series of extension
by zero. Its coefficients on the nonzero fundamental cone vanish
by Sections~\ref{D:sec:cone} and~\ref{D:sec:tree} and the leaf argument
of Corollary~\ref{D:d:cmp}. Section~\ref{D:sec:reflection} gives the
strings for this inverse. Theorem~\ref{D:th:mac} gives the unique
solution $J_{\rm W}$. Taking reciprocals proves the formula.
The Weyl sum is taken formally before the polynomial coefficients
are evaluated at $q^{-1}$. No sum over lower leaves or formula
for their intersection cohomology enters this proof.
\end{proof}

\subsection{Moving the support}
The zero-support count determines a different series on the entire
support base. Spread out the factorization and translation maps in
\textup{(M1)} along with the charts, shrinking the common base
for the fixed range of degrees. With
$\operatorname{Exp}$ the plethystic exponential and
$\operatorname{Log}$ its inverse, one has
\begin{equation}\label{D:d:whole}
 \sum_{\alpha}q^{-|\alpha|}\#O_\alpha(\F_q)x^\alpha
   =\prod_{v\in|\A^1_{\F_q}|}I(x^{\deg v},q^{-\deg v})
   =\operatorname{Exp}\big(q\operatorname{Log} I(x,q^{-1})\big).
\end{equation}
Here $I(x,t)$ denotes the series determined in Theorem~\ref{D:th:top}.
The equality holds for the charts of that theorem with loops as well.
In the symmetric loopless case the left side also counts all based
maps with the indicated normalization, by the support-preserving isomorphism of Theorem~\ref{A:statement:1.1}.

Indeed an effective coloured divisor is specified by its multiplicity
at each closed point. Over a closed point $v$ of degree $d$,
factorization presents the geometric fibre as a product of $d$
conjugate local factors. Full rank holds exactly when it holds
in every factor. Frobenius cycles these factors, and a rational
tuple is specified by one point fixed by the $d$th power of
Frobenius. Translation over $\F_{q^d}$ gives the local factor
above. Its multiplicity contributes $d$ times its local degree
to the global degree. For the last equality take ordinary logarithms,
use $\sum_{d\mid n}d\,\#\{v:\deg v=d\}=q^n$, and let the Adams
operations raise $x_i$ and $q$ to simultaneous powers.
\clearpage\endgroup
\begingroup
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\A}{\mathbb A}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\cO}{\mathcal O}
\newcommand{\cR}{\mathcal R}
\newcommand{\cH}{\mathcal H}
\newcommand{\cI}{\mathcal I}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cL}{\mathcal L}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Proj}{\operatorname{Proj}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\sm}{\mathrm{sm}}
\newcommand{\topl}{\mathrm{top}}
\newcommand{\IC}{\operatorname{IC}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\pt}{\mathrm{pt}}
\newcommand{\etale}{\'{e}tale}
\newcommand{\der}{\operatorname{Der}}
\newcommand{\Fitt}{\operatorname{Fitt}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\mat}{\mathrm{mat}}
\newcommand{\allp}{\mathrm{all}}
\newcommand{\toprank}{\mathrm{top}}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cP}{\mathcal P}
\newcommand{\cS}{\mathcal S}
\newcommand{\cF}{\mathcal F}
\newcommand{\cV}{\mathcal V}
\newcommand{\cA}{\mathcal A}
\newcommand{\cK}{\mathcal K}
\newcommand{\cM}{\mathcal M}
\newcommand{\cT}{\mathcal T}
\startchapter{M}{Marked covers and individual leaf counts}{Marked covers and individual leaf counts}
Let $L_{\mathfrak p}$ be a leaf of the ordinary chart of a symmetric
quiver, with loops allowed. By Theorem~\ref{L:main:intrinsic} it is
the complement of $F_{\mathfrak p}$ in the open leaf $S_{\mathfrak p}$
of its source. We have just computed the count on such open leaves.
To subtract $F_{\mathfrak p}$ we must distinguish different lifts
of a point of a smaller leaf. For instance, on a null ray, the pair
$\delta,2\delta$ and a singleton $3\delta$ have the same total
degree. A permutation of two particles of degree $3\delta$ can
exchange their origins. This changes the rational point count.

Sections~\ref{L:cov:section} and~\ref{L:rec:section} prove the geometric
recursion of Theorem~\ref{L:main:recursion}. We use it twice.
Section~\ref{L:ex:section} evaluates it with the open counts of
\chapref{D}. In \chapref{E} the counts instead remain unknowns and
the recursion enters the proof of the open-leaf formula itself.

\section{Finite Poisson maps over algebraic symplectic leaves}\label{L:section:13}
\label{L:cov:section}

To understand the deletion locus we need to follow the lifts of a point as it moves in a lower leaf. The next theorem shows that the distinct lifts form a finite \etale{} cover. We use the Poisson bracket on the entire source algebra, including at singular points.

\begin{theorem}\label{L:statement:13.1}\label{L:cov:finite_etale}
Let $f:X\to Y$ be a finite Poisson morphism of schemes of finite type over a field of characteristic zero. Let $L\subset Y$ be a smooth locally closed reduced Poisson subscheme with nondegenerate induced Poisson tensor. Then
\[
 E=(X\times_Y L)_{\red}\longrightarrow L
\]
is finite \etale{}. Empty covers are allowed. No normality, flatness, or generic dominance hypothesis on $X$ is required.
\end{theorem}

In the application, $L$ is an algebraic symplectic leaf. The Poisson ideal condition is precisely the tangency of all ambient Hamiltonian vector fields. The assertion concerns a reduced inverse image. It does not say that this inverse image is a Poisson subscheme of $X$.

\begin{example}\label{L:statement:13.2}\label{L:cov:radical_counterexample}
Give $\A^2_{x,y}$ its bracket $\{x,y\}=1$ and consider the finite quotient
\[
 \Spec k[x,y]\longrightarrow\Spec k[x^2,xy,y^2].
\]
Writing $a=x^2,b=xy,c=y^2$, the target bracket satisfies
\[
 \{a,b\}=2a,\qquad \{b,c\}=2c,\qquad \{a,c\}=4b.
\]
The vertex is a zero-dimensional leaf. Its extended ideal is $(x^2,xy,y^2)$, with radical $(x,y)$, whereas $\{x,y\}=1\notin(x,y)$. Thus neither the quotient Poisson bracket nor the source-leaf interpretation descends to the reduced inverse image. The reduced point still maps \etale{} to the target point, in accordance with Theorem~\ref{L:cov:finite_etale}.
\end{example}

\subsection{Algebraic lemmas}

\begin{lemma}\label{L:statement:13.3}\label{L:cov:radical_stability}
If a derivation $D$ of a $\Q$-algebra $R$ preserves an ideal $J$, then it preserves $\sqrt J$.
\end{lemma}
\begin{proof}
For $z^n\in J$, the repeated Leibniz rule gives
\[
 D^n(z^n)=n!(Dz)^n+zh
\]
for some $h\in R$. Modulo $\sqrt J$ the left side and $z$ vanish. Since $n!$ is invertible, $(Dz)^n=0$ in the reduced quotient, hence $Dz\in\sqrt J$.
\end{proof}

\begin{lemma}\label{L:statement:13.4}\label{L:cov:relative_derivations}
Let $C\to R$ be finite, where $R$ is a reduced Noetherian $\Q$-algebra. Then $\der_C(R,R)=0$.
\end{lemma}
\begin{proof}
Let $D$ be $C$-linear and let $\mathfrak p$ be a minimal prime of $R$. The localization $R_{\mathfrak p}$ is a field. Localizing $D$ shows that $D(\mathfrak p)\subset\mathfrak p$, because elements of $\mathfrak p$ become zero and the kernel of $R\to R_{\mathfrak p}$ is $\mathfrak p$. The descended derivation on $R/\mathfrak p$ extends to its fraction field $K_{\mathfrak p}$. This is a finite extension of
\[
 \operatorname{Frac}\bigl(C/(\mathfrak p\cap C)\bigr).
\]
It is separable. Differentiating a minimal polynomial gives $P'(z)D(z)=0$ with $P'(z)\ne0$ in a field, so $D(z)=0$. This holds at every minimal prime. Their intersection is zero, whence $D=0$.
\end{proof}

\begin{remark}\label{L:statement:13.5}\label{L:cov:der_not_omega}
The conclusion does not imply $\Omega_{R/C}=0$. For $C=k[z^2]\subset R=k[z]$, one has $\der_C(R,R)=0$ but
\[
 \Omega_{R/C}\cong R/(z)\,dz\ne0.
\]
The second connection argument below is therefore essential.
\end{remark}

\begin{lemma}\label{L:statement:13.6}\label{L:cov:differential_simplicity}
On a connected smooth finite-type scheme over a characteristic-zero field, an ideal stable under all local vector fields is either zero or the unit ideal. For a smooth symplectic scheme, stability under Hamiltonians is sufficient.
\end{lemma}
\begin{proof}
It suffices to work after a field extension and locally at a closed point of a putative nonempty proper zero locus. In regular completed local coordinates the extended ideal in $k[[z_1,\ldots,z_n]]$ is stable under all partial derivatives. A nonzero element of smallest order cannot have positive order because a nonzero derivative of its lowest homogeneous part has smaller order. Thus the ideal contains a unit. Faithful flatness of completion gives the local assertion, and connectedness gives the global assertion. The symplectic anchor identifies $\Omega^1$ with the tangent sheaf, and the differentials $dh$ generate $\Omega^1$. Hence Hamiltonians generate the tangent sheaf as an $\cO$-module.
\end{proof}

\begin{lemma}\label{L:statement:13.7}\label{L:cov:connection_free}
A coherent module admitting a connection along all vector fields on a smooth characteristic-zero scheme is locally free. Integrability is unnecessary here.
\end{lemma}
\begin{proof}
Locally write the base as $\Spec C$ and the module as $M$. For a derivation $D$, the connection gives a semilinear automorphism
\[
 c\mapsto c+\epsilon D(c),\qquad
 m\mapsto m+\epsilon\nabla_D(m)
\]
over the dual numbers. Naturality and base change of Fitting ideals show
\[
 D\bigl(\Fitt_j(M)\bigr)\subset\Fitt_j(M).
\]
On a connected component Lemma~\ref{L:cov:differential_simplicity} makes each Fitting ideal either zero or the unit ideal. If the generic rank is $r$, then $\Fitt_{r-1}(M)=0$ and $\Fitt_r(M)=C$. The local-freeness criterion for Fitting ideals proves the result. See \cite[Tags 07Z6 and 07ZD]{Stacks}.
\end{proof}

\subsection{Descent of target Hamiltonians}

\begin{proof}[Proof of Theorem~\ref{L:cov:finite_etale}]
Work on an affine open of $Y$ where $L$ is closed and write
\[
 Y=\Spec A,\quad X=\Spec B,\quad L=\Spec C,\quad
 C=A/I,\quad J=\sqrt{IB},\quad R=B/J.
\]
Here $I$ is Poisson and $C$ is smooth symplectic. For $a\in A$, the target Hamiltonian $\{f^*a,-\}$ preserves $IB$, hence $J$ by Lemma~\ref{L:cov:radical_stability}. Let $\delta_a$ denote the induced derivation of $R$. If $a\in I$, this derivation kills the image of $C$, so Lemma~\ref{L:cov:relative_derivations} gives $\delta_a=0$. Thus $\delta_a$ depends only on $c=a\bmod I$. The inherited identities are
\begin{align}
 \delta_{cd}&=c\delta_d+d\delta_c, &
 \delta_c(d)&=\{c,d\}_C, &
 [\delta_c,\delta_d]&=\delta_{\{c,d\}_C}.
 \label{L:cov:lift_identities}
\end{align}
These are identities for lifts of target Hamiltonians. No source bracket on $R$ is asserted.

The first identity defines a $C$-linear map
\[
 \Omega^1_{C/k}\longrightarrow\der_k(R),\qquad dc\longmapsto\delta_c.
\]
Compose with the inverse of the symplectic anchor on $C$. For every vector field $V$ this gives a derivation $\nabla_V$ of $R$, satisfying
\[
 \nabla_V(cr)=V(c)r+c\nabla_V(r).
\]
Thus $R$ has a multiplicative connection. The Jacobi identity makes it integrable, although local freeness uses only its existence. Lemma~\ref{L:cov:connection_free} proves that $R$ is finite locally free over $C$.

Multiplicativity also defines a connection on the finite $C$-module $\Omega_{R/C}$ by
\begin{equation}\label{L:cov:omega_connection}
 \nabla_V(r\,ds)=\nabla_V(r)\,ds+r\,d\bigl(\nabla_V(s)\bigr).
\end{equation}
The relative relation $dc=0$ is respected because $d(\nabla_Vc)=d(Vc)=0$ for $c\in C$. Lemma~\ref{L:cov:connection_free} applies again. Over the fraction field of a connected base component, the algebra $R$ becomes a finite reduced characteristic-zero algebra, hence a product of separable field extensions. Its relative differentials vanish. The locally free module $\Omega_{R/C}$ therefore has generic rank zero and is zero everywhere.

Consequently $R$ is finite flat and unramified over $C$, hence finite \etale{}. See \cite[Tag 08WD]{Stacks}. All constructions are canonical and glue over locally closed charts of $L$.
\end{proof}

\subsection{The source-top portion is a complete cover}

\begin{corollary}\label{L:statement:13.8}\label{L:cov:top_components}
Assume in addition that $X$ is reduced and irreducible, of even dimension, and generically symplectic. Let $S\subset X$ be its smooth nondegeneracy locus. Then
\[
 E\cap S\subset E=(X\times_YL)_{\red}
\]
is open and closed. In particular $E\cap S\to L$ is finite \etale{}.
\end{corollary}
\begin{proof}
The complement $X\setminus S$ is stable under every Hamiltonian derivation. Indeed, the singular locus is defined by the relevant radical of Fitting ideals of $\Omega_{X/k}$. Lie differentiation preserves these ideals. On the smooth locus Hamiltonians preserve the Poisson tensor, hence its rank-degeneracy ideal. Lemma~\ref{L:cov:radical_stability} permits reduction and taking the closed union with the singular locus.

Thus the ideal of $(X\setminus S)\cap E$ is stable under the descended target Hamiltonians. Since $E\to L$ is \etale{}, lifts of base vector fields generate all vector fields on $E$ locally. Apply Lemma~\ref{L:cov:differential_simplicity} on each connected component of the smooth scheme $E$. The stable closed subset is either empty or the whole component. This proves the assertion.
\end{proof}

In particular, a source-top recipe which is empty generically over a connected leaf is empty everywhere on that leaf. Conversely every nonempty component of its inverse image covers the whole leaf. The corollary does not identify these components with source symplectic leaves. Example~\ref{L:cov:radical_counterexample} would contradict that stronger assertion.

\begin{proposition}\label{L:statement:13.9}\label{L:cov:generic_extension}
Let $L$ be smooth and connected, and let $E_1,E_2\to L$ be finite \etale{}. An isomorphism of their covers over a dense open subset of $L$ extends uniquely over $L$.
\end{proposition}
\begin{proof}
On an affine normal open of $L$, each finite \etale{} algebra is normal and is the integral closure of the base in its generic finite separable algebra. The generic isomorphism identifies these integral closures. Uniqueness makes the local extensions agree on overlaps.
\end{proof}

The datum in this proposition is an isomorphism of generic algebras, not equality of generic geometric cardinalities. For instance, over ${\Gm}^2_{t,s}$ the double covers $z^2=t$ and $z^2=s$ have two geometric points in each fibre but different generic field extensions. This distinction is indispensable for permutation descent and finite-field counts.

\begin{remark}[Characteristic]\label{L:statement:13.10}\label{L:cov:characteristic}
Characteristic zero enters radical stability and separability. In the application below the quiver data are integral, the signed resultant frames and residue formulas are rational, and the packet assignments are defined over $\Q$. Their uniquely extended isomorphisms are also defined over $\Q$, by uniqueness and descent. For a fixed total degree, the finitely many schemes and maps therefore admit a common model over $\Z[1/N]$ for some positive integer $N$. Enlarging $N$ spreads the needed finiteness, \etale{} properties and isomorphisms. We make no uniform assertion for all small positive characteristics from the characteristic-zero Hamiltonian argument alone.
\end{remark}

\section{Marked recipes and the global deletion recursion}\label{L:section:14}
\label{L:rec:section}

For the unmarked partition $\mathfrak p$, write $F=F_{\mathfrak p}$
as in \eqref{L:src:original-deletion}. A point of $F$ is on the open
leaf of the source and maps to a lower leaf of the ambient space.
We shall partition $F$ into locally closed pieces. Each piece will be
the complement of a new deletion in the open leaf of a smaller
standard source. The construction remembers which colours met at
each point. This information determines a finite cover even when two
packets have equal total length.

\subsection{Current colours and admissible recipes}

Let $J$ be the set of current colours of a standard source. A colour $j$ has multiplicity $d_j$, a vector $\lambda_j$ and a level $r_j$. A non-null bubble has $r_j=1$ and $\lambda_j$ equal to its whole degree. A null bubble has $\lambda_j=\delta$ primitive null and occurrence degree $r_j\delta$. Initially, in an unmarked partition, equal degrees on a fixed null ray form one colour. Later stages may retain several distinct marked colours with equal numerical data.

The matching line has self orders and cross pairings
\begin{equation}\label{L:rec:data}
 \ell_j=1-\frac12\lambda_j^tC\lambda_j,
 \qquad g_{jk}=-\lambda_j^tC\lambda_k\quad(j\ne k).
\end{equation}
For each new set of colours we use the ordinary chart of the
levelled model in Definition~\ref{L:src:construction}, with the
matching line and the finite dual of the contracted ideal. The construction preserves
$r_j>1\Rightarrow\ell_j=1$. Indeed, the only new colours below are
on null rays. The two degrees to keep track of are
\begin{equation}\label{L:rec:degrees}
  \alpha=\sum_{j\in J}r_jd_j\lambda_j,\qquad
  m=\sum_{j\in J}d_j .
\end{equation}
The first is the ambient degree and the second is the number of
particles. On support spaces the map sends a tuple of effective
divisors $(D_j)_j$ to $\sum_j r_j\lambda_j D_j$. In particular its
inverse image of $\alpha[0]$ has underlying set the single support
tuple $(d_j[0])_j$. We always take reduced fibres when using this
observation to count points.

Fix a lower ambient leaf $L_{\mathfrak q}$ and let
$U_{\mathfrak q}\subset L_{\mathfrak q}$ be the dense open set on
which its coarse particles have pairwise distinct curve supports.
After ordering those particles, factorization assigns each parent
occurrence to the unique coarse site at its support. Its packet at
that site has total degree equal to the prescribed coarse degree.
The rank is additive over these disjoint sites by
Lemma~\ref{L:src:block-rank}. Propositions~\ref{L:src:strict-exclusion}
and~\ref{L:src:null-fiber} give the following possibilities for a
point on the parent top.
\begin{enumerate}[label=(\roman*)]
\item A strict target bubble is the image of a singleton packet.
\item A null target bubble $N\delta$ is the image of null particles on that same primitive ray, with the same physical point $(c,u)$, and with at most one occurrence of each current colour in the packet.
\end{enumerate}
Here $(c,u)$ denotes a point of the physical cylinder
$\A^1_c\times{\Gm}_u$. At a separated pair with spectators,
\eqref{L:src:deleted-phase-equation} converts the raw coordinates to
this cylinder. Equality requires both support and phase to agree.
For marked colours we justify the same two rules below, keeping the
colours distinct throughout the rank calculation.

\begin{definition}\label{L:statement:14.1}\label{L:rec:recipe}
For a primitive null ray $\delta$, let $J_\delta\subset J$ be its current colours. A packet mark is a nonempty subset $T\subset J_\delta$. Its level is
\[
 R_T=\sum_{j\in T}r_j.
\]
A recipe $\rho$ consists of nonnegative multiplicities $d_T$ satisfying
\begin{equation}\label{L:rec:conservation}
 d_j=\sum_{T\ni j}d_T\qquad(j\in J_\delta)
\end{equation}
on every null ray, with all strict colours unchanged as singleton packets. Its coarse output is the unmarked partition obtained by forgetting packet marks and collecting equal ambient degrees. We consider only recipes with coarse output $\mathfrak q$.
\end{definition}

Different subsets $T,T'$ remain different current colours even if
$R_T=R_{T'}$. Equation~\eqref{L:rec:conservation} counts each occurrence
once. In particular
\[
 \sum_T R_Td_T=\sum_{j\in J_\delta}r_jd_j,\qquad
 \sum_{j\in J_\delta}d_j-\sum_Td_T=\sum_T(|T|-1)d_T
\]
on each ray. We call a recipe \emph{nontrivial} when at least one of
these differences is positive. A recipe specifies multiplicities of
packet types. Labelings of the individual occurrences are auxiliary
and contribute no separate summands to the recursion. The number of
possible subsets is finite, and each $d_T$ is bounded by
$\min_{j\in T}d_j$.

\subsection{The marked source exists independently of its interpretation}

Construct $\widetilde Z_\rho$ by the same standard matching and finite-dual construction, with current colours
\[
 (\lambda_T,r_T,d_T,\ell_T)=(\delta,R_T,d_T,1)
\]
on null rays and unchanged strict colours. Cross pairings are those of~\eqref{L:rec:data}. Distinct marked colours on the same null ray have pairing zero, regardless of their levels.

Within each coarse type $(\delta,R)$, fully label its null occurrences.
Let $A_{\mathrm{lab}}$ be the actual standard ordinary algebra after
all these splittings, leaving the strict factors unchanged.
Propositions~\ref{L:src:null-cloning} and~\ref{L:src:marked-quotient} give
\begin{equation}\label{L:rec:invariant_rings}
 \cO(\widetilde Z_\rho^\circ)=A_{\mathrm{lab}}^{W_\rho},
 \qquad
 \cO(\widetilde Z_{\mathfrak q}^\circ)=A_{\mathrm{lab}}^{W_{\mathfrak q}},
 \qquad W_\rho\subset W_{\mathfrak q}.
\end{equation}
For one coarse null type the groups are
\[
 W_\rho=\prod_{T:R_T=R}\mathfrak S_{d_T},
 \qquad
 W_{\mathfrak q}=\mathfrak S_{\sum_{T:R_T=R}d_T}.
\]
For the whole partition take products of the displayed groups over
$(\delta,R)$. The construction uses equality of the bounded modules
for every bound. In particular both invariant rings carry the global
brackets of their respective matching constructions.

\begin{proposition}\label{L:statement:14.2}\label{L:rec:child_cover}
The inclusion in~\eqref{L:rec:invariant_rings} defines a finite surjective Poisson morphism
\[
 \pi_\rho:\widetilde Z_\rho^\circ\longrightarrow
 \widetilde Z_{\mathfrak q}^\circ.
\]
Consequently
\[
 \tau_\rho=\sigma_{\mathfrak q}\circ\pi_\rho:
 \widetilde Z_\rho^\circ\longrightarrow Y_{\mathfrak q}
\]
is finite and globally Poisson. Its inverse image
\[
 C_\rho=\tau_\rho^{-1}(L_{\mathfrak q})
\]
is a dense finite \etale{} cover of $L_{\mathfrak q}$ and lies in
$S_\rho=(\widetilde Z_\rho^\circ)^{\topl}$.
\end{proposition}
\begin{proof}
For an element of $A_{\mathrm{lab}}^{W_\rho}$, its orbit polynomial under $W_{\mathfrak q}$ is monic and has coefficients in $A_{\mathrm{lab}}^{W_{\mathfrak q}}$. The extension is integral and of finite type, hence finite, and lying-over gives surjectivity. Equal coarse data have identical interaction and Poisson data, so the group acts by Poisson automorphisms. No normality of the algebra and no normality of the subgroup is required.

The composite is finite Poisson by Theorem~\ref{L:src:ordinary-comparison}.
The leaf~$L_{\mathfrak q}$ is the open symplectic leaf of~$Y_{\mathfrak q}$. Its inverse image is an open subset of the
reduced source, so Theorem~\ref{L:cov:finite_etale} applies
without any additional reduction. This open is dense by
surjectivity and irreducibility. Since it is \etale{} over the
smooth leaf, it is smooth. At each of its points the differential
is an isomorphism carrying the source tensor to the nondegenerate
target tensor. This proves containment in $S_\rho$.

The cover has constant geometric degree
\begin{equation}\label{L:rec:cover_degree}
 [W_{\mathfrak q}:W_\rho]=
 \prod_{\delta,R}
 \frac{(\sum_{T\subseteq J_\delta:\, R_T=R}d_T)!}
      {\prod_{T\subseteq J_\delta:\, R_T=R}d_T!}.
\end{equation}
Indeed, over $U_{\mathfrak q}$ the unmarked comparison is an
isomorphism. Ordering the occurrences of each coarse null type
identifies the remaining fibre with $W_\rho\backslash W_{\mathfrak q}$.
One may then use connectedness of $L_{\mathfrak q}$ and the
local constancy of the degree of a finite \etale{} map.
\end{proof}

\subsection{The deletion in a marked child}

\begin{definition}\label{L:statement:14.3}\label{L:rec:marked_deletion}
Inside $S_\rho$, take every pair of distinct current marked null colours on the same primitive ray. On the chart where all other particle supports are separate, impose equality of their physical cylinder points. Let $F'_\rho$ be the finite union of the reduced closures of these families inside $S_\rho$.
\end{definition}

\emph{Distinct marks can have equal numerical levels.} They must still occur in this deletion. For the original unmarked source, equal levels on the same ray were already one colour. Thus this definition specializes to the original unequal-level deletion $F$ without changing it.

\begin{proposition}\label{L:statement:14.4}\label{L:rec:child_deletion}
For the marked child constructed above,
\begin{equation}\label{L:rec:child_top_complement}
 C_\rho=S_\rho\setminus F'_\rho.
\end{equation}
The same assertion holds for any current marked parent constructed by~\eqref{L:rec:invariant_rings}, with its finite map to the coarse ambient closure.
\end{proposition}
\begin{proof}
We first determine the possible packets over the support-separated
part of a lower ambient leaf. Factorization reduces the question to
one coarse bubble. The proof of Proposition~\ref{L:src:strict-exclusion}
applies with separate names for equal-level null colours. To see this,
in the case with no interacting pair of higher levels the weight
bound depends only on the sum of the selected degrees. In the
remaining case an interacting pair of higher colours still has
equal occupied fractions in weights zero and one. Splitting a colour
preserves its interaction with every occurrence of the other colour.
The relative phase torus of a chosen interacting pair therefore
still gives the contradiction at a smooth symplectic point.
Thus a strict target accepts only its singleton packet.

For a null target of degree $N\delta$ repeat the product calculation
in \eqref{L:src:null-product}. Off-ray elementary constituents have
total degree $M\delta$. If $M>0$, their factor at the given point
has rank two in a space of dimension $2M|\delta|>2$, by
Proposition~\ref{L:src:null-fiber}. This precludes a point of the
source top. The remaining pure null block has source
\[
 \prod_j\Sym^{b_j}(S_{r_j}),
 \qquad S_{r_j}=\A^1\times\Gm,
 \quad\{c,u\}=u/r_j,
\]
where $b_j$ counts occurrences of the current colour $j$ at this site.
The map on this product is $(B_j)_j\mapsto\sum_jr_j B_j$ by
\eqref{L:src:null-cycle-comparison}. Since all coefficients are positive,
the unique geometric point above $N[(c,u)]$ has
$B_j=b_j[(c,u)]$ for every $j$. The rank there is
$2\#\{j:b_j>0\}$, whereas the generic rank is $2\sum_jb_j$.
Equality is equivalent to $b_j\le1$ for every current colour.
In this case the block is a product of smooth cylinders. This
explains why equal levels of different marks must be tested separately.

Now take a source-top point above a lower leaf.
Corollary~\ref{L:cov:top_components} places it in a complete finite
\etale{} cover of that leaf. The preimage of the support-separated
open is dense in every component. There at least one packet is
multiple, since the lower leaf has smaller dimension than
$L_{\mathfrak q}$. Pick two of the distinct current colours in it.
Keep the corresponding physical cylinder points equal. In the
local product, a deformation sending each other support $c_a$ to
$c_a+t h_a$, with distinct nonzero constants $h_a$, separates
the other members of the packet and also every other multiple
packet for general $t$. Keep the phases fixed in the block
coordinates. The frames between disjoint blocks change by units.
The original point lies in the top, which is open, so this curve
near $t=0$ exhibits it as a specialization of a chosen-pair family.
Closedness of $F'_\rho$ in $S_\rho$ gives the result on the entire
cover of the lower leaf.

Conversely the cycle formula sends each chosen-pair family to the
leaf obtained by replacing that pair by its sum. Its ambient closure
has dimension $2m(\mathfrak q)-2$ and is Poisson. It misses the
rank-$2m(\mathfrak q)$ open leaf $L_{\mathfrak q}$. The inverse
image of this closed set contains the whole closure of the
chosen-pair family inside $S_\rho$. This proves both inclusions
in~\eqref{L:rec:child_top_complement}. The argument used finiteness,
global Poisson compatibility and the generic packet description.
These properties apply to every marked parent arising from the
invariant rings in~\eqref{L:rec:invariant_rings}.
\end{proof}

The deformation is needed because distinct coarse supports can still
carry several multiple packets at once.

\subsection{The corresponding piece in the original source}

Set
\begin{equation}\label{L:rec:parent_cover}
 E_{\mathfrak p,\mathfrak q}
 =\bigl(\widetilde Z_{\mathfrak p}^\circ
       \times_{Y_{\mathfrak p}}L_{\mathfrak q}\bigr)_{\red}
       \cap S_{\mathfrak p}.
\end{equation}
By Theorem~\ref{L:cov:finite_etale} and Corollary~\ref{L:cov:top_components},
this is finite \etale{} over $L_{\mathfrak q}$. For an already
marked parent the formula uses its finite composite map to the
coarse ambient closure in place of $\sigma_{\mathfrak p}$. On
$U_{\mathfrak q}$ the packet calculation defines a subcover
$E_{\rho,U}$ for each recipe in Definition~\ref{L:rec:recipe}.

\begin{lemma}\label{L:statement:14.5}\label{L:rec:clopen_recipe}
The subcover $E_{\rho,U}$ is open and closed and is preserved by the permutation monodromy of the coarse particles. Its reduced closure $E_\rho$ in $E_{\mathfrak p,\mathfrak q}$ is a union of connected components and is finite \etale{} over $L_{\mathfrak q}$.
\end{lemma}
\begin{proof}
After labelling the coarse particles their supports are disjoint.
The multiplicity of a given parent colour above a given labelled
support is locally constant on this factorization chart. For
example, one can project the finite divisor algebra onto that
support by the idempotent from the Chinese remainder theorem
and take the rank of the resulting direct summand. Each packet
assignment is therefore open and closed. Permutations of the coarse
particles preserve the numbers $d_T$ in~\eqref{L:rec:conservation}.
The union of assignments with a prescribed recipe is invariant
under descent and gives an open-and-closed algebraic subcover.

A finite \etale{} cover of a smooth base is normal. Its connected components are irreducible, and a nonempty open subset of an irreducible component is irreducible. Thus restriction to the dense open $U_{\mathfrak q}$ does not split a component. Closing the selected subcover selects whole components, proving the claim.
\end{proof}

The definition of $E_\rho$ uses the parent map and its current colours.
The child source was constructed independently from the recipe.

\begin{theorem}[Global marked recipe comparison]\label{L:statement:14.6}\label{L:rec:comparison}
For every admissible recipe $\rho$ over $L_{\mathfrak q}$ there is a natural support-compatible isomorphism
\begin{equation}\label{L:rec:main_isomorphism}
 E_\rho\xrightarrow{\ \sim\ }
 (\widetilde Z_\rho^\circ)^{\topl}\setminus F'_\rho
\end{equation}
of finite \etale{} covers of $L_{\mathfrak q}$. It retains the permutation descent data. If there is no admissible recipe, $E_{\mathfrak p,\mathfrak q}$ is empty.
\end{theorem}
\begin{proof}
First work on the finite ordered cover of $U_{\mathfrak q}$. A coarse strict particle keeps its singleton. For a null coarse particle of degree $R_T\delta$ with mark $T$ and physical point $(c,u)$, assign to every $j\in T$ one parent occurrence at the same physical point $(c,u)$.

These assignments are regular in the factorization coordinates. In raw finite-dual frames one uses the fixed derivative/residue changes and the spectator resultant units from the ordinary comparison. The spectators have distinct coarse supports, so these units and their inverses are regular even when the members of the chosen packet coincide.

For the inverse assignment, the coarse support selects its block
and the current colours determine $T$. The reduced null-cycle
comparison recovers the common physical phase $u$. Indeed the
generating polynomial of the ray functions in this block is
$(1+uz)^{R_T}$ in the fixed frame. Its coefficient of $z$ is
$R_Tu$. Thus $u$ is regular in characteristic zero and this
calculation requires no choice of an $R_T$-th root of the full
coordinate. The strict singletons are carried identically in
both directions.

The assignments are inverse and commute with permutations of equal parent colours and equal coarse types. They descend to an isomorphism of algebraic covers
\[
 E_{\rho,U}\cong C_\rho|_{U_{\mathfrak q}}.
\]
By Lemma~\ref{L:rec:clopen_recipe} and Proposition~\ref{L:rec:child_cover}, both sides extend as finite \etale{} covers of the whole smooth leaf. Proposition~\ref{L:cov:generic_extension} extends the generic isomorphism uniquely. Proposition~\ref{L:rec:child_deletion} identifies $C_\rho$ with the right side of~\eqref{L:rec:main_isomorphism}.

If there is no recipe, the generic source-top cover is empty. Corollary~\ref{L:cov:top_components} implies that it is empty everywhere on the leaf.
\end{proof}

At this last stage Proposition~\ref{L:cov:generic_extension} uses
normality only of the smooth leaf and its finite \etale{} covers.
The argument allows divisors in the complement of the separated
open and leaves the original source unchanged.

\subsection{A closed finite recursion}

For an original unmarked partition, Theorem~\ref{L:src:top-comparison} and the ambient leaf partition give
\begin{equation}\label{L:rec:decomposition}
 F=\bigsqcup_{\mathfrak q\text{ lower than }\mathfrak p}
     \ \bigsqcup_{\rho\text{ over }\mathfrak q}E_\rho.
\end{equation}
These are locally closed pieces. The same statement applies to the deletion in a marked parent by Proposition~\ref{L:rec:child_deletion}.

\begin{theorem}[Finite intrinsic-top recursion]\label{L:statement:14.7}\label{L:rec:recursion}
Fix a total degree. The deletion in every standard marked parent has a finite recursion in terms of top loci of explicitly determined standard marked intrinsic sources. On the fibre where all supports are zero, and over any common finite field of good characteristic for the comparisons in this degree,
\begin{equation}\label{L:rec:count_recursion}
 \#F_0(\mathbb F_q)
 =\sum_{\rho\text{ nontrivial}}
 \left(
 \#(S_\rho)_0(\mathbb F_q)
 -\#(F'_\rho)_0(\mathbb F_q)
 \right).
\end{equation}
Successive application terminates. In particular the original deletion count is a finite integral linear combination of intrinsic top counts in this marked category.
\end{theorem}
\begin{proof}
Theorem~\ref{L:rec:comparison} applied to~\eqref{L:rec:decomposition} gives~\eqref{L:rec:count_recursion}, because the isomorphisms respect support. A recipe replaces nonempty packets by their total degrees. At least one packet has at least two members if the recipe is nontrivial. Hence the number of particles strictly decreases, while the total degree is preserved. Induction on this nonnegative integer proves termination.

At each step retain the packet marks as distinct colours. By~\eqref{L:rec:invariant_rings} the new source is again a standard marked source with a finite Poisson map defined everywhere. The complement of its deletion in its open leaf may cover the coarse leaf with degree greater than one. Proposition~\ref{L:rec:child_deletion} and Theorem~\ref{L:rec:comparison} therefore apply again with the marks retained.

We spell out the arithmetic step. All generic assignments use signed
resultant frames over $\Q$. A Galois conjugate of an extended
comparison agrees with it over the separated open, so uniqueness in
Proposition~\ref{L:cov:generic_extension} descends the comparison.
The same argument applies to the open-and-closed subcovers, since the
recipe is determined by the invariant multiplicities $d_T$. In a fixed
degree there are only finitely many initial partitions, and the finite
branching and strict descent just proved give only finitely many
subsequent marked data.

Choose models of these schemes, their locally closed immersions,
the support maps, the comparisons and their inverses over one
$\Z[1/N_0]$. Enlarge $N_0$ so the morphisms compose as required,
the finite \etale{} covers remain finite \etale{}, and every
coefficient $R_T$ used for phase recovery is a unit. The failure
of a finite constructible partition to be disjoint or exhaustive has
constructible image on the base. Here these images miss the generic
point. Inverting finitely many further primes removes them. This
spreads the decompositions, as well as the individual isomorphisms in
Remark~\ref{L:cov:characteristic}. All leaf and top loci on these
fibres mean the reductions of the indicated characteristic-zero
loci. We have no need to reclassify Hamiltonian orbits in positive
characteristic.

Base change to the zero-support point preserves the comparisons
by \eqref{L:rec:degrees}. Taking rational points now proves
\eqref{L:rec:count_recursion} over every remaining finite field and
every finite extension. More explicitly, for a rational point $x$
of the coarse leaf, a cover contributes the number of fixed points
of Frobenius on its geometric fibre over $x$. Over the separated
open this is the number of packet assignments fixed under the
permutation of the coarse particles. Formula~\eqref{L:rec:cover_degree}
counts all assignments before taking fixed points.
\end{proof}

\begin{remark}[Current marks and historical overlap]\label{L:statement:14.8}\label{L:rec:history}
At a later stage a colour is its current packet name. Two distinct
current colours can share an original colour and still fuse in the next
step. Each packet may use at most one occurrence of each current colour.
\end{remark}

\section{Counting individual leaves}\label{L:section:15}
\label{L:ex:section}

On the zero-support fibre all positions coincide. On a single null ray the remaining data are configurations of phases, and Frobenius may permute the points of each colour. We first count these configurations directly. For general symmetric quivers, Corollary~\ref{L:ex:leaf_arithmetic} combines the marked recursion with the open-leaf count of \chapref{D}. Throughout, a subscript~$0$ denotes the fibre over the divisor supported at zero.

\subsection{All configurations on one null ray}

Suppose all current colours lie on the same primitive null ray.
By Corollary~\ref{L:src:pure-null} and the vanishing cross pairings the
ordinary source is $\prod_j\Sym^{d_j}(S_{r_j})$. The top requires
distinct cylinder points within each colour. After deletion the
point sets for different colours are also disjoint. Indeed the pair
diagonals in the labelled product are closed, and their images under
the finite permutation quotient are closed. On each such diagonal
with the other points in the top it is possible to separate all
other supports by changing their curve coordinates. Hence these
closed sets on the top are exactly the closures in the deletion.

\begin{proposition}\label{L:statement:15.1}\label{L:ex:null_product}
Let~$a_{\mathbf d}(q)$ count the~$\mathbb F_q$-points that remain in the open leaf of this marked product of symmetric powers after deletion and restriction to zero support. Set~$a_{\mathbf 0}(q)=1$.
For the split configuration models one has
\begin{equation}\label{L:ex:closed_points}
 \sum_{\mathbf d}a_{\mathbf d}(q)\prod_j y_j^{d_j}
  =\prod_{x\in|(\Gm)_{\mathbb F_q}|}
            \left(1+\sum_j y_j^{\deg x}\right).
\end{equation}
Here the product ranges over closed points. For an unmarked
partition this gives the count on the corresponding ambient leaf
whenever the comparison is defined over the field.
\end{proposition}
\begin{proof}
At zero support every physical point is specified by its phase.
A rational point of an unordered configuration is a Frobenius-stable
set of geometric phases. Each orbit can either be omitted or be used
in its entirety in exactly one current colour. It contributes its
length to the degree in that colour. Multiplying these choices proves
\eqref{L:ex:closed_points}. Equivalently, each colour gives a monic
squarefree polynomial with nonzero constant term, and the
polynomials for different colours are pairwise coprime.
\end{proof}

For one colour the product is
\[
 \frac{Z(\Gm,y)}{Z(\Gm,y^2)}
      =\frac{(1-y)(1-qy^2)}{(1-qy)(1-y^2)} .
\]
Indeed $1+y^a=(1-y^{2a})/(1-y^a)$ and the degree-$n$ coefficient
of $Z(\Gm,y)$ for $n>0$ counts the $(q-1)q^{n-1}$ monic
polynomials of degree $n$ with nonzero constant term. Keeping
closed points of all degrees in this product will be important
even in the examples with two particles.

\subsection{The smallest unequal-level deletion}

Let $S=\A^1_c\times{\Gm}_u$ and take the partition $\{\delta,2\delta\}$. The source is $S\times S$, and its top is the whole product. Its map is the weighted-cycle map
\[
 (P,Q)\longmapsto [P]+2[Q].
\]
The deletion is the diagonal $P=Q$. Thus on the all-zero support fibre, writing $g=q-1$,
\[
 \#(S\times S)_0=g^2,\qquad \#F_0=g,\qquad
 \#\bigl((S\times S)\setminus F\bigr)_0=g(g-1).
\]
The two particles can have the same curve coordinate and different phases and still lie in the retained set.

\subsection{A repeated original colour in \texorpdfstring{$\{\delta,\delta,2\delta\}$}{the partition (1,1,2)}}
\label{L:ex:112}

The source is~$\Sym^2(S)\times S$. Its open leaf consists of $([P_1]+[P_2],Q)$ with $P_1\ne P_2$. The original deletion is
\begin{equation}\label{L:ex:112_F}
 F=\{([P_1]+[P_2],Q):P_1\ne P_2, Q=P_1\text{ or }Q=P_2\}.
\end{equation}
Sending the point to the fused point $Q$ and the remaining point gives
\[
 F\cong(S\times S)\setminus\Delta.
\]
In recipe notation the child colours are $\{j_1,j_2\}$ of level $3$ and $\{j_1\}$ of level $1$. They are distinct colours at this step even though both contain~$j_1$. The child deletion is its diagonal. Therefore
\[
 \#F_0=g^2-g.
\]
The subtracted child diagonal would give two equal occurrences of the
original colour $j_1$ and hence leave the parent top. The recursion
uses the comparison of the child open with a piece of the parent.
It requires no embedding of the entire child in the parent.
Before deletion the open leaf of the parent has~$g^3$ points at zero support
by the degree-two and degree-one terms of the one-colour product.
The ambient leaf therefore contributes $g^3-g^2+g$.

\subsection{Equal numerical outputs from \texorpdfstring{$\{\delta,2\delta,3\delta\}$}{the partition (1,2,3)}}
\label{L:ex:123}

The parent source is $S^3$. The recipe $\{1,2\}\mid\{3\}$ produces two level-$3$ particles with different marks. Its child is the marked $S\times S$, and
\[
 E_\rho\cong(S\times S)\setminus\Delta.
\]
The map to the unmarked $\{3\delta,3\delta\}$ leaf has degree two. On the zero-support fibre the marked open has $g(g-1)$ rational points. The unmarked top consists of squarefree degree-two cycles on $\Gm$, including Frobenius-conjugate pairs, and has $g^2$ rational points. Indeed monic quadratics with nonzero constant term number $q(q-1)$, and precisely $q-1$ are repeated-root cycles. Thus
\[
 \#E_{\rho,0}=g(g-1),\qquad
 \#L_{\{3\delta,3\delta\},0}=g^2.
\]
The geometric degree alone therefore fails to determine the rational
point count of the cover.

For instance, a quadratic irreducible over $\mathbb F_q$ defines
a rational point of the unmarked leaf above which Frobenius
interchanges the two assignments. A split squarefree quadratic has
two rational lifts. These two cases give respectively
$(q^2-q)/2$ and $g(g-1)/2$ unmarked points, accounting for $g^2$
in total.

The full parent deletion is the union of its three pair diagonals. Their common intersections are the total diagonal. Equivalently it has three two-packet pieces and one total-collision piece. Hence
\[
 \#F_0=3g(g-1)+g=3g^2-2g.
\]

\begin{center}
\begin{tabular}{rrrrr}
\toprule
$q$ & marked $3+3$ & unmarked $3+3$ & $F_{\{1,1,2\}}$ & $F_{\{1,2,3\}}$\\
\midrule
11 & 90 & 100 & 90 & 280\\
13 & 132 & 144 & 132 & 408\\
17 & 240 & 256 & 240 & 736\\
\bottomrule
\end{tabular}
\end{center}
These entries also result from direct enumeration of squarefree monic
quadratics, retaining irreducible quadratics as rational cycles.
They test permutation descent and the child deletion rule. Subtraction
from $g^3$ leaves $g(g-1)(g-2)$ points, as expected for three
ordered distinct phases.

\subsection{From the open-leaf series to each ambient leaf}
\label{L:ex:conjectural_boundary}

Each step of Theorem~\ref{L:rec:recursion} requires the count on the open leaf of the current source before deletion. We identify its matrix in the convention of \chapref{D}. For a current datum~$s$ write
$\mathbf d_s=(d_j)_{j\in J_s}$, $m_s=\sum_jd_j$, and put
\begin{equation}\label{L:ex:current_matrix}
 B_s=(\lambda_j^t C\lambda_k)_{j,k\in J_s},\qquad
 C_s=\diag(r_j) B_s,\qquad A_s=C_s^t .
\end{equation}
The diagonal of $C_s$ is $2-2\ell_j$, since $r_j>1$ implies
$(B_s)_{jj}=0$. Its off-diagonal entries at an interacting pair
are $-r_jg_{jk}$ and $-r_kg_{jk}$. In particular the edge
multiplicity in the valued matrix convention is
$\gcd(r_j,r_k)g_{jk}=\nu_{jk}$ of \eqref{L:src:valued-data}.
The row of $A_s$ at a real colour $i$ therefore uses the levels
of its neighbors. Equal numerical degrees with different marks
index different rows and columns.

Let $I_s(\mathbf x,t)$ denote the normalized open-leaf series of
Theorem~\ref{D:statement:1.2} for the matrix $C_s$ with these levels.
Its variables record physical multiplicities. Thus the ambient
degree of a monomial $\mathbf x^{\mathbf n}$ is
$\sum_jn_jr_j\lambda_j$, whereas the exponent of $q$ removed in
normalizing its count is $\sum_jn_j$. We keep these two gradings
separate. For the initial unmarked datum set $F'_s=F_{\mathfrak p}$.
For any marked datum use Definition~\ref{L:rec:marked_deletion}.

\begin{corollary}[Individual leaf counts]\label{L:statement:15.2}\label{L:ex:leaf_arithmetic}
Fix an ambient degree~$\alpha$ of the symmetric quiver. For the finitely many current data and subdegrees reached by the recursion, use the standard matching charts with properties \textup{(M1)--(M3)} of Section~\ref{D:section:2}. Work over a common split good reduction for these charts, their comparisons and Theorem~\ref{L:rec:recursion}. Starting with an unmarked partition~$\mathfrak p$ of~$\alpha$, put~$t=q^{-1}$ and define
\begin{equation}\label{L:ex:leaf_eval}
  a_s(q)=q^{m_s}[\mathbf x^{\mathbf d_s}] I_s(\mathbf x,t)
            -\sum_{\rho\ {\rm nontrivial\ from}\ s}a_\rho(q).
\end{equation}
Each recipe occurs once. Then
\[
 a_s(q)=\#(S_s\setminus F'_s)_0(\mathbb F_q),\qquad
 a_{\mathfrak p}(q)=\#(L_{\mathfrak p})_0(\mathbb F_q).
\]
In particular the same rules count each of the marked covers
after restriction to the zero-support fibre. They apply over
finite extensions of the chosen field.
\end{corollary}
\begin{proof}
Theorem~\ref{L:src:adjoint-comparison} identifies the source with the standard matching chart, and Proposition~\ref{L:src:marked-quotient} retains the marks when several colours have the same null degree. Section~\ref{D:section:2} collects the properties of this model used in the count. For \textup{(M1)} we use Proposition~\ref{B:prop:comparison} and the bounded filtration of~\cite{Symm}. The decomposition in \textup{(M2)} is the empty-growth formula of Section~\ref{B:section:2} and~\cite[Section~2]{SymHopf}. The grading and current calculations in Sections~\ref{B:section:4} and~\ref{B:section:6}, together with the edge exponents of~\cite{Symm}, give \textup{(M3)}.

Theorem~\ref{D:statement:1.2} applied to~\eqref{L:ex:current_matrix} identifies the first term of~\eqref{L:ex:leaf_eval} with~$\#(S_s)_0(\mathbb F_q)$. Indeed the \hyperref[ranktest]{full-rank criterion} in Section~\ref{L:pi:setup} identifies the locus of maximal Poisson rank used there with the smooth nondegeneracy locus~$S_s$ before reduction.

When there are no nontrivial recipes, \eqref{L:rec:decomposition}
gives an empty deletion. Otherwise, all the $a_\rho$ are already
known by induction on $m_s$. The sum on the right of
\eqref{L:ex:leaf_eval} equals $\#(F'_s)_0(\mathbb F_q)$ by
\eqref{L:rec:count_recursion}. Theorem~\ref{L:src:top-comparison}
identifies the resulting complement for the initial partition
with its ambient leaf, preserving support. This proves both
assertions.
\end{proof}

Equivalently, sum
\[
 (-1)^h q^{m_{s_h}}[\mathbf x^{\mathbf d_{s_h}}]
                     I_{s_h}(\mathbf x,q^{-1})
\]
over all paths $s=s_0\to s_1\to\cdots\to s_h$ of nontrivial
recipes, including the path of length zero. Here each term uses
the variables of its last datum. Two paths ending with identical
numerical matrices still give two terms. No degree of a cover
occurs as a multiplier. If one normalizes $a_s$ by $q^{-m_s}$
before applying \eqref{L:ex:leaf_eval}, the summand for $\rho$ must
instead carry the factor $t^{m_s-m_\rho}$.

\subsection{Computing the coefficients in the recursion}

We give the rules specialized to \eqref{L:ex:current_matrix}, so that
the leaf calculation can be performed directly. Write
$\cJ_s=I_s^{-1}=\sum_{\mathbf n}j_{\mathbf n}\mathbf x^{\mathbf n}$
in this subsection, with $j_{\mathbf 0}=1$, and put $u=1-t$.
For $\mathbf n$ in the fundamental cone $A_s\mathbf n\le0$,
multiply the coefficients on the connected components of the
active support. The contribution of an isolated imaginary vertex
of multiplicity $n$ is the coefficient of $z^n$ in
\[
 \begin{cases}
 1-u z/(1-tz^2),&\ell_j=1,\\
 1-u z,&\ell_j\ge2.
 \end{cases}
\]
An isolated real vertex with positive multiplicity cannot be in
the cone. On a connected component $T$ with an edge, take
$-u t^{|T|-1}$ if all of the following hold.
\begin{enumerate}[label=(\roman*)]
 \item Every multiplicity on $T$ is one.
 \item The underlying graph on $T$ is a tree and $g_{jk}=1$
       on every edge.
 \item At least one vertex has level one, and every vertex of
       higher level is a leaf.
\end{enumerate}
Otherwise take zero.

Here is the reduction of the integral condition of
Definition~\ref{D:statement:1.1} to (ii) and (iii). On an oriented
edge $jk$ that condition uses the row
$f_{jk}k_k-f_{kj}k_j$ on the integer lattice with coordinates
$(k_j)$. It requires $\nu_{jk}=1$, one reduced level equal to
one, and surjectivity of the map to all edge coordinates together.
Since $\nu_{jk}=\gcd(r_j,r_k)g_{jk}$, the first two requirements
give $g_{jk}=1$ and one actual level equal to one at every edge.
If a higher vertex $j$ had two neighbors, they would both have
level one. Orient the two edges out of $j$. Their rows would
agree modulo $r_j$, contradicting surjectivity. Conversely,
with (ii) and (iii) the level-one vertices form a connected
subtree. Assigning an integer at one of them, solve successively
for the other integers by the prescribed edge differences.
Each remaining edge ends in a higher leaf whose unknown has
coefficient $\pm1$. This solves all the remaining equations
independently. The reduction uses the special form of $C_s$ in
\eqref{L:ex:current_matrix}.

Outside the cone, choose a real vertex $i$ with
$2n_i>b=\sum_{j\ne i}r_jg_{ij}n_j$. Holding the other
multiplicities fixed, write $j_n$ for the coefficient at $n_i=n$.
The reflection rule is
\begin{equation}\label{L:ex:j_reflection}
 D_n=j_n+u\sum_{a=0}^{n-1}j_a\quad(n\ge0),\qquad
 D_n=0\quad(n<0),\qquad D_n=D_{b-n}\quad(n\ge0).
\end{equation}
Since $b-n_i<n_i$, the right side uses only smaller heights.
After computing $\cJ_s$ through $\mathbf d_s$, invert the series
by $I_{\mathbf 0}=1$ and
\[
 I_{\mathbf n}=-\sum_{\mathbf 0<\mathbf b\le\mathbf n}
                  j_{\mathbf b}I_{\mathbf n-\mathbf b}.
\]
These rules give the formula~$I=P/G$ of Theorem~\ref{D:statement:1.2}, with~$P$ formed from the positive real roots of~$A_s$. The proof in \chapref{D} uses extension by zero from the open leaf, contraction on the fundamental cone and simple reflections. It computes the first term of~\eqref{L:ex:leaf_eval} for each~$s$ independently of the counts on lower leaves.

Since~$A_s=B_s\diag(r_j)$ and only isotropic vertices can have level greater than one, the intrinsic data also lie in the range of Theorem~\ref{E:statement:1.1}. That theorem recovers the same series by summing over leaves, using the marked comparison and the three trace identities for symmetric quivers in Section~\ref{E:sec:inputs}.

\subsection{A mixed example with one real colour}
\label{L:ex:mixed_count}

Let $i$ be a real vertex with simple degree $\varepsilon$ and
let a second vertex with one loop have simple null degree
$\delta$. Join the two by one edge. In degree
$\alpha=\varepsilon+3\delta$ consider the partition
$\mathfrak p=\{\varepsilon,\delta,2\delta\}$.
Name its colours $i,a,b$, in that order. The unique nontrivial
recipe merges $a,b$ into a colour $c$ of level three, giving a
child $\rho$ without further deletions. Formula~\eqref{L:ex:current_matrix}
gives
\[
 C_{\mathfrak p}=
 \begin{pmatrix}2&-1&-1\\-1&0&0\\-2&0&0\end{pmatrix},
 \qquad
 C_\rho=\begin{pmatrix}2&-1\\-3&0\end{pmatrix}.
\]
Use subscripts consisting of the active letters to denote
squarefree coefficients. In the parent,
\[
 j_i=j_a=j_b=-u,\qquad j_{ab}=u^2,\qquad
 j_{ia}=j_{ib}=-ut,\qquad j_{iab}=-ut^2 .
\]
For $i$ alone one has $D_1=0$ in \eqref{L:ex:j_reflection}. For
$ia$ the reflection length is one, so $j_{ia}+u j_a=j_a$.
The edge $ib$ and the full tree are in the fundamental cone.
Inverting through the squarefree degree gives
\begin{align*}
 I_{iab}
 &=-j_{iab}+2(j_i j_{ab}+j_a j_{ib}+j_b j_{ia})
                         -6 j_i j_a j_b\\
 &=ut^2+4u^2t+4u^3=u(2-t)^2 .
\end{align*}
In the child, $j_{ic}=-ut$ and
$I_{ic}=ut+2u^2=u(2-t)$. Consequently
\begin{align*}
 \#(S_{\mathfrak p})_0(\mathbb F_q)&=(q-1)(2q-1)^2,\\
 \#(F_{\mathfrak p})_0(\mathbb F_q)&=(q-1)(2q-1),\\
 \#(L_{\mathfrak p})_0(\mathbb F_q)&=2(q-1)^2(2q-1).
\end{align*}
The same calculation applies to a leaf of a loopless quiver.
Take vertices $1,2,3$, two edges between $1$ and $2$, and one
between $2$ and $3$. Now put $\delta=(1,1,0)$ and
$\varepsilon=(0,0,1)$. The degree $\delta$ is null on its support
and $\varepsilon^{\mathsf T} C\delta=-1$. In particular the
partition $\{\varepsilon,\delta,2\delta\}$ gives precisely the two
matrices above, with the same single merger. The point count
therefore agrees by Corollary~\ref{L:ex:leaf_arithmetic}.

In either example the two partitions have the same ambient degree. Their two normalized
coefficients have been multiplied by $q^3$ and $q^2$, respectively,
because the number of particles drops by one.

\subsection{Three equal particles in a loopless quiver}\label{M:kronecker}
Let $Q_m$ be the $m$-arrow Kronecker quiver, $m=2,3$, with matrix
$C_m$. Put $\beta=(1,1)$ and let $L_m$ be the leaf of degree
$3\beta$ with partition $\{\beta,\beta,\beta\}$. The proper cuts
of $\beta$ have value $m$, so $\beta$ is a particle in both cases.
It is primitive null for $m=2$ and strict for $m=3$. The source
has one colour of level one, with multiplicity three. Its diagonal
entry is $\beta^t C_m\beta=4-2m$. Since no two distinct levels
occur, the deletion locus of Theorem~\ref{L:main:intrinsic} is
empty.

Write $t=q^{-1}$ and $u=1-t$. The one-colour inverse series in
Theorem~\ref{D:th:top} is $1-uz/(1-tz^2)$ for $m=2$ and $1-uz$
for $m=3$. Their reciprocals have cubic coefficients $u^3+ut$
and $u^3$. Restoring the factor $q^3$ in
\eqref{L:ex:leaf_eval} gives
\[
 \#(L_2)_0(\mathbb F_q)=(q-1)^3+q(q-1),\qquad
 \#(L_3)_0(\mathbb F_q)=(q-1)^3 .
\]
The exponent three counts particles, although the ambient degree
has height six. These are counts on individual lower leaves of
$Q_m$. The two one-colour sources have the same total trace series
by Theorem~\ref{B:thm:pbw}. Their open counts distinguish the two
values of the self-pairing.

\subsection{The four leaves in degree \texorpdfstring{$(2,2)$}{(2,2)} of the three-arrow quiver}
\label{L:ex:kronecker}
Let $C=\left(\begin{smallmatrix}2&-3\\-3&2\end{smallmatrix}\right)$
and abbreviate $(a,b)$ by $ab$ in the subscripts and partitions
below. In addition to $10,01$, the only bubble degrees bounded by
$22$ are $11$ and $22$. For $11$ the two proper cuts have value
three. For $22$, up to complement and exchange of the colours, the
cuts $10,20,11$ have values $4,12,2$, respectively. Neither $21$
nor $12$ survives the degree-one obstruction. The two pure double
degrees have negative cuts. All the bubbles in this rectangle are
strict. Thus the closure order is the chain of successive partitions
displayed in the table below, from the largest leaf to the smallest.
There are no null deletions.

Put~$h=q-1$ and work over a common split good reduction as in Corollary~\ref{L:ex:leaf_arithmetic}. The counts on the zero-support fibre are
\[
\begin{array}{lcr}
 \toprule
 \text{Partition}&\dim L_{\mathfrak p}&
           \#(L_{\mathfrak p})_0(\mathbb F_q)\\ \midrule
 \{10,10,01,01\}&8&6h^4+6h^3+2h^2\\
 \{11,10,01\}&6&6h^3+4h^2\\
 \{11,11\}&4&h^2\\
 \{22\}&2&h\\
 \bottomrule
\end{array}
\]
The first row also counts based maps of degree~$(2,2)$ with support at zero by Theorem~\ref{A:statement:1.1} and Proposition~\ref{A:statement:6.2}, on the common arithmetic model of Section~\ref{A:section:6}.

To compute this row, write~$x,y$ for the two variables of the original graph. Modulo $(x^3,y^3)$ the inverse series is
\[
 J=1-u(x+y)-tu(x^2+y^2).
\]
Indeed $j_{11}=j_{22}=0$ by the cone rule. At $21$ the reflection
string has $b=3$ and $n=2$, whence $j_{21}=j_{11}-u j_{11}=t j_{11}=0$ by \eqref{L:ex:j_reflection}.
The same holds at $12$. Expanding $J^{-1}$ gives coefficient
$6u^4+6tu^3+2t^2u^2$ at $22$. For $\{11,10,01\}$ the source
has degree $(1,1,1)$ and matrix
\[
 \begin{pmatrix}-2&-1&-1\\-1&2&-3\\-1&-3&2\end{pmatrix}.
\]
With variable $z$ for $11$, its inverse series modulo
$(z^2,x^2,y^2)$ is
$1-u(z+x+y)-tu(zx+zy)$. The two mixed terms come from reflection
at a real vertex with $b=n=1$. The real pair has edge multiplicity
three, and the full triangle has a cycle. Their cone coefficients
vanish. Inversion gives $6u^3+4tu^2$ at $zxy$.
Finally the source for $\{11,11\}$ is a single two-loop vertex
of degree two, since $(1,1)C(1,1)^t=-2$. Its inverse series is
$1-uz$, giving $h^2$ after normalization is undone. The last
leaf is one punctual cylinder. Proposition~\ref{E:e:many} gives a direct calculation in coordinates of the first row for every number of arrows at least three.

\subsection{Relation to the trace of an intersection complex}

For a finite-field model, the formal trace decomposition is
\begin{equation}\label{L:ex:ic_trace}
 \sum_i(-1)^i\Tr\!\left(\Frob_q\mid H_c^i(Z^{\alpha,\circ}_{\overline{\mathbb F}_q},\IC)\right)
 =\sum_{\mathfrak p}\ 
   \sum_{x\in L_{\mathfrak p}(\mathbb F_q)}
   \Tr\!\left(\Frob_x\mid\IC_x\right),
\end{equation}
with the usual alternating trace on the stalk complex and consistent
normalization of $\IC$. Restricting $\IC$ to a support fibre gives
the corresponding trace formula on that fibre. Replacing an inner sum
by a point count times one stalk polynomial requires a separate
constancy and descent statement.

Corollary~\ref{L:ex:leaf_arithmetic} gives the number of terms in each inner sum on the zero-support fibre. The summands may vary along a leaf because of monodromy. For the three-arrow quiver, Section~\ref{C:section:9} computes the phase characters of the stalks, and Section~\ref{E:section:9} combines them with the four counts in Section~\ref{L:ex:kronecker} to recover the total trace. Section~\ref{E:section:10} gives the calculation in coordinates for any number of arrows at least three.

Throughout the deletion argument the ambient quiver is symmetric. The symmetrizable case of Theorem~\ref{D:statement:1.2} is needed for the marked sources. Its wider range does not extend the deletion argument to arbitrary symmetrizable ambient quivers.

\clearpage\small\LocalAppendix
\section{Local formal checks and reproducibility}\label{L:section:B}
\label{L:app:verification}

The files in the \texttt{verification} directory of the source
archive concern selected algebraic steps in this chapter and \chapref{S}. The
geometric classification and the comparison of projective closures
are outside the scope of the formal checks. The compiler logs and
numerical results below refer to the archived calculations.

The archived November 2026 logs record checks of the three algebraic statements below with Lean 4.19.0, release commit \texttt{6caaee842e94}, and mathlib commit
\begin{center}\small\ttfamily
c44e0c8ee63ca166450922a373c7409c5d26b00b.
\end{center}
Each module was compiled with \texttt{--trust=0} and \texttt{-DwarningAsError=true}, returned exit code zero, and printed the axioms of its public conclusions. The successful outputs contain no \texttt{sorryAx}. The proof files contain no added axiom declaration, \texttt{sorry}, or \texttt{admit}. The printed foundational axioms are subsets of \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\paragraph{Relative derivations.}
The formalized algebraic statement allows a finite-dimensional reduced commutative algebra over a characteristic-zero field, including zero divisors. A separable minimal polynomial and a B\'ezout identity with its derivative prove that a relative derivation vanishes. One does not cancel an arbitrary nonzero element in a non-domain. A further theorem descends uniqueness through an injective generic-fibre embedding when compatible extensions are supplied explicitly. The construction of the geometric inverse image, the connection, the Fitting-ideal argument and the vanishing of the differential module in Theorem~\ref{L:cov:finite_etale} are not formalized by that module.

\paragraph{The radical counterexample.}
In~$\Q[x,y]$ with the bracket~$\{f,g\}=\partial_x f\,\partial_y g-\partial_y f\,\partial_x g$, the second module verifies
\[
 x,y\in\sqrt{(x^2,xy,y^2)},\qquad
 \{x,y\}=1,\qquad
 1\notin\sqrt{(x^2,xy,y^2)}.
\]
It formalizes the obstruction in Example~\ref{L:cov:radical_counterexample}. The statement covers neither the quotient-scheme construction nor all the Poisson axioms.

\paragraph{Termination.}
The third module uses nonempty finite packets and permits permutations of input and output. It derives preservation of total level and every degree component, strict decrease of the particle count for a nontrivial packet operation, and well-foundedness of the resulting relation. Geometric admissibility and the marked comparison are supplied by the mathematical proofs in Section~\ref{L:rec:section}.

\paragraph{Direct counts.}
The two null-cylinder examples in Section~\ref{L:ex:section} were enumerated at $q=11,13,17$, including irreducible quadratics as rational cycles. These computations check the stated examples, not a general closed top-count formula.

\paragraph{Ramified layers and dressing rings.}
For Lemma~\ref{L:src:bounded-generation} the additional Lean sources prove
that taking the common-disk residue height commutes with clipping and
that the sum of the clipped loss exponents equals the full loss for
every bound. They also prove generation of the stabilizer invariant
ring by the clipped-layer invariant rings, and its linear spanning by
products with one insertion per layer. These results use the actual
permutation action on polynomials over a characteristic-zero field, with
arbitrary numbers of eigenlines and independently varying vertex widths.
The geometric open-orbit convolution and the comparison at collision
divisors are proved in the text.

The December 2026 numerical checks comprised seven algebraic test
programs and an enumeration of marked cycles. The residue tests distinguish a
signed lift sum from a vanishing unsigned sum for two level-two
Jordan particles. The frame checks include $3\,200$ pairwise
comparisons and $7\,200$ mixed-block ordering checks. The
convolution tests include a nonclipped control with a nontrivial
excess Euler factor. These computations illustrate the signs and
integrality tests used in the proofs.
\clearpage\endgroup
\begingroup
\newcommand{\Ax}{\mathbb A}
\newcommand{\Cx}{\mathbb C}
\newcommand{\Qx}{\mathbb Q}
\newcommand{\Gx}{\mathbb G_m}
\newcommand{\Nx}{\mathbb N}
\newcommand{\Zx}{\mathbb Z}
\newcommand{\Ix}{\mathrm{IC}^{0}}
\newcommand{\Ixal}{\mathcal I}
\newcommand{\Tate}{\mathbb L}
\newcommand{\cohwt}{\operatorname{wt}}
\newcommand{\pexp}{\operatorname{Exp}}
\newcommand{\plog}{\operatorname{Log}}
\newcommand{\Symx}{\operatorname{Sym}}
\newcommand{\ex}{\mathbf e}
\newcommand{\sgx}{\mathfrak g}
\newcommand{\sx}{\mathfrak S}
\newcommand{\ordx}{\operatorname{ord}}
\newcommand{\remx}{\operatorname{rem}}
\newcommand{\Irrx}{\operatorname{Irr}}
\newcommand{\suppx}{\operatorname{supp}}
\startchapter{C}{Intersection cohomology and phase monodromy}{Stalks and phase monodromy}
\section{The stalk formulas}\label{C:section:1}\label{C:sec:statement}

In \chapref{M} we counted the points of a leaf, each with weight
one. To compute its contribution to the total trace of
Theorem~\ref{B:thm:pbw}, we must weight each point by the Frobenius
trace on its stalk. Even on a single leaf these weights can vary.

On the ordinary chart of $\mathbb P_{\mathrm{loc}}(V^\alpha)$,
a particle can vary its phase while its support stays fixed.
What happens to the stalk of the intersection complex when the
phase goes once around the origin?
We compute the graded stalk and its monodromy for the symmetric
data of \chapref{L}, allowing loops. These determine which part of
the total trace in Theorem~\ref{B:thm:pbw} comes from each lower
leaf in \chapref{E}.

Consider the three-arrow Kronecker quiver in degree $(2,2)$.
At a strict particle the fourth stalk cohomology has dimension two.
One line is fixed by a circuit of the phase circle and the other
changes sign. Only the fixed line contributes to the integral over
the phase. Theorem~\ref{C:thm:primary} computes the multiplicities of
both characters, and Theorem~\ref{C:thm:arith} determines the
arithmetic contribution of the invariant part.

We first separate the supports of the particles. For a strict block
a finite cover splits off the phase from a contracting slice. A
Kummer twist in the defect calculation singles out each character
of the phase action. On a null ray the fixed locus parametrizes
unordered phases, so symmetric powers enter the calculation in
Sections~\ref{C:sec:cone} and~\ref{C:sec:null}. Section~\ref{C:sec:arith}
then computes the classes of the phase invariants in the Grothendieck
ring of Galois representations. We conclude with examples, a direct
calculation for stars with one central particle and an independent
proof of trivial phase monodromy for strict blocks meeting a vertex
with loops.

Fix a finite quiver with $g_i$ loops at $i$ and $p_{ij}$ arrows in total between distinct vertices $i,j$. Put
\[
 C_{ii}=2-2g_i,\qquad C_{ij}=-p_{ij}\quad(i\ne j),\qquad
 R=\{i:g_i=0\}.
\]
In the local projective space of Section~\ref{L:loc:grading-section},
set the empty coordinate equal to one. This gives the positive chart
$Z_\alpha=Z^{\alpha,+}$. Inverting the full selection $U=U_\alpha$
gives the ordinary chart
$X_\alpha=Z_\alpha[U^{-1}]=Z^{\alpha,\circ}$.
In the gauge description we keep the common scalar in the product
of general linear groups.
Write $F_\alpha^+$ and $F_\alpha$ for their respective fibres over
$\alpha[0]$, and put $N_\alpha=|\alpha|$. We normalize the intersection
complex $\Ix$ to be constant in degree zero on the smooth locus. At
$x\in F_\alpha$ we take the stalk $i_x^*\Ix_{X_\alpha}$ of the
ambient intersection complex.

For a degree $\beta$ with connected support $S$, call $\beta$ \emph{null} if $C_S\beta_S=0$. Put
\[
 c_\beta(\eta)=-\eta^{\mathsf T} C(\beta-\eta).
\]
Here $0<\eta<\beta$ denotes a nonempty proper subdegree in the componentwise order. A connected non-null degree is \emph{strict} if all these cuts are at least two. This includes a real simple degree. A connected null degree is a multiple $n\delta$ of a primitive null degree. Its support is affine or consists of one Jordan vertex.

As in \chapref{B}, we use the ordinary Borcherds Lie algebra with one simple generator at each vertex. Let $m_\rho=\dim\sgx(C)_\rho$ for a positive root. Define
\begin{align}
 K_C(x)&=\prod_{\rho>0}(1-x^\rho)^{-m_\rho},&
 D_C(x,t)&=\prod_{\rho>0}
       \left(\frac{1-x^\rho}{1-tx^\rho}\right)^{m_\rho},\label{C:eq:root}\\
 B_\gamma(t)&=\frac{[x^\gamma]D_C(x,t)}{t-1}
       &&(\gamma\ne0).\nonumber
\end{align}
Since $D_C(x,1)=1$, the numerator defining $B_\gamma$ is divisible by $t-1$ in $\Zx[t]$. We use $v$ to record half the cohomological degree.

\begin{theorem}\label{C:statement:1.1}\label{C:thm:primary}
For every $x\in X_\alpha$ the stalk $i_x^*\Ix_{X_\alpha}$ vanishes
in odd degrees. If the leaf of $x$ has block multiset
$\{\beta_j^{a_j}\}$, then
\[
 \sum_b v^b\dim H^{2b}(i_x^*\Ix_{X_\alpha})
          =\prod_j P_{\beta_j}(v)^{a_j}.
\]
The single-block polynomials are given as follows.
\begin{enumerate}
\item For a strict block let $V_\beta$ denote the stalk at zero support with all nonempty proper selections zero and $U=1$. Its phase monodromy factors through $\mu_d$, $d=\gcd_{i\in S}\beta_i$. Over a splitting field, for a character $\chi$ of order $m$,
\begin{equation}\label{C:eq:strict}
 P_{\beta,\chi}(v)=\sum_b v^b\dim H^{2b}(V_\beta)_\chi
  =
 \begin{cases}
 v^{N_\beta-1} B_\beta(v^{-1}) &m=1,\\
 v^{N_\beta-1} B_{\beta/m}(v^{-1})&m>1,\ S\subset R,\\
 0 &m>1,\ S\not\subset R .
 \end{cases}
\end{equation}
Thus $P_\beta=\sum_\chi P_{\beta,\chi}$, with each character counted separately.
\item On the small diagonal of a null ray the primitive phase has trivial monodromy. For a Jordan vertex $P_{n\delta}=1$. For affine support set $h=|\delta|$ and let $e_1,\ldots,e_l$ be the exponents of the underlying finite root system. With $P_0=1$,
\begin{equation}\label{C:eq:null}
 \sum_{n\ge0}P_{n\delta}(v)z^n
   =\prod_{k\ge1}\prod_{a=1}^l(1-v^{kh-1-e_a}z^k)^{-1}.
\end{equation}
\end{enumerate}
\end{theorem}

By Theorem~\ref{L:loc:ambient-leaves} we can move $x$ within its leaf
until the blocks have distinct supports. The cohomology sheaves are
locally constant along the leaf, and at separated supports
Proposition~\ref{L:loc:block-poisson} identifies the stalk with the
tensor product of the single-block stalks. Each repeated block
contributes a tensor power at a geometric point. When we integrate
over a family we must also keep track of the permutations of equal
blocks. It remains to compute the single-block stalks.

\section{Geometric inputs and conventions}\label{C:section:2}\label{C:sec:inputs}

\begin{remark}[Geometry of the ordinary chart]\label{C:statement:2.1}\label{C:as:geometry}
We recall the properties of the symmetric quiver model used below.
\begin{enumerate}
\item The positive chart $Z_\alpha$ is integral of dimension
$2N_\alpha$ and flat over the coloured support base. Apply
Lemma~\ref{L:src:bounded-generation} and
Theorem~\ref{L:src:adjoint-comparison} to the partition into simple
degrees. The support coefficients and the selections
\eqref{C:eq:selection} generate its coordinate ring
by Proposition~\ref{L:pi:positive-generation}. The Poisson bracket
on the separated locus extends to this ring. For the orbit filtration,
localization and the unframed model see \cite{BFN2,BFNQ,Dong}.
The factorization over disjoint divisors in
Proposition~\ref{L:loc:block-poisson} for the ordinary chart has the
positive-chart counterpart described below. Both allow collisions
within each divisor.
\item By Theorems~\ref{L:main:ambient} and~\ref{L:loc:ambient-leaves},
$X_\alpha$ has finitely many symplectic leaves. Each leaf contains
representatives with separated strict and null blocks, each block
moving in a two-dimensional family of positions and phases.
For each leaf $L$ of dimension $2l$,
Proposition~\ref{L:pi:fiber-isotropy} gives
$\dim(F_\alpha\cap L)\le l$. See also \cite{Bellamy} for the
symplectic singularity theorem.
\item At a real vertex we use the oriented pure-gauge embeddings
of Sections~\ref{B:section:1} and~\ref{B:section:6}. The pure factor
has coordinates a monic support polynomial and a unit modulo it,
represented by a polynomial of degree less than the support degree.
\end{enumerate}
\end{remark}

The linear coordinates of $\mathbb P_{\mathrm{loc}}(V^\alpha)$
come from the incidence module \eqref{L:loc:incidence-module}.
We write them in the positive chart to track the Kummer twist
through growth and collision.
On the ordered chart write $w_a,\tau_a$ for roots and pure phases, with $\{w_a,\tau_b\}=\delta_{ab}\tau_b$ and the two other types of brackets zero. Write $i(a)$ for the colour of a label. Expand every arrow over the labels. One loop gives one arrow in each direction between any two distinct labels of its colour. If $f$ is symmetric separately in the selected and omitted roots of each colour, our sign convention is
\begin{equation}\label{C:eq:selection}
 M_\xi(f)=\sum_{\deg I=\xi}
 f(I,I^c)\frac{\displaystyle\prod_{a\in I}\tau_a
           \prod_{a\to b,\,a\notin I,\,b\in I}(w_b-w_a)}
          {\displaystyle\prod_{a\in I,\,b\notin I,\,i(a)=i(b)}(w_a-w_b)} .
\end{equation}
At collisions we apply the finite-dual pairing to the entire selection. In particular $U=M_\alpha(1)=\prod_a\tau_a$, and the derivation $\{-,U\}/U$ translates all the roots simultaneously. Under support scaling, with root weight two, the weight of \eqref{C:eq:selection} for homogeneous $f$ of degree $j$ is $c_\alpha(\xi)+2j$. To obtain this weight, assign to each phase the number of outgoing arrows minus the number of incoming arrows at its label. The colour torus acts with weight $\xi$.

For disjoint supports choose the product trivialization that preserves the pure phases. Cross differences are units in each finite selection algebra. Its idempotents isolate the distributions of the selection between the two groups, and multiplication of the insertion by inverse units recovers their product generators. Thus $U$ is multiplicative, and permutation of equal blocks acts by the usual symmetry of external products.

\section{Growth and a collision with twisted coefficients}\label{C:section:3}\label{C:sec:growth}

Fix a multiplicative Kummer local system $\mathcal L$ of exact order $m$ on $\Gx$ over $\Cx$. We work with a cyclotomic coefficient field, or with the corresponding summands of the finite power cover. Write $\Ixal_\alpha$ for the normalized intermediate extension to $Z_\alpha$ of $\Ix_{X_\alpha}\otimes U^*\mathcal L$, and $\Ixal_\alpha^-$ for the inverse twist. In each case we apply the perverse shift before taking the intermediate extension and undo it afterwards. At the pure defect point $o_\eta$ all nonempty selections vanish and the support is $\eta[0]$.

Given a divisor $E$ of degree $\eta$ and $\alpha=\gamma+\eta$, adjoining empty particles gives a map $g_E:Z_\gamma\to Z_\alpha$. It adds $E$ to the support and satisfies
\[
 g_E^*M_\xi(f)=
 \begin{cases}
 M_\xi(f(A,B+E))&\xi\le\gamma,\\
 0&\text{otherwise},
 \end{cases}
\]
where $A,B$ denote the residual selected and omitted divisors. To see regularity, on the disjoint chart set the new phases to zero and multiply an old phase of colour $i$ at $w$ by
\[
 E_i(w)\prod_jE_j(w)^{-a_{ji}},
\]
where $E_j$ is the monic polynomial of colour $j$ in $E$ and $a_{ji}$ counts arrows $j\to i$, including $a_{ii}=g_i$. The extra factors in \eqref{C:eq:selection} cancel. The displayed polynomial pullbacks therefore respect the relations by density as $E$ varies. Monic division recovers the omitted divisor and the residual support over the base of the chosen splitting. Thus the map is a closed immersion over the base of the splitting. Addition of support divisors is finite, so the union of images is closed. With zero bracket on the defect parameters the map is Poisson, as is seen on disjoint supports.

\begin{lemma}\label{C:statement:3.1}\label{C:lem:growth}
On the reduced central fibre there is a locally closed decomposition
\begin{equation}\label{C:eq:growth}
 F_\alpha^+=\coprod_{\gamma+\eta=\alpha}g_{\eta[0]}F_\gamma.
\end{equation}
\end{lemma}
\begin{proof}
On the locus of distinct roots, $U=0$ means that at least one phase
vanishes. Every irreducible component of the divisor $U=0$ has
dimension $2N_\alpha-1$. By flatness, a component lying over the
collision locus would have to dominate a collision divisor and
contain a component of its generic fibre.

It suffices to examine the two colliding particles, since the others
are separated. For different colours joined by $p>0$ arrows the
local equation is $xy=h^pU'$, with $h$ the difference of the roots.
At $h=0$, $U'$ is free on both components. For $p=0$ we have $U'=xy$.
For two roots of one colour put $s=(w_1-w_2)^2/4$. Interpolation
in \eqref{C:eq:selection} gives $a^2-sb^2=(-4s)^{g_i}U'$ in centred
coordinates. At $s=0$ either $U'=a^2$ or $a=0$ and $U'$ is free.
Thus no component of the generic collision fibre lies in $U=0$.

Every component of $U=0$ therefore meets the separated locus.
Closedness of the union of the growth images shows that every
boundary point arises by adjoining an empty particle. Iterating
gives the union in \eqref{C:eq:growth}. On the piece of residual
degree $\gamma$, $M_\gamma(1)$ restricts to $U_\gamma\ne0$ and
every nonzero selection has degree at most $\gamma$ componentwise.
These locally closed conditions distinguish the pieces.
\end{proof}

\begin{proposition}\label{C:statement:3.2}\label{C:prop:collision}
For $E=\eta[0]$ there is a comparison in the derived category of mixed Hodge modules
\begin{equation}\label{C:eq:collision}
 (g_E|_{F_\gamma})^*\Ixal_\alpha
  \simeq (\Ixal_\gamma|_{F_\gamma})\otimes(\Ixal_\eta)_{o_\eta}.
\end{equation}
\end{proposition}
\begin{proof}
Denote the right side by $B$. For $\gamma=0$ or $\eta=0$ the comparison is immediate. Otherwise let $\theta$ translate all roots and put $a(y,t)=g_E(\theta_{t^m}y)$, $\mathcal K=a^*\Ixal_\alpha$ on $F_\gamma\times\Ax^1$. Write $\rho$ for projection to $F_\gamma$ and $i_s$ for its constant sections. We compare the algebraic maps
\[
 i_0^*\mathcal K\ \longleftarrow\ R\rho_*\mathcal K\
                      \longrightarrow\ i_1^*\mathcal K .
\]
For $t\ne0$ the residual phase change is an automorphism of the ambient chart with support away from zero. On restricting to our translated fibre its multiplier on $U_\gamma$ is a constant times
$t^{m\sum_i\gamma_i(\eta_i-\sum_j a_{ji}\eta_j)}$. The multiplier has an $m$th root on the punctured line. Factorization therefore gives $\mathcal K=B\boxtimes\Qx$ on the punctured line with our coefficient convention.

Near the central image $H=M_\gamma(1)$ is nonzero. The local analytic flow of $\{-,H\}/H$ translates the residual factor, since $g_E$ is Poisson and $g_E^*H=U_\gamma$. It multiplies $U_\alpha$ by an analytic unit with initial value one, by the translation identity for $U_\alpha$. Locally that unit has an $m$th root. The flow preserves the twisted intermediate extension by uniqueness, so over a small analytic neighbourhood times a disc the Betti complex is pulled back from the first factor.

The ordinary pushforward from the punctured line to this neighbourhood agrees with the corresponding one from the punctured disc, by the external product and homotopy equivalence. Mayer--Vietoris for the disc and the punctured line now identifies the whole pushforward with that from the disc. Evaluation at zero and at a small nonzero parameter are isomorphisms. The latter compares to evaluation at one on the punctured line. Conservativity of Betti realization now shows that both algebraic arrows are isomorphisms, proving \eqref{C:eq:collision}.
\end{proof}

\section{Twisted component counts and the ordinary fibre}\label{C:section:4}\label{C:sec:twisted}

Set $N=N_\alpha$ and write $\cohwt_v$ for the alternating weight polynomial, assigning weight $a$ the monomial $v^{a/2}$. Introduce
\[
 k_m(\alpha)=\#\{B\in\Irrx F_\alpha:\dim B=N,\
                     U\in\Cx(B)^{\times m}\},\qquad
 K_m(x)=\sum_{\alpha} k_m(\alpha)x^\alpha,\quad k_m(0)=1.
\]
An integer subscript records the twist. A matrix subscript, as in $K_C$, refers to the root product in \eqref{C:eq:root}.

\begin{proposition}\label{C:statement:4.1}\label{C:prop:top}
The complex $R\Gamma_c(F_\alpha^+,\Ixal_\alpha)$ is concentrated in degree $2N$, pure of weight $2N$ there, and has dimension $k_m(\alpha)$ in that degree. A necessary condition for $k_m(\alpha)\ne0$ is $m\mid\alpha_i$ for all $i$.
\end{proposition}
\begin{proof}
On a nonopen ordinary leaf of dimension $2a$ the stalk degrees satisfy $j<2N-2a$ by strict support. Indeed the cohomology sheaves are locally constant there, by local analytic Hamiltonian flows and the smooth Kummer twist. The bound in Proposition~\ref{L:pi:fiber-isotropy} shows that the ordinary fibre contributes only in degrees at most $2N$. At $o_\eta$ for $\eta\ne0$ the stalk degrees are at most $2|\eta|-2$ by strict support along the translate of this point. Thus by \eqref{C:eq:growth} and \eqref{C:eq:collision} every nonempty defect contributes at most degree $2N-2$.

Combine inverse support scaling with sufficiently large positive weight on all colours. Every nonempty selection generator then has positive weight and every nonconstant support generator has negative weight. The attracting variety at the unique fixed point is $F_\alpha^+$, and the repelling variety $S^-$ is the empty-selection section over all supports. On its locus with $a$ distinct positions the stalk degrees are at most $2N-2a$ by separation. Hence $R\Gamma_c(S^-,\Ixal_\alpha^-)$ has the same upper bound $2N$. After precomposing the action with the $m$th power the coefficients are weakly equivariant. Hyperbolic localization \cite{Br} and Verdier duality give
\[
 H_c^j(F_\alpha^+,\Ixal_\alpha)\simeq
 H_c^{4N-j}(S^-,\Ixal_\alpha^-)^\vee(-2N).
\]
The two upper bounds thus force concentration in degree $2N$.

Choose disjoint smooth dense opens $B^0$ of the $N$-dimensional components in the open leaf, away from all other components. The complement contributes zero in degree $2N$ by the bounds just proved. Its group in degree $2N-1$ has weights at most $2N-1$ \cite{Saito,Schnell}, so cannot map nontrivially to the pure group
\[
 \bigoplus_B H^0(B^0,U^*\mathcal L^\vee)^\vee(-N).
\]
A summand has dimension one precisely when the power cover splits at the generic point, since the chosen character is faithful on $\mu_m$. Finally the connected colour torus preserves each component. Pulling a rational $m$th root to the product with its $i$th one-parameter subgroup gives an $m$th root of $s^{\alpha_i}U$. The valuation at $s=0$ proves divisibility.
\end{proof}

Use $\pexp f=\exp(\sum_{a>0}f(x^a,v^a)/a)$ and write $\plog$ for its inverse. Define the ordinary central-fibre series by $[x^\alpha]J_m=v^{-N_\alpha}\cohwt_v R\Gamma_c(F_\alpha,\Ixal_\alpha)$.
\begin{proposition}\label{C:statement:4.2}\label{C:prop:eliminate}
We have
\begin{align}
 K_m &= J_m\,\pexp(v^{-1}\plog K_m),\label{C:eq:elim}\\
 D_m(x,v)&:=\pexp((v-1)\plog K_m)
   =\sum_\alpha v^{-N_\alpha}\cohwt_v R\Gamma_c(X_\alpha,\Ixal_\alpha)x^\alpha .
 \label{C:eq:whole}
\end{align}
\end{proposition}
\begin{proof}
For a normalized central-fibre series $A$, integration over all supports on the line gives $\pexp(v\plog A)$. Indeed on ordered configurations translation gives constant external products, with signed permutation descent. Multiplication of local series corresponds to the union of two configurations, tensoring the labels at coincidences. This makes the operation multiplicative. For one even generator with local series $(1-v^{b/2}x^\alpha)^{-1}$ it follows from $\Symx^a\Ax^1=\Ax^a$ that the resulting series is $(1-v^{1+b/2}x^\alpha)^{-1}$. Signed symmetric powers give inverses on virtual negatives, proving the rule by Euler factorization.

Thus for $Z$ the normalized compactly supported series is $\pexp(v\plog K_m)$. Now take \emph{positive} support scaling with sufficiently large positive colour weights. It contracts the entire chart to $o_\alpha$. The contraction isomorphism from ordinary global cohomology to the stalk and duality give $\pexp(v^{-1}\plog K_m)$ for the normalized stalk series. Here $K_m$ is unchanged for the inverse twist, and duality multiplies by $v^{2N}$ after inverting $v$ before normalization. Combining the decomposition \eqref{C:eq:growth} with the stalk comparison \eqref{C:eq:collision} gives \eqref{C:eq:elim}. Integrating $J_m$ over the line gives \eqref{C:eq:whole}.
\end{proof}

\begin{lemma}\label{C:statement:4.3}\label{C:lem:strict}
Suppose every nonempty proper cut of $\beta$ is positive. Define
$V_\beta$ at the same point as in Theorem~\ref{C:thm:primary}, allowing
cuts of value one, and put $d=\gcd_{i\in\suppx\beta}\beta_i$.
The phase action factors through $\mu_d$. For each character $\chi$
of order $m$,
\begin{equation}\label{C:eq:charextract}
 (1-v)\cohwt_v(V_\beta)_\chi
       =v^{N_\beta}[x^\beta]D_m(x,v^{-1}).
\end{equation}
These stalks are pure in each degree and vanish in odd degrees. If $N_\beta>1$, then $[x^\beta]K_m^{-1}=0$ for every $m$.
\end{lemma}
\begin{proof}
The degree-zero ring for support scaling on $X_\beta$ is $\Cx[U^{\pm1}]$. Choose integers $a_i$ with $\sum a_i\beta_i=d$. On the cover $U=s^d$ the colour action $(s^{a_i})$ gives the product of $\Gx$ with the fibre $U=1$. The second factor contracts to its unique fixed point. Its normalized intersection cohomology is the stalk $V_\beta$. Ordinary pushforward gives the weight lower bound and star pullback gives the upper bound, yielding purity in each degree. Deck transformations act on the torus by translation and hence trivially on its cohomology. Choose the inverse twist to cancel $\chi$. Taking invariants on the cover gives
\[
 R\Gamma(X_\beta,\Ixal_\beta^-)
   \simeq R\Gamma(\Gx,\Qx)\otimes (V_\beta)_\chi .
\]
Equation~\eqref{C:eq:charextract} follows by dualizing \eqref{C:eq:whole}. Its right side has only integral powers. Purity excludes odd degrees. For $N_\beta>1$ the position and phase vary in a surface, so strict support gives $j<2N_\beta-2$ for nonzero stalk degrees. The coefficient of $v^{N_\beta}$ on the left vanishes. On the right it equals $[x^\beta]D_m(x,0)=[x^\beta]K_m^{-1}$. For $m\nmid d$ use divisibility in Proposition~\ref{C:prop:top}.
\end{proof}

\section{Reflections for the power condition}\label{C:section:5}\label{C:sec:shears}

\begin{theorem}\label{C:statement:5.1}\label{C:thm:components}
For the ordinary charts of Remark~\ref{C:as:geometry}, the component series are
\[
 K_1(x)=K_C(x),\qquad K_m(x)=K_{C_{RR}}((x_i^m)_{i\in R})\quad(m>1).
\]
\end{theorem}
For $m=1$ the result agrees with the PBW calculation in
Theorem~\ref{B:thm:pbw}. We prove the reflection relation while
tracking whether $U$ is an $m$th power in each component's function
field. Section~\ref{C:sec:cone} supplies the initial coefficients
and completes the proof.

Fix a real vertex $i$ and choose the other multiplicities to be multiples of $m$. Vary $n=\alpha_i$ through multiples of $m$ and set $b=\sum_{j\ne i}p_{ij}\alpha_j$. In the orientation with $i$ a source let $Q=Q_i$ and $P=\prod_{j\ne i}Q_j^{p_{ij}}$, where $Q_j$ are the monic support polynomials. The elementary polynomial coordinates $E,F$ have degree less than $n$ with
\[
 E(w_a)=\tau_a,\quad F(w_a)=-P(w_a)/\tau_a\quad(i(a)=i),\qquad
 QD=P+EF .
\]
The polynomial identity extends by monic division from the separated chart. The first flow of the pure factor has
\[
 Q'=Q+tE,\qquad E'=E,\qquad F'=\remx_{Q'}(F+tD),
\]
and interchanging $E$ and $F$ gives the second flow. Both preserve $U$, by invariance of the pure-gauge norm under adding a multiple of the interpolating polynomial to $Q$. They preserve the other support coordinates.

\begin{lemma}\label{C:statement:5.2}
Both flows restrict to algebraic flows of the ordinary chart in these coordinates.
\end{lemma}
\begin{proof}
For the first flow fix the selected labels $J$ of all other colours and put $H(z)=\prod_{a\in J}(w_a-z)^{p_{i,i(a)}}$. In \eqref{C:eq:selection} a selection of $k$ roots of colour $i$ has inner sum
\[
 \sum_{|I|=k}
 \frac{f(w_I,w_{I^c})\prod_{a\in I}E(w_a)\prod_{a\notin I}H(w_a)}
      {\prod_{a\in I,b\notin I}(w_a-w_b)}.
\]
Here $I^c$ ranges over colour $i$, and the remaining variables are parameters. Expand the insertion in products of Schur functions of the two sets of roots. Each term is, up to sign, a determinant of coefficients modulo $Q$ of $k$ rows $Ez^a$ and $n-k$ rows $Hz^b$ in the monomial basis. This follows by multiplying by the Vandermonde matrix, expanding along the first $k$ rows and cancelling the two within-group Vandermondes.

For a row polynomial $B$, monic division gives
\[
 \remx_{Q'}B=\remx_Q(B-tE\operatorname{quo}_{Q'}B).
\]
Consequently $E$ rows remain combinations of $E$ rows, while $H$ rows become combinations of both kinds. The coefficients are polynomial in $Q,E$ and in the other selected roots, symmetric in each group. Reversing the determinant expansion and summing over $J$ gives selection generators with polynomial insertions. Thus the first flow preserves the ring, with inverse at $-t$. On the separated chart $E(F+tD)=Q'D-P$ gives the formula for $F'$.

For an arrow $a\to b$ with $L=w_b-w_a$, reversing it and replacing $(\tau_a,\tau_b)$ by $(\tau_a/L,\tau_b L)$ preserves $U$. The sign change in the summand for that arrow occurs when $a$ alone is selected. After reversing a whole edge its sign depends only on the selected degrees. Passing also to complementary selections divided by $U$ realizes the second flow in the reversed orientation with inverse phases. In particular, when applying separation to the second flow one uses this orientation, so the displaced pure factor contributes the inverse norm.
\end{proof}

Write $k(n)=k_m(\alpha)$. Let $A(n)$ and $C_0(n)$ count the $N_\alpha$-dimensional components of the closed loci $E=0$ and $E=F=0$ in the central fibre, respectively, on which $U$ is an $m$th power in the function field. At $n=0$ both counts are $k(0)$.
\begin{lemma}\label{C:statement:5.3}\label{C:lem:shear}
For $m\mid n$,
\begin{align}
 k(n)&=\sum_{\substack{0\le r\le n\\m\mid r}} A(r),\label{C:eq:first}\\
 A(n)&=\sum_{\substack{0\le s\le\min(n,b-n)\\m\mid s}} C_0(s).
 \label{C:eq:second}
\end{align}
\end{lemma}
\begin{proof}
On the central fibre $Q=z^n$, $P=z^b$. On the piece $E=z^rH$ with $H(0)\ne0$, $r<n$, use the first flow at $t=1$. Then $Q'=z^rT$, $T=z^{n-r}+H$. Near zero the elementary coordinate vanishes modulo $z^r$. On the separated pure-colour factor it equals $-z^n\bmod T$, a unit. This determines the displaced factor. The Chinese remainder theorem followed by the inverse flow recovers the original point. The parameters of $H$ form $\Gx\times\Ax^{n-r-1}$. The contribution to $U$ on the displaced factor is the norm of $-z^n$ modulo $T$, equal to $\pm H(0)^n$. It is an $m$th power, and adjoining independent variables cannot create an $m$th root of a constant in the residual function field. The residual multiplicity must be divisible by $m$ by the colour action. The piece $E=0$ contributes $A(n)$. Since the dimension bound for the residual fibre drops by exactly $n-r$, each full component of a piece has closure a component of the original fibre. Two disjoint pieces cannot contain dense locally closed subsets of the same component. This proves \eqref{C:eq:first}.

On $E=0$ one needs $n\le b$, and $D=z^{b-n}$. For $F=z^s H$ with $s<n$ and $H(0)\ne0$ the opposite flow gives $Q'=z^sT$, $T=z^{n-s}+H$, $F'=F$, and $E'=\remx_{Q'}z^{b-n}$. If $s\le b-n$, both residual coordinates vanish. Conversely on the pure factor $F'=-z^n\bmod T$ determines $E'=z^{b-n}\bmod T$. Since $E'-z^{b-n}$ is divisible by both $z^s$ and $T$, it is divisible by $Q'$. Using $Q'D'=z^b+E'F'$ we obtain
\[
 E'-D'=\frac{z^n(E'-z^{b-n})}{Q'}\equiv0\bmod z^n .
\]
Thus the inverse flow gives $E=0$. The inverse norm is $\pm H(0)^{-n}$ and gives the same power condition. If $s>b-n$ the residual $E'$ is fixed at a nonzero value. Scaling it by the colour torus adds one dimension, so the prescribed fibre misses full dimension. Finally when $s=n$ both coordinates vanish. If $n>b-n$ the first flow keeps $Q,E$ fixed and produces $F'=t z^{b-n}$, recovering $t$ from a coefficient. This embeds the piece times a line in the fibre, excluding another full-dimensional contribution. For $n\le b-n$ this last piece contributes $C_0(n)$, proving \eqref{C:eq:second}.
\end{proof}

Set $y_i=x_i^m$, $K_m(x)=H(y)$ and $H^{-1}=\sum g_\lambda y^\lambda$. The lemma says that $(1-y_i)H$ is invariant under the simple reflection $s_i$ acting on exponents. For each fixed degree away from $i$ the coefficients are polynomials in $y_i$, symmetric about $b/(2m)$. At degree zero away from $i$ the polynomial equals one. We may therefore invert it in series in the remaining variables with Laurent polynomial coefficients in $y_i$. It follows that
\begin{equation}\label{C:eq:shiftref}
 g_{s_i\lambda+\ex_i}=-g_\lambda ,
\end{equation}
where missing coefficients are zero.

\section{Null geometry and the initial coefficients}\label{C:section:6}\label{C:sec:cone}

The recursion \eqref{C:eq:shiftref} determines $g_\lambda$ from the cone $C\lambda\le0$. If $(C\lambda)_i=1$, the shifted reflection fixes $\lambda$ and forces $g_\lambda=0$. If $(C\lambda)_i>1$, it lowers the height. On disconnected support the coefficients multiply by factorization over connected components and K\"unneth. For connected nonempty support in the cone we claim
\begin{equation}\label{C:eq:initial}
 g_\lambda=
 \begin{cases}
 -1 &m=1,\quad \lambda=\ex_i,\quad i\notin R,\\
 0 &\text{otherwise}.
 \end{cases}
\end{equation}
Indeed, for $\beta=m\lambda$, setting $r_i=\eta_i/\beta_i$ on the support gives
\[
 c_\beta(\eta)=\sum_i (-(C\beta)_i)\beta_i r_i(1-r_i)
       +\sum_{i<j}p_{ij}\beta_i\beta_j(r_i-r_j)^2.
\]
If an active row is negative, vanishing would force all ratios to coincide at zero or one. Thus Lemma~\ref{C:lem:strict} applies, including when a cut equals one. In degree one the fibre is $\Gx$ with $U$ its coordinate. If all active rows vanish and the support contains an imaginary vertex, connectedness forces the Jordan case. There $X_{a\ex_i}=\Symx^a(\Ax^1\times\Gx)$ by \cite[Proposition~6.14]{BFN2}. The reduced central fibre is $\Symx^a\Gx$ and $U$ is its last elementary function, which has no rational $m$th root for $m>1$. This gives \eqref{C:eq:initial} in that case. The remaining support is an affine diagram of real vertices.

\subsection{Contraction and motion on the affine ray}

Let $\delta$ be the primitive null root and set $\beta=n\delta$ and $N=n|\delta|>n$. The only vanishing cuts have degree $k\delta$. The primitive fixed point with $U=1$, acted on by translation and colours, traces out a cylinder $S_0=\Ax^1_c\times(\Gx)_u$. For $n$ copies put $D_I=\sum_{a\in I}[c_a]$. The separated formula reads
\begin{equation}\label{C:eq:cylinder}
 M_{k\delta}(f)=\epsilon_k\sum_{|I|=k}
         f(\delta D_I,\delta D_{I^c})\prod_{a\in I}u_a,
 \qquad M_\xi(f)=0\quad(\xi\notin\Zx\delta).
\end{equation}
Indeed one can select only whole blocks. Cross powers cancel since
$\sum_{i<j}p_{ij}\delta_i\delta_j=\sum_i\delta_i^2$, leaving a sign $\epsilon_k$ with $\epsilon_n=1$. Polynomiality in the positions extends the map to $j:\Symx^n S_0\to X_\beta$. The degree-zero generators for support scaling restrict to the elementary symmetric functions of the $u_a$ up to sign and the inverse product. Their algebraic independence before localization identifies the contraction and its section
\[
 p_n:X_\beta\to W_n=\Symx^n\Gx,\qquad
 s_n:W_n\to X_\beta,\quad c_a=0.
\]
Here $U=\prod_a u_a$. On the small diagonal the primitive phase is $u$ and the full selection is $u^n$.

\begin{lemma}\label{C:statement:6.1}\label{C:lem:finite}
Parametrize $a$ distinct phases $u_b$ of multiplicities $k_b$ in a fixed order, allowing the positions $c_b$ to coincide. The pullback of $j^*\Ix_{X_\beta}$ to this parameter space has constant cohomology sheaves. For the twisted complex the same holds after taking $u_b=v_b^m$.
\end{lemma}
\begin{proof}
Let $H$ be the kernel of the primitive colour character $\delta$. On the single primitive degree the reduced fixed locus for $H$ is $S_0$. Indeed each distinct support block must have an invertible full selection of $H$-weight zero. Its degree is then a positive multiple of $\delta$, which exhausts the degree. All proper nonempty selections vanish by their weights. The invariant bracket on the fixed locus has $\{c,u\}=u$.

Lift $\sum_j f(u_j)$ on the space of $n$ individual phases to an invariant function using the elementary generators in \eqref{C:eq:cylinder}. On distinct positions, factorization and invariance give its Hamiltonian flow on the cylinder product by
\[
 \dot u_j=0,\qquad \dot c_j=u_j f'(u_j).
\]
Both derivatives agree on all positions by regularity on each ambient generator, so the same motion holds at coincidences by uniqueness of analytic flows. Interpolation prescribes separate velocities for distinct phase values, simultaneously separating positions on a neighbourhood. This gives local constancy. On the dense separated-position locus factorization gives external products of the single diagonal families. Translation and a colour cocharacter pairing to one with $\delta$ trivialize each family. The inclusion of this dense open surjects on fundamental groups of the smooth parameter space, proving constancy. The additional Kummer system is trivialized by the specified powers. For the corresponding variations of mixed Hodge structure, evaluation from global degree-zero sections is an isomorphism by conservativity, giving constancy also with weights.
\end{proof}

\begin{lemma}\label{C:statement:6.2}\label{C:lem:nullvanish}
For $\beta=n\delta$ in the affine case, $[x^\beta]K_m^{-1}=0$.
\end{lemma}
\begin{proof}
Let $R^-=s_n^*\Ixal_\beta^-$. If the stalk in degree $j$ on a phase stratum $S$ of length $a$ is nonzero, then $j+2a<2N$. For $j=0$ this follows from $a\le n<N$. For $j>0$ the preceding lemma transports the nonvanishing along a $2a$-dimensional family of phases and positions, so strict support gives the inequality.

The finite map $T=(\Gx)^a\to W_n$, $(v_j)\mapsto\sum k_j[v_j^m]$, restricts to a finite \'etale cover on $T^\circ$ above $S$. By transfer and finiteness, with $i:S\to W_n$ the inclusion, the ordinary cohomology of $i_!\mathcal H^j(i^*R^-)$ is a summand of
\[
 H^*(T,T\setminus T^\circ;\Qx)\otimes V_j',
\]
where $V_j'$ is the constant fibre on the cover of weights at most $j$. The complement is a union of subtori translated by roots of unity, given by $v_i=\zeta v_j$. All intersections of these translates are finite unions of translated subtori. The spectral sequence for this finite closed cover bounds the cohomology weights of the complement by $2a$. The same bound holds for $T$ and hence for relative cohomology. Thus the displayed summand has weights strictly below $2N$. Filtering by strata and cohomology degrees gives this bound on $R\Gamma(W_n,R^-)=R\Gamma(X_\beta,\Ixal_\beta^-)$ by contraction. By duality in \eqref{C:eq:whole} the weight-$2N$ coefficient is $[x^\beta]K_m^{-1}$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{C:thm:components}]
Lemma~\ref{C:lem:nullvanish} proves the remaining affine case of \eqref{C:eq:initial}. We compare the resulting recurrence with the denominator identity. Take $\langle h_i,\rho\rangle=1$ at real vertices. For $J$ a set of pairwise nonadjacent imaginary vertices put $\epsilon_J=\sum_{j\in J}\ex_j$. The Weyl--Kac--Borcherds denominator identity \cite{Bor} reads
\[
 K_C(y)^{-1}=\sum_{w\in W_R}\sum_J
       (-1)^{\ell(w)+|J|}y^{\rho-w(\rho-\epsilon_J)} .
\]
Left multiplication by a simple reflection gives \eqref{C:eq:shiftref}. For $w\ne1$ take a left descent $i$. Since $w^{-1}h_i$ is a negative real coroot, the $i$th Cartan row of the exponent is $1-\langle w^{-1}h_i,\rho-\epsilon_J\rangle\ge2$. Thus the cone coefficients are precisely the $w=1$ terms. They agree with \eqref{C:eq:initial} for $m=1$ and its disconnected products. For $m>1$ keep only $J=\varnothing$. This gives the real-subdiagram denominator, with constant term its only cone coefficient. Real reflections preserve imaginary multiplicities, so extension by zero in all other degrees satisfies the same recurrence. Uniqueness proves the theorem.
\end{proof}

Now \eqref{C:eq:whole} gives $D_1=D_C$ and $D_m(x,t)=D_{C_{RR}}(x_R^m,t)$ for $m>1$. Substitution in \eqref{C:eq:charextract} and $1-v=v(v^{-1}-1)$ prove \eqref{C:eq:strict}.

\section{The null stalk from ordinary cohomology}\label{C:section:7}\label{C:sec:null}

In the Jordan case the normalized intersection complex of $\Symx^n(\Ax^1\times\Gx)$ is constant. Indeed, it is the invariant part of the finite pushforward from the smooth ordered product. For the affine case set
\[
 R_n=s_n^*\Ix_{X_{n\delta}},\qquad V_n=(R_n)_{n[1]},\qquad
 P(z,v)=\sum_{n\ge0}\cohwt_v(V_n)z^n,\quad V_0=\Qx .
\]
The monodromy along the primitive phase of the small diagonal is trivial by Lemma~\ref{C:lem:finite}.

\begin{lemma}\label{C:statement:7.1}
The group $H^j(V_n)$ is pure of weight $j$.
\end{lemma}
\begin{proof}
Contraction gives $R_n\simeq Rp_{n*}\Ix_{X_{n\delta}}$. The pullback $s_n^*$ bounds the weights from above and the direct image $Rp_{n*}$ bounds them from below. Hence $R_n$ is pure. For a partition $\lambda=(1^{a_1}2^{a_2}\cdots)$ use the finite map
\[
 b_\lambda:(\Gx)^{\sum a_k}\to W_n,\qquad
 (u_{kj})\longmapsto\sum_{k,j}k[u_{kj}],\qquad
 G_\lambda=\prod_k\sx_{a_k}.
\]
On the corresponding stratum it is the ordered cover. By Lemma~\ref{C:lem:finite}, each strict-support summand of the pure complex is a summand of a shifted pushforward along such a map with constant pure coefficients. Indeed, transfer splits the local systems off the pushforward from the ordered cover. Since $b_\lambda$ is finite, it is small, and its pushforward gives the intermediate extension. Finite fibres contribute only degree zero. The shift and coefficient weights in the pure decomposition therefore give weight $j$ in degree $j$ at each point.
\end{proof}

In the Grothendieck ring of mixed Hodge structures define $L_k$ recursively by
\[
 \sum_{n\ge0}[V_n]z^n=\pexp\left(\sum_{k>0}L_kz^k\right).
\]
Here the exponential uses symmetric powers, including cohomological signs. In the Grothendieck group of mixed Hodge modules on $W_n$, the class of $R_n$ is the sum over partitions of the $G_\lambda$-invariant finite pushforwards of constant coefficients $\bigotimes_k L_k^{\otimes a_k}$ along $b_\lambda$. To see this, restrict to a stratum, distribute the ordered labels over its distinct phases, and take stabilizer invariants. At one phase of multiplicity $r$ the sum over distributions gives exactly $[V_r]$. Different phases give tensor products and permutation descent between equal multiplicities. These are the actual restrictions by separation and Lemma~\ref{C:lem:finite}. Additivity over strata proves the equality.

We now take ordinary global cohomology on $W_n$. Each label contributes a factor $[R\Gamma(\Gx,\Qx)]$ of alternating weight $1-v$. Thus \eqref{C:eq:whole} and duality give, with $h=|\delta|$,
\begin{equation}\label{C:eq:ordinarynull}
 \sum_{n\ge0}v^{nh}[x^{n\delta}]D_C(x,v^{-1})z^n
       =\pexp((1-v)\plog P(z,v)).
\end{equation}
Equation~\eqref{C:eq:ordinarynull} already determines the parity
of the stalks. At order $z^n$ its right side is
$(1-v)\cohwt_v(V_n)$ plus an expression in the lower coefficients
and their Adams operations. By induction the latter has only
integral powers of $v$, as does the left side. The half-integral
part of $\cohwt_v(V_n)$ therefore vanishes. By purity,
$H^j(V_n)=0$ for odd $j$. The diagonal point varies on a
two-dimensional leaf, so strict support gives
$j<2nh-2$ for nonzero stalk degrees when $nh>1$.

\paragraph{Evaluation of the affine product.}
Restrict to the support of $\delta$. The affine correction-factor identity of Muthiah, Pusk\'as and Whitehead \cite[Theorems 3.12 and 4.2]{MPW} gives for the real-root part on the null ray, at $Z=z^k$, the product
\[
 \prod_b\frac{(1-t^bZ)^2}{(1-t^{b-1}Z)(1-t^{b+1}Z)},
\]
over finite positive-root heights $b$ with multiplicity. These heights form the multiset union of the strings $1,\ldots,e_a$. Telescoping each string and restoring imaginary factors $((1-Z)/(1-tZ))^l$ gives
\[
 \sum_{n\ge0}[x^{n\delta}]D_C(x,t)z^n
   =\prod_{k\ge1}\prod_{a=1}^l
      \frac{1-t^{e_a}z^k}{1-t^{e_a+1}z^k}.
\]
Set $t=v^{-1}$ and replace $z$ by $v^h z$. After taking the plethystic logarithm in \eqref{C:eq:ordinarynull} and cancelling $1-v$ we obtain
$\plog P=\sum_{k,a}v^{kh-1-e_a}z^k$.
Since purity and parity identify $\cohwt_v(V_n)$ with the graded
stalk polynomial, exponentiation gives \eqref{C:eq:null}. This
completes the proof of Theorem~\ref{C:thm:primary}.

\section{Arithmetic of the invariant stalks}\label{C:section:8}\label{C:sec:arith}

Fix a finite box of degrees and take the split models and algebraic
maps above over a common number field $K$. Let
$G_K=\operatorname{Gal}(\overline K/K)$. We work in the Grothendieck
ring of continuous finite-dimensional $\overline{\Qx}_\ell$-representations
of $G_K$, with $\Tate=[\overline{\Qx}_\ell(-1)]$. Brackets around a
complex denote its alternating class. The series identities below
hold coefficientwise in the chosen box.

For a strict block let $d=\gcd_{i\in\suppx\beta}\beta_i$ and write
$P_{\beta,1}$ for the polynomial of the trivial character. On a null
ray, including the Jordan case, let $V_n$ be the stalk on the small
diagonal of degree $n\delta$ at position zero and primitive phase one.

\begin{theorem}\label{C:statement:8.1}\label{C:thm:arith}
For strict blocks and null diagonals, respectively, the stalk classes are
\[
 [V_\beta^{\mu_d}]=P_{\beta,1}(\Tate),\qquad
 [V_n]=P_{n\delta}(\Tate).
\]
Every geometric top-dimensional component of $F_\alpha$ is defined over $K$, and the ambient intersection complex satisfies
\begin{equation}\label{C:eq:trace}
 \sum_\alpha \Tate^{-|\alpha|}[R\Gamma_c(F_\alpha,\Ix_{X_\alpha})]x^\alpha
       = D_C(x,\Tate^{-1})^{-1}.
\end{equation}
\end{theorem}
\begin{proof}
Let $\Pi_\alpha$ be the permutation representation on the geometric
top-dimensional components of $F_\alpha$ and put
$\mathcal B=\sum_\alpha[\Pi_\alpha]x^\alpha$. At $m=1$, the fundamental
classes of the smooth opens in Proposition~\ref{C:prop:top} identify
the normalized positive-fibre cohomology with $\Pi_\alpha$. The
comparison map is algebraic and becomes an isomorphism under Betti
comparison. The same holds for the two evaluation maps in the proof
of Proposition~\ref{C:prop:collision}.

The configuration calculation of Proposition~\ref{C:prop:eliminate}
works in this ring, with Adams operations acting on the coefficients
as well as on the variables. For instance, for an even label $W$ the
term of multiplicity $a$ on the line is the invariant part of
$W^{\otimes a}\otimes R\Gamma_c((\Ax^1)^a)$, with class
$\Tate^a\Symx^a W$. Since permutation representations are self-dual,
we obtain, with $N=|\alpha|$,
\[
 [R\Gamma(X_\alpha,\Ix)]
       =\Tate^N[x^\alpha]\pexp((\Tate^{-1}-1)\plog\mathcal B).
\]

We prove simultaneously by induction on $N$ that the component
action is trivial and that the stated stalk identities hold.
Degree zero is immediate. Suppose both assertions hold in all
smaller degrees. Set
$\Delta_\alpha=[\Pi_\alpha]-k_1(\alpha)\mathbf 1$ and
$A_\alpha^0=\Tate^N[x^\alpha]D_C(x,\Tate^{-1})$.
By Theorem~\ref{C:thm:components}, replacing $\mathcal B$ by the
series of dimensions gives $K_C$. At degree $\alpha$ only the
linear terms in the plethystic logarithm and exponential can
involve $\Delta_\alpha$. Hence
\begin{equation}\label{C:eq:diff}
 [R\Gamma(X_\alpha,\Ix)]-A_\alpha^0
      =(1-\Tate)\Tate^{N-1}\Delta_\alpha .
\end{equation}

First suppose the support is connected, $C\alpha\le0$ and $N>1$.
The Jordan case follows directly from the symmetric product
description and the constant normalized intersection complex.
If an active row of $C\alpha$ is negative, all proper cuts are
positive by the cut identity in Section~\ref{C:sec:cone}. Put
$V=V_\alpha^{\mu_d}$, allowing cuts of value one as in
Lemma~\ref{C:lem:strict}, and let
$V^0=\sum_b\dim H^{2b}(V)\Tate^b$.
The splitting of the phase cover in that lemma is algebraic over
$K$. Taking deck invariants gives $(1-\Tate)[V]$ for the ordinary
global class. Equation~\eqref{C:eq:charextract} with $m=1$ gives
$(1-\Tate)V^0$ for $A_\alpha^0$.

The remaining case in the cone is an affine null degree
$\alpha=n\delta$. Set $V=V_n$ and $V^0=P_{n\delta}(\Tate)$.
The argument for \eqref{C:eq:ordinarynull} applies in the
representation ring, with coefficients $[V_a]$ on the right and
the ordinary global classes on the left. Indeed, by comparison the
cohomology sheaves on the ordered parameter spaces of
Lemma~\ref{C:lem:finite} are geometrically lisse. On the dense open
of separated positions the external-product identifications are
defined over $K$ and respect permutations of equal blocks. The
arithmetic fundamental group of this open surjects onto that of
the smooth parameter space. The identifications therefore extend
uniquely and restrict to zero positions. We may now apply the finite
pushforward calculation of Section~\ref{C:sec:null}. The lower
diagonal classes agree with numerical substitution by induction,
so at order $z^n$ the discrepancy is $(1-\Tate)([V]-V^0)$.

In both cases comparison with \eqref{C:eq:diff} gives
\[
 [V]-V^0=\Tate^{N-1}\Delta_\alpha.
\]
Cancellation of $1-\Tate$ is valid because the simple classes form
an additive basis and Tate twist has no finite orbit. The latter
follows by taking determinants and using the infinite image of the
cyclotomic character. By parity, $[V]$ is effective. The strict
support bounds of Lemma~\ref{C:lem:strict} and
Section~\ref{C:sec:null} give $\deg V^0<N-1$. Thus, writing $S_\alpha$
for the set of top-dimensional components, we have
\[
 0\le \operatorname{mult}_{\Tate^{N-1}}[V]
       =\#(G_K\backslash S_\alpha)-\#S_\alpha\le0.
\]
Every component is therefore fixed, so $\Delta_\alpha=0$ and
$[V]=V^0$. This proves both assertions in the cone.

For a single particle the fibre is $\Gx$ and the stalk is constant.
For disconnected support the component action is trivial by the
product decomposition and induction. Every strict block of height
greater than one lies in the cone, since the cut at $\ex_i$ gives
$(C\alpha)_i\le C_{ii}-2\le0$ for every active $i$. Thus outside the
cone only the component action remains to be determined.

Choose $i$ with $2n>b$ in the notation of Lemma~\ref{C:lem:shear},
and write $\Pi(n)$ for $\Pi_\alpha$ as $\alpha_i=n$ varies.
The two decompositions in that lemma are defined over $K$, their
parameter spaces are geometrically irreducible and taking closures
of full-dimensional pieces commutes with the Galois action.
Consequently at $m=1$, with negative indices interpreted as zero,
\[
 [\Pi(n)]-[\Pi(n-1)]=
 \begin{cases}
 [\Pi(b-n)]-[\Pi(b-n-1)] & n\le b,\\
 0 & n>b.
 \end{cases}
\]
All indices on the right, as well as $n-1$, are smaller than $n$.
Induction therefore expresses $[\Pi(n)]$ as a multiple of the
trivial class. The action factors through a finite group, so
semisimplicity gives triviality and completes the induction.

Now $\mathcal B=K_C$. Applying \eqref{C:eq:elim} in the representation
ring gives the normalized central-fibre series
$K_C/\pexp(\Tate^{-1}\plog K_C)=D_C(x,\Tate^{-1})^{-1}$,
which proves \eqref{C:eq:trace}.
\end{proof}

\paragraph{Specialization to finite fields.}
For the chosen finite range of degrees, spread the varieties,
complexes and comparison maps over an open subscheme of the ring of
integers of $K$. After shrinking the base, generic base change for
restrictions, duals and direct images on a finite adapted stratification
preserves the strict support and cosupport bounds, and hence the
middle extensions. Exclude the primes above $\ell$ and those dividing
the orders of the power covers. At a remaining place with residue
field of size $q$, the $r$th power of geometric Frobenius evaluates
$\Tate$ at $q^r$. Thus Theorem~\ref{C:thm:arith} gives the alternating
traces used in \eqref{E:eq:total}--\eqref{E:eq:null} over every
finite extension. For strict blocks it determines the trace on the
phase invariants. The Frobenius action on the individual nontrivial
characters remains open.

\section{Three-arrow Kronecker examples}\label{C:section:9}\label{C:sec:examples}

For $C=\left(\begin{smallmatrix}2&-3\\-3&2\end{smallmatrix}\right)$, the first two reflection lengths in the denominator give
\[
 K_C^{-1}=1-x-y+x^4y+xy^4\pmod{(x^5,y^5)} .
\]
The next exponents are $(12,4)$ and $(4,12)$, outside the box. To compute the coefficients in this box, put $E=1-x-y+x^4y+xy^4$ and use
\[
 L(x,y)=-\sum_{a=1}^4\frac{\mu(a)}{a}\log E(x^a,y^a),\qquad
 D_C=\exp\left(\sum_{a=1}^4\frac{t^a-1}{a}L(x^a,y^a)\right)
       \pmod{(x^5,y^5)} .
\]
Here $\mu$ is the M\"obius function, and the lowercase exponential and logarithm are ordinary power series. Equation~\eqref{C:eq:strict} gives the following polynomials \emph{per character}. Dashes indicate absent character orders.
\begin{center}
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
$\beta$ & $m=1$ & $m=2$ & $m=3$ & $m=4$\\
\midrule
$(1,1)$ & $1$ & -- & -- & --\\
$(2,2)$ & $1+v^2$ & $v^2$ & -- & --\\
$(3,3)$ & $1+v^2+v^3+v^4$ & -- & $v^4$ & --\\
$(4,4)$ & $1+v^2+v^3+2v^4+v^5+2v^6$ & $v^4+v^6$ & -- & $v^6$\\
\bottomrule
\end{tabular}
\end{center}
In degree $(2,2)$ the constant line and the sign line in $H^4$
account for the two copies of $v^2$. Only the constant line enters
the invariant polynomial $1+v^2$, giving
$b_{(2,2)}(t)=t+t^3$ in \eqref{E:eq:strict}. In degree $(3,3)$ the
two characters of order three contribute one copy of $v^4$ each,
so its coefficient in the full stalk polynomial is three.

The degree $(2,4)$ has a zero cut at $\eta=(0,1)$ and hence is not
strict. For the two-arrow Kronecker quiver the degree $(2,2)$ is
$2\delta$ on an affine ray. In this case \eqref{C:eq:null} gives
$1+v^2$ with trivial monodromy along the primitive phase.

\section{A star with one central particle}\label{C:section:10}\label{C:sec:star}

Consider a loopless star with central vertex $0$, outer vertices
$1,\ldots,r$, $p_i\ge1$ edges from $i$ to $0$, and no other edges.
Take $\alpha=(1,n_1,\ldots,n_r)$ with $n_i\ge1$. Retain the common scalar.
Write $T_\alpha(q)$ for the number of points of the open leaf over
$\alpha[0]$ on a split good reduction. The following calculation
uses only the ordinary selection presentation and the identification
of the open leaf with the smooth locus. For the latter we use
\cite[Proposition~6.15]{BFN2} and irreducibility.

\begin{theorem}\label{C:statement:10.1}\label{C:star:theorem}
In the finite-dual coordinates of Section~\ref{C:sec:inputs},
$X_\alpha$ is rationally smooth. Thus
$i_x^*\Ix_{X_\alpha}\simeq\Qx[0]$ for every complex point $x$.
For $t=q^{-1}$ and $u=1-t$ one has
\begin{equation}\label{C:star:count}
 q^{-|\alpha|}T_\alpha(q)
 =u\prod_{i=1}^r\left(2u+(\min(p_i,n_i)-1)u^2+
                     \mathbf 1_{\{p_i=n_i\}}t\right).
\end{equation}
\end{theorem}

\begin{proof}
\emph{Separating the arms.}
Let $c$ be the central root. Translate all outer roots by $-c$.
For one arm define
\[
 X_{p,n}=\{(Q,E,F): Q\text{ monic of degree }n,\quad
            \deg E,\deg F<n,\quad Q\mid z^p+EF\}.
\]
Write $D=(z^p+EF)/Q$, a regular polynomial in the coordinates by
monic division. We claim an isomorphism of varieties
\begin{equation}\label{C:star:product}
 X_\alpha\simeq \Ax^1_c\times(\Gx)_U\times\prod_i X_{p_i,n_i}.
\end{equation}
On the separated chart with translated roots $w$ of colour $i$,
use the polynomials $E_i(w)=\tau_w$ and
$F_i(w)=-w^{p_i}/\tau_w$ of Section~\ref{C:sec:shears}.
The one-root selections in \eqref{C:eq:selection}
give the functionals
$\sum_w w^j E_i(w)/Q_i'(w)$, $0\le j<n_i$.
These functionals determine $E_i$ even at collisions. Indeed, the
pairing on the quotient by the monic polynomial $Q_i$ takes the
coefficient of $z^{n_i-1}$ in a product modulo $Q_i$. In the power
basis its matrix is anti-triangular with unit anti-diagonal.
The complementary selections
divided by $U$ give the same functionals for $F_i$ up to a fixed sign.
The divisibilities extend from the dense separated locus.

For a general selection let $Q_i=A_iB_i$ with $A_i$ selected.
Before applying the finite-dual pairing, the numerator of
\eqref{C:eq:selection} is
\[
 \prod_i\operatorname{Nm}_{A_i}(E_i)
 \quad\text{if the centre is omitted},\qquad
 \pm U\prod_i\operatorname{Nm}_{B_i}(F_i)
 \quad\text{if it is selected}.
\]
Here the norm is the determinant of multiplication modulo the
specified monic polynomial. Both expressions are polynomial in
the finite selection algebra. Pairing against any insertion is
therefore polynomial in the displayed coordinates. This gives a
closed immersion in \eqref{C:star:product} by generation.

To see that there are no further equations, fix $Q$ and split it
into primary factors. At a nonzero root $E$ is a unit and determines
$F$. At the zero root of multiplicity $s>0$ put
$a=\ordx_0 E$ in the truncated algebra, with $a=s$ for zero.
Solutions exist precisely for $a\le\min(s,p)$. The $E$-stratum has
dimension $s-a$, and the $F$-solutions form an affine space of
dimension $a$. Thus every fibre has dimension $n$. The $n$
remainder equations in $3n$ variables give every component
dimension at least $2n$, so all components dominate the $Q$-base.
Over $Q(0)\ne0$ the chart is the open set of pairs $(Q,E)$ with
$E$ invertible modulo $Q$. Hence the complete intersection is
irreducible and generically reduced, and so integral. On the
separated locus the phases on the arms and $U$ recover the central
phase. The closed immersion has dense image, proving the claim.

\smallskip
\emph{Counting smooth points.}
Over zero support $c=0$ and $Q=z^n$ on each arm.
The differential of the remainder equations is
\[
 (\dot Q,\dot E,\dot F)\longmapsto
       F\dot E+E\dot F-D\dot Q\bmod z^n .
\]
It is onto exactly when at least one of $E(0),F(0),D(0)$ is
nonzero. This is the smoothness test by the complete intersection
calculation. These equations and the smooth open spread out in
every fixed degree after discarding finitely many primes.

Set $d=\min(p,n)$ and $g=q-1$. The stratum $a=0$ contributes
$gq^{n-1}$ points. For $0<a<d$ there are $gq^{n-a-1}$ choices of
$E$. The relation determines $F$ modulo $z^{n-a}$ and forces
$F(0)=0$. The value $D(0)$ is affine linear in the free coefficient
$F_{n-a}$ with nonzero slope $E_a$. This leaves $gq^{a-1}$
choices, contributing $g^2q^{n-2}$ for each such $a$.
For $a=d$ with $p<n$, $F$ is a unit and all $gq^{n-1}$ solutions
are smooth. If $p\ge n$, then $E=0$. For $p>n$ one needs $F$ a
unit, whereas for $p=n$ one has $D(0)=1$ and all $q^n$ choices
work. Divide the sum by $q^n$ and multiply over the arms. The
single $U$ contributes $g/q$, giving \eqref{C:star:count}.

\smallskip
\emph{Rational smoothness when $p\ge2n$.}
Put $b=p-n$. In the product of the nilpotent cone
$\mathcal N_p\subset\mathfrak{gl}_p$ with $(\Cx^p)^2$ consider
the open set of triples $(N,v,w)$ for which
\[
 v,Nv,\ldots,N^{n-1}v,\quad w,Nw,\ldots,N^{b-1}w
\]
form a basis. The last column of each chain gives one of the relations
\[
 Q(N)v+\widetilde F(N)w=0,\qquad
 E(N)v+\widetilde D(N)w=0
\]
with $Q,\widetilde D$ monic of degrees $n,b$ and
$\deg E<n$, $\deg\widetilde F<b$. In this basis the characteristic
polynomial is $Q\widetilde D-E\widetilde F$, by elimination of the
shift columns of $z-N$. Divide $\widetilde F=HQ+F$ and write
$\widetilde D=HE+D$, so $\deg H<p-2n$. Nilpotence becomes
$QD-EF=z^p$. Conversely this equation gives a monic $D$ of degree
$b$, and the two relations in any chosen basis recover the triple.
Both changes of coordinates are regular. The open set is thus
\[
 \mathrm{GL}_p\times\Ax^{p-2n}\times X_{p,n}.
\]

We recall a proof of rational smoothness of $\mathcal N_p$.
The proper map from the smooth variety of endomorphisms preserving
a complete flag to $\mathfrak{gl}_p$ is generically finite of degree
$p!$. The unit followed by its dual trace on the constant sheaf is
multiplication by $p!$ on the regular semisimple locus, hence globally.
Divide by $p!$ and restrict to the nilpotent cone by proper base
change. With $d_0=\dim\mathcal N_p$, one obtains a retraction
$A=\Qx_{\mathcal N_p}[d_0]\xrightarrow{a}K\xrightarrow{b_0}A$,
where $K$ is the shifted direct image from the cotangent bundle
of the flag variety. Indeed a nilpotent preserving a flag acts
trivially on its successive quotients. This bundle is smooth of
dimension $d_0$, so $K$ is self-dual. Choose $h:K\simeq\mathbb D K$.
The maps $(\mathbb Da)ha$ and $b_0h^{-1}(\mathbb D b_0)$ are inverse
on the regular nilpotent orbit, where the flag is unique. They
are inverse globally, since the endomorphism rings of $A$ and
$\mathbb DA$ are both $\Qx$. The shifted constant sheaf satisfies
strict support and, by self-duality, strict cosupport, so is the
intersection complex. The smooth factors in the open chart now give
rational smoothness of $X_{p,n}$.

\smallskip
\emph{Removing the bound on $p$.}
At $Q=z^sT$ with $T(0)\ne0$, factorization into coprime factors
is \'etale locally available. The Chinese remainder theorem splits
the equations and the $T$ factor is smooth. It suffices to treat
$Q=z^s$ in $X_{p,s}$ when $2s>p$. There is an automorphism
\[
 Q'=Q+E,\qquad E'=E,\qquad F'=\remx_{Q'}(F+D).
\]
Indeed, $E(F+D)=Q'D-z^p$. If $F+D=F'+HQ'$, then
$D'=D-EH$ and $F'-D'=F-HQ$, which gives the inverse.
One may interchange $E$ and $F$.

Use ordinary polynomial orders, with infinite order for zero.
If one of $E,F$ has order at most $p/2$, shear by it to lower the
zero multiplicity to at most $p/2$. Otherwise the equation
$z^sD=z^p+EF$ forces $s\le p$ and $\ordx_0D=p-s<p/2$.
After the displayed shear $Q'$ has order greater than $p/2$,
so taking the remainder leaves $\ordx_0 F'=p-s$. A second shear,
by $F'$, gives the required smaller multiplicity.
Splitting off the smooth factor again reduces to the case
$p\ge2s$ for the new multiplicity, or to a unit $Q(0)$.
This completes the proof by \eqref{C:star:product}.
\end{proof}

\begin{proposition}\label{C:statement:10.2}\label{C:star:series}
The normalized count $q^{-|\alpha|}T_\alpha(q)$ in
\eqref{C:star:count} is the coefficient of degree $\alpha$ in
$P/G_{\rm W}$ of Theorem~\ref{D:th:mac}, with $t=q^{-1}$.
If $p_i\ge2n_i$ for every arm, the single-block formula of
Theorem~\ref{C:thm:primary} gives $P_\alpha(v)=1$.
\end{proposition}
\begin{proof}
Let $x$ be the central variable and $y_i$ the outer variables.
Write $R(y)=(1-ty)/(1-y)$, $P=\prod_{\rho>0\ {\rm real}}R((x,\mathbf y)^\rho)$.
Write $G=G_{\rm W}$. We use the normalization $G_0=1$, with $G$ Weyl invariant
after extending by zero off the positive cone, and
$[x^{d_0}\mathbf y^{\mathbf d}]G/P=0$ for nonzero degrees $d$
satisfying $Cd\le0$. These conditions determine successive
coefficients by reflecting a positive row to lower height, or
using the vanishing with $P_0=1$.

A positive real root $(1,\mathbf b)$ has $0\le b_i\le p_i$ by
outer reflections, and its squared length gives
$\sum_i b_i(p_i-b_i)=0$. Thus $b_i\in\{0,p_i\}$, and every such
choice is obtained by reflecting the central simple root. Set
$A_p(y)=1+u\sum_{j=1}^{p-1}y^j+y^p$. Modulo $x^2$ one obtains
\[
 P=\prod_i R(y_i)\left(1+ux\prod_i(1+y_i^{p_i})\right),
 \qquad
 G=1+ux\left(\prod_i(1+y_i^{p_i})-\prod_i A_{p_i}(y_i)\right).
\]
Indeed $G$ has only the constant term in central degree zero.
The proposed linear coefficient is invariant under
$b_i\mapsto p_i-b_i$. A height-lowering central reflection requires
$\sum_i p_i b_i<2$, where the coefficient is zero as required.
In the fundamental cone $2b_i\le p_i$ and $\mathbf b\ne0$.
Since $A_p=R\bmod y^p$, the coefficient of $\mathbf y^{\mathbf b}$
in $[x]G/P=-u\prod_i(A_{p_i}/R)(y_i)$ vanishes there.
It follows that $[x]P/G=u\prod_i(RA_{p_i})(y_i)$, giving
\eqref{C:star:count} by multiplication.

Now take $p_i\ge2n_i$. For a proper nonempty cut, choose the side
without the centre. Its cut value is
$\sum_i b_i(p_i-2n_i+2b_i)\ge2$. Except for the two-arrow arm
with $n_1=1$ and no other arms, the degree is non-null.
Truncate modulo $x^2$ and all $y_i^{n_i+1}$. In this box the only
Serre relations are commutations of outer letters. With
$L=\prod_i(1-y_i)^{-1}$ the PBW series is $K_C=L+xL^2$, since the
central letter separates two commutative words. Consequently
\[
 [x]D_C=[x]\pexp((t-1)\plog K_C)
   =(t-1)L\prod_i\frac{1-y_i}{1-ty_i}
   =(t-1)\prod_i(1-ty_i)^{-1}.
\]
Thus $B_\alpha=t^{|\alpha|-1}$. For non-null $\alpha$ we have
$\gcd_i\alpha_i=1$, so \eqref{C:eq:strict} gives $P_\alpha(v)=1$.
In the exceptional affine case the coefficient of $z$ in
\eqref{C:eq:null} is likewise one.
\end{proof}

\section{An independent phase argument at a vertex with loops}\label{C:section:11}
\label{C:c:loopphase}

We give a second proof of the vanishing of nontrivial characters
in \eqref{C:eq:strict} when the support contains a vertex with loops.
Splitting this vertex into labelled copies lets us deduce both the
power condition of Theorem~\ref{C:thm:components} at such a vertex
and the monodromy statement directly by finite descent.

\begin{proposition}\label{C:statement:11.1}\label{C:c:loop}
Let $\beta_i=n>0$ at a vertex carrying $g\ge1$ loops. On every
irreducible component of the reduced ordinary zero fibre the full
coordinate $U$ is not an $m$th power in the function field for any
$m>1$. If $\beta$ is strict, all cohomology sheaves of the normalized
intersection complex on its position and phase family are constant.
\end{proposition}
\begin{proof}
Split $i$ into $n$ vertices of dimension one, replicating each
external arrow. Between two copies place $g-1$ arrows in each
direction and remove their loops. Use tildes on the labelled space.
Let $W=\sx_n$ permute the copies. We claim that the quotient map $\pi$ satisfies
\[
 X_\beta=\widetilde X/W,\qquad \pi^*U=\widetilde U .
\]
Indeed, in \eqref{C:eq:selection} one loop cancels the same-colour
denominator across the selection. The remaining factors are the
labelled arrow factors. This realizes the original ring as a
subring of the invariants. Inverting the discriminant of colour
$i$ alone gives equality. On the ordered cover, interpolation
idempotents recover each prescribed subset of the $n$ labels.

Generically on the remaining divisor we need only consider two
colliding labels. Put $h=w_1-w_2$, $c=(w_1+w_2)/2$,
$X=h^{g-1}\tau_1$, $Y=(-h)^{g-1}\tau_2$ and $U'=\tau_1\tau_2$.
The labelled ring for this factor is
\[
 \Cx[c,h,X,Y,(U')^{\pm1}]/(XY-(-h^2)^{g-1}U').
\]
The presentation follows from the generators and the separated
chart, since the displayed ring is integral. The involution changes
the signs of $h$ and $X-Y$, fixing $X+Y$. Eliminating $(X-Y)^2$
shows that the invariants are generated by
$c,h^2,X+Y,h(X-Y),(U')^{\pm1}$. The two mixed generators are the
original one-root selections with insertions $1,2(w-c)$.
Factorization handles the other roots. Thus the rings agree over
an open of the support base with complement of codimension at least
two. To extend a regular invariant function across the complement,
tensor the augmented \v{C}ech sequence for a finite principal-open
cover of this open with the original coordinate ring. Normality of
the polynomial base gives exactness at the first two terms, and
flatness preserves it after tensoring. Density then proves the
claimed equality of rings.

A component of the original fibre is dominated by a labelled
component. A single label torus, being connected, preserves that
component and multiplies $\widetilde U$ by $s$. Pulling back a
putative $m$th power along the action would make $s\widetilde U$
an $m$th power in the rational function field in $s$ over that
component. Its valuation at $s=0$ is one.

For a strict degree, a cut choosing $k$ labels has contribution
$2(g-1)k(n-k)$ inside this set, equal to the original contribution.
All proper cuts therefore remain strict. The labelled section
of zero support with every proper nonempty selection zero and
$\widetilde U=u$ is fixed by $W$ and maps to the unlabelled section.
A finite-group fibre is a single orbit, so this is the unique point
of the reduced preimage. A single label torus trivializes the
labelled intersection complex along this section, since it changes
$u$ with weight one. The finite generically free quotient is small,
so intermediate extension from the torsor locus gives
\[
 \Ix_{X_\beta}=(\pi_*\Ix_{\widetilde X})^W .
\]
By proper base change at the unique preimage, each cohomology local
system on the unlabelled section is a summand of a constant one.
The argument uses the single label torus only to trivialize the
labelled family, so commutation with $W$ is unnecessary.
Translation trivializes the position coordinate.
\end{proof}
\clearpage\endgroup
\begingroup
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\A}{\mathbb A}
\newcommand{\Fq}{\mathbb F_q}
\newcommand{\Qell}{\overline{\mathbb Q}_\ell}
\newcommand{\ee}{\mathbf e}
\newcommand{\NN}{\mathbb N}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Fr}{\operatorname{Fr}}
\newcommand{\IC}{\mathrm{IC}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\mt}{\mathfrak m}
\newcommand{\pa}{\mathfrak p}
\newcommand{\LL}{\mathbb L}
\newcommand{\diag}{\operatorname{diag}}
\startchapter{E}{The Borcherds correction factor by~summation~over~leaves}{The correction factor by summation over leaves}
\section{The series and its initial conditions}\label{E:section:1}
For symmetric data, including loops, we give a second proof of the
open-leaf formula. We intersect the central fibre in the ordinary
chart of $\mathbb P_{\mathrm{loc}}(V^\alpha)$ with each symplectic
leaf and compute its contribution to the intersection cohomology trace.
The marked sources of \chapref{M} specify which phase coincidences
to exclude. The stalks of \chapref{C} supply the local systems on
the remaining loci. Proposition~\ref{E:prop:leaf} combines these data
into a summand for each particle partition.

The point counts of Section~\ref{L:ex:section} are applications
of the direct formula. Here we use only the marked comparison
and the decomposition~\eqref{L:rec:decomposition} from
Sections~\ref{L:cov:section}--\ref{L:rec:section}. The open count in
each degree will be the last unknown in the total trace.

On the root side, cutting bridges in the occupied graph gives the
formal identity of Theorem~\ref{E:thm:formal}. On the geometric
side, the total trace is known from Theorem~\ref{B:thm:pbw}.
Every partition other than the open one involves fewer particles.
Matching the two sums therefore determines the open count by
induction. We compare the result with the extension-by-zero
calculation only after this induction. In the loopless case the
same argument gives a second geometric proof of the Kac--Moody
orbit formula.

Let $C$ be the symmetric matrix of a finite unframed quiver, with
$c_{ii}=2-2g_i$ for $g_i$ loops and $c_{ij}=-p_{ij}$ for $p_{ij}$ edges
between distinct vertices. In $\mathbb P_{\mathrm{loc}}(V^\alpha)$
set the empty coordinate equal to one and invert the full
selection $U$. Write $X_\alpha=Z_C^{\alpha,\circ}$ for this ordinary
chart, $F_\alpha$ for its fibre over $\alpha[0]$, and
$\mathcal T_\alpha=F_\alpha\cap O_\alpha$ for the intersection
with the open symplectic leaf. We form $O_\alpha$ in
characteristic zero and then spread it out. In the gauge
description we retain the common scalar. Put
\[
 t=q^{-1},\quad u=1-t,\quad
 T_{C,\alpha}=\#\mathcal T_\alpha(\Fq),\qquad
 I_C=\sum_\alpha q^{-|\alpha|}T_{C,\alpha}x^\alpha .
\]
On a lower leaf the blocks of a partition become the particles
of the intrinsic source. A block of degree $k\delta$ on a primitive
null ray gives one particle of level $k$. In
Definition~\ref{B:def:Z} its projective factor is the degree-$k$
Veronese image of a single projective line. It contributes one
phase to the count, regardless of $k$.

Here is the class of auxiliary data needed below. Take a symmetric matrix
$B$ of the same kind as $C$ and positive integers $r_i$, with $r_i>1$
allowed only when $B_{ii}=0$. Use the standard matching with these levels,
and put
\[
 A=B\diag(r),\qquad R=\{i:B_{ii}=2\},\qquad
 s_i d=d-(Ad)_i\ee_i\quad(i\in R).
\]
The variables record particle multiplicities $d_i$. Write $T_{B,r;d}$ for
the corresponding count. The real roots below are those generated by the
simple roots on $R$. Define
\begin{equation}
 P=\prod_{\rho\in\Phi^+_{\rm re}}\frac{1-tx^\rho}{1-x^\rho},
 \qquad I^{\rm alg}_{B,r}=P/G,\qquad J=P^{-1}G.
 \label{E:eq:pg}
\end{equation}
Set $G_0=1$, take the coefficients of $G$ constant on real reflection
orbits, and extend them by zero outside $\NN^I$. For $Ad\le0$ prescribe
$[x^d]J=h_d$. Multiply the following contributions over the connected
components of the occupied graph, with empty product one.
\begin{itemize}
\item At an isolated isotropic or negative vertex take the coefficient of
$x_i^{d_i}$ in the respective factor
\[
 1-\frac{u x_i}{1-tx_i^2},\qquad 1-u x_i .
\]
An isolated real vertex cannot occur in the cone.
\item A component $T$ with an edge contributes $-ut^{|T|-1}$ if it is
a tree with $d_i=1$ at every vertex, $B_{ij}=-1$ along every edge,
all vertices of level greater than one leaves, and at least one vertex
of level one. In all other cases it contributes zero. Here $|T|$ counts
vertices.
\end{itemize}

\begin{theorem}[The open-leaf formula by summation over leaves]\label{E:statement:1.1}\label{E:thm:count}
Let $(B,r)$ be an auxiliary datum as above.
For each fixed finite range of degrees, over a common split good reduction
and every finite extension of it,
\[
             q^{-|d|}T_{B,r;d}=[x^d]I^{\rm alg}_{B,r}.
\]
In particular the original quiver has $I_C=P/G$ with $B=C$, $r_i=1$.
If $C$ has no loops, then $I_C=P\mt$ with $\mt$ the correction factor
of \cite{MPW}.
\end{theorem}

\begin{lemma}\label{E:statement:1.2}\label{E:lem:uniqueness}
These data determine $G$ uniquely. Equivalently, $J$ is determined by its
cone coefficients and the requirement that
$c_iJ$, with $c_i=(1-tx_i)/(1-x_i)$, be reflection invariant and polynomial
in $x_i$ at each fixed degree in the other variables.
\end{lemma}
\begin{proof}
Reflection at a positive real row lowers height until the orbit leaves
the effective cone or reaches $Ad\le0$. At such a $d$, $wd-d$ is a
nonnegative combination of real simple roots for each $w$, by expanding
a reduced word into positive real roots paired with the antidominant
weight. Thus an orbit contains at most one such representative. Determine
$G_d$ there by increasing height using $[1]P^{-1}=1$ and propagate it
around the orbit. Orbits meeting a negative coordinate have coefficient
zero. For fixed other degrees, effectiveness of the reflected exponent
bounds the $i$-degree of $G$. The same bound applies to the expansion of
$c_i/P$, since $s_i$ permutes the positive real roots other than $\ee_i$.
The coefficient equality for $c_iJ$ at $d,s_id$ when $(Ad)_i>0$ now
determines $J_d$ from smaller heights. Unused real vertices may be retained
with degree zero throughout.
\end{proof}

\section{Leaf geometry and the three trace identities}\label{E:section:2}\label{E:sec:inputs}
Write $(v,w)=v^{\mathsf T}Cw$. A connected nonzero degree $\beta$ is
\emph{null} if $C_S\beta_S=0$ on its support $S$. Write $\beta=k\delta$
with $\delta$ primitive. A \emph{strict} block is a connected non-null
degree satisfying
\[
       -(\eta,\beta-\eta)\ge2\qquad(0<\eta<\beta)
\]
in the coordinatewise order. This includes real simple vertices. Every
other strict block has negative square. A particle partition is a multiset
of these strict and null blocks of sum $\alpha$.

\begin{remark}[Geometry of the marked sources]\label{E:statement:2.1}\label{E:ass:geom}
We use the ordinary-leaf classification and the marked-source comparison
of Theorems~\ref{L:statement:1.2}--\ref{L:statement:1.4} and
Sections~\ref{L:section:11}--\ref{L:section:12} and~\ref{L:section:13}--\ref{L:section:14}. Partitions
index the leaves, the partition into individual vertex particles
indexes the top leaf, and the intersection of a leaf with $F_\alpha$ is computed
on its source after the marked phase deletions below. We use the
finite-dual selection presentation, flatness over the support base for
symmetric charts, factorization with internal collisions, and the finite
Poisson comparisons for labelled sources. In particular we use the
following consequences.
\begin{enumerate}
\item Labelling the copies of an isotropic vertex gives the original
space as the permutation quotient. Marked covers and their identifications
on disjoint supports extend over the specified leaves. In a finite
Poisson quotient the test for a lift to the top leaf is constant along
each target leaf when the full fibre is a group orbit.
\item A strict nonsimple block has a two-dimensional leaf through the point
with all supports zero, all proper nonempty selections zero and $U=1$.
The grading for this block contracts the $U=1$ slice to that point and
preserves the types of separated blocks away from the limit.
\item The marked deletion rule uses closures inside the top leaf.
On a given null ray the allowed coincidences are exactly the groupings
in \eqref{E:eq:delete}, including the same rule on marked covers. The
comparison maps preserve support and the physical phases in factorization
coordinates up to invertible support factors.
\end{enumerate}
The comparisons are taken over a common field of definition in each finite
degree range. For the finite-dual presentation and flatness see
Section~\ref{L:section:9} and Proposition~\ref{B:prop:comparison}.
The quotient assertions follow from
Propositions~\ref{L:src:null-cloning} and~\ref{L:src:marked-quotient}
and the finite Poisson argument of Section~\ref{L:cov:section}.
For the strict contraction use Proposition~\ref{L:pi:strict-construction}
and the positive degrees of proper selections. The deletion rule
is the marked recursion of Theorem~\ref{L:main:recursion}.
\end{remark}

Use geometric Frobenius, alternating traces, and ambient $\IC^0$
normalized to degree zero on the smooth locus. Write $m_\rho$ for root
multiplicity in the ordinary Borcherds Lie algebra with one generator per
vertex, and put
\[
 D_C(x,t)=\prod_{\rho>0}\left(\frac{1-x^\rho}{1-tx^\rho}\right)^{m_\rho},
 \qquad
 \Delta_C=\prod_{\rho>0}(1-x^\rho)^{m_\rho}.
\]
\begin{proposition}[Three trace identities]\label{E:statement:2.2}\label{E:ass:tr}
For the symmetric matrices in the recursion the following identities
hold over the common split good reduction and all its finite extensions.
\begin{align}
 q^{-|\alpha|}\Tr(\Fr\mid R\Gamma_c(F_\alpha,\IC^0_{X_\alpha}))
    &=[x^\alpha]D_C^{-1}, \label{E:eq:total}\\
 b_\beta(t):=q^{1-|\beta|}\Tr(\Fr\mid V_\beta^{\mu_{\gcd\beta}})
    &=\frac{[x^\beta]D_C}{t-1}\qquad(\beta\text{ strict}).\label{E:eq:strict}
\end{align}
Here $V_\beta$ is the ordinary stalk on the single block at $U=1$,
and the cover trivializing the phase is $U=v^{\gcd\beta}$.
For real simples $b_{\ee_i}=1$. On a null ray phase monodromy is trivial,
$b_{k\delta}=q^{1-k|\delta|}\Tr(\Fr\mid V_{k\delta})$, and
\begin{equation}\label{E:eq:null}
 M_\delta(z)=1+t\sum_{k\ge1}b_{k\delta}z^k
 =\begin{cases}
 \displaystyle\prod_{n\ge1,a}(1-t^{e_a+1}z^n)^{-1}
      &\text{on affine support},\\
 (1-tz)^{-1}&\text{at a Jordan vertex}.
 \end{cases}
\end{equation}
The $e_a$ are the finite exponents. The restrictions in cohomology are
lisse along leaves, with external products on disjoint supports compatible
with permutations and Frobenius.
\end{proposition}
\begin{proof}
The total trace \eqref{E:eq:total} is
Theorem~\ref{B:thm:pbw}, or equivalently the central-fibre identity
in Theorem~\ref{C:thm:arith}. By that theorem the invariant trace
of a strict block is $P_{\beta,1}(q)$. Multiplying the trivial-character
line of \eqref{C:eq:strict} by $q^{1-|\beta|}$ gives
\eqref{E:eq:strict}. On an affine null ray put $h=|\delta|$, substitute $v=q$
and replace $z$ by $q^{-h}z$ in \eqref{C:eq:null}.
The exponent $kh-1-e_a$ then gives $t^{1+e_a}$ in the factor
of degree $k$. At a Jordan vertex all the stalk polynomials are one.
This proves \eqref{E:eq:null} in both cases. The same calculation
with $q$ replaced by $q^s$ applies over each extension of degree $s$.
Local constancy along a leaf and the product description follow
from Theorem~\ref{C:thm:primary} and disjoint factorization.
The factors are pulled back from the ordered support chart,
so permuting the labels permutes the factors with the usual
cohomological signs. These maps are defined over the common base.
\end{proof}

Only symmetric ambient traces are required. For example, the passage
from \eqref{E:eq:total} to \eqref{E:eq:strict} can be seen in the Grothendieck
ring of Weil representations. Write $\LL=[\Qell(-1)]$ and let $\Exp$
be the plethystic exponential, with inverse $\Log$. Its Adams operations
raise eigenvalues and variables simultaneously to powers. The trace
formulas over all extensions determine virtual classes by Vandermonde
inversion. Integrating the normalized central-fibre series over the
support line replaces $J^\circ=D_C(x,\LL^{-1})^{-1}$ by
$\Exp(\LL\Log J^\circ)=D_C(x,\LL)$, by factorization and
$\Sym^a\A^1=\A^a$. Duality gives
\[
 [R\Gamma(X_\beta,\IC^0)]=\LL^{|\beta|}[x^\beta]D_C(x,\LL^{-1}).
\]
Contraction on the phase cover identifies the left side with
$(1-\LL)[V_\beta^{\mu_{\gcd\beta}}]$ for a strict block.
Dividing traces by $1-q$ gives \eqref{E:eq:strict}. The null calculation
instead uses the ordered phase strata of Section~\ref{C:section:7}.

\section{Marked deletions and the contribution of a leaf}\label{E:section:3}\label{E:sec:marked}
A strict particle is recorded by $(v_j,r_j)=(\beta,1)$ and a null
particle by $(\delta,k)$ for $\beta=k\delta$. Let $d_j$ count copies of
the same type. Null particles of the same type may be given distinct
marks, each becoming a separate vertex. For these data $s$ put
\[
 B_{ij}=(v_i,v_j),\qquad |s|=\sum_j d_j .
\]
The underlying block of mark $j$ is $r_jv_j$. Indeed, the support
divisor $D_j$ contributes $r_jv_jD_j$ to the ambient divisor, while
the selected divisor $F_j$ contributes $v_jF_j$ to the argument
of the local line \eqref{L:loc:local-line}. Thus the pairings
$B_{ij}$ use the vectors $v_i,v_j$ before multiplication by the
levels. Write $T_s$ for the source
count before deletion and $L_s$ for the count after deletion. With the
original marks $L_s$ counts the indicated ambient leaf in its zero fibre.

On each null ray choose multiplicities $m_D$ of nonempty subsets $D$ of
the marks there, with $\sum_{D\ni j}m_D=d_j$. A subset becomes one new
mark of level $\sum_{j\in D}r_j$, even if another subset has the same
level. Let $\rho$ be the collection of these choices and $s_\rho$ the
resulting data. Each mark occurs at most once at a fixed phase point.
The marked comparison gives
\begin{equation}\label{E:eq:delete}
            T_s=L_s+\sum_{\rho\ne{\rm id}}L_{s_\rho}.
\end{equation}
Each term already counts its marked cover. The multiplicities $m_D$
introduce no factorial. Every nonidentity choice lowers the number of
particles. In particular the deletion cannot be implemented by simply
comparing two selected coordinates after specializing support to zero.

For a partition $\pa$ split each null type into separate marks, one
for each occurrence of a monomial $t^a$ in $b_{k\delta}$, and distribute
its multiplicity among them. Write $s'$ for the resulting data and
$w_j=t^a$ for a null mark, $w_j=b_\beta$ for a strict type. Denote the
leaf at zero by $L_{\pa,0}$.
\begin{proposition}\label{E:statement:3.1}\label{E:prop:leaf}
The contribution of the leaf is
\begin{equation}\label{E:eq:leaf}
 q^{-|\alpha|}\Tr(\Fr\mid R\Gamma_c(L_{\pa,0},\IC^0_{X_\alpha}))
          =\sum_{s'}q^{-|s'|}L_{s'}\prod_j w_j^{d_j(s')}.
\end{equation}
\end{proposition}
\begin{proof}
Label all null and negative-square particles individually. For the
negative-square labels the finite \'etale comparison over the required
open sets is verified in Section~\ref{E:sec:quotient}. We first show why
two labels $a,b$ of the same negative type cannot be exchanged by a
twisted Frobenius at zero support. Put $h=w_a-w_b$ for their support
difference, using $w_a,w_b$ locally for positions, and $p=-B_{aa}\ge2$.
If $X$ selects only $a$ of the two and $Y$ only $b$, then
\[
                            XY\in h^p\mathcal O
\]
on the labelled smooth symplectic open. At a single collision this is
the two-particle equation $xy=h^p U'$. The assertion elsewhere follows
by normality on the smooth open, since the locus of further collisions
has codimension at least two by the finite quotient below and flatness
of its symmetric target.

At $h=0$ at most one direction can have a nonzero selection. If neither
did, the torus scaling these phases inversely would fix the point.
Its Hamiltonian is $h$ up to sign, so $dh=0$. A nontrivial torus acting
effectively cannot act trivially on the tangent space of a smooth fixed
point, by equivariant formal parameters. Symplecticity gives opposite
weights. Since selection generators have weights $0,\pm1$, some $X,Y$
have nonzero linear terms. Their product has order two in a regular
local ring, contradicting divisibility by $h^p$ of order at least four.
Thus the sets of nonvanishing selections containing each repeated label
form a strict chain under inclusion. Take a permutation-stable family
of generators defined over the base. Frobenius must respect this order
and hence fixes the individual labels in the descent calculation.

Each negative label has an independent phase torus preserving the
deleted open. Indeed, on the dense locus used to define a null coincidence
the condition uses only the null phases and support units, and the
equality persists on taking closures. On disjoint supports the phase
action pulls a character summand $\mathcal V_\chi$ back to
$\mathcal K_\chi\boxtimes\mathcal V_\chi$ for a Kummer system
$\mathcal K_\chi$. This extends on the smooth labelled leaf because the
fundamental group of a dense open surjects onto that of each smooth
connected component. Restrict the extended identity to zero support.
The automorphism $(a,x)\mapsto(a,ax)$ identifies
\[
 H_c^\bullet(\Gm)\otimes H_c^\bullet(\mathcal V_\chi)
   \simeq H_c^\bullet(\Gm,\mathcal K_\chi)\otimes
              H_c^\bullet(\mathcal V_\chi).
\]
For a nontrivial character the right side vanishes, by the action of
deck translations on the cohomology of the power cover. This proves
vanishing after integration even if the ordinary stalk has nontrivial
characters. On the invariant part the ordered system is geometrically
constant and its arithmetic structure is read on separated supports.

A cycle of length $a$ permuting identical null blocks contributes
$b_{k\delta}(t^a)$ by the signed tensor permutation rule. Assigning one
monomial mark constant around the cycle gives exactly this trace.
Descent therefore gives the sum over marked covers above. The factors
$q^{|\beta|-1}$ change the normalization to $q^{-|s'|}$.
\end{proof}
For a symmetric input, subtract \eqref{E:eq:leaf} for every partition except the one into individual vertex particles from \eqref{E:eq:total}. The missing term is $q^{-|\alpha|}
T_{C,\alpha}$, since the top restriction is constant. All sources in
this subtraction have fewer particles than $|\alpha|$.

\section{Reduction of the level data to a symmetric matrix}\label{E:section:4}\label{E:sec:quotient}
Let $H=\{i:r_i>1\}$ and $L=I\setminus H$. Write $X$ for the ordinary
chart of the matching source of $(B,r;d)$ and $Y$ for the ordinary
chart of the level-one model of degree $d$ with symmetric matrix
$C'=\diag(r)B\diag(r)$. Label the particles at $H$, making each
copy a separate vertex with the same outside edges and no edges between
copies of the same colour. Put
\[
 W=\prod_{i\in H}\mathfrak S_{d_i},\qquad
 \Gamma=\prod_{i\in H}\mu_{r_i}^{d_i}.
\]
The respective labelled spaces have permutation quotients $X$ and $Y$.

\begin{lemma}\label{E:statement:4.1}\label{E:lem:power}
In oriented phase coordinates the rule $\tau_a\mapsto\tau_a^{r_a}$
at each high label and the identity on the other phases and supports
induce a Poisson quotient $X_{\rm lab}/\Gamma=Y_{\rm lab}$.
\end{lemma}
\begin{proof}
The bracket is $\{w_a,\tau_b\}=\delta_{ab}\tau_b/r_a$. To check the
rings, prescribe high selections $0\le k_a\le r_a$. In the finite-dual
presentation of Section~\ref{L:section:8} the remaining correspondence
is the ordinary low selection. For monic selected polynomials $F_j$ its
ideal acquires the factors
\[
 \prod_{a\ {\rm high},\,j\in L} F_j(w_a)^{p_{aj}k_a}
 \prod_{a<b\ {\rm high}}(w_a-w_b)^{p_{ab}H_{ab}(k_a,k_b)}.
\]
Here $p_{ab}=-B_{ab}$ for distinct vertices, with the copied edge
convention. For levels $r,s$ let $h=\gcd(r,s)$. Then
\[
 H_{ab}(k,l)=h\max\left\{\sum_{v=1}^h A_v B_v:
 \sum A_v=k,\ \sum B_v=l,\ 0\le A_v\le r/h,\ 0\le B_v\le s/h\right\}
\]
with integral variables. Indeed one counts selected layers of each
residue, with multiplicity $h$ for each matched pair. The low factors
are common to all lifts. The remaining differences are distinct primes
in the polynomial ring of the correspondence, so intersection takes
their separate maximum powers. At $k_a=0,r_a$ the factors reproduce the
ordinary edges $p_{ab}r_ar_b$. The low finite-dual pairing is unchanged.
This gives the inclusion of the target ring in the invariants, including
insertions and $U^{-1}$.

The inclusion is equality off collisions. At a single collision involving
a high point set $z=w_1-w_2$ and choose the orientation in which the
first single selection carries the difference. Every monomial
$\tau_1^a\tau_2^b z^c$ satisfies
\[
                 c\ge\max(0,p(sa-rb))
\]
by $H_{12}(k,l)\le\min(sk,rl)$, also for $s=1$. An invariant has
$a=ra'$, $b=sb'$. The resulting inequality is exactly the condition
for the ring generated by the difference, the two single selections and
the invertible full selection for $prs$ edges. Low collisions are unchanged.
The omitted locus on the support base has codimension at least two.
Tensoring the equalizer for functions on its complement with the flat
target algebra extends the equality everywhere. Density identifies the
extensions with the original functions.
\end{proof}

Call a partition of $d$ \emph{admissible} if its blocks are low singletons,
multiples of one high simple, or stars
\[
     \gamma=\ee_i+\sum_{j\in H}a_j\ee_j,\qquad
     i\in L,\quad \sum a_j>0 ,
\]
where the high vertices occurring are pairwise nonadjacent and
$p_{ij}=1$ for each. Write $\mathcal A$ for this set.
\begin{lemma}\label{E:statement:4.2}\label{E:lem:star}
The image of the labelled top leaf in $Y$ is the union of the leaves
indexed by $\mathcal A$.
\end{lemma}
\begin{proof}
The finite Poisson comparison allows the test on separated blocks.
Work first with labels. A connected block containing a high point and
a neighbour cannot be null. For a strict block take the contracted
point $y$ of Remark~\ref{E:ass:geom} and suppose that every lift is
in the top leaf. For each edge from a high label merge just its endpoints,
keeping all other particles separate and the full product one. This is
a valid strict pair since its effective edge multiplicity is at least two.
The strict contraction takes these configurations to $y$. Finiteness makes
the image of the complement of the top leaf closed. Thus the general
separated pair must also lift to the top.

A high--low pair upstairs has equation $xy=z^p$ after removing common
position and invertible full selection. At the origin this forces $p=1$,
and $\mu_r$ moves precisely the two transverse coordinates. For two high
points the semigroup of the proof of Lemma~\ref{E:lem:power} has bidegree
$(c,c-p(sa-rb))$. The difference has degree $(1,1)$, and each generator
has degree $p(sk-H,rl-H)$. Every nonzero axis degree is at least two.
For $h>1$ it is divisible by $h$ and for $h=1$ use $H=kl$.
The smallest degrees on the two axes and $(1,1)$ are therefore
indecomposable. All positive degrees vanish over the contracted point,
as is seen by taking invariant powers. The degree-zero units have rank
one. After fixing their value each indecomposable degree contributes
at least one cotangent direction, since its monomials form free orbits
under these units. With common position and the unit direction this
gives tangent dimension at least five in dimension four.

Every high label now has a low neighbour. Specializing the fixed locus
from its pair to a lift $x$ of $y$ shows that $\mu_{r_i}$ fixes $x$ and
moves only two tangent directions. Indeed the fixed locus of a finite
group on a smooth variety in characteristic zero is smooth with locally
constant tangent representation, and $\Gamma$ acts transitively on lifts.
Averaging functions gives all invariant covectors and the invariant
tangent space is symplectic. Hence
\[
 2=\operatorname{rank}_y\{\ ,\ \}
   =\dim (T_xX_{\rm lab})^\Gamma
   \ge 2|\gamma|-2\#\{\text{high labels in the block}\}.
\]
There is just one low particle. Conversely orient a star towards the
low centre and put $a_j=(w_j-w_0)\tau_j$, $b_j=\tau_j^{-1}$ for its
labelled leaves. Its selections are $\prod a_j^{k_j}$ and
$U\prod b_j^{r_j-k_j}$. The coordinates $w_0,U^{\pm1},a_j,b_j$
are free with brackets $\{w_0,U\}=U$, $\{a_i,b_j\}=-\delta_{ij}/r_i$
and zero cross brackets. Forgetting isotropic labels preserves all strict
cuts, and the contracted lift is fixed by the within-block permutations.
An isolated multiple of a high simple lifts to labelled singletons at
equal phase. These give the remaining cases.
\end{proof}

For the extra negative labels used in Proposition~\ref{E:prop:leaf}, insert
$g_i-1$ edges in each direction between copies. One loop cancels the
same-colour finite-dual denominator. The original selections are sums of
labelled selections with insertions. On the symmetric side the permutation
quotient follows by interpolation off collisions. At a pair, with
$h=w_1-w_2$, $x=h^{g_i-1}\tau_1$, $y=(-h)^{g_i-1}\tau_2$, the invariants
are generated by the average position, $h^2,x+y,h(x-y)$ and the invertible
full selection. Flatness again extends the equality. The composite to
the symmetric quotient is finite by Lemma~\ref{E:lem:power}, so the
forgetful map upstairs is finite too. The added edges contribute exactly
$2(g_i-1)k(d_i-k)$ to each internal cut. Strict blocks and the star test
are consequently preserved. By the finite Poisson comparison, the
preimage of the top leaf is the labelled top leaf, where the map is
\'etale by nondegeneracy. The permutation torsor on separated points
extends by the uniqueness of finite \'etale comparisons in Section~\ref{L:section:13}.

\begin{proposition}\label{E:statement:4.3}\label{E:prop:geometric}
Let $M$ be the symmetric space for $B$ in degree $(r_i d_i)_i$. For
partitions $\lambda_i\vdash d_i$ at high vertices let $\pa(\lambda)$
consist of the low singletons and one $kr_i\ee_i$ for each part $k$
at $i$. With $L^Z_{\pa,0}$ denoting a leaf in the zero fibre of $Z$,
\begin{equation}\label{E:eq:compare}
 T_X+\sum_{\lambda\ne(1^{d_i})_i}\# L^M_{\pa(\lambda),0}(\Fq)
       =\sum_{\mathfrak q\in\mathcal A}\# L^Y_{\mathfrak q,0}(\Fq).
\end{equation}
\end{proposition}
\begin{proof}
Let $V$ be the labelled top at zero. For each $\sigma\in W$ and
$\gamma\in\Gamma$, the endomorphisms $\gamma\sigma F$ and $\sigma F$
on $V$ are conjugate by the phase torus, by Lang's theorem for its
permutation twist. Here $F$ acts on points by $q$th powers. Averaging
fixed points gives $\#(V/W)(\Fq)=\#(V/(\Gamma\rtimes W))(\Fq)$,
since each stable geometric orbit contributes the group order before
division. Lemma~\ref{E:lem:star} computes the right side. The labelled
source comparison in $M$ permits only groups of high labels of the same
colour to coalesce. Assignments to a given partition form one $W$-orbit
on separated supports. The resulting degree-one cover extends over the
leaf. The singleton grouping has no distinct marks on a common ray
in this realization and gives precisely $T_X$.
\end{proof}
The only term with $|d|$ particles on the right is $T_Y$. The degree
of $M$ may be larger, but all its displayed terms have fewer particles.

\section{Deleting marks in the inverse series}\label{E:section:5}
We now work over $\mathbb Q(t)$, in each finite degree truncation. Use
$q=t^{-1}$ to define the formal counts $T^{\rm alg}_s$ by \eqref{E:eq:pg}
and solve \eqref{E:eq:delete} for $L_s^{\rm alg}$. All formal counts below
are normalized by $t$ per particle unless an unnormalized count is indicated.

\begin{lemma}\label{E:statement:5.1}\label{E:lem:marks}
Give the marks $j$ on one null ray variables $v_j=y_jz^{r_j}$ and put
$Y_j=tv_j$. The series before deletion depends on them via
$M=\prod_j(1+Y_j)$. After deletion use the same operation with
$M=1+\sum_jY_j$.
\end{lemma}
\begin{proof}
For the inverse series, first work on the fundamental cone. Marks on
a ray have equal outside neighbours and are pairwise orthogonal. When
there are at least two occupied marks on a nonisolated ray, they must
be leaves attached to one common neighbour of level one. Otherwise
there is a four-cycle or a high internal vertex. Compress such a family
to one leaf of total level $n$ with coefficient $[z^n](M-1)/t$.
The tree factor accounts for the powers of $t$ in this substitution.
A vertex with several neighbours must have level one and hence expands
uniquely. A two-vertex tree with both levels high is excluded. On an
isolated ray the rule is
\[
 \prod_j\left(1-\frac{u v_j}{1-tv_j^2}\right)
           =\Exp\big(-(t^{-1}-1)\Log M\big)
\]
by $\Log(1+Y_j)=Y_j-Y_j^2$ for monomials. Reflection uses only total
level on the ray. Thus compression, reflection and inversion define an
operation on the series $M$ for each ray.

In the deletion identity a coincident subset $D$ has variable
$Y_D=\prod_{j\in D}Y_j$. The power $t^{|D|-1}$ in $Y_D/t$ is the change
of normalization. Substitution of the proposed series on the right
of \eqref{E:eq:delete} recovers the original series by
$1+\sum_{D\ne\varnothing}Y_D=\prod_j(1+Y_j)$. Uniqueness follows by
the decrease in particle number.
\end{proof}

\begin{theorem}[The formal root identity]\label{E:statement:5.2}\label{E:thm:formal}
In the sum over all partitions of all degrees, replace every leaf
count on the right of \eqref{E:eq:leaf} by $L^{\rm alg}_{s'}$.
The resulting generating series is $D_C^{-1}$.
\end{theorem}
\begin{proof}
Keep the real vertices of the original quiver. For each negative-square strict $\beta$
use a distinct virtual vertex with variable $b_\beta x^\beta$ at level
one. On each null ray use Lemma~\ref{E:lem:marks} with one mark for each
monomial of each $b_{k\delta}$. This gives exactly $M_\delta$ of
\eqref{E:eq:null}, with $z=x^\delta$. A Jordan simple is already included.
Denote the inverse of the resulting series by $\mathcal J$. For an
isolated null ray its initial factor satisfies
\begin{equation}\label{E:eq:isol}
 \Exp\big(-(t^{-1}-1)\Log M_\delta\big)
       =\sum_{n\ge0}([x^{n\delta}]D_C)z^n .
\end{equation}
For a Jordan simple this is $(1-z)/(1-tz)$. On affine support the
relative inverse and affine product formulas of \cite[Theorems~3.12
and~4.2]{MPW}, including the imaginary-root factor of $D_C$, give
$\prod_{n\ge1,a}(1-t^{e_a}z^n)/(1-t^{e_a+1}z^n)$ on the right.
This also follows on the left by applying the stated Adams operations.

The projection of degrees intertwines real reflections since virtual
pairings are the pairings of the represented vectors. Every virtual degree
has a coordinate outside any given real simple vertex. Thus for fixed
other degrees the projection is finite, and $c_i\mathcal J$ retains
the reflection and polynomial properties of Lemma~\ref{E:lem:uniqueness}.
So does $c_iD_C$ by the permutation of roots other than $\ee_i$. For
$C\lambda\le0$ all terms above $\lambda$ are in their own fundamental
cones, since the extra rows are nonpositive. It remains to compare
coefficients there.

\smallskip\noindent\textit{Disjointness of the blocks.}
A virtual vertex represents $v=\beta$ or $v=\delta$ with level one or
$n$, respectively. Suppose two such vectors $v,w$ overlap. Put
$a=\min(v,w)$, $b=v-a$, $c=w-a$. Then
\[
                   -(v,w)=-(a,w)-(b,a)-(b,c).
\]
All terms are nonnegative. For $b\ne0$ the middle term is at least two
by strictness or the positive even cut of a primitive null vector.
Exchange $v,w$ if needed. Equal negative vectors also have edge weight
at least two, and equal null rays were compressed. None of these
overlaps can occur in a contributing forest.

Suppose real simples inside the support of $v$ also occur. Take one
connected component of their induced forest. Each outside neighbour
other than $v$ is disjoint from $v$ and must meet $v$ by an edge as
well. Acyclicity permits at most one exit. Its outside endpoint has
level one, either because it is internal, or because it is $v$ itself
and a null vector pairs to zero inside its support. Some real simple
then sees total neighbouring level at most one, contrary to the cone.

\smallskip\noindent\textit{Forced bridges.}
Work on one connected support. The only possible edges between the
disjoint blocks are bridges of the following two types.
\begin{enumerate}[label=(\roman*)]
\item A single edge $j$--$k$ with $\lambda_j=\lambda_k=1$.
\item A single edge $j$--$k$ with $\lambda_j=1$ and the entire $k$-side
of degree $n\delta$, $n\ge2$, $\delta_k=1$ for a primitive null vector.
\end{enumerate}
Conversely each bridge of type (i) gives a cut of value one inside
any block containing it. The null side in (ii) has all coordinates
at least two and cannot be split by a tree edge. Keeping the bridge
inside a block and cutting off one copy of $\delta$ gives value one.
Thus all these bridges have to be cut.

Remove the null sides of type (ii), then cut the bridges of type (i).
Every nonsimple remainder with more than one vertex has nonpositive
rows. A new positive row could only be a real vertex of multiplicity
one joined by a single edge to another such multiplicity. That edge
was already a bridge of type (i). A remaining null component is primitive
or was originally isolated. For a non-null remainder of degree $\nu$,
put $a_i=\eta_i/\nu_i$ on its support. The identity
\[
 -(\eta,\nu-\eta)=
 \sum_{i<j}p_{ij}\nu_i\nu_j(a_i-a_j)^2
       -\sum_i \nu_i(C\nu)_i a_i(1-a_i)
\]
gives positivity for every proper nonempty cut. A cut of value one
would give a bridge of type (i) or (ii) by the bridge criterion
\cite[Corollary~5.7 and Theorem~8.1]{CBmoment}, in the form of
Lemma~\ref{L:statement:A.6}. Either would have been present originally,
since no previously removed bridge attaches inside a side of
multiplicities at least two. Hence the remainder is strict.
This proves existence and uniqueness of the compressed forest.

\smallskip\noindent\textit{Evaluation at a bridge of type (i).}
Denote its two sides by $A,B$, with variables $X=x_j,Y=x_k$.
Modulo $(X^2,Y^2)$ write
$\Delta_A=\Delta_{A,0}(1+XL)$,
$\Delta_B=\Delta_{B,0}(1+YR)$. Then
\[
             \Delta_C=\Delta_{A,0}\Delta_{B,0}(1+XL+YR).
\]
In the Weyl--Kac--Borcherds denominator sum \cite{Bor}, selected imaginary
simples are orthogonal. Along a reduced word, read from right to left,
each real reflection increases its coordinate strictly. The first use
of a vertex with an occupied neighbour increases it by at least two.
Hence adjacent coordinates cannot both equal one. Since
$D=\Exp((1-t)\Log\Delta)$, the terms involving $X,Y$ here use only the
first Adams operation. Expanding $(1+XL+YR)^{1-t}$ gives
\begin{equation}\label{E:eq:bridge}
 [x^\lambda]D_C=\frac{t}{t-1}
             [x^{\lambda_A}]D_A\,[x^{\lambda_B}]D_B .
\end{equation}

\smallskip\noindent\textit{Evaluation at a bridge of type (ii).}
Write $B$ for its null side. Put
$\chi_k=e^{-\Lambda_k}\operatorname{ch}L_B(\Lambda_k)$ in variables
$x_i=e^{-\alpha_i}$, or $\chi_k=(1-x_k)^{-1}$ at a Jordan vertex.
The denominator sum gives
\[
 [X^0]\Delta_C=\Delta_{A,0}\Delta_B,\qquad
 [X]\Delta_C=([X]\Delta_A)\Delta_B\chi_k .
\]
Indeed, in a summand of exponent $\rho-w(\rho-\epsilon_E)$, where $E$
is an orthogonal imaginary subset and $\epsilon_E=\sum_{a\in E}\ee_a$,
an imaginary $j$ must belong to $E$. A real $j$ must occur exactly
once with no occupied neighbour at its first use, so it commutes to
the right end of the word. Conversely right multiplication by $s_j$
increases length for a word avoiding $j$. In both cases the remaining
sum avoids $j$ in the word and avoids $j$ and its neighbours in the
imaginary subset, with $\rho$ replaced by $\rho-\ee_j$. The $B$-factor
is the character numerator for $\Lambda_k$, or one at a Jordan vertex.
Therefore
\[
 [x^\lambda]D_C=[x^{\lambda_A}]D_A
        \,[x^{n\delta}](D_B\chi_k),\qquad
 [x^{n\delta}](D_B\chi_k)=t b_{n\delta}.
\]
The last equality follows from $(1-tx_k)^{-1}$ for a Jordan vertex.
In affine type $\delta_k=1$ makes $k$ an extending vertex, and the
coefficient is the $t$-multiplicity of $\Lambda_k-n\delta$ in the
basic representation, computed in \cite[Section~5.2, Corollary~2]{Vis}.

Each high leaf thus contributes $tb_{n\delta}$. Each ordinary block
contributes $(t-1)b_\beta$, with $b=1$ for a real simple, by
\eqref{E:eq:strict} and \eqref{E:eq:isol}. Including \eqref{E:eq:bridge} gives
$(t-1)t^{|T|-1}\prod_{v\in T}b_{\beta_v}$ on a connected tree.
The isolated null case was already evaluated. Multiplication over
components proves $\mathcal J=D_C$ on the cone and hence everywhere.
\end{proof}

\section{The formal quotient and the conclusion of the induction}\label{E:section:6}
The formal root identity handles the symmetric step. To proceed by
particle number one also needs an identity in the opposite direction.

\begin{proposition}\label{E:statement:6.1}\label{E:prop:formalquot}
The equality \eqref{E:eq:compare} holds for the unnormalized candidate
counts, using \eqref{E:eq:delete} on every leaf.
\end{proposition}
\begin{proof}
Write $x_i$ for a low variable and $y_j$ for a high one, $v_j=ty_j$.
Sum both sides in all degrees after multiplication by $t^{|d|}$.
On the left, a group of $k$ high labels of colour $j$ has level $kr_j$
and variable $t^{k-1}y_j^k$. The series in Lemma~\ref{E:lem:marks} is
$M_j=(1-v_j)^{-1}$ with the level measured in multiples of $r_j$.
On the right the series is identical with levels measured in units of
one, and the pairing is $C'$. Add a level-one colour for each admissible
star with vector and variable
\[
       \gamma_{i,a}=\ee_i+\sum_{j\in H}a_j\ee_j,
       \qquad z_{i,a}=x_i\prod_{j\in H}v_j^{a_j}.
\]
Writing $b_a=\sum r_ja_j\ge2$, its square is $B_{ii}-2b_a\le-2$.
These substitutions enumerate exactly the indicated partitions,
with equal groups counted as one colour.

Take the inverses. The real row at $i$ on both sides is
$\sum_{k\in L}B_{ik}d_k-\sum_{j\in H}p_{ij}r_jd_j$. Thus it suffices
to compare their forest contributions on the fundamental cone.
On the left, absorb all high leaves attached to a low centre into
one star. The leaves must be mutually nonadjacent, and no such colour
can be incident to another occupied centre. For $k$ labels of a given
colour the tree factor supplies $t$ and the variable change supplies
$t^{k-1}$, giving precisely $v_j^k$ with its degree variable. A whole
tree collapsing to one negative vertex also has the right coefficient.

Conversely, an unabsorbed high colour on the right has every nonzero
external pairing at most $-2$ and can only be isolated. Two stars sharing
a centre have pairing at most $2-b_a-b_{a'}\le-2$. A star cannot coexist
with a residual imaginary centre either. For a residual real centre its
edge to the star has multiplicity $e=b_a-2$. If $e\ge2$ it is forbidden.
Every other neighbour of this centre must be adjacent to its star as
well, since any contribution through high particles alone would have
multiplicity at least two. The cone requires two neighbours counted with
edge multiplicity. For $e=1$ this forces a triangle, and for $e=0$
it forces a four-cycle. Both are excluded.

Any extra pairing between distinct centres produced by their high
particles is at most $-2$ when nonzero. Thus expanding all stars gives
the original forest with no extra edges. An unused high colour has the
same isolated factor on either side,
\[
 \Exp\big(-(t^{-1}-1)\Log M_j\big)=(1-y_j)/(1-ty_j).
\]
An absorbed colour cannot also contribute an isolated particle because
of the edge to its star. The forest comparison is therefore bijective
and preserves the coefficient.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{E:thm:count}]
In degree zero both counts are one. Suppose all counts with fewer
than $n$ particles agree, including their deleted versions. First use
a symmetric matrix in degree $n$. The total \eqref{E:eq:total} agrees
with Theorem~\ref{E:thm:formal}. By Proposition~\ref{E:prop:leaf} and the
induction hypothesis every proper lower term agrees separately. The
remaining partition into individual vertex particles has weight one and no deletion, proving
the symmetric assertion in this degree. Next compare
Propositions~\ref{E:prop:geometric} and~\ref{E:prop:formalquot}. The only
other term of size $n$ is the symmetric count just determined. This
gives equality for every allowed choice of levels. Finally
\eqref{E:eq:delete} gives the deleted counts of size $n$.

There are only finitely many auxiliary data in any fixed degree.
Thus we can choose a common reduction by discarding the union of
the finite sets of excluded places. For a loopless initial
matrix the nonzero fundamental-cone initial values vanish. Indeed every
leaf of a unit tree has positive real row and an isolated real vertex
does too. We now recover the relative inverse from these initial
values. Put $\Lambda=\bigcap_{w\in W}w\NN^I=Q^+_{\rm im}$ in the
notation of \cite[Section~2.2]{MPW}. Since $G$ is invariant and
effective, it is supported on $\Lambda$.

Let $j_\alpha=[x^\alpha](P^{-1}G)$. We claim $j_\alpha=0$ for
$0\ne\alpha\in\Lambda$. Induct on height. The fundamental cone
is settled by the initial values. Otherwise choose a positive
row $i$, fix the other coordinates, and put
$n=\alpha_i$, $b=-\sum_{j\ne i}C_{ij}\alpha_j$. Then
$0\le b-n<n$. Denote the coefficients along this string by $j_k$.
Reflection of $c_iJ$ from Lemma~\ref{E:lem:uniqueness} gives
\begin{equation}\label{E:e:segment}
 j_n=j_{b-n}-(1-t)\sum_{k=b-n}^{n-1}j_k .
\end{equation}
All degrees on the right lie on the integral segment from
$s_i\alpha$ to $\alpha$. They belong to $\Lambda$ because its
defining inequalities are linear. None is zero, since a positive
multiple of a simple root is outside $\Lambda$. All have smaller
height. This proves the claim, hence
\begin{equation}\label{E:e:relative}
                  [P^{-1}G]_{\Lambda}=1.
\end{equation}
With the support condition, this equation determines $G$ by
successively removing lower heights. Thus $G=\mt^{-1}$ in the
relative-inverse characterization of \cite[(3.11), Theorem~3.12]{MPW}.
The purely algebraic Weyl sum of Theorem~\ref{D:statement:8.1} gives the
same relative inverse independently of the geometric calculation in
\chapref{D}.
\end{proof}

\paragraph{Dependence on the affine calculation.}
Equation~\eqref{E:e:relative} was obtained by induction on the leaf
sum followed by induction on height. For a direct check of
\eqref{E:eq:isol}, write $h=|\delta|$ and
$P_\delta(z,v)=\sum_{k\ge0}P_{k\delta}(v)z^k$ for the ordinary
stalk series. The contraction calculation of Section~\ref{C:section:7}
before the affine product is evaluated gives
\[
 \sum_{k\ge0}v^{kh}[x^{k\delta}]D_C(x,v^{-1})z^k
     =\Exp((1-v)\Log P_\delta(z,v)).
\]
Substitute $v=t^{-1}$ and replace $z$ by $t^hz$.
Since $P_\delta(t^hz,t^{-1})=M_\delta(z)$ by the trace
normalization, this is exactly \eqref{E:eq:isol}. For the explicit
affine coefficients in \eqref{E:eq:null} and the basic-representation
calculation at a bridge of type (ii), the argument still uses the
affine product and string-function inputs specified in Section~\ref{E:section:5}.
The direct count in \chapref{D} avoids these
null-block evaluations.

\subsection*{Running the recursion over a number field}
The same calculation can be made before reduction.
Choose a common number field $K$ for the geometric comparisons.
Theorem~\ref{C:thm:arith} gives the identities of
Proposition~\ref{E:ass:tr} in the Grothendieck ring of continuous
$\ell$-adic Galois representations, by the substitutions in its proof.
Interpret
$q$ as $\LL$ and point counts as
$\langle Z\rangle=[R\Gamma_c(Z_{\overline K},\Qell)]$. Then the same
induction gives
\[
    \LL^{-|d|}\langle\mathcal T_{B,r;d}\rangle
       =[x^d]I_{B,r}^{\rm alg}(x,\LL^{-1}).
\]
Here $\mathcal T_{B,r;d}$ is the top locus of the corresponding source
over zero, and each coefficient is evaluated as a polynomial in
$\LL^{-1}$. We explain the two descent steps.

In Proposition~\ref{E:prop:leaf}, geometric vanishing of the Kummer
contribution gives the zero Galois representation. The order of
repeated negative labels is defined by the vanishing conditions of the
selections. Decomposing by this order distinguishes all labels over $K$.
For repeated null labels the signed tensor powers with their permutation
action are determined in the representation ring by the original
alternating class. One sees this by filtering the tensor power by total
filtration degree and passing to the associated graded. Equivalently,
the character on each cycle is the corresponding Adams operation.
The monomial colouring of \eqref{E:eq:null} then gives the invariant
classes of the marked covers.

For Proposition~\ref{E:prop:geometric}, the rational compactly supported
cohomology of a finite quotient is obtained by taking invariants, also
in the presence of stabilizers. The phase torus acts trivially on
$H_c^\bullet(V)$. Indeed $(a,x)\mapsto(a,ax)$ over the torus induces
an endomorphism of the constant cohomology sheaves of the first
projection, equal to the identity at the unit. Connectedness proves
the assertion everywhere. Hence
$\langle V/W\rangle=\langle V/(\Gamma\rtimes W)\rangle$ Galois
equivariantly. All other steps use additivity and exterior products.
After spreading out a fixed finite collection of top loci, shrink the
base so that the compactly supported cohomology sheaves are lisse.
Base change and the trace formula yield the desired counts, using only
constant coefficients in this final specialization.

\begin{example}[A Jordan vertex joined to a real vertex]\label{E:statement:6.2}
For $C=\left(\begin{smallmatrix}0&-1\\-1&2\end{smallmatrix}\right)$
in degree $(2,1)$ write $g=q-1$. The only lower partition is
$\{2\ee_1,\ee_2\}$. Its source $X$ has a level-two vertex. In the
symmetric comparison $Y$ the effective pair has two edges, so at zero
the transverse equation is $ab=0$ with its origin removed on top.
The admissible star puts back that origin, with its invertible phase.
Thus $T_X=2g^2+g=g(2q-1)$. Since $b_{2\ee_1}=t$ and
$\Delta_C=1-x-y\bmod y^2$, we have
\[
 D_C^{-1}\equiv\frac{1-tx}{1-x}
       \left(1+\frac{uy}{1-x}\right)\pmod{y^2},\qquad
 T_{C,(2,1)}=q^3u(1+2u)-g(2q-1)=g^2(3q-1).
\]
Replacing $T_X$ by the top count of $Y$ would overcount by $g$.
\end{example}

\begin{example}[Three marks on the same ray]\label{E:statement:6.3}
Take a single low centre and high or low leaves of levels $1,2,3$
on one ray, each attached by one primitive edge. Each leaf has a
coordinate pair on $ab=0$ in the zero fibre. For one of each mark,
put $a_0=2q-1$. Before deletion the count is $(q-1)a_0^3$. Equality
of phase on this chart is equality of the whole coordinate pair.
The deleted count is therefore
$(q-1)a_0(a_0-1)(a_0-2)$. The exceptional grouping $\{1,2\}$ has
the same total level as $\{3\}$. They still give two different marks
when computing the corresponding lower term.
\end{example}

\subsection*{Agreement with the direct count}
We now apply Section~\ref{D:section:2} to the standard matching
of the same auxiliary datum.
The matrix in the convention of \chapref{D} is
$\widehat C=\diag(r)B$, so that
$\widehat C^{\mathsf T}=B\diag(r)=A$. Its diagonal is unchanged since
the vertices with $r_i>1$ are isotropic. For an edge $ij$ the
two local conditions there reduce to
$|B_{ij}|\min(r_i,r_j)=1$. On a tree satisfying these conditions
the integral incidence map is surjective precisely when all
vertices of level greater than one are leaves. Indeed, if such a
vertex is internal, each incident edge has a level-one neighbour.
Modulo a prime dividing the central level, two incident rows are
then proportional. Conversely, root the tree at a level-one vertex.
Deleting that column leaves a triangular minor with diagonal
entries of absolute value one, in order of increasing distance
from the root. This proves the two prescriptions agree on every
connected support with an edge. They also agree at an isolated
vertex. Lemma~\ref{E:lem:uniqueness} identifies their series.
This comparison uses the same particle multiplicities throughout.

\subsection*{Individual leaf counts without stalks}
\begin{corollary}[Expansion by paths of marked identifications]\label{E:statement:6.4}
\label{E:e:paths}
Take an initial partition $\pa$ of a symmetric ambient quiver and
its datum $s$. Use the marked comparison \eqref{E:eq:delete} and
the standard matching of Section~\ref{D:section:2} for each datum
reached from $s$. For $a$ such a datum write $d_a$ for its multiplicities,
$|a|=\sum_j(d_a)_j$, and $I_a$ for its normalized open-leaf
series before deletion. On a common split good reduction,
\begin{equation}\label{E:e:pathsum}
 \# L_{\pa,0}(\Fq)=L_s
  =\sum_{s=s_0\to\cdots\to s_h}
      (-1)^h q^{|s_h|}
      [\mathbf x^{d_{s_h}}]I_{s_h}(\mathbf x,q^{-1}).
\end{equation}
The sum includes the empty path. Each arrow represents one
nonidentity recipe of Section~\ref{E:sec:marked}. The same expansion
computes the count $L_s$ for an already marked starting datum.
\end{corollary}
\begin{proof}
The finite comparison and disjoint decomposition of
Theorems~\ref{L:statement:11.6} and \ref{L:statement:14.7} and Corollary~\ref{L:statement:15.2}
identify the initial leaf and give \eqref{E:eq:delete}. At every
node $a$, Theorem~\ref{D:statement:1.2} computes the full term
$T_a=q^{|a|}[\mathbf x^{d_a}]I_a$. Substitute this in
$L_a=T_a-\sum_{\rho\ne{\rm id}}L_{a_\rho}$ and iterate.
The particle count strictly decreases, so expansion terminates.
Even when two paths yield the same final numerical matrix each
path contributes once. The covers are counted as spaces in
\eqref{E:eq:delete}, so there is no multiplier equal to a covering
degree. In normalized counts an edge $a\to b$ contributes the
factor $-t^{|a|-|b|}$.
\end{proof}

Formula~\eqref{E:e:pathsum} is an application of the direct theorem.
It is not an input to the induction proving Theorem~\ref{E:thm:count}.
For the IC trace on a specified leaf, first introduce the colourings
of Proposition~\ref{E:prop:leaf}, then apply \eqref{E:e:pathsum} to
each resulting marked count with the weights in \eqref{E:eq:leaf}.
The weights here are the invariant traces in Proposition~\ref{E:ass:tr}.

\section{The Kac--Moody orbit formula by summation over leaves}\label{E:section:7}\label{E:e:gk}
For a loopless symmetric matrix let $\mathcal M^\alpha_0$ be the fibre
of the based-map space over $\alpha[0]$. Identify simple coroots and
simple roots by their indices. By Theorem~\ref{A:mt:main} the based-map space is the open leaf
over the support base. We now apply the calculation of
Section~\ref{E:section:6} to its fibre at zero.

\begin{corollary}\label{E:statement:7.1}\label{E:cor:gk}
Let $C$ be symmetric and loopless. With the flag and orbit conventions
of Corollary~\ref{A:a:orbit}, on the common split good reductions
we have coefficientwise
\[
 \sum_\alpha q^{-|\alpha|}\#(T^{-\alpha}\cap S^0)x^\alpha
   =\sum_\alpha q^{-|\alpha|}\#\mathcal M^\alpha_0(\Fq)x^\alpha
   =\mt(x,t)\prod_{\rho\in\Phi^+_{\rm re}}\frac{1-tx^\rho}{1-x^\rho}.
\]
Here $T^{-\alpha},S^0$ are the opposite semi-infinite orbits over
$\Fq((z))$ in the conventions of \cite{BFK}.
\end{corollary}
\begin{proof}
For a fixed finite range first choose the common arithmetic model
of Proposition~\ref{A:statement:6.2}. The cocharacter indexing the orbit
is $\gamma=\sum_i\alpha_i\beta_i^\vee$, abbreviated to $\alpha$
in the displayed formula. By \cite[Theorem~2.7]{BFK}, the first
cardinality is the number of based maps whose entire coloured
divisor lies at zero. By Theorem~\ref{A:statement:1.1} and Corollary~\ref{A:statement:6.3},
the latter fibre is identified on points with $\mathcal T_\alpha$.
Thus the middle coefficient is $q^{-|\alpha|}T_{C,\alpha}$.

Here is the leafwise calculation of this coefficient. Take
$[x^\alpha]D_C^{-1}$ from \eqref{E:eq:total}. Subtract the
contribution \eqref{E:eq:leaf} for each partition other than the
one into individual vertex particles. Each such contribution
uses fewer particles. The induction of Section~\ref{E:section:6} evaluates it
by the corresponding marked formal term. Theorem~\ref{E:thm:formal}
then leaves precisely $[x^\alpha]P/G$. The relative inverse
\eqref{E:e:relative} gives $P/G=P\mt$, as asserted.
\end{proof}

The two geometric proofs share the zero-divisor comparison
of \chapref{A}. Here the total trace and the invariant stalks
determine each term to be subtracted. In Section~\ref{D:section:9}
extension by zero computes the inverse open series directly.
Neither proof uses generation in Theorem~\ref{B:thm:hopf}.

For a general symmetrizable input the levels in the matching model may
occur at real vertices. The reduction of Section~\ref{E:sec:quotient}
requires the high vertices to be isotropic. In fact, for
\[
 C=\begin{pmatrix}2&-2&-3\\-1&2&0\\-1&0&2\end{pmatrix},
       \qquad\alpha=(1,1,1),
\]
the chart in Section~\ref{A:section:7} is smooth, with levels $(6,3,2)$, and the
zero fibre is $\Gm$ times two copies of the nodal cross $zw=0$.
The map locus omits the simultaneous origin of the crosses. Thus
\[
 T_{C,\alpha}=(q-1)(2q-1)^2,\qquad
 \#\mathcal M^\alpha_0(\Fq)=4q(q-1)^2.
\]
The difference after normalization is $ut^2$. The two counting problems are distinct in this generality.
For arbitrary matching levels the direct top-count argument of
Theorem~\ref{D:statement:1.2} computes the open count directly.

\section{The primitive summand on the small diagonal}\label{E:section:8}
For symmetric quivers, allowing loops, we have obtained $I_C=P/G$ in
two ways. We now identify the part of the geometry that gives
its plethystic logarithm. On the moving support base the open
leaf factors over disjoint divisors, since Poisson ranks add on
products. Translation preserves this leaf. Spread out these
identities over the common base for the degrees under consideration.
The compactly supported direct image of the constant sheaf is mixed
by the stability of mixed complexes under $R\pi_!$ \cite{BBD}.
Let
\[
 \pi_\alpha:O_\alpha\longrightarrow
 H_\alpha=\prod_i\Sym^{\alpha_i}\A^1,\qquad
 \mathcal F_\alpha=R\pi_{\alpha,!}\Qell(|\alpha|).
\]
Write $i_\alpha$ for the point $\alpha[0]$, and
$\Delta_\alpha(z)=\alpha[z]$ for the small diagonal, distinguishing
this map from the Weyl denominator by its subscript. Work in a finite
range with residue characteristic larger than the heights in question.
Let
\[
 \mathcal P_\alpha^{j,w}=\operatorname{Gr}^W_w\,{}^pH^j\mathcal F_\alpha,
 \qquad
 \mathcal E_\alpha=\bigoplus_{j,w}\mathcal P_\alpha^{j,w}[-j].
\]
For a pure perverse sheaf $P$ let $P_{\Delta_\alpha}$ be its summand
of strict support the small diagonal. By geometric semisimplicity
\cite{BBD} the sum of all these simple summands is canonical and stable
under Frobenius. Equivalently, with $j_\alpha$ the complementary open,
\[
 P_{\Delta_\alpha}
   =\ker\big(P\longrightarrow{}^pH^0 Rj_{\alpha,*}j_\alpha^*P\big).
\]
Indeed the kernel is maximal with support inside the diagonal and
translation excludes any smaller nonempty support. Translation also
makes the summand constant along the diagonal. Define
\begin{equation}\label{E:eq:primitive}
 \mathcal B_\alpha=\bigoplus_{j,w}
      i_\alpha^*(\mathcal P_\alpha^{j,w})_{\Delta_\alpha}[-j]
       \qquad(\alpha\ne0).
\end{equation}
It matters that strict support is taken first. Every partition closure
passes through $\alpha[0]$.

Write $\star$ for exterior product followed by finite pushforward along
addition of coloured divisors. Symmetric powers use the signs of
complexes. In the following statement the degrees are completed.
\begin{proposition}\label{E:statement:8.1}\label{E:prop:primitive}
There is an isomorphism preserving perverse and weight gradings
\[
 \bigoplus_{\alpha\ge0}\mathcal E_\alpha x^\alpha
  \simeq
 \Sym_\star\left(\bigoplus_{\beta\ne0}
   \Delta_{\beta,*}\underline{\mathcal B_\beta}\,x^\beta\right).
\]
The summands on the right of symmetric degree one are precisely the
primitive part for the coproduct splitting disjoint blocks.
\end{proposition}
\begin{proof}
We give the coloured version of the factorization argument in
\cite[Sections~3.6--3.7]{DGT}. Over pairwise disjoint supports the
addition map is \'etale. Factorization, base change with compact supports
and K\"unneth give the exterior product rule for $\mathcal F$.
The same holds for $\mathcal E$ by exactness of \'etale restriction for
the perverse structure, the perverse K\"unneth isomorphism and the
external weight filtration.

For an unordered partition $\nu=\{\beta_1,\ldots,\beta_r\}$ of $\alpha$
let $S_\nu$ be the locus of $r$ distinct points of these multiplicities.
Its closure is the image of the finite map
\[
 a_\nu:(\A^1)^r\to H_\alpha,\qquad
           (z_b)\mapsto\sum_b\beta_b[z_b].
\]
Write $W_\nu$ for the permutations of equal blocks. At a general point
of the support of any geometric simple constituent, label the distinct
points and use the disjoint product chart. If the general point is in
$S_\nu$, the pulled-back support lies generically in the product of
the corresponding small diagonals. By the exterior product description
each factor must have support inside its own small diagonal. Translation
then gives that entire diagonal. It follows that the original support
is $\overline S_\nu$, and its contribution on the ordered distinct
locus is the exterior product of the corresponding
$\underline{\mathcal B_{\beta_b}}$, with graded permutation descent.

The shifted constant sheaves on $(\A^1)^r$ are middle extensions from
the distinct locus. Finite pushforward is perverse exact and commutes
with the open extensions used to define the image of $!$ in $*$.
Taking finite group invariants is exact. The entire contribution is
therefore
\[
       \left(a_{\nu,*}
             \big(\boxtimes_b\underline{\mathcal B_{\beta_b}}\big)
       \right)^{W_\nu}.
\]
Sum over $\nu$. The coproduct on the symmetric algebra sends a generator
to $b\otimes1+1\otimes b$. On each ordered open stratum it splits the
distinct blocks into two groups and extends by middle extension. On
$r\ge2$ blocks, splitting off one block and multiplying back gives
$r$ times the identity. Thus the joint kernel of all proper two-part
coproducts is exactly the one-block summand.
\end{proof}

Since the fibre of $a_\nu$ over $\alpha[0]$ has a single geometric point,
finite base change gives
\[
 \bigoplus_\alpha i_\alpha^*\mathcal E_\alpha x^\alpha
     \simeq\Sym\left(\bigoplus_{\beta\ne0}\mathcal B_\beta x^\beta\right).
\]
Additivity for both filtrations identifies the alternating classes of
the stalks of $\mathcal E$ and $\mathcal F$. Consequently
\[
 \sum_\alpha [R\Gamma_c(\mathcal T_\alpha,\Qell)(|\alpha|)]x^\alpha
             =\Exp\left(\sum_{\beta\ne0}[\mathcal B_\beta]x^\beta\right)
\]
in the completed Grothendieck ring of Weil representations. For loopless
$C$ use the exponent convention of \cite[(5.1)]{MPW},
\[
 \mt=\prod_{\lambda\in Q^+_{\rm im}\setminus\{0\}}
       \prod_{n\ge0}(1-t^nx^\lambda)^{-m(\lambda,n)},\qquad
 m_\lambda(t)=\sum_n m(\lambda,n)t^n .
\]
\begin{corollary}[The primitive Weil class]\label{E:statement:8.2}\label{E:e:weilm}
Let $C$ be symmetric, allowing loops, and write $\LL=[\Qell(-1)]$.
With $G=G_C$ as in \eqref{E:eq:pg}, the alternating Weil classes of
\eqref{E:eq:primitive} satisfy
\[
 \sum_{\beta\ne0}[\mathcal B_\beta]x^\beta
   =(1-\LL^{-1})\sum_{\rho\in\Phi^+_{\rm re}}x^\rho
       -\Log G_C(x,\LL^{-1}).
\]
If the quiver is loopless, this gives
\begin{equation}\label{E:e:branches}
 [\mathcal B_\beta]=
 \begin{cases}
     1-\LL^{-1},&\beta\in\Phi^+_{\rm re},\\
     \sum_{n\ge0}m(\beta,n)\LL^{-n},&\beta\in Q^+_{\rm im},\\
     0,&\text{otherwise}.
 \end{cases}
\end{equation}
In particular
\begin{equation}\label{E:eq:traceprimitive}
 \Tr_{\rm alt}(\Fr_q\mid\mathcal B_\lambda)=m_\lambda(q^{-1})
               \qquad(0\ne\lambda\in Q^+_{\rm im}).
\end{equation}
\end{corollary}
\begin{proof}
In every fixed degree Theorem~\ref{E:thm:count} gives the
identity $I_C=P/G_C$ over every finite extension.
Equality of all power traces implies equality of virtual Weil
classes. After collecting the finitely many distinct nonzero
eigenvalues, the linear equations for consecutive powers have
invertible Vandermonde matrix. Take the plethystic logarithm of
the symmetric-algebra identity above. The real product contributes
$(1-\LL^{-1})\sum_{\rho\in\Phi^+_{\rm re}}x^\rho$.
The other term is $-\Log G_C(x,\LL^{-1})$. For a loopless
quiver $G_C^{-1}=\mt$, and the Euler factorization of $\mt$
gives the second line of \eqref{E:e:branches}. These sets
of degrees are disjoint, giving the other assertions.
\end{proof}

In the loopless case, keeping those partitions in which \emph{every} block lies in
the positive imaginary cone realizes the correction factor on
the graded object. Merely imposing that the sum belongs to this
cone would also retain products of real-root terms. The class
in \eqref{E:e:branches} does not recover the individual cohomology
groups. The argument gives no splitting of the original $R\pi_!$
complex, whose stalks may carry connecting differentials.

\begin{proposition}[Disconnected support]\label{E:statement:8.3}\label{E:e:discon}
If the support of $\beta$ is disconnected, then
$\mathcal B_\beta=0$ as a graded object, also in the presence of loops.
\end{proposition}
\begin{proof}
Split the vertices into two nonempty groups with no edges between
them. Even at coincident positions the top family is the product
of the two independent top families, since the Poisson ranks add.
Its direct image is an external product on the entire support base.
Each simple support in its graded perverse cohomology is stable
under independent translations of the two groups. A nonempty such
support cannot be contained in the small diagonal.
\end{proof}

\subsection{Consequences for the exponents}
We now restrict to loopless quivers. The argument at the level
of alternating classes recovers the support and divisibility statements of
\cite[Theorems~7.5--7.6]{MPW}. For $0\ne\lambda\in Q^+_{\rm im}$,
\begin{equation}\label{E:e:exponents}
 m_\lambda(t)\in (1-t)^2\mathbb Z[t],\qquad
 m_\lambda(0)=\dim\mathfrak g_\lambda,\qquad
 m_\lambda(t)=0\ \text{if $\lambda$ is not a root}.
\end{equation}
To see integrality and polynomiality of the Euler exponent at each height,
divide out the factors at lower heights and read the finite polynomial coefficient
there. Modulo $(1-t)^2$,
\[
 P^{-1}\equiv 1-(1-t)\sum_{\rho\in\Phi^+_{\rm re}}\sum_{a\ge1}x^{a\rho}.
\]
No positive multiple of a real root lies in the imaginary cone.
By \eqref{E:e:relative}, induction on height gives
$G\equiv1\bmod (1-t)^2$, hence the same congruence for $\mt$.
Ordinary logarithms preserve this congruence over $\mathbb Q$,
as do all Adams substitutions $t\mapsto t^a$. The plethystic
logarithm and integrality give the divisibility.

For the constant term, specialize Theorem~\ref{D:statement:8.1} at
$t=0$. Its inversion-set product becomes
$(-1)^{\ell(w)}x^{\rho-w\rho}$ for a Weyl vector $\rho$.
The Weyl--Kac denominator identity gives $G(x,0)$ equal to the
imaginary-root denominator, since $P(x,0)$ cancels the real
factors. Comparing Euler exponents gives the middle equality.

Finally the coefficients of $\Log\mt$ are invariant because the
Weyl action preserves the imaginary cone and commutes with Adams
operations. Reflect $\lambda$ to a nonzero antidominant vector.
If its support is connected, the fundamental-region criterion
\cite[Theorem~5.4]{Kac} makes this vector an imaginary root.
For disconnected support restrict the relative inverse to the
occupied subdiagram. This restriction agrees with the correction
for the subdiagram because the real-root product restricts and the
zero initial values and reflection strings on the remaining
vertices are unchanged. On a disjoint union these data factor
by uniqueness, so the logarithm has no term involving both
components. This proves \eqref{E:e:exponents}.

\section{The three-arrow Kronecker quiver}\label{E:section:9}
Write $ab$ for the degree $(a,b)$ and $I_{ab}=[x^ay^b]I_C$. In degree
$11$ the equation is $XY=h^3U$, $h=w_1-w_2$, $U$ invertible.
The top deletes $h=X=Y=0$. The open $X\ne0$ has fibre $\Gm^2$
over the entire support base. Its reduced complement in the top is
$\Gm^2$ over the diagonal. For $E=R\Gamma_c(\Gm^2,\Qell)(2)$ the
open--closed triangle gives
\[
 \underline E_{\A^2}\longrightarrow\mathcal F_{11}
       \longrightarrow\Delta_{11,*}\underline E_{\A^1}
       \xrightarrow{+1}.
\]
The connecting maps on perverse cohomology vanish because the simple
supports differ. Taking the weight grading and strict support yields
\[
 \mathcal B_{11}\simeq\Qell(2)[-2]\oplus
        \Qell(1)^{\oplus2}[-3]\oplus\Qell[-4].
\]
Its total Betti number is four and its trace is $u^2$.
There is also a direct test of the cancellation on a transverse line.
Set $w_2=0$ and let $K$ denote the restriction of $\mathcal F_{11}$
to this copy of $\A^1_h$. Then
\[
 \operatorname{Fib}\big(R\Gamma(\A^1,K)\longrightarrow K|_{h=1}\big)
      \simeq E .
\]
Indeed the constant term of the open--closed triangle restricts
isomorphically to its fibre at $1$ in ordinary cohomology. The term
supported at $0$ has zero restriction there. This test first takes
compact supports along the family and then ordinary cohomology on
the line. The central fibre alone does not retain this restriction map.

We now compute the trace contributions of the four leaves in the
table of Section~\ref{L:ex:kronecker}. In degree $22$ the first Serre relations in mixed degrees are at $41$
and $14$. In the rectangle through $22$ the positive roots
$10,01,11,12,21,22$ have multiplicity one, by the free Lie formula
in the mixed degrees. Expanding $D_C$ gives
\[
 [x^2y^2]D_C^{-1}=2u+3u^2+u^3,\qquad b_{11}=t,\quad b_{22}=t+t^3.
\]
Only the phase-invariant trace occurs in $b_{22}$. The proper blocks
$12,21$ are excluded by cuts of value one. With $g=q-1$ the complete
list of lower contributions is
\[
\begin{array}{ccc}
\toprule
 \text{Partition}&\text{Leaf count at zero}&
        \text{Normalized contribution}\\ \midrule
 22&g&u(t+t^3)\\
 11+11&g^2&u^2t^2\\
 11+10+01&6g^3+4g^2&(6u^3+4u^2t)t\\
\bottomrule
\end{array}
\]
For the repeated $11$ the pairing is $-2$ and the permutation quotient
exchanges the two copies of $\Gm^2$ on the labelled top. For the last
row the three edges have multiplicities $1,1,3$. The selection
relations for subsets $A,B$ are
\[
 V_AV_B=\pm V_{A\cap B}V_{A\cup B}
     \prod_{i\in A\setminus B,\,j\in B\setminus A}(w_i-w_j)^{p_{ij}}.
\]
Straightening gives a chain of subsets, uniquely recovered with
multiplicities from its phase monomial after separating full selections.
At zero support the nonzero proper selections form a chain. The six
complete flags each give $g^3$. With just one nonzero proper selection,
inverting it leaves a pair transverse equation $XY=h^p$ up to a unit.
Two single edges with two orders each give $4g^2$. All proper selections
zero is singular since every cut has value at least two.

Subtraction gives $I_{22}=2u^2(1+u+u^2)$. Likewise $I_{11}=2u^2$,
$I_{12}=I_{21}=2u^2+u^3$, the latter by removing $11+01$ or $11+10$
with count $2g^2+g$ from normalized total $u+2u^2$. The pure nonzero
degrees have coefficient $u$. The ordinary logarithm has coefficients
$u^2$ and $u^2+u^4/2$ at $11$ and $22$. The degree-two Adams correction
in the plethystic logarithm therefore gives
\[
 \Tr_{\rm alt}(\Fr_q\mid\mathcal B_{22})
      =u^2+\tfrac12u^4-\tfrac12(1-t^2)^2=(1-t)^2(1-2t).
\]
This determines the alternating trace while leaving the individual
cohomology groups of $\mathcal B_{22}$ open.

\subsection*{A mixed check with two null supports}
Consider three vertices $0,1,2$ with two edges from $0$ to each other
vertex and a single edge between $1$ and $2$. In degree $(1,2,2)$
the two affine subgraphs share vertex $0$. Deleting it leaves type
$A_2$, so at most one block can be nonsimple. Write $(1,b)$ for the
block containing $0$, allowing it to be a singleton. Enumerating the
cuts gives the following five rows, where the third column is the
normalized count on the source.
\[
\begin{array}{cccc}
\toprule
 b&(\beta,\beta),\ \beta=(1,b)& I_{\rm source}& b_{(1,b)}\\ \midrule
 (0,0)&2&F&1\\
 (0,1)&0&H&t\\
 (1,0)&0&H&t\\
 (1,1)&-4&6(1-t)^2&t+t^2\\
 (2,2)&-6&1-t&t^2+t^3+t^4\\
\bottomrule
\end{array}
\]
The cone recursion and \eqref{E:eq:strict}--\eqref{E:eq:null} give
\[
 F=20-66t+85t^2-53t^3+15t^4-t^5,\quad
 H=7-22t+24t^2-10t^3+t^4.
\]
Summing the products gives
\[
 F+2tH+6(1-t)^2(t+t^2)+(1-t)(t^2+t^3+t^4)
     =20-46t+36t^2-11t^3+t^4,
\]
the coefficient of $x_0x_1^2x_2^2$ in $D_C^{-1}$. This illustrates
the scope of the formal tests in \cite{Checks}. The first tabulation
covered $2\,892$ degrees with $19\,175$ partition terms. A second
tabulation used $382$ connected loopless graph--degree pairs with
$35\,021$ partition terms. These are checks of the weighted sum.
They cannot distinguish nontrivial phase characters that disappear
upon integration.

\section{A coordinate count in degree \texorpdfstring{$(2,2)$}{(2,2)}}\label{E:section:10}\label{E:e:kronecker}
The example of Section~\ref{E:section:9} admits a second computation for every
number $p\ge3$ of arrows. This checks the open term without
taking a trace of an IC stalk.

\begin{proposition}\label{E:statement:10.1}\label{E:e:many}
For the symmetric Kronecker quiver on $A,B$ with $p\ge3$, on
split good reductions of the ordinary selection chart one has
\[
 T_{C,(2,2)}(q)=2(q-1)^2(3q^2-3q+1)
              =q^4[x^2y^2]P/G .
\]
\end{proposition}
\begin{proof}
Write $g=q-1$. Use the elementary currents of
Sections~\ref{C:section:2} and \ref{C:section:5} and the pure-block convention of
Section~\ref{D:section:6}. For $i,j$ the two distinct colours
the supports $Q_i$ and the currents $E_i,F_i$ satisfy
\[
 Q_i D_i=Q_j^p+E_i F_i,\qquad
 Q_i'=Q_i+E_i,\quad E_i'=E_i,\quad
 F_i'=(F_i+D_i)\bmod Q_i'.
\]
The shear fixes $Q_j,F_j$ and the full phase $U$. Its opposite
interchanges $E,F$. To see the assertion about $F_j$, orient
all arrows out of $i$. On separated roots $E_i$ and the opposite
current $F_j$ are the bare phase and the negative inverse bare
phase respectively. The shear changes only the $i$-block. The
identities extend by regularity. In the same coordinates
$\operatorname{Nm}_{Q_i}E_i=\pm U\operatorname{Nm}_{Q_j}F_j$.
Consequently on the central fibre $E_i$ is a unit if and only
if $F_j$ is a unit. Here a unit means a residue with nonzero
constant term.

First consider degree $(1,2)$ with $A$ simple. Prescribing a
nonzero value of $E_A$ separates a pure simple block by the
shear, leaving an arbitrary pure double block. The latter has
$qg$ choices, one for each unit modulo $z^2$. The same holds
for a prescribed nonzero value of $F_A$. If both vanish, the
one-centre presentation of Section~\ref{C:section:10} gives
$E_B=cz,F_B=dz$. Its smoothness test is $cd\ne0$ since
$D_B(0)=cd$ for $p>2$. Together with $U$ these points give $g^3$.

In degree $(2,2)$ a unit $E_A$ or $F_A$ contributes $(qg)^2$
in each case by the same separation. They cannot both be units.
In the remaining cases write $E_A=ez,F_A=fz$.
If $e\ne0$, then
\[
 D_A=z^{2p-2}+ef,\qquad Q_A'=z(z+e),\qquad
 E_A'(-e)=-e^2,\quad E_A'(0)=0,\quad F_A'(0)=ef .
\]
For fixed $e$ the displaced point is determined. On the residual
$(1,2)$ block the prescribed value $ef$ recovers $f$. Conversely
the two values of $E_A'$ determine this polynomial by interpolation,
so the inverse shear recovers the original support. Exchange the
currents if $e=0$ and $f\ne0$. Thus the first three rows below
are disjoint and have the asserted counts.
\[
\begin{array}{lr}
\toprule
 \text{Condition}&\text{Number of open points}\\\midrule
 E_A\text{ or }F_A\text{ a unit}&2q^2g^2\\
 E_A=ez,\ F_A=fz,\ ef\ne0&qg^3\\
 E_A=ez,\ F_A=fz,\ \text{exactly one of } e,f\ne0&2g^4\\
 E_A=F_A=0,\ (E_B,F_B)\ne(0,0)&qg^3\\\bottomrule
\end{array}
\]
For the last row write $E_B=cz,F_B=dz$ using the norm criterion.
If $c\ne0$, shear at $B$. On the residual $(2,1)$ block $F_A$
is zero. The simple $B$-currents cannot both vanish by the
$(1,2)$ calculation with colours interchanged. Thus $cd\ne0$.
The opposite shear excludes $c=0,d\ne0$. Conversely if $cd\ne0$
the first shear makes $F_B'(0)$ nonzero on the residual block.
There $E_A'$ is a unit, whence $F_A'=0$ by the determinant equation
modulo $z^2$. The shear preserved $F_A$. The opposite shear gives
$E_A=0$ as well, which proves the last row by exchange of colours.

\paragraph{The locus where all four currents vanish.}
Work first over $\mathbb C$. The monochromatic full selections
vanish by the norm identity for each current. Selections of sizes
$(2,1)$ and $(1,2)$ vanish by complementation. Besides $U$ and
the empty selection only the mixed selection remains. Its value
in the finite-dual description is
\[
 V\in\mathbb C[X,Y]/(X^2,Y^2),
\]
where $X,Y$ are the selected roots. The point is fixed by the
cocharacter $(1,-1)$. On the reduced fixed locus the two colours
have equal multiplicity at every support position, since the full
selection of each separated block is nonzero and fixed. Hence
$H=\sum_{a\in A}w_a^2-\sum_{b\in B}w_b^2$ vanishes on that locus.
The Hamiltonian field of any mixed insertion $M_{11}(f)$ preserves
the fixed locus. The separated Poisson bracket extends to give
\[
 0=\{H,M_{11}(f)\}=2M_{11}((X-Y)f)
\]
at the point. Perfectness of the selection pairing implies
$(X-Y)V=0$, hence $V=b(X+Y)+SXY$. Its product with the complementary
selection is $U$ times the two crossed differences to power $p$,
up to sign. This vanishes in the truncated ring by degree.
Thus $V(X,Y)V(-X,-Y)=-2b^2XY=0$ and $b=0$.

Fix $S\ne0$ and $U\ne0$. At $0$ and $h\ne0$ take two $(1,1)$
blocks with only the empty and full selections nonzero. With
phases $u_0,u_h$ their mixed values are
$a=(-h)^p u_0$ and $b'=h^p u_h$, with $u_0u_h=U$.
Choose $a=Sh^2$ and $b'=(-1)^pUh^{2p-2}/S$.
Interpolation on the two supports gives
\[
 a(1-X/h)(1-Y/h)+b'XY/h^2\ \longrightarrow\ SXY .
\]
All other proper selections vanish. The coefficients are regular
at $h=0$ since $p>2$. Both separated blocks are singular by the
one-centre test. Closedness of the singular locus includes the
limit, and then also $S=0$. This exclusion spreads out after
discarding finitely many places. The four rows therefore exhaust
the open count. Their sum is $2g^2(q^2+qg+g^2)$.

\paragraph{Comparison with the root series.}
In the rectangle $[0,2]^2$ the mixed coefficients of $J=G/P$
vanish. For $11,22$ this is the cone condition, as it is for
$12,21$ when $p\ge4$. For $p=3$, equation~\eqref{E:e:segment}
gives $j_{12}=t j_{11}=0$ by the same string relation, and
similarly for $21$. The pure coefficients of degrees one and two
are $-u,-ut$. Thus modulo $(x^3,y^3)$,
\[
 J=1-u(x+y)-ut(x^2+y^2),\qquad
 [x^2y^2]J^{-1}=2t^2u^2+6tu^3+6u^4 .
\]
Multiplying by $q^4$ recovers the coordinate count. In particular,
for $p=3$ this gives the open contribution to the trace computed in
Section~\ref{E:section:9}. The same polynomial is obtained from the
marked-source calculation of Section~\ref{L:ex:kronecker}.
\end{proof}

\paragraph{What the central fibre records.}
For the three-arrow quiver we have now obtained the same open
count by a coordinate calculation, by extension by zero and by
removing the lower leaves with their stalk traces. The last
calculation uses the two-loop source of $\{11,11\}$ and the phase
character at $\{22\}$. These are different features of the
collision. The source describes the points of a leaf, and the
character determines which part of the stalk contributes when
those points are summed. The example of three equal particles in
Section~\ref{M:kronecker} shows why the passage from the total
trace to the open count can distinguish imaginary simple roots
with identical positive halves.
\clearpage\endgroup
\clearpage
\renewcommand{\runhead}{References}
\phantomsection\label{references}
\pdfbookmark[0]{References}{refsec}

\end{document}